\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=1.1in]{geometry}

\usepackage{amsmath,amssymb,mathtools,mathrsfs,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage{array,placeins}
\usepackage{hyperref}
\usepackage{xcolor}
\hypersetup{colorlinks,	linkcolor={red!50!black},citecolor={blue!50!black},urlcolor={blue!75!black}}

\newcommand{\paperkeywords}{Kirillov--Reshetikhin crystals, perfect crystals, coherent families,
  theta bases, global cluster bases, quantum affine algebras, Schubert Cox rings}
\usepackage{bookmark}
\bookmarksetup{depth=2,open,openlevel=1}
\hypersetup{pdftitle={Kirillov--Reshetikhin crystals from cluster structures on KR Cartan algebras},
  pdfauthor={JiaRui Fei},pdfkeywords={\paperkeywords}}

\numberwithin{equation}{section}
\allowdisplaybreaks

\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\Cox}{Cox}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\KR}{KR}
\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\divg}{div}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\Der}{Der}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Up}{\mathcal U_{\mathrm{pol}}}
\newcommand{\Lp}{\mathcal L_{\mathrm{pol}}}
\newcommand{\g}{\mathfrak g}
\newcommand{\ga}{\mathfrak a}
\newcommand{\h}{\mathfrak h}
\newcommand{\tc}{\mathfrak C}
\newcommand{\cL}{\mathcal L}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cJ}{\mathcal J}
\newcommand{\OO}{\mathcal O}

\newtheorem*{introresult}{Theorem}
\newtheorem*{introconsequence}{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\deSeedQ}{\mathbb Q}
\newcommand{\deSeedUinv}{\mathcal U^{\mathrm{inv}}}
\newcommand{\deSeedSl}{\mathscr S}
\newcommand{\deSeeddd}{\mathrm d}
\newcommand{\deSeedHH}{\mathcal H}
\newcommand{\deSeedpa}{\operatorname{pa}}
\newcommand{\deSeedch}{\operatorname{ch}}
\DeclareMathOperator{\deSeedGr}{Gr}
\DeclareMathOperator{\deSeeddlog}{dlog}

\providecommand{\Eul}{\mathsf E}
\providecommand{\divisor}{\operatorname{div}}

\begin{document}
\raggedbottom

\title[KR crystals from cluster structures on KR Cartan algebras]{Kirillov--Reshetikhin Crystals from Cluster Structures on KR Cartan Algebras}
\author{JiaRui Fei}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University, China}
\email{jiarui@sjtu.edu.cn}
\thanks{The author was supported in part by National Natural Science Foundation of China (No. 12571038)}

\date{}
\dedicatory{}

\begin{abstract}
We construct a polyhedral model for every Kirillov--Reshetikhin (KR) crystal $B^{r,s}$. For each finite node $r$ of an affine diagram, the lattice points in the dilates of one rational polytope carry the crystals of all widths $s$. We identify the Cartan algebra of the restricted KR modules with a Schubert Cox ring and construct the finite crystal on its regular theta basis.

We obtain the affine arrows by loop translation in untwisted type, seed transposition in four twisted families, and folding in $A_{2n}^{(2)}$. In the translated and transposed cases the quantum upper cluster algebras realize the KR modules up to loop rotation. Their global cluster bases restrict to the upper global bases of these modules.

We prove the perfectness and coherent-family conjectures in all affine types. The minimum level is $\lceil s/c_r\rceil$ for the KR scaling factor $c_r$. The crystal is perfect precisely when $c_r\mid s$. At each node we construct the limit of the perfect crystals and the embedding associated with each minimal element.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage

\section*{Introduction}
Deleting the arrows of color $0$ from a Kirillov--Reshetikhin (KR)
crystal $B^{r,s}$ leaves a disjoint union of finite highest weight
crystals. The character of the quantum KR module $W^{r,s}$ determines
this union up to isomorphism. How do the arrows of color $0$ connect
its components? A uniform answer would give a combinatorial model
of $B^{r,s}$ for every affine type, finite node $r$, and width
$s\ge1$ \cite{LenartScrimshaw,JangScrimshaw}.

For each $r$ we construct a rational polytope whose $s$th dilate
realizes $B^{r,s}$ on its lattice points. We determine the minimum
level of each crystal, prove the conjectural criterion for perfectness,
and construct the limit of the perfect crystals at $r$.

We assemble the duals of the restricted KR modules into a graded
algebra with an action of the current algebra. For each finite
Chevalley generator we find a cluster chart in which it acts as
a monomial times a partial derivative. Whenever this action on
a theta function is nonzero, its leading term determines a crystal
arrow. The construction from frozen vertices in \cite{FeiCrystal}
treats skew-symmetric exchange matrices. The approach of
\cite{FeiTheta} using the theta basis of Gross, Hacking, Keel, and
Kontsevich \cite{GHKK} also applies to skew-symmetrizable matrices.

\begin{introresult}[The Cartan algebra]
Let $\omega_r$ be the finite fundamental weight at $r$, and let
$K_{r,m}$ be the restricted KR module of highest weight $m\omega_r$
for the untwisted or fixed-point twisted current algebra.
With Cartan multiplication, the graded sum
$R_r=\bigoplus_{m\ge0}K_{r,m}^*$ is the Cox ring of an affine
Schubert variety $Y_r$. Its unique Schubert boundary divisor
$D_r$ gives
\[ \Cl(Y_r)=\Z[D_r],\qquad R_r\simeq\bigoplus_{m\ge0}H^0(Y_r,\OO_{Y_r}(mD_r)). \]
This isomorphism identifies Cartan degree one with the primitive
divisor class $[D_r]$. The lifted Schubert seed, which we call the
\emph{origin seed}, gives $R_r$ the structure of an upper cluster
algebra with polynomial frozen variables.
\end{introresult}

Cartan multiplication is dual to the maps taking a cyclic vector
to the tensor of two cyclic vectors. The KR--Demazure correspondence
identifies a Veronese subalgebra of $R_r$ with a section ring.
We compute the character on the cyclic line to recover the primitive
divisor class and hence every graded piece
(Theorem~\ref{thm:kr-primitive-cox} and Corollary~\ref{cor:kr-origin-cluster}).

The \emph{regular theta functions} are those that extend across all
frozen divisors. In degree $m$ they form a basis of $K_{r,m}^*$.
With the opposition convention \eqref{eq:opposition-convention},
the leading terms of the finite Chevalley operators give the
crystal of $K_{r,m}$ (Theorem~\ref{thm:origin-theta-crystals}).
The positive affine generator at the origin need not give the desired
arrows of color $0$ (Section~\ref{sec:even-rank-one}).

In untwisted type we let the loop variable $t$ act by $u+a$ with
$a\ne0$. Since $u+a$ is invertible in the truncated current ring,
both affine generators act. We construct a \emph{translated seed}
on $R_r$ adapted to this action. For twisted currents the diagram
automorphism couples the eigenspaces to the powers of $u$.
Translation need not preserve this condition. We use transposition
or folding instead.

\begin{introresult}[The affine crystal and its quantum realization]
For every affine type and finite node $r$ there is a seed with vertex
set $V$ and a rational polytope $\mathscr P_r\subset\mathbb R^V$ such that
\[ s\mathscr P_r\cap\Z^V\simeq B^{r,s}\qquad(s\in\Z_{\ge1}). \]
These points index the regular theta functions of width $s$.
At the spin node of $A_{2n}^{(2)}$ this means Cartan degree $2s$.
Section~\ref{sec:seed-constructions} gives the polytopes and arrows.

In untwisted type and the four twisted families of
Table~\ref{tab:transposed-nodes}, the width-$s$ summand of the
translated or transposed quantum upper cluster algebra is isomorphic
to $W^{r,s}$ up to loop rotation. With the integral form, bar
involution and crystal lattice of the seed, the \emph{global cluster
basis} in this summand is the upper global basis. The Kashiwara
operators on its residue classes give the arrows of $B^{r,s}$.
\end{introresult}

The raising length of the string of color $i$ through $b$ is
$\varepsilon_i(b)=\max\{k:\widetilde e_i^k b\ne0\}$. Write
$\varepsilon(b)=\sum_i\varepsilon_i(b)\Lambda_i$ for the corresponding
sum of affine fundamental weights. Its pairing with the central
element $c_{\rm aff}$ is the \emph{level} of $b$. The following
result proves the minimum level and perfectness conjecture
\cite[Conjecture~2.1(1)]{HKOTY,HKOTT} and the coherence conjecture
\cite[Remark~2.5]{HKOTT}. See also \cite[Conjecture~1.1(iii)--(iv)]{KNO}.

\begin{introconsequence}[Minimum level, perfectness, and coherence]
In untwisted type normalize long roots to have squared length two
and set $c_r=2/(\alpha_r,\alpha_r)$ for the simple root $\alpha_r$.
In twisted type set $c_r=1$. The \emph{minimum level} is
\[ \min_{b\in B^{r,s}}\langle c_{\rm aff},\varepsilon(b)\rangle=\lceil s/c_r\rceil. \]
The crystal is perfect exactly
when $c_r\mid s$, in which case its level is $s/c_r$.
At each node the perfect crystals $B^{r,c_r\ell}$, $\ell\ge1$,
form a \emph{coherent family}. Each element of minimum level determines
an embedding of the corresponding crystal, with its weights and
string functions shifted, into a common limit. The embedding sends
that element to the distinguished vertex, and the images cover the limit.
\end{introconsequence}

\subsection*{Reading the arrows}
In untwisted type the translated seed has one frozen variable for
each affine node. For each lowering current $F_i$ there is an
\emph{adapted chart} in which $F_i=\kappa x^u\partial/\partial b$,
where $b$ is frozen, the monomial $x^u$ is independent of $b$,
and $\kappa\ne0$. Let $T_i$ be the tropical change of coordinates
to this chart for the opposite exchange matrix, and let $e_b$ be
the coordinate vector at $b$. For a theta index $g$ the coordinate
at $b$ gives the length of the lowering string, and one step adds
the fixed vector $u-e_b$ in this chart \cite[Theorem~7.1]{FeiTheta}.
\[ \varphi_i(g)=(T_i g)_b,\qquad \widetilde f_i g=T_i^{-1}(T_i g+u-e_b)\quad\text{if }\varphi_i(g)>0. \]
The main difficulty is to find a chart for the affine raising
operator. We reduce this problem to constructing a \emph{reddening
sequence}, a sequence of mutations after which all $c$-vectors
for principal coefficients are nonpositive. When the coefficient of
$\alpha_r$ in the highest root exceeds one, we first prove reddening
for a second seed, the \emph{spectral seed}. Its variables are
spectral coordinates on a transverse slice and chamber minors.
We identify the frozen sections by their Poisson brackets and
recover a common cluster by applying simple root operators to
terminal minors. The common cluster transfers reddening to the
translated seed (Theorem~\ref{supp:thm:next-common-spectral-seed}).

In $A_{2n-1}^{(2)}$, $D_{n+1}^{(2)}$, $E_6^{(2)}$, and $D_4^{(3)}$,
we transpose the seed of an ambient untwisted type. A step of
color $i$ in the transposed seed gives $t_i$ successive ambient
steps, with $t_i$ as in Table~\ref{tab:transposed-nodes}
(Proposition~\ref{prop:transposed-seed-structure}). This constructs
the affine crystal directly on the transposed lattice.

In twisted type the Cartan algebra of the simply laced cover
degenerates to $R_r$ except at the spin node of $A_{2n}^{(2)}$,
where it degenerates to the second Veronese of $R_r$
(Theorem~\ref{thm:cartan-degeneration}). In $A_{2n}^{(2)}$ this
degeneration uses the cover $A_{2n}$ and the filtration by order
of vanishing along an isotropic Grassmannian. Sections on its normal
bundle recover every Cartan degree and give a multiplicity-free
finite character (Theorem~\ref{thm:normal-cartan}). To construct
the affine arrows we use the virtual component in a tensor product
of two $A_{2n-1}^{(1)}$ crystals. Multiplicity one determines the
finite crystal isomorphism uniquely. On this component
$\widetilde f_0$ acts by $(\widetilde f_0^A)^2$
\cite[\S2.4]{OSSVirtual}. Section~\ref{sec:even-rank-one} treats $n=1$ directly.

\subsection*{Quantum recognition and perfectness}
In untwisted type the Chevalley commutators force the
\emph{exact boundary pair} condition of
Section~\ref{sec:quantum-realization} except at the ends of type $A$.
It relates the exponents of the raising and lowering monomials.
At these ends all variables are frozen, so we give the quantum
action directly on monomials (Proposition~\ref{lem:affine-frozen-multiplier}
and Theorem~\ref{thm:untwisted-quantum}). In the four families of
Table~\ref{tab:transposed-nodes}, transposition preserves exact
pairs and transposes the Cartan matrix \cite[Proposition~6.6]{FeiTheta}.
For exact pairs the global cluster basis and the theta basis give
the same crystal \cite[Theorem~9.1 and Corollary~9.2]{FeiLiu}.
Connectedness and the unique top vertex give irreducibility.
Multiplicity one at $s\omega_r-\alpha_r$ forces a single string
of roots of the Drinfeld polynomial at $r$
(Lemma~\ref{lem:string-recognition}), identifying the module up to loop rotation.

The key to perfectness is a degree identity. In untwisted type,
subtracting the opposite $g$-vector of a theta function from the
exponent vector of a frozen monomial exchanges bounds on the
lowering and raising lengths (Lemma~\ref{lem:theta-complement}).
These bounds define two filtrations by simultaneous kernels. Their
Rees algebras have a common toric degeneration after we regrade
the lowering algebra by complementary width
(Section~\ref{sec:theta-levels}).
For a vertex of width $s$ and level $\ell$, the difference
$c_r\ell-s$ is the degree of a regular theta function of order zero
along each frozen divisor. This difference vanishes precisely on
frozen monomials (Theorem~\ref{thm:theta-degree-level}).
At a perfect width each minimal vertex is therefore a frozen
monomial. Subtracting its exponent vector embeds the crystal,
with the indicated shifts, into the common limit. We restrict
these embeddings to the scaled lattice in the transposed families.
In even twisted type the limit is a component of the tensor
product of two type-$A$ limits
(Proposition~\ref{prop:even-perfect-limit}).

\subsection*{Relation to earlier work}
In nonexceptional types, Fourier, Okado, and Schilling proved the
perfectness criterion at every node and width \cite[Theorem~1.2]{FOSPerfect}
using the KR crystals and combinatorial models of \cite{OSExistence,FOSNonexceptional}.
Lenart and collaborators gave path and alcove models for $B^{r,1}$ in
all untwisted types. They verified the width-one perfectness criterion
at every untwisted exceptional node except two in $E_8^{(1)}$
\cite[Theorem~A.3]{LNSSS}.
At the minuscule nodes of $E_6^{(1)}$ and $E_7^{(1)}$, Hiroshima proved
perfectness at every width using Jang's polyhedral models
\cite{JangMinuscule,HiroshimaMinuscule}. For other models at these nodes,
see \cite[Theorem~3.15 and Corollary~3.16]{JS} and \cite[Theorem~3.5]{BS7}.

Known coherent families include $\{B^{1,s}\}_{s\ge1}$ in type
$A_n^{(1)}$ \cite[\S3.4]{KNO} and the families at the nodes adjacent
to $0$ in $D_4^{(3)}$ \cite[Theorem~1.2 and \S7.3]{KMOY} and
$G_2^{(1)}$. In the latter case, Misra, Mohamad, and Okado constructed
the limit of Yamane's perfect crystals \cite{YamaneG2,MMOG2}.

Lenart and Scrimshaw related tensor products of nonexceptional KR crystals
of different levels to Demazure crystals \cite{LenartScrimshaw}.
Poincar\'e--Birkhoff--Witt models
cover all widths at nodes in the diagram-automorphism orbit of $0$
\cite{JangScrimshaw}. Crystal pseudobases were known at all
nodes and widths in $G_2^{(1)}$ and $D_4^{(3)}$ \cite{NaoiG2} and at
the near-adjoint nodes in $E_{6,7,8}^{(1)}$, $F_4^{(1)}$, and
$E_6^{(2)}$ \cite{NaoiScrimshaw}. Assuming perfectness on the simply laced
cover, Naito and Sagaki constructed perfect fixed-point crystals and
conjectured their identification with twisted KR crystals
\cite[Conjecture~5.7.1]{NaitoSagaki}.

We use restricted current modules \cite{CM}, their Demazure
realizations \cite{FL,FK,KV} and Schubert seeds
\cite{GYIntegral,GLSFlags,Francone,FranconeLifting}. The Schubert
root charts of \cite{FeiSchubert} give the finite arrows at the
origin. We use the interior translation of \cite[Proposition~6.3]{FeiSchubert}
to determine the first dilate of each $\mathscr P_r$ with an
interior lattice point (Corollary~\ref{cor:kr-interior}).
In type $A$ we recover Scott's Grassmannian cluster structures \cite{Scott}.

\subsection*{Organization}
Part~\ref{part:crystals} constructs the seeds and arrows
(Sections~\ref{sec:origin-model}--\ref{sec:translated-structure}),
identifies the quantum KR crystals (Section~\ref{sec:theta-simplicity-limit}),
and proves perfectness and coherence (Section~\ref{sec:theta-levels}).
Part~\ref{part:charts} develops the Schubert geometry, constructs the
spectral charts and transfers reddening to the translated seeds
in Section~\ref{sec:reddening}. Page~\pageref{guide:types} gives a guide by type.

We work over $\C$ and use Bourbaki numbering for the finite nodes,
with the ambient numbering of Table~\ref{tab:transposed-nodes}
in the transposed types.

\clearpage
\part{Cluster structures and Kirillov--Reshetikhin crystals}\label{part:crystals}

\section{KR Cartan algebras and their Schubert seeds}\label{sec:origin-model}\label{sec:kr-realization}

\subsection{Current modules and Cartan multiplication}

Let $\g$ be a complex simple Lie algebra of rank $n$, and let
$G$ be the simply connected group with Lie algebra $\g$.
Fix a pinning, with Cartan subalgebra $\h$, Chevalley generators
$e_i,f_i,h_i$, simple roots $\alpha_i$, and fundamental
weights $\omega_i$, where $1\le i\le n$. We use the Cartan matrix
$A_{ij}=\langle\alpha_j,\alpha_i^\vee\rangle$. We denote the
fundamental coweights by $\omega_i^\vee$ and the irreducible
$\g$-module of highest weight $\lambda$ by $V(\lambda)$.

In untwisted type the current algebra is $\tc=\g[u]$. To define the
\emph{twisted current algebra}, fix a pinned diagram automorphism $\sigma$ of
order $m$ of a simply laced simple Lie algebra $\ga$, and a primitive
$m$-th root of unity $\zeta$. Write $\ga_j$ for the $\zeta^j$-eigenspace
of $\sigma$, with $j$ read modulo $m$. Then
$\tc=\bigoplus_{j\ge0}\ga_j\otimes u^j$ and $\g=\ga_0$.
Write $\tc[j]$ for the subspace of current degree $j$ and
$\tc_+=\bigoplus_{j>0}\tc[j]$. The superscripts in
$\tc^-\oplus\tc^0\oplus\tc^+$ refer to negative, zero and positive
finite weights. In type $A_{2n}^{(2)}$ we use the fixed-point
realization with finite part $B_n$. The hyperspecial realization
has finite part $C_n$.

Fix a finite node $r$. Let $\xi_r$ be a nonzero current of weight
$-\alpha_r$ in the first positive degree in which that weight
occurs. For untwisted currents, $\xi_r=f_r\otimes u$. In the
twisted families other than $A_{2n}^{(2)}$, its degree is one at
a short root and $m$ at a long root. In $A_{2n}^{(2)}$ it is one at every node. The \emph{restricted Kirillov--Reshetikhin module}
$K_{r,s}=\KR(s\omega_r)$, for $s\ge0$, is generated by a vector
$v_s$ subject to
\begin{equation}\label{eq:kr-presentation}
\begin{aligned}
 \tc^+v_s&=0,&(\tc^0\cap\tc_+)v_s&=0,&
 hv_s&=s\omega_r(h)v_s\quad(h\in\h),\\
 f_iv_s&=0\quad(i\ne r),&f_r^{s+1}v_s&=0,&\xi_rv_s&=0.
\end{aligned}
\end{equation}
For the defining relations see \cite[Sections~2--3]{CM},
\cite[Section~3.2]{FL} and \cite[Section~7.2]{KV}.
In type $A_{2n}^{(2)}$, bracketing $\xi_r$ with a suitable
zero-weight element of current degree one gives a nonzero multiple
of $f_r\otimes u^2$ by \cite[Lemma~3.1(ii)]{CM}. Both operators
kill $v_s$, so $(f_r\otimes u^2)v_s=0$. We write $K_s$ for
$K_{r,s}$ when the node is fixed.

The tensor $v_s\otimes v_t$ satisfies \eqref{eq:kr-presentation} for
$s+t$. Hence there is a unique current-module map
$\Delta_{s,t}:K_{s+t}\to K_s\otimes K_t$ taking $v_{s+t}$ to this tensor.
Coassociativity and symmetry under the tensor flip follow by
evaluating on the cyclic vector. Dualizing gives the commutative
graded \emph{KR Cartan algebra}
\[ R_r=\bigoplus_{s\ge0}K_{r,s}^*,\qquad \varphi\psi=\Delta_{s,t}^*(\varphi\otimes\psi) \quad(\varphi\in K_s^*,\ \psi\in K_t^*). \]

We refer to $s$ as the \emph{Cartan degree}. The current grading on
$K_s$ gives its dual the grading $(K_s^*)_{-j}=K_s[j]^*$.

To fix the weights on dual modules, let $\varsigma$ be the pinned
diagram involution induced by $-w_0$, where $w_0$ is the longest
element of the finite Weyl group. We extend it coefficientwise to
$\g[u]$. In the twisted families finite opposition is trivial, and
we take $\varsigma=\mathrm{id}$ on $\tc$. For $X\in\tc$ we define
\begin{equation}\label{eq:opposition-convention} (D_X\varphi)(v)=-\varphi(\varsigma(X)v).\end{equation}
Each $D_X$ preserves Cartan degree and satisfies the Leibniz rule.
With this convention the degree-zero current component of $K_s^*$
has highest weight $s\omega_r$, including at the non-self-dual nodes
in types $A$, $D$ and $E_6$. For $i>0$ write $E_i=D_{e_i}$,
$F_i=D_{f_i}$ and $H_i=D_{h_i}$, except under the spectral indexing
of Section~\ref{sec:spectral-data}.

The degree-two generator at the first symplectic node in
\eqref{eq:symplectic-polynomial-ring} shows that $R_r$ need not be
generated in degree one.

\subsection{Schubert Cox rings}\label{sec:schubert-foundation}

We recall the Schubert seed of \cite{FeiSchubert} and identify
its divisor grading with the Cartan grading of $R_r$.

Let $Y=X_w^{P_J}$ be a positive-dimensional Schubert variety in a
partial flag variety of a symmetrizable Kac--Moody group. Here
$P_J$ is the standard parabolic attached to the simple roots in $J$,
and $w$ is the minimal representative of its coset modulo the
parabolic Weyl group $W_J$. Write $C$ for the open Schubert cell,
$d=\ell(w)$ for its dimension, and $S=\supp(w)$ for the simple
reflections occurring in a reduced expression for $w$. The classes
of the prime divisors $D_1,\ldots,D_q$ in $Y\setminus C$ form a
basis of the divisor class group $\Cl(Y)$ \cite[Section~2.1]{FeiSchubert}.

We use these divisors to define the \emph{Cox ring}
\[ \Cox(Y)=\bigoplus_{\mathbf a\in\Z^q}H^0\!\left(Y,\OO_Y\!\left(\sum_{j=1}^q a_jD_j\right)\right)\boldsymbol\tau^{\mathbf a}\subset\C[C][\tau_1^{\pm1},\ldots,\tau_q^{\pm1}]. \]
We interpret the sheaf associated with a Weil divisor as a rank-one
reflexive sheaf.
Write $\tau_j$ for the canonical section of $D_j$.
For $0\ne f\in\C[C]$, its \emph{minimal homogeneous lift}
is $\boldsymbol\tau^{\nu(f)}f$, where
$\nu(f)_j=-\ord_{D_j}(f)$ and $\boldsymbol\tau^{\mathbf a}=\prod_j\tau_j^{a_j}$.
As a section of $\OO_Y(\sum_j\nu(f)_jD_j)$, this lift has order
zero along every $D_j$ \cite{Francone,FranconeLifting}.

\subsection{Reduced-word seeds}

Choose a reduced expression $w=s_{i_1}\cdots s_{i_d}$.
Let $p(k)$ and $s(k)$ be the preceding and following
positions carrying the letter $i_k$, with values $-\infty$ and
$+\infty$ when there is no such position. For the prefix
$w_{\leq k}=s_{i_1}\cdots s_{i_k}$ we use the \emph{unipotent
minor} $f_k=D_{\Lambda_{i_k},w_{\leq k}\Lambda_{i_k}}$. Here
$\Lambda_i$ denotes the fundamental weight at $i$, and the minor
is the matrix coefficient on $C$ between extremal weight vectors
of the indicated weights in the module of highest weight $\Lambda_{i_k}$.

The position $k$ is mutable precisely when $s(k)<+\infty$.
The last occurrence of each letter is frozen.
Our exchange matrix $B$ has one row for each mutable position and
one column for each position. Mutation at $k$ replaces $x_k$ by
$x_k'$ according to
\[ x_kx_k'=\prod_j x_j^{[B_{kj}]_+}+\prod_j x_j^{[-B_{kj}]_+},\qquad [a]_+=\max(a,0). \]
For the reduced word the entries are given by the Cartan matrix $A$.
\begin{equation}\label{eq:word-matrix}
 B_{kj}=\begin{cases}
  1,&j=p(k),\\
  -1,&j=s(k),\\
  A_{i_j i_k},&j<k<s(j)<s(k),\\
  -A_{i_j i_k},&k<j<s(k)<s(j),\\
  0,&\text{otherwise}.
 \end{cases}
\end{equation}
These are the classical specializations of the reduced-word seeds
of Goodearl and Yakimov. Their construction uses a symmetric
\emph{Cauchon--Goodearl--Letzter (CGL) extension} in the quantum
setting \cite[Theorems~7.1 and~7.3]{GYIntegral}.
Let $\nu$ be the $q\times d$ matrix with $k$th column $\nu(f_k)$.
To lift the seed to $\Cox(Y)$, replace each $f_k$ by
$x_k=\boldsymbol\tau^{\nu(f_k)}f_k$ and adjoin the frozen boundary
sections $\tau_1,\ldots,\tau_q$. Homogeneity gives the extended
exchange matrix $\widetilde B=(B\mid-B\nu^{\mathsf T})$.

We can read both $\nu$ and the boundary columns directly from the
word. Let $j$ be the position whose deletion gives a reduced
expression for the minimal representative indexing $D_a$.
By \cite[Lemma~3.2 and Theorem~3.4]{FeiSchubert},
\[ \nu(f_k)_a=\langle\Lambda_{i_k},s_{i_k}\cdots s_{i_{j+1}}\alpha_{i_j}^\vee\rangle\quad(k\ge j),\qquad \widetilde B_{k,\tau_a}=\delta_{s(k),j}-\delta_{k,j}\quad(k\text{ mutable}). \]
We have $\nu(f_k)_a=0$ for $k<j$, and the product of reflections
is empty for $k=j$.
For a seed $\Sigma$ with mutable coordinates $x_k$ and frozen
coordinates $b_j$, let $\Lp(\Sigma)$ be the Laurent ring in the
$x_k$ with polynomial coefficients in the $b_j$. Intersecting
these rings over the mutation class gives the
\emph{upper cluster algebra with non-inverted frozen variables},
\[ \Lp(\Sigma)=\C[x_k^{\pm1}:k\text{ mutable}][b_j:j\text{ frozen}],\qquad \Up(\Sigma)=\bigcap_{\Sigma'\sim\Sigma}\Lp(\Sigma'). \]
We call $\Spec\Lp(\Sigma)$ the \emph{mixed Laurent chart}.

\begin{proposition}\label{prop:schubert-cox}
The lifted seed satisfies
\[ \Cox(Y)=\Lp(\Sigma)\cap\bigcap_{k\text{ mutable}}\Lp(\mu_k\Sigma)=\Up(\Sigma). \]
It has $d-|S|$ mutable and $|S|+q$ frozen variables.
In every seed the coordinates are pairwise nonassociated primes.
The extended exchange matrix has full row rank and primitive rows.
The degrees of the frozen variables sum to $-K_Y$.
All reduced expressions of $w$ give the same mutation class,
and every seed in this class is the minimal lift of its cell seed.
\end{proposition}

\begin{proof}
The ring equalities, minimality, frozen degree sum and independence
of the word follow from \cite[Theorem~3.4 and Corollary~3.8]{FeiSchubert}. Counting last
occurrences and boundary sections gives the two numbers of variables.
In \eqref{eq:word-matrix} the last nonzero entry of row $k$ is $-1$
in column $s(k)$. Ordering the rows and their successor columns by
$s(k)$ gives a triangular minor with diagonal $-1$. This proves full
row rank and primitivity. Primality follows from the general
criterion below.
\end{proof}

The \emph{universal grading} takes values in
$\Cl(Y)\oplus Q_S$, where $Q_S=\sum_{i\in S}\Z\alpha_i$
is the root lattice of the support
\cite[Proposition~3.6]{FeiSchubert}. For the affine Schubert varieties considered here, it records current
degree, finite Cartan weight, and Cartan degree. Finite Cartan weights
alone do not recover this grading.

\phantomsection\label{obs:coordinate-primes}
In any upper cluster algebra of full row rank with polynomial
frozen variables, a Laurent monomial in any seed belongs to
the algebra only if all its exponents are nonnegative.
The algebra is factorial exactly when the exchange rows are primitive.
In that case the coordinates of every seed are pairwise nonassociated
primes \cite[Lemma~1.4 and Proposition~1.5]{FeiSchubert}. Thus, if
two seeds in the mutation class have no mutable variable in common,
their mixed Laurent charts cover in codimension one
\cite[Corollary~1.6]{FeiSchubert}.

\subsection{Boundary degrees and the canonical form}

Suppose now that $\Cl(Y)=\Z[D]$. There is a unique Schubert
boundary divisor $D$, with canonical section $\tau$.
If it is indexed by $ws_\beta$, with $\beta$ positive, the formula
for the terminal degrees and Proposition~\ref{prop:schubert-cox} give
\[ -K_Y=\kappa[D],\qquad \kappa=1+\langle\rho,\beta^\vee\rangle,\qquad \deg\widetilde\Delta_i=\langle\Lambda_i,\beta^\vee\rangle, \]
where $\Delta_i=D_{\Lambda_i,w\Lambda_i}$ is the terminal
$i$-minor for $i\in S$ and $\widetilde\Delta_i$ is its minimal
homogeneous lift. Here $\rho$ is a Weyl vector for the Kac--Moody root system, so it pairs to one with every simple coroot. For the coordinate volume form on the cell,
we have, up to a nonzero scalar,
\begin{equation}\label{eq:cell-volume} \omega_C=\left(\prod_{i\in S}\Delta_i\right)d\log f_1\wedge\cdots\wedge d\log f_d.\end{equation}
Indeed, in the cell coordinates of \cite[proof of Lemma~3.1]{FeiSchubert},
the Jacobian of the prefix minors is triangular with diagonal entries
$f_{p(k)}$, where $f_{-\infty}=1$. Its determinant is the product
of the nonterminal minors. Thus
$\Omega=\tau^\kappa\omega_C\wedge d\log\tau$ is, up to scalar,
the wedge of logarithmic differentials of the mutable variables
and ordinary differentials of the frozen variables. It has degree
$\kappa$ and divisor zero on $\Spec\Cox(Y)$ by the chart cover
in \cite[Theorem~3.4]{FeiSchubert}.

We use the following criterion for both translated and spectral seeds.

\begin{proposition}\label{prop:volume-criterion}
Let $R$ be a finitely generated normal positively graded
$\C$-domain with $R_0=\C$, and let $\Omega$ be a
homogeneous rational top form with divisor zero and degree
$\kappa$. Suppose a homogeneous seed has pairwise nonassociated
prime coordinates which form a transcendence basis and generate
$\Frac R$. Assume its extended exchange matrix has full rank
and primitive rows, and each variable obtained by a single mutation
belongs to $R$. Then
\[ R=\Up(\Sigma)\quad\Longleftrightarrow\quad\sum_{b\text{ frozen}}\deg b=\kappa. \]
When these conditions hold, the initial and adjacent mixed Laurent
charts cover $\Spec R$ in codimension one. In particular,
\[ R=\Lp(\Sigma)\cap\bigcap_{i\ {\rm mutable}}\Lp(\mu_i\Sigma). \]
In this case inverting all initial coordinates gives their Laurent
polynomial ring, and the form
$\bigwedge_i d\log x_i\wedge\bigwedge_f db_f$ in mutable coordinates
$x_i$ and frozen coordinates $b_f$ is a nonzero scalar multiple of $\Omega$.
\end{proposition}

\begin{proof}
This is \cite[Theorem~1.2 and its proof]{FeiSchubert}. In particular,
each mixed Laurent ring is the localization at its mutable variables,
and mutation changes the indicated form only by sign.
\end{proof}

\subsection{Demazure section rings}

For untwisted types we normalize long roots to have squared length
two and write $t_i=2/(\alpha_i,\alpha_i)$.
Table~\ref{tab:kr-periods} gives the integer $p_r$ for which the
degrees divisible by $p_r$ form a Demazure section ring. We call
$p_r$ the \emph{Veronese index} and write
$R_r^{(p_r)}=\bigoplus_{a\ge0}(R_r)_{ap_r}$. The table also gives
the anticanonical degree $\kappa_r$. Here $h^\vee$ is the dual
Coxeter number of $\g$.

\begin{table}[ht]
\centering
\caption{Veronese indices and anticanonical degrees.}
\label{tab:kr-periods}
\begin{tabular}{llll}
\toprule
Current type&Finite type&$p_r$&$\kappa_r$\\
\midrule
Untwisted&Any simple type&$t_r$&$t_rh^\vee$\\
$A_{2n-1}^{(2)}$, $n\ge2$&$C_n$&1&$2n$\\
$D_{n+1}^{(2)}$, $n\ge3$&$B_n$&1&$2n$\\
$E_6^{(2)}$&$F_4$&1&12\\
$D_4^{(3)}$&$G_2$&1&6\\
$A_{2n}^{(2)}$, $r<n$&$B_n$&2&$2n+1$\\
$A_{2n}^{(2)}$, $r=n$&$B_n$&4&$4n+2$\\
\bottomrule
\end{tabular}
\end{table}

We use the fixed-point realization in the last two lines.
For $n=1$ the finite algebra is $\mathfrak{sl}_2$, and
$\omega_1$ denotes its fundamental weight.

In the Demazure realizations below, we precompose the geometric
current action with $\varsigma$. The geometric action on the
dual section ring then agrees with
\eqref{eq:opposition-convention}.

\begin{proposition}\label{prop:kr-demazure-period}
For every type and node in Table~\ref{tab:kr-periods}, there are a
dominant affine weight $\Lambda$ and an affine Weyl group element
$w$, minimal modulo the stabilizer of $\Lambda$, such that
$K_{ap_r}\simeq V_w(a\Lambda)$ for every $a\ge0$. Here $V_w(a\Lambda)$
is the \emph{Demazure module} generated by the extremal weight line
of weight $w(a\Lambda)$ under the positive affine Borel subalgebra.
We choose the null-root component of $\Lambda$ so that the cyclic
vectors have current degree zero. The isomorphisms respect
the gradings, cyclic vectors, and tensor maps.
Consequently, the Veronese algebra $R_r^{(p_r)}$ is the complete
section ring of the ample line bundle $\cL_\Lambda$ of weight $\Lambda$
on $Y_r=X_w^{P_\Lambda}$, where $P_\Lambda$ stabilizes the highest-weight line.
\end{proposition}

\begin{proof}
In untwisted type the invariant form identifies $\omega_r^\vee$
with $t_r\omega_r$. Thus the KR--Demazure isomorphism of Fourier and
Littelmann \cite[Theorem~4]{FL} applies with their $d_r=t_r$.
The corresponding Schubert variety is indexed by $\omega_r^\vee$
in the affine Grassmannian of the adjoint group, whose cocharacter
lattice contains all fundamental coweights. We use the opposition
convention \eqref{eq:opposition-convention} for its current action.

For the first four twisted families in Table~\ref{tab:kr-periods},
which we call \emph{reduced}, we use $K_s=D(s,s\omega_r)$
\cite[Proposition~7.2]{KV}. We spell out the argument in small ranks.
In $A_3^{(2)}$ and $D_4^{(2)}$, the fundamental local Weyl module is $D(1,\omega_r)$.
In its defining Demazure relations, the exponent of the first
positive current of weight $-\alpha_r$ is
$1+\max\{0,\langle\omega_r,\alpha_r^\vee\rangle-1\}=1$
\cite[Theorem~5.0.2 and its proof]{FK}. Thus this module already
satisfies the additional KR relation $\xi_rv_1=0$ and equals
$K_1$. For arbitrary $s$, Chari--Moura's embedding realizes
$K_s$ as the submodule of $K_1^{\otimes s}$ generated by
$v_1^{\otimes s}$ \cite[Theorem~3.4(ii)]{CM}.
The Demazure Cartan embedding has the same cyclic image.
Proposition~\ref{supp:prop:even-demazure} proves the assertion for
$A_{2n}^{(2)}$, with central level two and Veronese indices two
and four.

The Cartan embedding between integrable highest-weight modules
sends the relevant extremal vector to the tensor of extremal
vectors. Its restriction to the Demazure submodules is therefore
the prescribed cyclic-vector map. Borel--Weil for Schubert
varieties identifies the dual modules with the section spaces of
$\cL_{a\Lambda}$, and identifies their multiplication with
the dual tensor maps \cite[Chapter~8]{Kumar}. This proves the
assertion about graded algebras.
\end{proof}

We next bound the current degrees needed at a fixed node. For the
classical families, see also \cite{CM}.

\begin{lemma}\label{lem:uniform-jet}
There is an integer $M$, independent of $s$, such that
$\bigoplus_{j\ge M}\tc[j]$ annihilates every $K_s$.
For untwisted currents, one may take
$M=\langle\theta,\omega_r^\vee\rangle$, where $\theta$
is the highest root. In type $A_{2n}^{(2)}$ one may take $M=2$.
\end{lemma}

\begin{proof}
In untwisted type, express a negative root vector $f_\alpha$
as an iterated bracket of negative simple-root vectors. Replace
every occurrence of $f_r$ by $f_r\otimes u$. The resulting
bracket is a nonzero multiple of
$f_\alpha\otimes u^{\langle\alpha,\omega_r^\vee\rangle}$
and belongs to the Lie algebra generated by the linear annihilating
relations in \eqref{eq:kr-presentation}. Bracketing with $h\otimes u$, for $h\in\h$ with $\alpha(h)\ne0$,
gives the higher modes. Since $\langle\alpha,\omega_r^\vee\rangle\le M$,
every negative current in $u^M\g[u]$ kills $v_s$. The positive and
Cartan currents in the same ideal kill $v_s$ by
\eqref{eq:kr-presentation}. As $u^M\g[u]$ is an ideal, the vectors
it annihilates form a submodule containing the cyclic vector.

For the four reduced twisted families the Demazure Cartan
embeddings give $K_s\hookrightarrow K_1^{\otimes s}$. Any bound
for the finite-dimensional graded module $K_1$ therefore suffices.

For $A_{2n}^{(2)}$ we show that $M=2$ suffices and determine the
linear relations in degree one. Let $V$ be the $(2n+1)$-dimensional
orthogonal space with form $\langle-,-\rangle$. Then
$\ga=\mathfrak{sl}(V)$, $\ga_0=\mathfrak{so}(V)$, and $\ga_1$
consists of the traceless self-adjoint endomorphisms.
Let $E$ be the highest isotropic $r$-plane and write
$V=E\oplus T\oplus E^*$ using an opposite isotropic plane.
Here $T$ is the orthogonal complement of their sum. We claim
that the Lie algebra generated by $\h$ and the linear annihilating
relations in \eqref{eq:kr-presentation} has degree-one part
$\mathfrak m_E\otimes u$, where
\[ \mathfrak m_E=\{A\in\ga_1:\langle Av,w\rangle=0 \text{ for all }v,w\in E\}. \]
Indeed, omit the scalar endomorphisms by identifying $\ga_1$ with
$\operatorname{Sym}^2 V$ modulo the invariant line. The kernel
above is the sum of all terms except $\operatorname{Sym}^2 E^*$
and is stable under the parabolic stabilizing $E$. It contains
all the degree-one generators. The positive weight spaces give
$\operatorname{Sym}^2 E$ and $E\otimes T$. The positive and zero weight spaces
and the Levi action give $E\otimes E^*$ and
$\operatorname{Sym}^2 T$ modulo the invariant line, since the
Levi Weyl group carries each of their nonzero weights to a positive one.
Finally $T\otimes E^*$ is irreducible for the Levi and contains
the weight $-\alpha_r$ of $\xi_r$. This includes $\dim T=1$.

Choose a unit vector $z\in T$. Write $x\odot y$ for the symmetric
operator given by $v\mapsto\langle x,v\rangle y+\langle y,v\rangle x$,
with its scalar part subtracted. For $x,y\perp z$ the brackets of
$z\odot x$ with $z\odot y$ and with $z\odot z$ give nonzero
multiples of the skew tensors $x\wedge y$ and $x\wedge z$.
Hence $[\mathfrak m_E,\mathfrak m_E]=\ga_0$. Bracketing
$x\wedge z$ with $z\odot y$ gives, up to sign,
$x\odot y-\langle x,y\rangle z\odot z$, and bracketing it with
$z\odot z$ gives a multiple of $x\odot z$. These span $\ga_1$,
so the generated algebra contains current degrees two and three.
Bracketing with degree two gives all higher degrees. As in
untwisted type, this ideal kills the whole module.

We can now see directly that $K_s$ is finite dimensional. The degree-one ideal in the quotient is abelian.
By the Poincar\'e--Birkhoff--Witt theorem the piece of degree $j$
is a quotient of $\operatorname{Sym}^j\ga_1\otimes V(s\omega_r)$,
so the finite Lie algebra action integrates. Every element of
$\mathfrak m_E\otimes u$ acts locally nilpotently, since it kills
$v_s$ and its adjoint action is locally nilpotent. The same holds
for its $G$-translates. These span $\ga_1\otimes u$ by
irreducibility. Choose a basis among them. Its commuting elements
each have a power killing the entire degree-zero piece. Their
monomials applied to that piece span $K_s$, proving the claim.
\end{proof}

\subsection{The primitive divisor grading}

To recover the degrees between successive multiples of $p_r$, we
realize the full Cartan algebra as a ring of matrix coefficients.

Choose the jet algebra of Lemma~\ref{lem:uniform-jet} and integrate
it to $\cJ=G\ltimes U$, with $U$ connected and unipotent.
Let $P_r\subset G$ be the stabilizer of the highest-weight line in $V(\omega_r)$.
The current vectors in the linear annihilating relations of
\eqref{eq:kr-presentation}, together with $\h$, generate a Lie
subalgebra whose degree-zero part is
$\mathfrak p_r=\operatorname{Lie}(P_r)$. Its positive-degree part is normalized by
$P_r$ and integrates to a closed connected unipotent subgroup
$U_r$. We therefore obtain the closed connected subgroup
$H=P_r\ltimes U_r\subset\cJ$.

The character $\omega_r$ of $P_r$ extends trivially across
$U_r$ to a character $\chi$ of $H$. Because $G$
is simply connected, $\chi$ generates the character group $X^*(H)$.
Its kernel $S$ is connected. The reductive quotient of $S$ is the
derived group of a Levi subgroup of $P_r$, so $S$ has no nontrivial
characters. These groups and the character $\chi$ are independent
of $s$.

\begin{proposition}\label{prop:primitive-cartan-invariants}
Matrix coefficients give a graded isomorphism
$R_r\simeq\C[\cJ]^S$, where the grading on the right is defined
by the right action of $H/S\simeq\C^\times$. If a Veronese
algebra $R_r^{(p)}$ is the complete section ring of an ample
line bundle on a normal projective variety $Y$, then $R_r$
is finitely generated and factorial, $\Cl(Y)\simeq\Z$, and
$R_r$ is the Cox ring of $Y$ with its primitive positive
grading.
\end{proposition}

\begin{proof}
Write $R=R_r$. The matrix coefficient
$f_\varphi(g)=\varphi(gv_s)$ satisfies
$f_\varphi(gh)=\chi(h)^s f_\varphi(g)$ for $h\in H$.
The cyclicity of $v_s$ gives injectivity, and the maps
$\Delta_{s,t}$ identify coefficient multiplication with the
Cartan product.

Conversely, take a nonzero $f\in\C[\cJ]^S$ of right character
$\chi^s$, with $s\in\Z$. Its left translates span a
finite-dimensional space $W$ of functions with the same right
character. In $W^*$ let $v$ be evaluation at the identity.
Then $gv$ is evaluation at $g$, so the orbit of $v$ spans $W^*$.
The right character gives $hv=\chi(h)^s v$ for $h\in H$ and hence
the linear relations of \eqref{eq:kr-presentation}. The finite
$\mathfrak{sl}_2$-string at $r$ gives $s\ge0$ and
$f_r^{s+1}v=0$. Thus $K_s$ maps onto $W^*$, and
$f(g)=(gv)(f)$ is a matrix coefficient of $K_s$.

The variety $\cJ$ is the product of a simply connected semisimple
group and an affine space. Hence $\C[\cJ]$ is a unique factorization
domain with only constant units
\cite[Proposition~1 and Section~1.2]{Popov}. Since $S$ is
connected, it fixes the line spanned by each irreducible factor
of an invariant function. It acts trivially on that line because
it has no nontrivial characters. The factors therefore lie in
$R$, and each is prime there since the quotient of two invariant
functions is invariant. Thus $R$ is factorial with only constant units.

Let $A=R^{(p)}$ and choose $0\ne\tau\in R_1$. For $x\in R_s$
choose $0\le j<p$ with $p\mid s+j$. Then $x\tau^j\in A$.
It follows that $\Frac R=\Frac(A)(\tau)$, a finite extension since
$\tau^p\in A$. Each homogeneous $x$ satisfies $x^p\in A$, so
$R$ is integral over $A$. As $R$ is integrally closed, it is
the integral closure of $A$ in $\Frac R$. Finiteness of normalization
for finitely generated $\C$-algebras shows that $R$ is finite over
$A$. In particular, $\Proj R=\Proj A=Y$.

Chevalley's theorem realizes $S$ as the stabilizer of a line
in a finite-dimensional $\cJ$-module
\cite[Theorem~4.27]{Milne}. Since $S$ has no characters, it
fixes that line pointwise. Thus $\cJ/S$ is a locally closed
orbit in an affine space, hence quasi-affine. Its canonical map
to $\Spec\Gamma(\cJ/S,\OO)=\Spec R$ is an open immersion
\cite[Tag~01P9]{Stacks}. A prime divisor in the complement
would have a prime equation $f$ by factoriality. Then $1/f$ would
be regular on $\cJ/S$, hence in $R$, a contradiction. Thus the
complement has codimension at least two.

The grading torus acts freely on $\cJ/S$, with quotient $\cJ/H$.
On $\Spec R$ away from the vertex defined by $R_{>0}$, its
geometric quotient is $Y=\Proj R$. Every fiber is an orbit of
dimension one. Hence $\cJ/H$ is open in $Y$ and its complement
again has codimension at least two. The Picard group sequence for
homogeneous spaces, together with
$\Pic(\cJ)=0$ and $X^*(\cJ)=0$, gives
\[ \Cl(Y)=\Pic(\cJ/H)=X^*(H)=\Z[\mathscr M], \]
where $\mathscr M$ is the line bundle associated with the fiber
character $\chi^{-1}$ \cite[Theorem~4]{Popov}. Functions of
degree $s$ on $\cJ/S$ are sections of $\mathscr M^s$.
In particular $\mathscr M^p$ is the restriction of the ample
line bundle defining $R^{(p)}$, so the generator has the positive sign.
Reflexive extension across the complement identifies their algebra
with $\Cox(Y)$. Since $\chi$ generates $X^*(H)$, this
identification preserves the primitive grading.
\end{proof}

\subsection{The boundary and the canonical class}

By Proposition~\ref{prop:primitive-cartan-invariants} the class
group of $Y_r$ has rank one. Its Schubert boundary divisors form a
basis, so there is exactly one, say $D_r$. Its class is the positive
generator of $\Cl(Y_r)$, and its canonical section $\tau$ has Cartan
degree one. The extremal section defining the open cell has divisor $p_rD_r$
and is proportional to $\tau^{p_r}$. In the convention
\eqref{eq:opposition-convention}, $\tau$ has finite weight
$\omega_r$ and current degree zero.

Let $c_{\mathrm{aff}}$ be the canonical central element, let
$\delta_{\mathrm{aff}}$ be the null root, and choose
$\widehat\rho$ with
$\langle\widehat\rho,\alpha_i^\vee\rangle=1$ for all
affine nodes $i$. We write
$\widehat h^\vee=\langle\widehat\rho,c_{\mathrm{aff}}\rangle$.
In the extended affine Weyl group we write a translation as
$t_{-\lambda}=w\pi^{-1}$, with $w$ in the affine Weyl group
and $\pi$ of length zero. We also write $\pi$ for its permutation
of the affine nodes.

\begin{proposition}\label{prop:kr-boundary-coroot}
The unique Schubert divisor of $Y_r=X_w^{P_\Lambda}$ is
$X_{s_rw}^{P_\Lambda}$. Writing $s_rw=ws_\beta$ with
$\beta$ positive, we have
\[ \beta^\vee=-w^{-1}\alpha_r^\vee =q_r c_{\mathrm{aff}}-\alpha_{\pi^{-1}(r)}^\vee. \]
Here $q_r=t_r$ in untwisted type, $q_r=1$ in the four
reduced twisted families, and $q_r=1$ or $2$ in
$A_{2n}^{(2)}$, according as $r<n$ or $r=n$.
Consequently, $-K_{Y_r}=q_r\widehat h^\vee[D_r]$.
\end{proposition}

\begin{proof}
In untwisted type take $\lambda=\omega_r^\vee$.
The affine translation formula gives
$w^{-1}\alpha_r=\alpha_{\pi^{-1}(r)}-\delta_{\mathrm{aff}}$.
Its negative has coroot
$t_rc_{\mathrm{aff}}-\alpha_{\pi^{-1}(r)}^\vee$.
In the four reduced twisted families, normalize short finite roots
to squared length two and write
$d_r=(\alpha_r,\alpha_r)/2$. Here $\lambda=\omega_r$ in
the weight realization of the translation lattice, so
$(\alpha_r,\lambda)=d_r$. The corresponding formula is
$w^{-1}\alpha_r=\alpha_{\pi^{-1}(r)}-d_r\delta_{\mathrm{aff}}$,
so the central coefficient of the negative coroot is one.
These are the affine translation formulas in
\cite[Chapter~6]{Kac}.

For $A_{2n}^{(2)}$, the word of
Proposition~\ref{supp:prop:even-demazure} represents translation by
$-(\epsilon_1+\cdots+\epsilon_r)$, and $\pi$ is
the identity. Here $\epsilon_i$ are the standard orthonormal coordinates of the
$B_n$ root system. The inverse sends $\alpha_r$ to
$\alpha_r-\delta_{\mathrm{aff}}$. Its finite part has squared length
two for $r<n$ and one for $r=n$, giving central coefficients one and two.

In each case $w^{-1}\alpha_r<0$, so $w$ has a reduced expression
beginning with $s_r$. The suffix represents $s_rw$ minimally in its
parabolic coset, since a shorter representative would also shorten
$w$ in its coset. Thus $s_rw$ indexes a boundary divisor, unique
by Proposition~\ref{prop:primitive-cartan-invariants}.

The canonical class formula now gives
\[ -K_{Y_r} =\bigl(1+\langle\widehat\rho,\beta^\vee\rangle\bigr)[D_r] =q_r\widehat h^\vee[D_r]. \]
\end{proof}

\begin{theorem}\label{thm:kr-primitive-cox}
For every type and node in Table~\ref{tab:kr-periods}, the KR
Cartan algebra is finitely generated and factorial, and
\[ R_r\simeq\Cox(Y_r) =\bigoplus_{s\ge0}H^0(Y_r,\OO_{Y_r}(sD_r)),\qquad \Cl(Y_r)=\Z[D_r]. \]
This isomorphism identifies Cartan degree with the primitive divisor
class grading. The divisor $p_rD_r$ is ample and Cartier, and
$\OO_{Y_r}(p_rD_r)\simeq\cL_\Lambda$. Moreover,
$-K_{Y_r}=\kappa_rD_r$, with $\kappa_r$ as in the table,
and the Cox space has a homogeneous rational top form of degree
$\kappa_r$ with divisor zero.
\end{theorem}

\begin{proof}
Apply Proposition~\ref{prop:primitive-cartan-invariants} to the
finite jet group and the Veronese section ring of
Proposition~\ref{prop:kr-demazure-period}. The ample line bundle
has degree $p_r$, which proves the polarization statement.
Proposition~\ref{prop:kr-boundary-coroot} gives the canonical
degrees. The form constructed from \eqref{eq:cell-volume} has the
required degree and divisor.
\end{proof}

\begin{corollary}\label{cor:kr-origin-cluster}
Every KR Cartan algebra in Table~\ref{tab:kr-periods} has the
upper cluster structure of Proposition~\ref{prop:schubert-cox},
homogeneous for its primitive Cartan grading. If $d=\ell(w)$,
the seed has $d-|\supp(w)|$ mutable variables and
$|\supp(w)|+1$ polynomial frozen variables.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{prop:schubert-cox} to
Theorem~\ref{thm:kr-primitive-cox}. For a word beginning with $r$,
only deletion of the first position gives a boundary divisor, by
Proposition~\ref{prop:kr-boundary-coroot}. Thus the degree of $x_k$
and the entry of the boundary column in each mutable row are
\[ \deg x_k=\langle s_{i_2}\cdots s_{i_k}\Lambda_{i_k},\alpha_r^\vee\rangle,\qquad \widetilde B_{k,\tau}=-\delta_{k,1}. \]
\end{proof}

\subsubsection{Choosing the word for a twisted origin seed}\label{sec:origin-word}
In the four reduced twisted families take the level-one extremal
weight of $K_{r,1}=D(1,\omega_r)$ in Proposition~\ref{prop:kr-demazure-period},
with finite part $w_0\omega_r=-\omega_r$ and null-root coordinate
zero. Its simple-coroot pairings are $-\delta_{ir}$ for $i>0$ and
$1+a_r^\vee$ for $i=0$, where $a_r^\vee$ is the twisted comark.
At positive level the affine Weyl orbit meets the dominant chamber.
Reflect successively at negative pairings until the weight is dominant.
If the indices are $i_1,\ldots,i_d$, then $s_{i_1}\cdots s_{i_d}$
takes the dominant weight back to the extremal one. Strict negativity
gives a reduced word minimal modulo the dominant stabilizer.
A null-root shift preserves the pairings.

For $A_{2n}^{(2)}$ use fixed-point numbering and take the word
\begin{equation}\label{eq:origin-even-word} w_{n,r}=\left(\prod_{j=r}^{n-1}s_j s_{j-1}\cdots s_{j-r+1}\right) (s_n s_{n-1}\cdots s_0)^r ,\end{equation}
with factors ordered by increasing $j$. It has length
$r(2n+1-r)$ and takes the level-two weight
$\Lambda_0+r\delta_{\rm aff}$ to $\Lambda_0-p_r\omega_r$.
It is minimal modulo the stabilizer of $\Lambda_0$
(Proposition~\ref{supp:prop:even-demazure}). In either construction,
take the prefix minors and last occurrences of the chosen word and
apply \eqref{eq:word-matrix} and its boundary-column lift. This
gives the origin seed for the finite crystal. For the affine
crystal we use a transposed seed in the four reduced families
(Section~\ref{subsec:transposed-seed-recipe}) and folded operators
on the origin seed in $A_{2n}^{(2)}$ (Section~\ref{subsec:even-folding-recipe}).

\subsection{The normal bundle in even twisted type}\label{sec:normal-model}

Keep the orthogonal space $V$ and the integer $r$ of
Lemma~\ref{lem:uniform-jet}. Write
\[ Y=\operatorname{Gr}(r,V),\qquad X=\operatorname{OGr}(r,V)\subset Y . \]
Thus $X$ parametrizes totally isotropic $r$-planes. Write $\mathcal S$
for the tautological bundle and $p:N\to X$ for the normal bundle of
$X$ in $Y$. The differential of the section
$E\mapsto\langle-,-\rangle|_E$ sends $A:E\to V/E$ to the form
$(v,w)\mapsto\langle Av,w\rangle+\langle v,Aw\rangle$.
This map is onto since $V/E\to E^*$ is onto at an isotropic $E$.
Thus $N=\operatorname{Sym}^2\mathcal S^*|_X$.

Let $\mathcal L$ be the primitive ample line bundle of weight
$\omega_r$ on $X$ for $\operatorname{Spin}(V)$, and let
$\rho_r=1$ for $r<n$ and $\rho_n=2$. The Pl\"ucker bundle restricts
to $\mathcal L^{\rho_r}$, since the weight of the highest exterior
line is $\eta_r$, where
\[ \eta_j=\epsilon_1+\cdots+\epsilon_j\quad(0\le j\le n),\qquad \eta_j=\omega_j\ (0<j<n),\qquad \eta_n=2\omega_n . \]
Here the $\epsilon_i$ are the orthonormal weight coordinates of $B_n$.
We include $B_1=A_1$ with $\epsilon_1=2\omega_1$.

\begin{theorem}\label{thm:normal-cartan}
In the fixed-point realization of $A_{2n}^{(2)}$ there is an isomorphism
of graded $\operatorname{Spin}(V)$-algebras
\[ R_r\simeq\bigoplus_{m\ge0}H^0(N,p^*\mathcal L^m). \]
Sections homogeneous of degree $k$ on the fibers have dual current
degree $-k$. The total space of $N$ identifies with the open orbit
$\cJ/H$ of Proposition~\ref{prop:primitive-cartan-invariants}.
In particular, its complement in $Y_r$ has codimension at least two.
At $r=n$ the ring includes the odd Cartan degrees.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:uniform-jet} we may take
$\cJ=\operatorname{Spin}(V)\ltimes\ga_1$ with additive second
factor. On $N$ the first factor acts naturally, and $A\in\ga_1$
translates the fiber over $E$ by $2\langle A\,\cdot,\cdot\rangle|_E$.
This action is transitive. Indeed any symmetric form on $E$
extends to $V$, and subtracting a multiple of $\langle-,-\rangle$
to remove the trace leaves its restriction to $E$ unchanged.
By the same lemma the stabilizer of zero over the highest plane
$E_*$ is precisely $P_r\ltimes\mathfrak m_{E_*}=H$.

The character $\chi^{-1}$ gives $p^*\mathcal L$, with the additive
group acting by translation on $N$ and trivially on the line from
$X$. The matrix coefficients of Proposition~\ref{prop:primitive-cartan-invariants}
therefore identify the two algebras with their current actions.
Under this identification $v_m$ evaluates a section at $(E_*,0)$
in the frame determined by the highest line. Scaling $u$ by $t$
scales the translation coordinates by $t$, so functions of fiber
degree $k$ have weight $-k$.

This proves the algebra assertion using only the matrix coefficients
in Proposition~\ref{prop:primitive-cartan-invariants}. We use it below
to compute the finite constituents and the generators of the Veronese
of index $p_r$. These in turn give the Demazure realization in
Proposition~\ref{supp:prop:even-demazure}. With that realization,
the codimension assertion follows from the open immersion in the
proof of Proposition~\ref{prop:primitive-cartan-invariants}.
\end{proof}

We now recover the graded decomposition of \cite[\S3.4(i)]{CM}
and construct the sections needed for multiplication. Write
$m=2\rho_r h+b$ with $0\le b<2\rho_r$. The finite constituents
of $K_{r,m}$ occur once each, with highest weights and current degrees
\begin{equation}\label{eq:normal-weights}
 b\omega_r+2\sum_{a=1}^h\eta_{j_a},\qquad
 \sum_{a=1}^h(r-j_a),\qquad r\ge j_1\ge\cdots\ge j_h\ge0 .
\end{equation}

To see this, choose a basis $e_1,\ldots,e_r$ of $E_*$ of weights
$\epsilon_1,\ldots,\epsilon_r$. Trivialize $\mathcal L$ at $E_*$
and use the induced trivializations of its powers.
A lowest section is determined by its restriction to $N_{E_*}$,
since the opposite Borel orbit of $E_*$ is dense in $X$.
The restriction is a polynomial in the symmetric matrix $q$,
invariant under $q\mapsto l^{\mathsf T}ql$ for lower unitriangular
$l$ in the Levi. A general $q$ can be diagonalized this way by
elimination starting at the last coordinate. It therefore suffices
to restrict to $q=\diag(z_1,\ldots,z_r)$.

The diagonal coordinates have independent torus weights, so a
lowest section restricts up to scalar to a monomial $\prod_i z_i^{c_i}$.
Its weight $-m\omega_r+2\sum_i c_i\epsilon_i$ is antidominant.
Hence $0\le c_1\le\cdots\le c_r\le h$. Set $c_0=0$. Take
$c_{j+1}-c_j$ copies of $j$ for $0\le j<r$ and complete the
list to length $h$ with entries $r$. This gives exactly the
negatives of the weights in \eqref{eq:normal-weights}, with the
indicated fiber degrees. Distinct lists give distinct weights.

Extend the $e_i$ to a weight basis of $V$ and let
$\ell_j=e_1^*\wedge\cdots\wedge e_j^*$, with $\ell_0=1$.
For $q\in N_E$ and $\xi\in\bigwedge^r E$ define
\[ Q_j(E,q)(\xi^{\otimes2})= (\textstyle\bigwedge^{r-j}q)(\iota_{\ell_j}\xi,\iota_{\ell_j}\xi) \qquad(0\le j\le r), \]
where $\iota$ denotes contraction and the exterior power of a
bilinear form is its determinant pairing. This is a section of
$p^*\mathcal L^{2\rho_r}$ of fiber degree $r-j$. Since $\ell_j$
is a lowest vector of weight $-\eta_j$, equivariance makes $Q_j$
a lowest vector of weight $-2\eta_j$. At $E_*$
it restricts on the diagonal to $z_{j+1}\cdots z_r$, using
$\xi=e_1\wedge\cdots\wedge e_r$. Let $\Delta$ be the lowest
section of $\mathcal L$ normalized to one at $E_*$. It exists
by Borel--Weil. Now $\Delta^b\prod_a Q_{j_a}$ supplies every
required lowest line. This proves \eqref{eq:normal-weights}.
In particular the Veronese of index $2\rho_r=p_r$ is generated
in its first degree, since products of the $Q_j$ and their
finite translates span each piece.

\subsection{A degeneration from the simply laced cover}\label{sec:cartan-degeneration}

For a twisted type choose a node $\widehat r$ above $r$ on the
simply laced cover, with $\widehat r=r$ in $A_{2n}^{(2)}$.
Write $\widehat K_s$ for its restricted module of highest weight
$s\widehat\omega_{\widehat r}$, $\widehat v_s$ for the cyclic vector
and $\widehat R$ for the Cartan algebra. Set $\rho_r=1$ in the four
reduced families. In every twisted type the covering weight
$\widehat\omega_{\widehat r}$ restricts to $\rho_r\omega_r$,
so we give $(R_r)_{\rho_r s}$ width $s$ in $R_r^{(\rho_r)}$.
The Schubert polarization gives the separate index $p_r$ of
Table~\ref{tab:kr-periods}.

We first restrict $\widehat K_s$ along
$\iota(x\otimes u^d)=x\otimes(1+u)^d$ for $x\in\ga_d$.
On $\widehat R_s=\widehat K_s^*$ we take the dual of this restriction.
Since opposition for the fixed-point algebra is trivial, our convention
\eqref{eq:opposition-convention} gives
\[ (D_Z f)(v)=-f\bigl(\iota(Z)v\bigr)\qquad(Z\in\tc). \]
We filter the module by current degree from $\widehat v_s$ and its
dual by annihilators. Thus, with $F_j=0$ for $j<0$,
\[ F_j\widehat K_s=U(\tc)_{\le j}\widehat v_s,\qquad \mathcal F^j\widehat R_s=(F_{j-1}\widehat K_s)^\perp . \]

\begin{theorem}\label{thm:cartan-degeneration}
The filtration $\mathcal F$ is multiplicative. Its Rees algebra gives a
graded flat degeneration of $\widehat R$ to $R_r^{(\rho_r)}$.
In width $s$ and filtration index $j$ the associated graded space is
$K_{r,\rho_r s}[j]^*$.

In type $A_{2n}^{(2)}$, $\widehat R$ is the Pl\"ucker algebra of
$Y=\operatorname{Gr}(r,V)$. For the ideal sheaf $\mathcal I_X$ of
the isotropic Grassmannian $X\subset Y$ we have
\[ \mathcal F^j\widehat R_s=H^0(Y,\mathcal I_X^j\otimes\OO_Y(s))\qquad(j\ge0). \]
The associated graded map takes a section of order $j$ to its
degree-$j$ term in the normal directions.
\end{theorem}

\begin{proof}
We identify the graded cyclic modules first, keeping track of their
generators so that we can compare multiplication in all widths.
In the four reduced families the filtration is exhaustive and
$\operatorname{gr}_F\widehat K_s\simeq K_{r,s}$ by
\cite[Definition~2.4 and Proposition~2.5]{LinTwisted}. We normalize
this isomorphism by sending the class of $\widehat v_s$ to $v_s$.

\emph{Normal symbols in type $A_{2n}^{(2)}$.}
The cover has type $A$, so by Lemma~\ref{lem:uniform-jet} the shifted
module is $V_{\ga}(s\widehat\omega_r)$ evaluated at one.
Write $\xi_*=e_1\wedge\cdots\wedge e_r$ and identify $\widehat v_s$
with $\xi_*^{\otimes s}$ in the Cartan component. Thus
$\widehat R_s=H^0(Y,\OO_Y(s))$ and $\widehat v_s$ evaluates sections
at $E_*$ in the Pl\"ucker frame given by $\xi_*$. Normalize
$\OO_Y(1)|_X\simeq\mathcal L^{\rho_r}$ by
$\ell_r|_X=\Delta^{\rho_r}$, with $\Delta(E_*)=1$ as in
Section~\ref{sec:normal-model}. We use its tensor powers in every width.

Set $J_s^j=H^0(Y,\mathcal I_X^j\otimes\OO_Y(s))$ for $j\ge0$.
The smooth embedding gives
$\mathcal I_X^j/\mathcal I_X^{j+1}\simeq\operatorname{Sym}^j N^*$.
Taking global sections after twisting by $\OO_Y(s)$ gives the
injective \emph{normal symbol} map
\[ \sigma_j:J_s^j/J_s^{j+1}\ \lhook\joinrel\longrightarrow\ H^0(X,\mathcal L^{\rho_r s}\otimes\operatorname{Sym}^j N^*). \]
To prove surjectivity we lift the lowest weight lines.
In the formula for $Q_i$ replace $q$ by the restriction of
$\langle-,-\rangle$ to the varying plane in $Y$. This gives a
quadratic Pl\"ucker section vanishing to order at least $r-i$
along $X$. Its symbol in that degree is $Q_i$, since the differential
of the restricted form identifies the normal space with
$\operatorname{Sym}^2 E^*$. The diagonal calculation in
Section~\ref{sec:normal-model} shows that $Q_i\ne0$, so the order
is exactly $r-i$. For $m=\rho_r s$ the remainder $b$ in
\eqref{eq:normal-weights} is divisible by $\rho_r$. We can therefore
lift $\Delta^b$ by $\ell_r^{b/\rho_r}$. Products of these sections
lift a lowest vector in every summand of fiber degree $j$.
Since $\sigma_j$ is $\operatorname{Spin}(V)$-equivariant, it is onto.

\emph{The current action.}
Constant currents preserve $J_s^j$. Every positive mode acts by
a first-order differential operator, so it lowers the order by at
most one. In particular the modes of degree $d>1$ induce zero from
degree $j$ to degree $j-d$ on the associated graded.
For $A\in\ga_1$ the motion $E\mapsto\exp(tA)E$ has velocity in the normal space
$n_A(E)=2\langle A\,\cdot,\cdot\rangle|_E$ by self-adjointness.
On sections we differentiate the inverse motion. Differentiating a
local frame or differentiating along $X$ preserves the vanishing
order, so only the normal derivative contributes in degree $j-1$.
For $f\in J_s^j$ and $j\ge1$ we obtain
\[ \sigma_{j-1}(D_{A\otimes u}f)(E,q)=-\left.\frac{d}{dt}\right|_{t=0}\sigma_j(f)(E,q+t\,n_A(E)). \]
This is precisely the action on sections in
Theorem~\ref{thm:normal-cartan}. Here the order of restriction and
duality matters. The pinned opposition on the cover acts by $-1$
on $\ga_1$. Taking the opposition-twisted dual on the cover first
would reverse the sign of the derivative and require the symbol
$(-1)^j\sigma_j$ in degree $j$.

\emph{Equality of filtrations.}
Define $G_j=(J_s^{j+1})^\perp\subseteq\widehat K_s$ for $j\ge-1$.
Then $G_{-1}=0$ and the filtration is exhaustive, since a section
vanishing to every order along $X$ is zero. The perfect pairings
of $G_j/G_{j-1}$ with $J_s^j/J_s^{j+1}$ and the symbol calculation
give a graded current-module isomorphism
\[ \operatorname{gr}_G\widehat K_s\simeq K_{r,\rho_r s}. \]
To identify the generator, take $f\in\widehat R_s$. In the frames
chosen above,
\[ \langle\sigma_0(f),v_{\rho_r s}\rangle=\sigma_0(f)(E_*,0)=f(\widehat v_s). \]
Thus the isomorphism sends $[\widehat v_s]$ to $v_{\rho_r s}$.
In particular $[\widehat v_s]$ generates $\operatorname{gr}_G\widehat K_s$.

We have $\widehat v_s\in G_0$ and $\tc[d]G_j\subseteq G_{j+d}$,
so $F_j\widehat K_s\subseteq G_j$. Conversely, cyclicity gives
a representative of every class in $G_j/G_{j-1}$ of the form
$P\widehat v_s$ with $P\in U(\tc)$ homogeneous of degree $j$.
Hence $G_j=F_j\widehat K_s+G_{j-1}$. Induction gives equality
of the two filtrations and, by taking annihilators,
$\mathcal F^j\widehat R_s=J_s^j$.

\emph{Multiplication in all twisted types.}
By the coproduct formula the Cartan map sends $F_k\widehat K_{s+t}$
into $\sum_{a+b=k}F_a\widehat K_s\otimes F_b\widehat K_t$.
For $k<i+j$ each summand has $a<i$ or $b<j$, so it pairs to zero
with $\mathcal F^i\widehat R_s\otimes\mathcal F^j\widehat R_t$.
This proves multiplicativity. On the associated graded the Cartan
map sends $v_{\rho_r(s+t)}$ to $v_{\rho_r s}\otimes v_{\rho_r t}$.
By cyclicity it equals $\Delta_{\rho_r s,\rho_r t}$. Its dual thus
gives the product of $R_r^{(\rho_r)}$.
The extended Rees algebra
\[ \sum_{j\in\Z} h^{-j}\mathcal F^j\widehat R\ \subseteq\ \widehat R[h,h^{-1}] \]
is free over $\C[h]$ in each width, as one sees by choosing a basis
adapted to the filtration.
Modulo $h$, the term $h^{-j}\mathcal F^j\widehat R$ contributes
$\mathcal F^j\widehat R/\mathcal F^{j+1}\widehat R$. Thus the
zero fiber is the graded algebra just identified, and every
nonzero fiber is $\widehat R$. Choose finitely many bihomogeneous
generators of $R_r^{(\rho_r)}$ by Theorem~\ref{thm:kr-primitive-cox}.
Their homogeneous lifts generate the Rees algebra over $\C[h]$ by
descending induction on the filtration index in each width.
\end{proof}

In even twisted type the filtration gives a rule for multiplication.
In width $s$, formula~\eqref{eq:normal-weights} gives precisely the
partitions $\lambda\subseteq(s^r)$ whose rows, padded by zeros to
length $r$, have the parity of $s$. Indeed for $s=2h+\epsilon$,
$\epsilon\in\{0,1\}$, the row lengths are
$\lambda_i=\epsilon+2\#\{a:j_a\ge i\}$. The corresponding finite
summand occurs once, in filtration index $(rs-|\lambda|)/2$,
where $|\lambda|$ counts boxes. Thus to multiply two summands of
shapes $\lambda,\mu$ in the special fiber, multiply in the
Pl\"ucker algebra and project onto the summands of shapes $\nu$
with $|\nu|=|\lambda|+|\mu|$.

\section{Seed constructions by type}\label{sec:seed-constructions}
The origin seed $\Sigma^\circ$ of Corollary~\ref{cor:kr-origin-cluster}
gives the finite crystal at every node. For the affine crystal
we use the following seeds and polytopes. Write $\mathscr P_\Sigma$
for the degree-one section of the regular theta cone of a homogeneous
seed $\Sigma$ in opposite $g$-coordinates
(Section~\ref{sec:theta-crystals}). In the first two rows $\Sigma_a$
is the translated seed at $a\ne0$ of the untwisted or ambient type,
respectively. In the second row $S$ scales the seed coordinates and
$t_r$ is the node scale of Table~\ref{tab:transposed-nodes}.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Affine type & Seed and affine arrows & $\mathscr P_r$\\
\midrule
Untwisted & Translated seed $\Sigma_a$ &
 $\mathscr P_{\Sigma_a}$\\
Table~\ref{tab:transposed-nodes} & Transposed seed &
 $S^{-1}(t_r\mathscr P_{\Sigma_a})$\\
$A_{2n}^{(2)}$, $r<n$ & Origin seed with folded arrows &
 $\mathscr P_{\Sigma^\circ}$\\
$A_{2n}^{(2)}$, $r=n$ & Origin seed with folded arrows &
 $2\mathscr P_{\Sigma^\circ}$\\
\bottomrule
\end{tabular}
\end{center}

In every case the width-$s$ crystal consists of the lattice points
in $s\mathscr P_r$. Sections~\ref{recipe:de} and~\ref{wmain:recipe}
construct \emph{spectral seeds}, a second realization of the
untwisted currents from which we transfer reddening to the
translated seeds in types $B,C,D,E,F_4,G_2$.

\subsection{The translated seed in untwisted type}\label{subsec:translated-seed-recipe}

Fix an untwisted type of finite rank $n$ and a finite node $r$.
Let $\lambda=\omega_r^\vee$, $L=t_r$, and write $\rho$ for the
half-sum of the finite positive roots. The cell has dimension
$d=\langle2\rho,\lambda\rangle$. The coefficient of $\alpha_r$ in
the highest root $\theta$ is $M=\langle\theta,\lambda\rangle=Lk_r$,
where the \emph{comarks} $k_i$ are the coefficients of the simple
coroots in the affine central element, with $k_0=1$.
The class of $\lambda$ modulo the coroot lattice contains a unique
coweight $\mu$ which is zero or dominant minuscule. We call the component
\emph{neutral} when $\mu=0$. In the extended affine Weyl group let
$t_{-\lambda}$ denote translation by $-\lambda$. There is a unique length-zero element
$\pi$ such that $w=t_{-\lambda}\pi$ lies in the affine Weyl group.
It permutes the affine nodes $\widehat I=\{0,1,\ldots,n\}$.
Write $q=\pi^{-1}(0)$ and $j_*=\pi^{-1}(r)$. We use the chart where the canonical section
$\tau\in(R_r)_1$ of the Schubert divisor is nonzero.

Choose a reduced word $w=s_{i_1}\cdots s_{i_d}$ beginning with
$r$. Write $g_k=D_{\Lambda_{i_k},w_{\le k}\Lambda_{i_k}}$ for
its prefix minors and $B^{\rm word}$ for the matrix
\eqref{eq:word-matrix}. Its rows correspond to the nonfinal
occurrences of letters. For each affine node $i$, let
$f_i=D_{\Lambda_i,w\Lambda_i}$ be the terminal minor, with
$f_i=1$ for an absent letter. Its minimal origin lift
$\widetilde b_i$ has degree
\begin{equation}\label{eq:untwisted-origin-degrees} \deg\widetilde b_i=Lk_i-\delta_{\pi(i),r}.\end{equation}
This is the boundary coroot formula of
Proposition~\ref{prop:kr-boundary-coroot}. In particular
$c=\tau^Lf_q$ is the homogeneous section associated with the
component of $\lambda$. We call it the \emph{component section}.

For $a\ne0$, act on the framed cell by source translation
$u\mapsto u-a$, denoted by $\Psi_a$, and fix $\tau$ on
$R_r[\tau^{-1}]$. The seed coordinates and its word rows are
\begin{equation}\label{eq:translated-seed-lift} \nu_k(a)=-\ord_{D_r}\bigl(\Psi_a(g_k)\bigr),\qquad x_k=\tau^{\nu_k(a)}\Psi_a(g_k),\qquad (B^{\rm word}\mid -B^{\rm word}\nu(a)),\end{equation}
where $\nu(a)$ is a column vector and the last column is indexed by
$\tau$. The formula for this column makes every word exchange
homogeneous. Proposition~\ref{prop:translation-pole-degree} also
computes the exponents from the origin lifts by a root-string
degree. The frozen sections are $b_i(a)=\tau^{Lk_i}\Psi_a(f_i)$ for $0\le i\le n$.
Their position in the seed depends on $M$.

\emph{Evaluation nodes ($M=1$).}
Translation fixes the cell functions, $j_*$ is the missing
letter, and $b_{j_*}(a)=\tau$. Thus the origin seed, including its frozen boundary section $\tau$,
is already the translated seed.

\emph{Nodes with $M>1$.}
All affine letters occur. Freeze the $n+1$ terminal coordinates
$b_i(a)$ and make $\tau$ mutable. In word order let $\mathsf P$ be
the log-canonical matrix for the $g_k$ in
Section~\ref{sec:cell-hamiltonian}, and let $\Gamma$ have rows the
finite parts of $(w_{\le k}-1)\Lambda_{i_k}$. The row at $\tau$ is
$(\mathbf u,0)$, where $\mathbf u$ is the unique rational solution of
\[ \mathbf u\mathsf P=\nu(a)^{\mathsf T}/L,\qquad \mathbf u\Gamma=0. \]
It is integral and primitive, as we show after
Corollary~\ref{cor:framing-symmetrizer}. To find the scalar in the original
coordinates, restrict to $\tau=0$. Writing
$\bar x_k$ for the residues there and
$\rho_{\mathbf u}=\prod_k\bar x_k^{u_k}\in\C^\times$, we have
\[ \tau\tau'=\prod_k x_k^{[u_k]_+} -\rho_{\mathbf u}\prod_k x_k^{[-u_k]_+}. \]
Full row rank permits a simultaneous rescaling over $\C^\times$
to coefficient-one exchanges. Accordingly the geometric sections
above specify the seed variables up to nonzero scalars.
In both cases the seed has $d-n$ mutable variables and realizes
$R_r$ with polynomial frozen coefficients
(Theorem~\ref{thm:untwisted-translated-cluster}).

\subsubsection{Example at the first node of type \texorpdfstring{$C_n$}{Cn}}\label{ex:symplectic-seed}

Let $x_1,\ldots,x_n,y_1,\ldots,y_n$ be symplectic coordinates on the
natural module of $\mathfrak{sp}_{2n}$, with $n\ge2$. At the first
node the KR Cartan algebra is
\begin{equation}\label{eq:symplectic-polynomial-ring} R=\C[x_1,\ldots,x_n,y_1,\ldots,y_n,z],\qquad \deg x_i=\deg y_i=1,\quad\deg z=2.\end{equation}
The finite Chevalley operators are
\[ E_i=x_i\partial_{x_{i+1}}-y_{i+1}\partial_{y_i},\qquad F_i=x_{i+1}\partial_{x_i}-y_i\partial_{y_{i+1}}\quad(i<n), \]
together with $E_n=x_n\partial_{y_n}$ and
$F_n=y_n\partial_{x_n}$. They annihilate $z$.
For $A\in\mathfrak{sp}_{2n}$ and the symplectic bracket
$\{x_i,y_j\}_{\mathrm{symp}}=\delta_{ij}$, let $h_A$
be the quadratic Hamiltonian with
$\{h_A,-\}_{\mathrm{symp}}=A$ on linear functions.
The representation $\rho$ of the positive-degree currents is given by
\[ \rho(A\otimes u)=-2h_A\partial_z,\qquad \rho(A\otimes u^j)=0\quad(j\geq2). \]
Equivariance of the quadratic Hamiltonians verifies the current
relations.

Let $v_s$ evaluate degree-$s$ polynomials at $y_1=1$ with all other
coordinates zero. The formulas give \eqref{eq:kr-presentation} on
$v_s$. Since $f_\theta\otimes u$ acts by a nonzero multiple of
$y_1^2\partial_z$, the vector $(f_\theta\otimes u)^jv_s$ extracts
the coefficient of $z^jy_1^{s-2j}$ up to a nonzero scalar for
$0\le j\le\lfloor s/2\rfloor$. It generates the finite summand
of highest weight $(s-2j)\omega_1$. These summands exhaust the
dual space and give the character of $K_{1,s}$ by
\cite[Theorem~2.2]{CM}, so the cyclic map is an isomorphism.
Multiplicativity of evaluation identifies $\Delta_{s,t}$ with
the dual of multiplication, proving \eqref{eq:symplectic-polynomial-ring}.

Set $Q_i=\sum_{j=1}^i x_jy_j$, $b_0=z$, and $b_i(a)=az-Q_i$
for $1\le i\le n$. For $a\ne0$ take $c_0=ab_0$,
$c_i=(-1)^ib_i(a)$, and $x_i'=(-1)^{i-1}y_i$ for $i>0$.
The translated seed has mutable variables $x_1,\ldots,x_n$,
frozen variables $c_0,\ldots,c_n$, and exchanges
\begin{equation}\label{eq:symplectic-exchanges} x_ix_i'=c_{i-1}+c_i\qquad(1\leq i\leq n).\end{equation}
The principal matrix vanishes, so we can exchange the $x_i$
independently. The initial chart and the chart obtained by exchanging
all $x_i$ have rings $R[(\prod_i x_i)^{-1}]$ and
$R[(\prod_i x_i')^{-1}]$. The two products are coprime, so these
rings intersect in $R$. Every mixed chart ring contains $R$,
proving $R=\Up(\Sigma_a)$.

The shifted affine operators are
\[ E_0(a)=ay_1\partial_{x_1}+y_1^2\partial_z,\qquad F_0(a)=a^{-1}x_1\partial_{y_1}+a^{-2}x_1^2\partial_z. \]
Their values on the active frozen coordinates, together with the
finite-root formulas, are
\[
\begin{aligned}
 E_0(a)b_0&=y_1^2,&F_0(a)b_0&=a^{-2}x_1^2,\\
 E_i b_i&=x_iy_{i+1},&F_i b_i&=-x_{i+1}y_i\quad(i<n),\\
 E_n b_n&=-x_n^2,&F_n b_n&=-y_n^2.
\end{aligned}
\]
Each operator kills the other frozen variables. For $i<n$,
mutate $x_{i+1}$ for $E_i$ and $x_i$ for $F_i$. The initial
chart works for $E_n$ and $F_0(a)$, while mutation at $x_n$
gives the chart for $F_n$ and mutation at $x_1$ that for $E_0(a)$.

At $a=0$ the first exchange in \eqref{eq:symplectic-exchanges}
becomes the factorization $c_1=x_1y_1$. The minimal Schubert lift
for $s_1s_2\cdots s_ns_{n-1}\cdots s_1s_0$ has $\tau=x_1$,
mutable variables $x_2,\ldots,x_n$, and frozen variables
$x_1,y_1,z,c_2(0),\ldots,c_n(0)$. The exchanges for $i\ge2$
are unchanged. Translation increases the mutable rank from
$n-1$ to $n$ and preserves the sum $2n+2$ of the frozen degrees,
the degree of the polynomial volume form.

\subsection{Spectral realizations and their current charts}\label{sec:spectral-data}

We use spectral coordinates at every node in types $D,E$ and at
the nodes with $M>1$ in types $B_n,C_n$ ($n\ge2$), $F_4$ and $G_2$.
We keep $L=t_r$ and extend the root-length factors by $t_0=1$.

\begin{theorem}\label{thm:spectral-upper}
The constructions in Sections~\ref{recipe:de} and~\ref{wmain:recipe}
give a homogeneous seed $\Sigma_r$ with
$\langle2\rho,\omega_r^\vee\rangle-n$ mutable variables and
$n+1$ frozen sections $b_0,\ldots,b_n$ of degrees $Lk_i$.

The initial variables are pairwise nonassociated primes of $R_r$.
The extended exchange matrix has full row rank and primitive rows.
Moreover,
\begin{equation}\label{eq:spectral-upper} R_r=\Lp(\Sigma_r)\cap\bigcap_{v\ {\rm mutable}}\Lp(\mu_v\Sigma_r) =\Up(\Sigma_r).\end{equation}
Inverting the frozen sections gives the upper cluster algebra with
invertible frozen coefficients in every case.
\end{theorem}

In types $D,E$ a generalized Jacobi identity gives the exchanges
where slice coordinates meet chamber minors. For both constructions
we deduce \eqref{eq:spectral-upper} from
$\sum_i Lk_i=Lh^\vee=\kappa_r$ and Proposition~\ref{prop:volume-criterion}
after proving primality and regularity of the first exchanges in
Section~\ref{sec:spectral-exchanges}. The localization assertion then
follows from \cite[Lemma~1.1]{FeiSchubert}.

For the spectral seeds we use the KR pinning directly. Thus
$(\partial_X\varphi)(v)=-\varphi(Xv)$, or equivalently
$\partial_X=D_{\varsigma^{-1}(X)}$ in \eqref{eq:opposition-convention}.
Choose root vectors $e_\theta,f_\theta$
for the highest root and its negative, normalized by
$[e_\theta,f_\theta]=\theta^\vee$. At parameter one we use
\begin{equation}\label{eq:spectral-currents} E_i=\partial_{e_i\otimes1},\quad F_i=\partial_{f_i\otimes1}\ (i>0),\qquad E_0=\partial_{f_\theta\otimes(1+u)},\quad F_0=\partial_{e_\theta\otimes(1+u)^{-1}} .\end{equation}
We take the inverse of $1+u$ in the finite jet quotient of
Lemma~\ref{lem:uniform-jet}.

When colors are indexed by $\partial_X$, the permutation is
$\pi_{\rm sp}=\pi_{\rm tr}^{-1}$ for the permutation $\pi_{\rm tr}$
of Section~\ref{subsec:translated-seed-recipe}. We use this spectral
indexing here and in Sections~\ref{sec:spectral-exchanges}--\ref{sec:weighted-charts}.
We write $\pi$ for the permutation in use and $q=\pi^{-1}(0)$.
Thus in spectral indexing $q=\pi_{\rm tr}(0)$ and $\mu=\omega_q^\vee$,
where $\omega_0^\vee=0$. Both permutations are the identity in neutral
components and $(0\ 1)$ in odd $B_n$ components.
Section~\ref{sec:seed-comparison} explains the change of indexing.

Let $\delta_v$ be the positive symmetrizing integer at a mutable vertex $v$,
normalized by the root lengths as specified below.
In types $D,E$ all $\delta_v$ and $t_i$ equal one.

\begin{theorem}\label{thm:spectral-currents}
For each affine node $i$, there is a seed reached by mutation in
which $E_i$ fixes every coordinate except $b_i$. There is also such
a seed for $F_i$, with $b_{\pi^{-1}(i)}$ in place of $b_i$.
In either seed, writing $b$ for this frozen variable, the operator is
\begin{equation}\label{eq:spectral-chart} \kappa\prod_{v\ {\rm mutable}} x_v^{(\delta_v/t_i)|B_{vb}|} \frac{\partial}{\partial b},\qquad \kappa\in\C^\times .\end{equation}
The exponents are integers. The active frozen column has one sign,
and the two charts at a fixed frozen section have opposite signs.
These formulas hold on the fraction field and restrict to $R_r$.
\end{theorem}

In types $D,E$, ordinary edge reversals make an active finite
color on the residual tree a sink for raising or a source for
lowering. At a sink we also mutate along a strip of Hankel minors
(Proposition~\ref{supp:de:prop:finite-strip-charts}).
In types $B,C,F_4,G_2$ we use reversals and strip mutations to
obtain one sign of the principal column. Reddening gives the other
(Proposition~\ref{prop:tree-column-signs}). In neutral components
the Hamiltonian identities then identify the two finite currents
(Proposition~\ref{supp:w:prop:finite-charts}). For the additional
chambers in odd orthogonal components we follow the degrees along
current strings by Lemma~\ref{supp:w:lem:boundary-exact-degrees}.
We prove Theorem~\ref{thm:spectral-currents} in
Section~\ref{sec:de-charts} for $D,E$ and in
Sections~\ref{sec:weighted-mutations} and~\ref{sec:weighted-charts}
for $B,C,F_4,G_2$.

\subsubsection{Homogeneity and scalar normalization}\label{sec:spectral-normalization}
Both spectral constructions use a component section $c$. For
primitive homogeneous lifts $x_z$ and a mutable vertex $u$,
homogeneity determines the $c$-entry of the exchange row by
$B_{u,c}=-\frac{1}{\deg c}\sum_{z\ne c}B_{u,z}\deg x_z$.
For the scalar normalization let $r_u$ be the residue of
$\prod_z x_z^{B_{u,z}}$ at the generic point of $x_u=0$.
The first-exchange calculations give $r_u\in\mathbb C^\times$.
Fix $s_c=1$, solve
$\prod_z s_z^{B_{u,z}}=-r_u^{-1}$ for all mutable $u$, and
replace $x_z$ by $s_zx_z$. The other columns have full row
rank because they span the $c$-column. Smith normal form therefore
gives a solution over $\mathbb C^\times$. The sum of the two
normalized exchange monomials now vanishes along $x_u=0$.

\subsection{The spectral seed in types D and E}\label{recipe:de}

Let $C$ be the finite Cartan matrix in Bourbaki numbering. Expressing
$\lambda=\omega_r^\vee$ and $\mu$ in fundamental-coweight coordinates
gives the dimension vector
\begin{equation}\label{de:eq:main-dimension-vector} \mathbf d=C^{-1}(\lambda-\mu).\end{equation}
If $\mu=\omega_q^\vee$, let $w_L$ be the longest element of the
Weyl group of the Levi obtained by deleting $q$, and let $U_\mu^-$
be the unipotent radical of the opposite parabolic. For $\mu=0$ set $q=0,\ w_L=w_0,\ U_\mu^-=1$.
A color $i$ is \emph{active} if $d_i>0$. When $\mathbf d\ne0$, the Dynkin
subdiagram on $I_+=\{i:d_i>0\}$ is the \emph{residual tree}. Orient it
away from $r$ and write $\mathrm{ch}(i)$ for the children of $i$ and $I_i$ for the
subtree rooted at $i$, including $i$. There is no residual tree
when $\mathbf d=0$. For a minuscule node $\mu=\lambda$. At the
other nonneutral nodes, $\mu=\omega_1^\vee$ for odd internal
$D_n$, $\mu=\omega_6^\vee,\omega_1^\vee$ for $E_6$ nodes
$3,5$ respectively, and $\mu=\omega_7^\vee$ for $E_7$ nodes
$2,5$. All other components are neutral.

\paragraph{The coordinates.}
Take $c\in (R_r)_1$ to be the extremal coefficient of the
least-energy finite summand, nonzero at $z^{w_0\mu}$ and of KR
weight $-\mu$. Here $z$ is the loop coordinate. On $c\ne0$ use the product coordinates
$(c,n_-,\xi)\in\mathbb C^\times\times U_\mu^-\times
\overline{\mathcal W}^{\lambda}_{\mu}$, where the last factor is the
transverse slice to the $\mu$-stratum in the $\lambda$-Schubert
variety. Choose a representative $h(z)z^\mu$ of $\xi$ with
$h(\infty)=1$.
For $\mu\ne0$ choose the pinned Tits representative $v=\dot w_0$.
For $\mu=0$ take $v=1$. The point represented by $(n_-,\xi)$ on the
Grassmannian is $\varsigma(n_-)v\xi$. In the KR pinning write
$g=\varsigma^{-1}(\operatorname{Ad}(v)h)$. With
$W=\dot w_L^{-1}$ in the nonneutral case, set
\begin{equation}\label{de:eq:ward-matrices}
 \bar g=\begin{cases}\operatorname{Ad}(W)g,&\mu\ne0,\\
                       g^{-1},&\mu=0,\end{cases}
 \qquad L_{\rm sp}=\bar g(-1),\qquad
 N=\operatorname{Ad}(W)n_-,\quad H=NL_{\rm sp}\quad(\mu\ne0).
\end{equation}
The matrix $L_{\rm sp}$ is denoted by $L$ in Section~\ref{supp:app:simply-laced}.
The highest weight columns of $\bar g$ are independent of this choice
by the stabilizer calculation following \eqref{supp:de:eq:shifted-QQ}.
In $V(\omega_i)$ choose a highest-weight vector $v_i$ and normalize
the contravariant form by $(v_i,v_i)=1$. Write
$\Delta_{v,w}(g)=(v,gw)$, using the pinned extremal vectors
when the arguments are weights. For every active $i$ form
\begin{align}
 Q_i(T)&=(T-c)^{d_i}\Delta_{v_i,v_i}\bigl(\bar g((T-c)/c)\bigr),
       \label{de:eq:spectral-Q}\\
 S_i(T)&=(T-c)^{d_i}\Delta_{f_iv_i,v_i}\bigl(\bar g((T-c)/c)\bigr).
       \label{de:eq:spectral-S}
\end{align}
Here $Q_i$ is monic of degree $d_i$, and $\deg S_i<d_i$.
The \emph{principal coordinate} at $i$ is
$\varphi_i=\Delta_{v_i,v_i}(L_{\rm sp})=Q_i(0)/(-c)^{d_i}$. At an inactive color set $\varphi_i=1$.
Over the function field the polynomial $\prod_{j\in\mathrm{ch}(i)}Q_j$
is invertible modulo $Q_i$. Let $U_i$ be the representative of
$S_i(\prod_{j\in\mathrm{ch}(i)}Q_j)^{-1}\bmod Q_i$ of degree less than $d_i$. Define
\begin{align}
 \mathcal M_{i,k}&=[T^{d_i-1}]
       \bigl(T^{d_i-1+k}U_i(T)\bmod Q_i(T)\bigr),\label{de:eq:moments}\\
 \mathcal H_{i,m}^{(\varepsilon)}
  &=(-1)^{\binom m2}\det\bigl(\mathcal M_{i,a+b+1-m+\varepsilon}\bigr)_{0\le a,b<m},
       \qquad\varepsilon=0,1.\notag
\end{align}
Set $\mathcal N_i=\mathcal H_{i,d_i}^{(0)}$,
$\mathcal L_i=\prod_{j\in I_i\setminus\{i\}}\mathcal N_j$, and
$\mathfrak a_i=\prod_{j\in I_i}\mathcal N_j$.
When $\mathbf d\ne0$, the residual coordinates in addition to the
active $\varphi_i$ are
\begin{equation}\label{de:eq:tree-functions}
 \begin{gathered}
 s(i,m)=\mathcal L_i\mathcal H_{i,m}^{(1)},\qquad
 t(i,m)=\mathcal L_i\mathcal H_{i,m}^{(0)}
            \quad(1\le m<d_i),\\
 \mathfrak a_j\quad(i\to j),\qquad \mathfrak a_r\quad\text{(framing)}.
 \end{gathered}
\end{equation}

If $\mu\ne0$, choose a reduced expression
\[ w=w_Lw_0=s_{i_1}\cdots s_{i_b},\qquad b=\langle2\rho,\mu\rangle . \]
The lexicographically first word gives a fixed choice. For each
prefix append the chamber coordinate
\begin{equation}\label{de:eq:chamber-functions} C_k=\Delta_{w_k\omega_{i_k},\omega_{i_k}}(H),\qquad w_k=s_{i_1}\cdots s_{i_k}.\end{equation}
There is no chamber word when $\mu=0$. For every coordinate $h$
so obtained, including the active $\varphi_i$, take its homogeneous
primitive lift at the prime $c$,
$\operatorname{Prim}_c(h)=c^{-\operatorname{ord}_{(c)}h}h$.
Multiplying a homogeneous representative by a power of $c$ gives
the same lift. Equivalently, write $h_0=h|_{c=1}$. Its lifted degree
is the least $e\ge0$ for which $h_0$ belongs to the image of
$(R_r)_e$ under $f\mapsto f/c^e$ on the product chart. The simply laced Cartan embedding $K_e\hookrightarrow K_1^{\otimes e}$
in Proposition~\ref{prop:kr-demazure-period} shows that products of $e$
degree-one sections span $(R_r)_e$. Thus one may test membership in
increasing degree. The lift is $c^eh_0$. Denote the lifts of
$\varphi_i$ and $C_k$ by $p_i$ and $z_k$, respectively.

\paragraph{The exchange rows.}
For the nonempty tree take lattice basis
$\mathbf p_{i,a},\mathbf x_{i,a}$ ($1\le a\le d_i$) and
$\boldsymbol\zeta$. Define
\[ \mathbf P_{i,m}=\sum_{a\le m}\mathbf p_{i,a},\quad \mathbf X_{i,m}=\sum_{a\le m}\mathbf x_{i,a},\quad \mathbf T_i=\sum_{j\in I_i}\mathbf X_{j,d_j},\quad \mathbf L_i=\sum_{j\in\mathrm{ch}(i)}\mathbf T_j . \]
Use the character column of the following table as the rows of
$\mathsf A$ and the nonempty direction entries as the rows of
$\mathsf D$, keeping the corresponding coordinate order.
\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
Coordinate&Character&Mutable direction\\\midrule
$s(i,m)$&$\mathbf P_{i,m}+\mathbf X_{i,m}+\mathbf L_i$&
 $\mathbf x_{i,m+1}-\mathbf x_{i,m}$\\
$t(i,m)$&$\mathbf X_{i,m}+\mathbf L_i$&
 $\mathbf p_{i,m}-\mathbf p_{i,m+1}-\mathsf D_{s(i,m)}$\\
Edge $i\to j$&$\mathbf T_j$&$\mathbf p_{j,d_j}-\mathbf p_{i,1}$\\
Framing&$\mathbf T_r$&$\mathbf p_{r,d_r}-\boldsymbol\zeta$\\
$c$&$\boldsymbol\zeta$&\\
Principal $i$&$\mathbf P_{i,d_i}$&\\\bottomrule
\end{tabular}
\end{center}
The character matrix $\mathsf A$ is unimodular. The tree matrix
$B^{\rm tr}=\mathsf D\mathsf A^{-1}$ includes the $c$-column.
At $c=1$ we delete this column and freeze the active $\varphi_i$.
For $\mu=0$ the full seed uses $B^{\rm tr}$ with the $c$-column
determined by homogeneity after lifting. Its frozen variables are
$c=b_0$ and, up to scalars, $p_i=b_i$ for $i>0$.

For $\mu\ne0$ form a skew-symmetric array $K$, initially zero.
Insert $-2B^{\rm tr}$ on the residual mutable rows, omitting the
$c$-column, and complete by skew-symmetry. For the active principal
coordinates add
\begin{equation}\label{de:eq:half-tree} K_{p_i,p_j}=1,\qquad K_{p_j,p_i}=-1\qquad(i\to j).\end{equation}
Start each finite color $i$ with coordinate $p_i$ if active,
and with the formal constant $1$ otherwise. At letter $i=i_k$
let $l$ be its most recent coordinate and $v=z_k$ the new coordinate.
For every $j\ne i$ let $q_j$ be its most recent coordinate. Add
\[ \Delta K_{v,l}=2,\qquad \Delta K_{l,q_j}=-C_{ij},\qquad \Delta K_{v,q_j}=C_{ij} \quad(j\ne i) \]
and the skew counterparts, omitting terms involving a formal
constant. The increment $\Delta K_{v,l}$ occurs once per letter.
Replace the latest coordinate of $i$ by $v$. Take the rows
$K_{u,*}/2$ at all residual mutable positions, all active
principals, and all nonfinal word positions. The final occurrence
of each color $j$ is frozen with affine index
\begin{equation}\label{de:eq:color-map} \chi(j)=(0\ q)\sigma_L(j),\end{equation}
where $\sigma_L$ is the diagram involution induced by $-w_L$ on the
Levi, extended to fix $0,q$. In particular,
$\chi\varsigma=\pi^{-1}$. Indeed, the length-zero element taking
$0$ to $q$ has finite part $w_Lw_0$. On the extended set of
simple roots, with $\alpha_0$ represented by $-\theta$, this
finite part sends $-\theta$ to $\alpha_q$ and
$\alpha_{\varsigma(q)}$ to $-\theta$. On the other simple roots
it acts by $\sigma_L\varsigma$.
The remaining frozen variable is $b_q=c$. At a minuscule node $r$
there is no residual tree, so the chamber word determines the matrix.
The homogeneity formula in Section~\ref{sec:spectral-normalization}, with $\deg c=1$, gives the $c$-column in both cases.

For the shared principal row, the normalization of
Section~\ref{sec:spectral-normalization} becomes
\begin{equation}\label{de:eq:shared-sign-equations} \prod_z s_z^{B_{p_i,z}}=-\epsilon_i(-1)^{\nu_i},\qquad \nu_i=d_i-\sum_{j\in\mathrm{ch}(i)}d_j,\qquad \dot s_i v_i=\epsilon_i f_i v_i .\end{equation}
For the pinned root subgroups $x_{\pm i}(t)$ we take
$\dot s_i=x_i(1)x_{-i}(-1)x_i(1)$, which gives $\epsilon_i=-1$.
This normalizes both coefficients in each exchange to one. With this
orientation the active column is nonnegative in the raising charts.
Section~\ref{supp:app:simply-laced} proves integrality and regularity of
the exchanges. For the finite current charts on the residual tree, see
Proposition~\ref{supp:de:prop:finite-strip-charts}.

\subsection{Spectral seeds in types \texorpdfstring{$B,C,F_4,G_2$}{B, C, F4, G2}}\label{wmain:recipe}
Let $\lambda=\omega_r^\vee$ and assume
$\langle\theta,\lambda\rangle>1$. As before, $A_{ij}=\langle\alpha_j,\alpha_i^\vee\rangle$,
$t_i=2/(\alpha_i,\alpha_i)$, and $L=t_r$, with long roots of
squared length two. Take $\mu=\omega_1^\vee,\ q=1$ in type
$B_n$ with $r$ odd, and $\mu=0,\ q=0$ otherwise.
Let $c$ be the basic Schubert section for the component at
$z^{-\mu}$. In the Demazure realization of $K_{r,L}$ inside
the affine module of highest weight $\Lambda_q$, $c$ is
the restriction of the highest-coordinate functional. It has degree $L$.
On $c\ne0$ the component chart on the Schubert variety is the
product of the opposite radical $U^-_\mu$ and the transverse
slice $\overline{\mathcal W}^{\lambda}_{\mu}$. Only the odd
orthogonal case has a radical factor.

\subsubsection{Residual tree and its coordinates}\label{wmain:tree}
In fundamental-coweight coordinates, $A^{\mathsf T}\mathbf d=\lambda-\mu$
determines the dimensions $d_i$. The vertices with $d_i>0$ form the
residual tree, which we orient away from $r$.
In Bourbaki numbering the strip sizes are given by
\[
\begin{array}{c|l}
B_n,\ r\ {\rm even}& d_i=\min(i,r)\ (i<n),\quad d_n=r/2\\
B_n,\ r\ {\rm odd}& d_i=\min(i,r)-1\ (i<n),\quad d_n=(r-1)/2\\
C_n,\ r<n& d_i=\min(i,r)\ (1\le i\le n)\\
F_4,\ r=1,2,3,4 &(2,3,2,1),\ (3,6,4,2),\ (4,8,6,3),\ (2,4,3,2)\\
G_2,\ r=1,2 &(2,3),\ (1,2).
\end{array}
\]
In $F_4$ the $t_i$ are $(1,1,2,2)$, and in $G_2$ they are
$(3,1)$. For either ordering of two adjacent nodes $i,j$, write
$a_{ij}=-A_{ji}$ and $\gamma_{ij}=\operatorname{lcm}(t_i,t_j)$.
Use a based negative-loop representative $g$ of the slice
(the transported Levi representative in the odd orthogonal case).
With $v_i$ a highest vector in $V(\omega_i)$ and $\ell_i$
its normalized highest-coordinate functional, set
\[ Q_i(z)=(z-1)^{d_i}\ell_i(g(z-1)^{-1}v_i),\qquad S_i(z)=-(z-1)^{d_i}\ell_i(e_i g(z-1)^{-1}v_i). \]
On the generic chart let $w_{ia}$ be the roots of $Q_i$, and set
\[ D_{ia}=\frac{S_i(w_{ia})}{\prod_{i\to j}Q_j(w_{ia})^{a_{ij}}}, \qquad N_i=\prod_aD_{ia},\qquad q_i=\prod_aw_{ia}. \]
Define the moments and signed Hankel determinants by
\[ m_{i,j}=\sum_a\frac{w_{ia}^{\,j}D_{ia}}{Q_i'(w_{ia})},\qquad H_{i,m}^{k}=(-1)^{\binom m2} \det(m_{i,d_i-m+k+a+b})_{0\le a,b<m}. \]
They are symmetric in the roots, with $H_{i,0}^{k}=1$ and $H_{i,d_i}^{k}=N_iq_i^{k}$.

Each subtree below contains its root. When $\alpha_r$ is long,
use $\mathcal T_i=\prod_{h\in\operatorname{subtree}(i)}
N_h^{\,t_h/t_i}$. When $\alpha_r$ is short, choose the
degree-one section $p$ on the primitive cone satisfying
$p^L=c\prod_i N_i^{t_i}$ and set
$\Theta=p/\prod_{t_h=L}N_h$. The section is unique up to an
$L$-th root of unity. In this short-root case define
\[
 \mathcal T_i=
 \begin{cases}
 \Theta\displaystyle\prod_{\substack{h\in\operatorname{subtree}(i)\\t_h=L}}N_h,
   &t_i=L\text{ and the subtree contains a long vertex},\\
 \displaystyle\prod_{h\in\operatorname{subtree}(i)}N_h,&\text{otherwise}.
 \end{cases}
\]
At an edge $i\to j$ take $e_{ij}=\mathcal T_j$, except at the
short-to-long edge for a short node $r$, where $e_{ij}=\Theta$.
Write $\mathcal L_i=\mathcal T_i/N_i$. The mutable residual positions are
\[ s_{i,m}=\mathcal L_i H_{i,m}^{1},\qquad z_{i,m}=\mathcal L_i H_{i,m}^{0}\quad(1\le m<d_i), \qquad e_{ij}\ (i\to j),\qquad \mathcal T_r . \]
Include the principal coordinate $q_i$ at every active color and
the component section $c$.
The $q_i$ are frozen in the neutral component and become mutable
in the odd orthogonal construction below.

\subsubsection{Exchange matrix}\label{wmain:matrix}
Use rational character coordinates with basis vectors
$p_{ia},x_{ia}$ for $1\le a\le d_i$, together with $\zeta$. Write
$P_{im}=\sum_{a\le m}p_{ia}$ and $X_{im}=\sum_{a\le m}x_{ia}$.
To take the character $[f]$ of a tree monomial, replace $N_i,c$
by $X_{i,d_i},\zeta$ and products by sums. At a short node $r$,
the identity $\Theta^L=c\prod_{t_i=1}N_i$ gives the additional
integral character $[\Theta]=(\zeta+\sum_{t_i=1}X_{i,d_i})/L$
on the primitive cone.
Set $\rho_i=[\mathcal T_i]-X_{i,d_i}$.
The square character matrix $\mathsf C$ and the mutable direction
matrix $\mathsf V$ have rows
\[
\begin{array}{c|l|l}
f&\mathsf C_f&\mathsf V_f\\\hline
s_{i,m}&P_{im}+X_{im}+\rho_i&x_{i,m+1}-x_{i,m}\\
z_{i,m}&X_{im}+\rho_i&p_{i,m}-p_{i,m+1}-x_{i,m+1}+x_{i,m}\\
e_{ij}&[e_{ij}]&p_{j,d_j}-p_{i,1}\\
\mathcal T_r&[\mathcal T_r]&p_{r,d_r}\\
q_i&P_{i,d_i}&\\
c&\zeta&
\end{array}
\]
Using the same coordinate order in both matrices gives
$B_{\rm res}=\mathsf V\mathsf C^{-1}$.
The symmetrizing integer is $t_i$ on the strip at $i$, $\gamma_{ij}$
at the edge $i\to j$, and $t_r$ at the framing vertex $\mathcal T_r$.
For a neutral component this is the matrix before homogeneous lifting.

\subsubsection{Odd orthogonal chamber word}\label{wmain:chamber}
For odd $r$ in type $B_n$, the residual tree is that of $B_{n-1}$ at $r-1$, on colors
$2,\ldots,n$. Append the word
$1,2,\ldots,n,n-1,\ldots,1$. In the component chart write $n(v)$
for the radical factor, $L_0=g_{\rm res}(-1)^{-1}$ for the Levi
factor, and $H=L_0n(-v)$. At letter $j=i_k$ with prefix
$w_k=s_{i_1}\cdots s_{i_k}$, take the generalized minor
$C_k=\Delta_{w_k\omega_j,\omega_j}(H)$, using
$\dot s_j=\exp(e_j)\exp(-f_j)\exp(e_j)$.
Take $\varphi_i=q_i$ for active $i$ and $\varphi_i=1$ otherwise.
Use the symmetrizer $t_i$ at each principal or chamber coordinate
of color $i$. Form a skew-symmetric array $K$ on all positions
except $c$. On the residual mutable rows and residual columns set
$K_{uv}=-2\delta_u(B_{\rm res})_{uv}$, complete by skew-symmetry,
and set the remaining entries to zero. Add $t_i a_{ij}$ at
$(\varphi_i,\varphi_j)$ for $i\to j$. At each letter $i$,
let $l$ be the previous coordinate of color $i$ (initially
$\varphi_i$), $v$ the new chamber, and $\xi_j$ the current
coordinate of each neighboring color $j$. Add $2t_i$ at $(v,l)$
once, and $t_i a_{ij},-t_i a_{ij}$ at $(l,\xi_j),(v,\xi_j)$,
respectively, adding the opposite entries by skew-symmetry throughout.
Omit entries at inactive constants. The residual mutables, all active
principals, and the nonterminal chambers are mutable. The terminal
chambers (the last occurrence of each color) and $c$ are frozen.
The entries are $B_{uv}=K_{uv}/(2\delta_u)$ on the mutable rows for $v\ne c$.

\subsubsection{Homogeneous lifts and normalization}\label{wmain:lift}
For each listed coordinate $f_j\ne c$ take its lift
$\widetilde f_j=c^{-\operatorname{ord}_c(f_j)}f_j$ of order zero
at the prime $(c)$ of $R_r$. For the component section itself take
$\widetilde f_c=c$.
To calculate this valuation on matrix coefficients, use the
contragredient derivation $D$ of $f_\theta\otimes u$ in a neutral
component and of $e_1\otimes1$ in an odd orthogonal component.
Here $m=Dc$ satisfies $Dm=0$ and is nonzero at the generic
point of $c=0$ (Section~\ref{supp:w:sec:normalization}).
Hence $\exp(tD)c=c+tm$. To find the order of $f_j$, form
$\exp(tD)f_j$, substitute $t=(\epsilon-c)/m$, and take the
order at $\epsilon=0$.
The entries away from $c$ come from $B_{\rm res}$ or the chamber
matrix above. Homogeneity gives the remaining column by the formula of
Section~\ref{sec:spectral-normalization} with $\deg c=L$.
Before lifting, the coordinates have degree zero except for $c$ and the
factors containing $\Theta$, whose degrees follow from
$\deg c=L,\ \deg\Theta=1$.
Up to a scalar, $b_q=c$. The other frozen sections $b_i$ are
the lifts of $q_i$ in a neutral component and of the last
chamber of color $\pi(i)$ in an odd orthogonal component, where
$\pi=(0\,1)$. Their degrees are $Lk_i$, with $k_i$ the affine comarks.

Normalize the primitive lifts by the scalar equations of
Section~\ref{sec:spectral-normalization}. The proofs of regularity
and integrality are in Sections~\ref{supp:w:sec:primes}
and~\ref{supp:w:sec:normalization}.

\subsection{Transposed seeds for four twisted families}\label{subsec:transposed-seed-recipe}

For a twisted type in Table~\ref{tab:transposed-nodes}, take the
translated seed of its ambient type at $r$ and any $a\ne0$,
in the chart \eqref{eq:translated-seed-lift} containing $\tau$.
Use the ambient node numbering, including $0$. For the fixed
finite algebra in Bourbaki numbering, reverse the finite labels in
the $F_4$ and $G_2$ rows. Unlisted scales are one.

\begin{table}[htbp]
\centering
\small
\caption{Node scales and comarks for transposition. A twisted step of
color $i$ uses $t_i$ ambient steps, and width $s$ at $r$ uses ambient
degree $t_rs$.}
\label{tab:transposed-nodes}
\begin{tabular}{@{}lccc@{}}
\toprule
Twisted type & Ambient type & Nonunit scales & $(a_0,\ldots,a_n)$\\
\midrule
$A_{2n-1}^{(2)}$ & $B_n^{(1)}$ & $t_n=2$ & $(1,1,2,\ldots,2)$\\
$D_{n+1}^{(2)}$ & $C_n^{(1)}$ & $t_1=\cdots=t_{n-1}=2$ & $(1,2,\ldots,2,1)$\\
$E_6^{(2)}$ & $F_4^{(1)}$ & $t_3=t_4=2$ & $(1,2,3,4,2)$\\
$D_4^{(3)}$ & $G_2^{(1)}$ & $t_1=3$ & $(1,3,2)$\\
\bottomrule
\end{tabular}
\end{table}

Give each mutable word position $k$ scale $\delta_k=t_{i_k}$,
with $t_0=1$, and each frozen section $b_i$ scale $\delta_{b_i}=t_i$.
The scale at $\tau$ is $t_r$ by Corollary~\ref{cor:framing-symmetrizer}
if it is mutable and by $\tau=b_{\pi^{-1}(r)}$ otherwise.
Let $S=\operatorname{diag}(\delta_v)$. We write $Sg$ for
componentwise scaling, also when $g$ is written as a row.
Complete the ambient exchange matrix to a square matrix $B$ on
the vertex set $V$ by
\[ B_{fv}=-\delta_v B_{vf}/\delta_f\quad(f\text{ frozen},\ v\text{ mutable}),\qquad B_{ff'}=0\quad(f,f'\text{ frozen}). \]
These choices give $SB=-B^{\mathsf T}S$.
For the quantization, let $\mathsf P$ be the log-canonical
Poisson matrix of Theorem~\ref{thm:untwisted-translated-cluster}.
Choose a positive integer $m$ clearing the denominators of
$\mathsf P$ and of all $\delta_v^{-1}$, and set
$\Lambda=m\mathsf P$. In our row convention the mutable rows of
$-B\Lambda$ form $(\operatorname{diag}(m/\delta_k)\mid0)$.
This is the compatibility condition of \cite[Definition~3.1]{BZ}.
On the transposed torus there is one variable for each $v\in V$.
The mutable positions are the same. Its exchange matrix consists of
the mutable rows of $B^\vee$, and its skew form is $\Lambda^\vee$, where
\begin{equation}\label{eq:transposed-seed-data} B^\vee=SBS^{-1}=-B^{\mathsf T},\qquad \Lambda^\vee=S^{\mathsf T}\Lambda S .\end{equation}
We take all frozen variables polynomial. Write $\mathscr C_r^\vee$
and $\mathscr C_r$ for the cones whose lattice points index theta
functions extending regularly across all frozen divisors in the
transposed and ambient patterns. We use the opposite $g$-vector
convention of Section~\ref{sec:theta-crystals}.
Let $D$ denote ambient Cartan degree. The width is
$W=(D\circ S)/t_r$, integral by the proof of
Theorem~\ref{thm:dual-quantum}. We take
\[ \mathcal B^\vee_{r,s} =\{g\in\mathscr C_r^\vee\cap\Z^V:W(g)=s\}. \]
Equivalently, if $P$ is the degree-one polytope for the ambient
seed (Proposition~\ref{prop:kr-theta-polytope}), then
$\mathcal B^\vee_{r,s}=S^{-1}(t_rsP)\cap\Z^V$.
In an ambient chart adapted to a color-$i$ operator, let $\mathbf v$
be the change of exponent under its action on a monomial. Its entry
at the active frozen variable is $-1$. The shift in the transposed
chart is $t_iS^{-1}\mathbf v$. We use ordinary $g$-vectors for
raising and opposite $g$-vectors for lowering, as in
Section~\ref{sec:theta-crystals}. A step is available when the
active frozen coordinate is positive. Proposition~\ref{prop:transposed-seed-structure}
proves integrality and identifies a transposed step with $t_i$
ambient steps. Theorem~\ref{thm:dual-quantum} identifies
$\mathcal B^\vee_{r,s}$ with the quantum KR crystal.

\subsection{Folded operators in even twisted type}\label{subsec:even-folding-recipe}

In type $A_{2n}^{(2)}$ we use the fixed-point finite algebra $B_n$
and the weights $\eta_j$ of Section~\ref{sec:normal-model}.
At quantum width $s\ge1$ we use the origin crystal
$\mathcal T_{r,s}$ of Cartan degree $d_r(s)=\rho_r s$.
Its vertices are the lattice points of $d_r(s)\mathscr P_{\Sigma^\circ}$
and its finite arrows are those of Theorem~\ref{thm:origin-theta-crystals}.

Let $C_k=\mathcal B^{A_{2n-1}^{(1)}}_{k,s}$ be the translated
type-$A$ cluster crystal at node $k$ and width $s$, with
highest finite vertex $u_k$. Theorem~\ref{thm:untwisted-quantum}
identifies these factors with the corresponding quantum KR crystals.
Throughout the paper, on $x\otimes y$ the operator $\widetilde e_i$
acts on $x$ if $\varphi_i(x)\ge\varepsilon_i(y)$ and on $y$ otherwise.
For $\widetilde f_i$ the inequality is strict.
Write $\widetilde f_j^A,\widetilde e_j^A$ for the operators on
$C_r\otimes C_{2n-r}$, using two copies of $C_n$ when $r=n$.
The reflection $j\mapsto 2n-j$ of the affine $A$ diagram fixes
$0$ and $n$. Define
\begin{equation}\label{eq:even-folding} f^{\rm v}_0=(\widetilde f_0^A)^2,\qquad f^{\rm v}_i=\widetilde f_i^A\widetilde f_{2n-i}^A\ (1\le i<n),\qquad f^{\rm v}_n=\widetilde f_n^A .\end{equation}
The corresponding formulas with $\widetilde e^A$ define $e_i^{\rm v}$.
The two colors in an interior orbit are nonadjacent, so their
operators commute. We write $\mathbf0_{\mathrm{cr}}$ for the null value of an undefined
crystal operator. A composite takes this value if any constituent step does.
Write $\mathcal V_{r,s}$ for the connected component containing
$u_r\otimes u_{2n-r}$ for the operators $e_i^{\rm v},f_i^{\rm v}$.

Match each finite highest vertex of $\mathcal T_{r,s}$ with the
vertex of the same highest weight in $\mathcal V_{r,s}$ and extend
along the finite arrows. This gives a unique finite crystal
isomorphism by Theorem~\ref{thm:even-quantum}. We transport the
two squared color-$0$ operators back along this isomorphism.

\subsubsection{Example in type \texorpdfstring{$A_2^{(2)}$}{A2(2)}}\label{sec:even-rank-one}

The conic $X\subset\mathbb P^2$ is $\mathbb P^1$, with
$\mathcal L=\OO_{\mathbb P^1}(1)$ and $N=\OO_{\mathbb P^1}(4)$.
In Cartan degree $m$ the sections of fiber degree $j$ are binary
forms of degree $m-4j$. Thus Theorem~\ref{thm:normal-cartan} gives
\[ R_1=\C[x,y,z],\qquad \deg x=\deg y=1,\quad \deg z=4 . \]
The finite operators are $E_1=x\partial_y$ and $F_1=y\partial_x$.
The degree-one currents translate the fibers by binary quartics,
so a quartic $p$ acts by $p(x,y)\partial_z$. We normalize the
positive affine generator as $E_0=y^4\partial_z$.

For the degeneration of Theorem~\ref{thm:cartan-degeneration},
write the conic as $Q=UV-W^2=0$. Its $j$th vanishing space in
width $s$ is $Q^j\C[U,V,W]_{s-2j}$ for $j\ge0$. Adjoining $Z=Q/h$ gives
\[ \C[h,U,V,W,Z]/(UV-W^2-hZ),\qquad \deg h=0,\quad\deg U=\deg V=\deg W=1,\quad\deg Z=2 . \]
At $h=0$, $(U,V,W,Z)=(x^2,y^2,xy,z)$ in the second Veronese of
$R_1$. The derivations
\[ U\partial_W+2W\partial_V,\qquad V\partial_W+2W\partial_U,\qquad hV\partial_U+V^2\partial_Z \]
preserve the relation and specialize to $E_1,F_1,E_0$, respectively.

The lifted seed for $s_1s_0$ has just three frozen variables
$x,y,z$. These coordinates are adapted to $E_1,F_1,E_0$.
The projective variety is $\mathbb P(1,1,4)$, and the polynomial
volume form has degree six as in Table~\ref{tab:kr-periods}.

At quantum width $s$ the Cartan degree is $2s$, so the origin
basis consists of the monomials $x^ay^bz^c$ with $a+b+4c=2s$.
Parametrize each $A_1^{(1)}$ factor by the number $0,\ldots,s$ of
finite lowerings from its top. In the tensor product, the finite
string of highest vertex $(0,2c)$ has length $2s-4c$. Its $b$th
vertex is
\[ J(x^ay^bz^c)=(p,q) =\bigl(\min(b,s-2c),\,2c+[b-s+2c]_+\bigr). \]
Indeed finite lowering first increases $p$ until $p+q=s$ and then
increases $q$. Thus these strings are disjoint and exhaust the
image, with $2c=\min(q,s-p)$.

For one ambient affine lowering, the tensor rule decreases $p$ if
$p+q>s$ and otherwise decreases $q$. The step is undefined if the
coordinate to be decreased is zero.
Set $d=(b-a)/2=p+q-s$. Applying this rule twice gives
\[
 \widetilde f_0(x^ay^bz^c)=
 \begin{cases}
 x^a y^{b-4}z^{c+1},& d\ge2,\\
 x^{a+2}y^{b-2}z^c,& d=1,\\
 x^{a+4}y^bz^{c-1},& d\le0,\ c>0,\\
 \mathbf0_{\mathrm{cr}},& d\le0,\ c=0 .
 \end{cases}
\]
The raising rule follows by interchanging $a,b$, which sends
$(p,q)$ to $(s-q,s-p)$ and reverses the arrows. Both folded
operators therefore preserve the image whenever they are defined.
For $c>0$, affine lowering at the finite highest monomial
$x^{2s-4c}z^c$ reaches the finite highest monomial with exponent
$c-1$ of $z$. The image is consequently the component of $(0,0)$.

To compare with Kang's rank-one model, set
$(X,Y)=(c+[d]_+,c+[-d]_+)$. These are the nonnegative pairs
$X+Y\le s$, with inverse $c=\min(X,Y)$ and $d=X-Y$.
In these coordinates affine lowering sends $(X,Y)$ to $(X-1,Y+1)$ for $X>0$.
Finite lowering increases $X$ for $X\ge Y$ and decreases $Y$
otherwise, whenever the result stays in the triangle. These are
Kang's two operators with the colors reversed
\cite[Section~2, (2.1)--(2.2)]{KangA2}. At $s=1$ the affine lowering sends
$y^2$ to $x^2$. At $s=2$ its three nonzero cases give
\[ y^4\xrightarrow{0}z\xrightarrow{0}x^4,\qquad xy^3\xrightarrow{0}x^3y. \]

Here $\varepsilon_0=Y$, $\varphi_0=X$, $\varepsilon_1=b$,
and $\varphi_1=a$. Since the central element is $2h_0+h_1$,
the level is $2Y+b=s+|d|$. Its minimum $s$ occurs precisely on
$(xy)^{s-2c}z^c$ for $0\le 2c\le s$. Both $\varepsilon$ and
$\varphi$ send this monomial to $c\Lambda_0+(s-2c)\Lambda_1$,
giving each dominant weight of level $s$ once.

\section{From current operators to crystal arrows}\label{sec:poisson-currents}
We give a criterion for recognizing current operators in the
translated and spectral seeds (Sections~\ref{sec:translated-structure},
\ref{sec:de-charts}, and~\ref{sec:weighted-charts}).

Let $D$ be a nonzero derivation of an upper cluster algebra.
A seed with coordinates
$x=(x_j)$ is \emph{adapted to $D$} if $D=cx^v\partial_b$ for a
frozen coordinate $b$, a scalar $c\in\C^\times$, and a monomial
$x^v=\prod_j x_j^{v_j}$ independent of $b$, with $v_j\ge0$.
We call $b$ the \emph{active coordinate} of $D$ in this seed.

\subsection{A canonical lift of the Poisson bracket}

To lift Poisson tensors to Cox rings, we use the
\emph{Poisson connection} on the canonical sheaf. This connection
and its extension to section rings are due to Polishchuk
\cite[Lemma~4.4, Proposition~5.2, and Corollary~5.3]{PolishchukPoisson}.
We use the convention $X_f=\{f,-\}$.

\begin{proposition}\label{prop:canonical-cox-poisson-lift}
Let $Y$ be a normal variety with
$\Cl(Y)=\Z[D]$ and $-K_Y=\kappa[D]$, where
$\kappa\in\Z\setminus\{0\}$. Fix an isomorphism of reflexive sheaves
$\OO_Y(-\kappa D)\simeq\omega_Y$.
Each regular Poisson tensor on $Y$ then has a
canonical degree-zero lift to $\Cox(Y)$. The lift
is linear in the tensor and preserves compatible Poisson
pencils.

On the smooth locus, choose a local frame $e$ of
$\OO_Y(D)$, and write $\omega=e^{-\kappa}$
for the corresponding volume form. If $t$ is the
fiber coordinate on $\OO_Y(D)^\vee$ given
by evaluation on $e$, the lift is determined by
\[ \{f,t\}=-\frac{t}{\kappa}\divg_\omega(X_f). \]
The homogeneous volume form
$t^{\kappa-1}\,dt\wedge\omega$ is invariant under every
Hamiltonian vector field.
\end{proposition}

\begin{proof}
On the smooth locus the flat canonical Poisson connection acts by
$\nabla_{df}\omega=\cL_{X_f}\omega=(\divg_\omega X_f)\omega$
\cite[Lemma~4.4]{PolishchukPoisson}. Its unique $(-\kappa)$-th
tensor root has coefficient $-\divg_\omega(X_f)/\kappa$ in the
frame $e$. Replacing $e$ by $ge$ adds $X_f(g)/g$ to this
coefficient, so the brackets glue. Flatness gives the Jacobi identity on the
Laurent algebra of the line bundle. In each degree the bracket
extends by reflexivity across the singular locus. The formula is linear in the Poisson tensor, so compatible pencils lift.

For a base function $f$, the fiber contribution to the divergence
of its lifted Hamiltonian vector field cancels $\divg_\omega X_f$. Let
$Z(f)=\divg_\omega X_f$. The Hamiltonian of $t$ is $tZ/\kappa$,
and $\divg_\omega Z=0$ because the terms with indices $(i,j)$
and $(j,i)$ in $\sum_{i,j}\partial_i\partial_j(\varrho\Pi_{ij})$
cancel in coordinates
with $\omega=\varrho\,dx_1\wedge\cdots\wedge dx_d$. The Leibniz
rule gives volume invariance for every Hamiltonian.
\end{proof}

\begin{lemma}\label{lem:canonical-lift-log-canonical}
Suppose an affine open subset of the smooth locus of $Y$ has
birational coordinates $f_1,\ldots,f_d$ in which the bracket is
\emph{log-canonical}, that is,
$\{f_i,f_j\}=p_{ij}f_if_j$ with $p_{ij}\in\C$.
Suppose it has a nowhere-vanishing volume form
\[ \omega=\left(\prod_{j=1}^{d}f_j^{a_j}\right)d\log f_1\wedge\cdots\wedge d\log f_d. \]
Use a local frame $e$ of $\OO(D)$ for which the isomorphism
$\OO(-\kappa D)\simeq\omega_Y$ sends $e^{-\kappa}$ to $\omega$ up to a
nonzero constant, and let $t$ be its degree-one coordinate.
Then the canonical lift is log-canonical in $t,f_1,\ldots,f_d$. If the original exchange
matrix is compatible with the bracket and the nonzero
$a_j$ occur only at frozen indices, the lift is
compatible with the homogeneous extension of that matrix.
\end{lemma}

\begin{proof}
With respect to $\omega$, the vector field $f_i^{-1}X_{f_i}$ has divergence
$\sum_j a_jp_{ij}$. Thus the coefficients
$q_i=\{f_i,t\}/(f_it)=-\sum_j a_jp_{ij}/\kappa$
are constant. If $B$ is the exchange matrix and
$\mathsf P=(p_{ij})$, compatibility makes every frozen
column of $B\mathsf P$ zero, so $Bq=0$.
For $x_i=t^{\nu_i}f_i$, the pairing matrix $Q$
of $t,x_1,\ldots,x_d$ has entries
$Q_{0i}=-q_i$ and
$Q_{ij}=p_{ij}+\nu_jq_i-\nu_iq_j$.
The homogeneous extension $B'=(-B\nu\mid B)$
therefore satisfies $B'Q=(0\mid B\mathsf P)$, as required.
\end{proof}

\subsection{Root covariance on the Cox space}

Let $R$ be the Cox ring of $Y=\Proj R$, with its
primitive positive grading, and suppose that $R$ is a
normal domain whose units are the nonzero constants. Let $\mathsf E$ be the
grading derivation. Fix a homogeneous rational top form
$\Omega$ on $\Spec R$ with divisor zero and
degree $\kappa\ne0$. A bivector is
\emph{unimodular with respect to $\Omega$} if every
Hamiltonian vector field preserves $\Omega$.

\begin{lemma}\label{lem:unique-unimodular-lift}
A rational bivector on $Y$ has at most one
homogeneous lift of degree zero that is unimodular with
respect to $\Omega$.
\end{lemma}

\begin{proof}
Over the generic point of $Y$, the Cox space is a
one-dimensional torus bundle. The difference of two lifts
is therefore $\mathsf E\wedge V$, for a rational
vector field $V$ of degree zero. Its divergence is
\[ \divg_\Omega(\mathsf E\wedge V)=\kappa V-(\divg_\Omega V)\mathsf E. \]
If this vanishes, projection to $Y$ gives
$\kappa\overline V=0$. Thus $V$ is vertical,
and $\mathsf E\wedge V=0$.
\end{proof}

\begin{samepage}
\begin{proposition}\label{prop:canonical-root-covariance}
Let $\Pi$ be a regular Poisson tensor on $Y$,
and let $\widetilde\Pi$ be its canonical Cox lift.
Suppose regular degree-zero vector fields $D,A_D$
on the Cox space satisfy
$\cL_D\Omega=0$,
$\cL_{A_D}\Omega=\gamma_D\Omega$, and
$[A_D,D]=\lambda_D D$, for constants
$\gamma_D,\lambda_D$. If their projections to
$Y$ satisfy
$\cL_{\overline D}\Pi
=\overline D\wedge\overline A_D$, then
\[ \cL_D\widetilde\Pi=D\wedge\left(A_D-\frac{\gamma_D+\lambda_D}{\kappa}\mathsf E\right). \]
The commutator of the second factor with $D$ is
$\lambda_D D$.
\end{proposition}
\end{samepage}

\begin{proof}
Since $D$ preserves $\Omega$, the Lie derivative
along $D$ commutes with divergence. Since $\widetilde\Pi$ has zero
divergence, so does $\cL_D\widetilde\Pi$. On the right,
$\divg_\Omega(D\wedge A_D)
=-\gamma_D D+[D,A_D]=-(\gamma_D+\lambda_D)D$,
whereas $\divg_\Omega(D\wedge\mathsf E)=-\kappa D$.
The right side is therefore unimodular as well. The
two sides have the same projection to $Y$, so
Lemma~\ref{lem:unique-unimodular-lift} shows that they agree.
Finally, $[\mathsf E,D]=0$.
\end{proof}

Every degree-preserving additive-group action preserves $\Omega$.
Indeed, its pullback has the same divisor and hence
differs from $\Omega$ by a constant. These constants form a character
of the additive group, hence are all one. In particular,
homogeneous locally nilpotent root derivations preserve
$\Omega$. The commutator of two such root fields also preserves $\Omega$.
This applies to the Cartan field of an $\mathfrak{sl}_2$-triple.

For a Cartan field $H$ with $\cL_H\Omega=\gamma\Omega$,
the field $H-(\gamma/\kappa)\mathsf E$ preserves $\Omega$
and has the same projection to $Y$. For the standard simple-root covariance,
$A_D=-H_i/(2t_i)$. The correction by the grading
derivation leaves the commutator eigenvalue unchanged. Thus it
is $-1/t_i$ for a raising operator and $1/t_i$ for a
lowering operator.
\subsection{Recognition of adapted charts}

Let $R$ be a positively graded $\C$-domain with
$R_0=\C$, and suppose $R=\Up(\Sigma)$ for a homogeneous seed $\Sigma$.
Assume that the extended exchange matrix has full row rank and
that the regular Poisson bracket is
log-canonical in the seed coordinates. We use the compatibility convention
\[ \{x_i,x_j\}=\mathsf P_{ij}x_ix_j,\qquad B\mathsf P=-\bigl(\diag (\delta_k^{-1})\mid0\bigr),\qquad \delta_k>0, \]
with the mutable coordinates listed first.
Assume an algebraic torus acts diagonally in every seed and preserves
the bracket. We also assume that the positive grading is induced by
a one-parameter subgroup of this torus. For a vector field in the Lie algebra of the torus, record its
eigenvalues on the seed variables as a column vector. We assume these
vectors span $\ker B$ and call the corresponding fields
\emph{grading derivations}.

\begin{proposition}\label{prop:hamiltonian-recognition}
Let $D$ be a locally nilpotent derivation of nonpositive degree
and nonzero torus weight. Let $b$ be frozen and suppose $a=Db\ne0$.
Assume that a grading derivation $\mathsf G$ and a nonzero real number
$\eta_D$ satisfy
\begin{equation}\label{eq:hamiltonian-recognition} bD=\eta_D\{a,-\}+a\mathsf G.\end{equation}
If a seed satisfies $B_{kb}/\eta_D\geq0$ at every mutable
position, then it is adapted to $D$. More precisely,
\[ D=c_Dx^v\partial_b,\qquad c_D\in\C^\times,\qquad v_b=0,\qquad v_k=\frac{\delta_k}{\eta_D}B_{kb}\quad(k\text{ mutable}), \]
and every entry of $v$ is a nonnegative integer. The same conclusion
holds, without the column-sign assumption, if $Db$ is already a
scalar multiple of a monomial in the seed coordinates other than $b$,
or if $D$ fixes every seed coordinate other than $b$.
\end{proposition}

\begin{proof}
By \cite[Lemma~1.1]{FeiSchubert}, the frozen variable $b$ is
prime and $b\Lp(\Sigma)\cap R=bR$. For a locally nilpotent derivation the
largest $m$ with $D^mf\ne0$ is additive on nonzero products by
the Leibniz rule. Applying $D$ lowers this integer by one when
$Df\ne0$. Hence $b\nmid a$, and the constant term $a_0$ of $a$
in $b$ is nonzero.

Write $\mathsf Gx_j=g_jx_j$. Apply \eqref{eq:hamiltonian-recognition}
to each $x_j$, divide by $x_j$, and compare constant terms in $b$.
For $x_j=b$ the left side after division is $a$. For $x_j\ne b$
it has zero constant term. Thus each exponent $v$ in $a_0$ satisfies
\[ \eta_D v\mathsf P+g^{\mathsf T}=e_b,\qquad g=(g_j)_j, \]
where $e_b$ is the unit row at $b$. The difference $u$ of two
such exponents satisfies $u\mathsf P=0$. Since their torus weights
agree, $u$ annihilates $\ker B$, so $u=cB$. Compatibility gives
$c=0$. Thus $a_0=c_Dx^v$. Transposing the equation and multiplying
by $B$ gives $\eta_Dv_k/\delta_k=B_{kb}$ for mutable $k$.

Under the sign assumption these exponents are nonnegative, and
so are the frozen exponents. Thus $a_0\in R$ and
$(a-a_0)/b\in R$. This quotient has the degree and torus weight
of $D$. It vanishes in negative degree and, in degree zero,
it is a scalar of nonzero weight, hence again zero.

If $a$ is already a monomial independent of $b$, then $a=a_0$
directly. If $D$ fixes the other coordinates, the same equation
holds for every exponent in $a$, so uniqueness again gives
$a=a_0$. In both cases the Laurent argument on
page~\pageref{obs:coordinate-primes} excludes negative exponents.
In all three cases substitution in \eqref{eq:hamiltonian-recognition}
now gives $D=c_Dx^v\partial_b$.
\end{proof}

\begin{corollary}\label{cor:graded-covariance}
Let $D$ be a locally nilpotent derivation of nonpositive degree
and nonzero torus weight. Suppose $b$ is frozen, $Db\ne0$, and
$D^2b=0$. If a grading derivation $A_D$ satisfies
\[ \cL_D\Pi=D\wedge A_D,\qquad [A_D,D]=\lambda_DD,\qquad \lambda_D\in\mathbb R\setminus\{0\}, \]
then \eqref{eq:hamiltonian-recognition} holds with
$\eta_D=-\lambda_D^{-1}$. Thus the conclusions of
Proposition~\ref{prop:hamiltonian-recognition} apply.
\end{corollary}

\begin{proof}
Set $a=Db$ and $T=b^{-1}\{b,-\}$. Compatibility places the eigenvalue vector
of $T$ in $\ker B$, so $T$ is a grading derivation. Write $[T,D]=\mu D$ and
$A_Db=hb$. Covariance evaluated on $(b,f)$ gives
\[ \{a,f\}=a(T-A_D)f+b(h-\mu)Df. \]
Since $Ta=\mu a$, $A_Da=(h+\lambda_D)a$, and
$Da=0$, evaluation at $f=a$ yields
$\mu=h+\lambda_D$. The desired identity follows with
$\mathsf G=\lambda_D^{-1}(T-A_D)$.
\end{proof}

An element $f\in R$ is \emph{Poisson-normal} if
$\{f,R\}\subseteq fR$.

\begin{lemma}\label{lem:grading-twist}
Let $H_1,\ldots,H_q$ be commuting grading derivations. Replacing
$\Pi$ by
$\Pi'=\Pi+\sum_{u<v}c_{uv}H_u\wedge H_v$
preserves compatibility and the hypotheses of
Proposition~\ref{prop:hamiltonian-recognition}, with the same
$\eta_D$. It also preserves the covariance hypothesis of
Corollary~\ref{cor:graded-covariance}, with the same
$\lambda_D$. Poisson normality is unchanged for simultaneous
eigenvectors of the $H_u$.
\end{lemma}

\begin{proof}
It suffices to consider one term $H\wedge K$. The commuting grading
fields preserve $\Pi$, so the new bivector is Poisson. Their
eigenvalue columns lie in $\ker B$, which preserves compatibility.
If $Ha=\alpha a$ and $Ka=\beta a$, the Hamiltonian vector field of
$a$ gains the term $a(\alpha K-\beta H)$. Thus only $\mathsf G$ changes in
\eqref{eq:hamiltonian-recognition}. For any simultaneous eigenvector the added term is divisible by that
eigenvector, which proves the assertion about Poisson normality.
If $[H,D]=hD$ and $[K,D]=kD$, then
$\cL_D(H\wedge K)=D\wedge(kH-hK)$. The field $kH-hK$ commutes
with $D$, so the covariance eigenvalue is unchanged.
\end{proof}

\subsection{Frozen factors in rank-one actions}

\begin{lemma}\label{lem:no-frozen-factors}
Let $R=\Up(\Sigma)$ be positively graded with $R_0=\C$ and
homogeneous polynomial frozen variables $b_j$.
Suppose degree-zero locally nilpotent derivations $E_i,F_i$
belong to an $\mathfrak{sl}_2$-triple. Let $\pi$ permute the
frozen indices, and suppose
\[ E_i b_j=0\quad(j\ne i),\qquad F_i b_j=0\quad(j\ne\pi^{-1}(i)),\qquad \deg b_i=\deg b_{\pi^{-1}(i)}. \]
In a seed adapted to $E_i$ with active variable $b_i$, the
coefficient of $\partial_{b_i}$ has no frozen factor unless
$E_i b_i$ is a scalar multiple of $b_{\pi^{-1}(i)}$.

Suppose in addition that $\pi$ is a diagram automorphism of a
connected untwisted affine diagram of type other than $A$, that
$\mathrm{wt}(b_j)=\Lambda_{\pi(j)}-\Lambda_j$ modulo the null root,
and that $E_i,F_i$ have weights $\alpha_i,-\alpha_i$.
Then neither the $E_i$- nor the $F_i$-coefficient in its respective
adapted seed has a frozen factor.
\end{lemma}

\begin{proof}
Write $E_i b_i=m_i$ and suppose a frozen variable $f$ divides $m_i$.
Since $m_i$ is independent of $b_i$, we have $f\ne b_i$. In the
adapted chart $E_i=m_i\partial_{b_i}$, so
$E_i(R)\subseteq f\Lp(\Sigma)\cap R=fR$ by \cite[Lemma~1.1]{FeiSchubert}.

Suppose $F_i f=0$. Then $H_i=[E_i,F_i]$ satisfies
$H_i(R)\subseteq fR$ and $H_i f=0$. If
$E_i(R)\subseteq f^aR$, both $H_iE_i(R)$ and
$E_iH_i(R)$ lie in $f^{a+1}R$. The relation
$[H_i,E_i]=2E_i$ therefore gives
$E_i(R)\subseteq f^{a+1}R$. Induction contradicts
$E_i\ne0$, since $\bigcap_{a\ge1}f^aR=0$.
Thus $f=b_{\pi^{-1}(i)}$. Equality of its degree with
$\deg m_i=\deg b_i$ forces $m_i/f\in R_0=\C$.

For the second assertion apply the first also to
$(F_i,E_i,-H_i)$ at $b_{\pi^{-1}(i)}$. A frozen factor in either
coefficient would give the weight identity
\[ \alpha_i=2\Lambda_i-\Lambda_{\pi(i)}-\Lambda_{\pi^{-1}(i)} \quad\bmod\ \delta_{\rm aff}. \]
Pairing with the simple coroots rules out $\pi(i)=i$. It also
shows that the only neighbors of $i$ are its predecessor and
successor in its $\pi$-orbit. The same holds throughout the orbit,
which by connectedness is the entire diagram. An orbit of size
two gives the affine $A_1$ matrix, and a longer orbit gives a
simply laced cycle. Both are excluded.
\end{proof}

\subsection{The current generators at the origin}

Let $R_r=\Cox(Y_r)$, with the current action and opposition
convention of Section~\ref{sec:kr-realization}. We normalize the invariant form so that the longest affine
real roots have squared length two and write
$t_i=2/(\alpha_i,\alpha_i)$. In a word seed the mutable
symmetrizer is $\delta_k=t_{i_k}$. Its entries remain attached
to the mutable positions under mutation.

Let $b_i$ be the minimal lift of the terminal $i$-minor
when the letter $i$ occurs, and let $\tau$ be the canonical
section of the unique Schubert boundary divisor.

\begin{corollary}\label{cor:kr-origin-currents}
For every family and node in Table~\ref{tab:kr-periods}, the
Schubert Cox mutation class contains an adapted seed for each
finite Chevalley operator and for the positive affine simple
operator whenever it is nonzero. The active coordinates are
\[ b(E_i)=b_i,\qquad b(F_r)=\tau,\qquad b(F_i)=b_j\quad(i\ne r). \]
In the third formula, $j$ is determined by
$w^{-1}\alpha_i=\alpha_j$. The first formula includes
$i=0$ when $E_0\ne0$.
In an adapted seed,
\[ D=c_D\prod_{x\ne b(D)}x^{m_x(D)}\partial_{b(D)},\qquad m_{x_k}(D)=\frac{\delta_k}{t_i}\lvert B^D_{k,b(D)}\rvert\quad(k\text{ mutable}), \]
where $i$ is the simple-root index of $D$. The active exchange
column is nonnegative for $E_i$ and nonpositive for $F_i$.
The operator $E_0$ vanishes precisely when the letter $0$ is absent
from a reduced expression of $w$.
All these seeds are homogeneous for Cartan degree, finite Cartan
weight, and current degree.
\end{corollary}

\begin{proof}
The Demazure identification is equivariant for the affine Borel
and $G$ on the complete Veronese section ring.
The current action and the geometric Cox action therefore agree
on $R_r^{(p_r)}$. A derivation extends uniquely across the finite
separable extension $\Frac R_r/\Frac R_r^{(p_r)}$, so the two
actions agree on $R_r$. The opposition convention
identifies the geometric boundary highest section with the section
of finite weight $\omega_r$.

The group $G$ preserves $Y_r$. By
Proposition~\ref{prop:kr-boundary-coroot}, its unique Schubert
boundary divisor is indexed by $s_rw$. Thus $r$ is the
unique left descent. The Schubert root-operator theorem
\cite[Theorem~4.1]{FeiSchubert} now supplies all the stated charts
and exponent formulas. More explicitly, raising charts are reached
by mutating the nonterminal occurrences of the corresponding
letter from left to right. A word beginning with $r$ already
gives a chart adapted to $F_r$. Its coefficient
is the first lifted minor. For $i\ne r$, one reverses
the symmetric CGL presentation and applies the raising construction
to the index $j$ determined by $w^{-1}\alpha_i=\alpha_j$.
All these charts belong to one mutation class by
\cite[Corollary~3.8]{FeiSchubert}. The support criterion in the
root-operator theorem applies also to $E_0$, and the universal
grading gives the asserted homogeneity.
\end{proof}

The first symplectic node and the rank-one twisted example
(Sections~\ref{ex:symplectic-seed} and~\ref{sec:even-rank-one})
show how frozen factors can occur at the origin.
For translated seeds outside type $A$, Lemma~\ref{lem:no-frozen-factors}
excludes such factors by using the affine diagram automorphism
that permutes the frozen variables.

In the spectral construction we take maximal derivatives before
proving reddening and allow denominators in the inactive frozen variables.

\begin{lemma}[Maximal derivatives in an adapted chart]\label{lem:adapted-maximal-derivative}
Let $R$ be an upper cluster algebra with non-inverted frozen
variables, and let $b$ be a frozen coordinate of a seed whose
extended exchange matrix has full row rank.
Suppose the nonzero entries of the $b$-column have one sign and
$D=cM\partial_b$ in this chart, where $c\in\C^\times$ and $M$ is
a monomial independent of $b$. Assume all mutable factors of $M$
belong to $J=\{j:B_{jb}\ne0\}$. For a cluster monomial $z$,
possibly with frozen variables distinct from $b$ inverted, let
$d=\max\{k:D^kz\ne0\}$. Then $D^dz/d!$ is a scalar multiple of
a Laurent monomial in a cluster reached without mutating $J$.
If $D^dz/d!$ belongs to a localization of $R$ at frozen
coordinates, negative exponents can occur only
at those coordinates. In particular, if $D^dz/d!\in R$, it is an
ordinary cluster monomial up to scalar.
\end{lemma}
\begin{proof}
Write $z=w/u$, where $w$ is a cluster monomial and $u$ a monomial
in frozen variables other than $b$. Negate $B$ if necessary to make
the $b$-column nonpositive. Let $w^{\rm top}$ be the sum of terms
of highest $b$-degree in the Laurent expansion of $w$. The freezing
argument in the proof of \cite[Proposition~4.11]{FeiSchubert} gives
$w^{\rm top}$ as a Laurent monomial in a seed reached without
mutating $J$. Indeed, in the separation formula one sets the
variables of the $F$-polynomial indexed by $J$ to zero, since
precisely those variables lower the $b$-exponent. This step uses
only the seed and $w$.

Since $D$ kills $u$ and $M$, the highest $b$-degree is $d$ and
\[ \frac{D^dz}{d!}=(cM)^d b^{-d}w^{\rm top}/u. \]
Every factor of $M$ and $u$ remains a coordinate of that seed.
After clearing any inverted frozen factors, we apply
\cite[Lemma~1.4]{FeiSchubert} to exclude negative exponents.
\end{proof}

\subsection{Regular theta functions and degree sections}\label{sec:theta-crystals}

Let $\Sigma$ be a homogeneous seed for $R_r$, with mutable set $U$,
frozen set $F$, and $N=|V|=\dim R_r$ for $V=U\sqcup F$.
We obtain theta functions from principal coefficients by setting
only the auxiliary coefficients to one. A theta function is
\emph{finite} if its principal-coefficient lift is a Laurent polynomial
and \emph{regular} if it belongs to $R_r$.

Write $\vartheta_g$ for the theta function of index $g\in\Z^V$
in this seed. Cartan degree and finite weight extend linearly by
\[ D(g)=\sum_{v\in V}g_v\deg x_v,\qquad \wt(g)=\sum_{v\in V}g_v\wt(x_v). \]
Each exchange relation is homogeneous for both gradings.
We use the convention of \cite{FeiTheta}, in which the
\emph{pointed expansion} of $\vartheta_g$ has initial monomial
$x^g$ and the other exponents have the form $g-\nu B$ with
$\nu\in\mathbb Z_{\ge0}^U$. Under mutation at $k$ the coordinates
change by
\[ g'_k=-g_k,\qquad g'_v=g_v+[B_{kv}]_+g_k-B_{kv}[g_k]_+\quad(v\ne k). \]
The index $0$ gives the constant function $\vartheta_0=1$.
We reserve $\mathbf0_{\mathrm{cr}}$ for the value of an undefined crystal operator.

A \emph{reddening sequence} is a finite sequence of mutable mutations
whose final principal-coefficient $c$-vectors are all nonpositive.

\begin{proposition}\label{prop:kr-theta-polytope}
Suppose $R_r=\Up(\Sigma)$, the extended exchange matrix
has full row rank, and the mutable pattern admits a reddening
sequence. The regular theta functions form a homogeneous basis
of $R_r$. Their $g$-vectors are the integral points
of a full-dimensional rational polyhedral cone
$\mathscr C_\Sigma\subseteq\mathbb R^V$.
The functional $D$ is strictly positive on
$\mathscr C_\Sigma\setminus\{0\}$. Consequently
$\mathscr P_\Sigma=\mathscr C_\Sigma\cap\{D=1\}$
is a bounded rational polytope of dimension $N-1$, and
\[ (R_r)_s=\bigoplus_{g\in s\mathscr P_\Sigma\cap\Z^V}\C\vartheta_g\qquad(s\geq1). \]
The multiplicity of a finite weight $\lambda$ in $(R_r)_s$ is the
number of lattice points in $s\mathscr P_\Sigma\cap\mathrm{wt}^{-1}(\lambda)$
for $s\ge1$. The degree-zero basis consists of $\vartheta_0$.
\end{proposition}

\begin{proof}
Apply \cite[Proposition~5.3]{FeiSchubert} with exchange matrix
$-B$ to obtain the homogeneous basis and the rational polyhedral
cone. The cone contains every coordinate vector, since the seed
variables are regular theta functions. It therefore has full dimension.
The grading is nonnegative on lattice points, hence on the whole
cone by rationality. A nonzero point on the face $D=0$ would give
a nonzero lattice point there and a second degree-zero basis element,
contrary to $(R_r)_0=\C$. This proves strict positivity and the
assertions about the slices.
\end{proof}

Negating $B$ preserves the exchanges and, under reddening, the set
of theta functions \cite[Proposition~1.4]{FeiTheta}. We call the
pointed exponents for $-B$ the \emph{opposite $g$-vectors}. In these
coordinates the exponents are $g+\nu B$, exactly the convention of
\cite[(5.1)--(5.2)]{FeiSchubert} for the matrix $B$.
We use opposite $g$-vectors for lowering operators and for the
polytopes of Section~\ref{sec:seed-constructions}.

\subsection{Perfect bases and rank-one actions}

For a locally nilpotent operator $X$, define its
\emph{nilpotence degree} on a nonzero vector by
$\rho_X(v)=\max\{m:X^mv\ne0\}$.
A weight basis $\mathcal B$ is \emph{perfect} for $X$
if, for each $b\in\mathcal B$ with $\rho_X(b)>0$,
there are $\widetilde Xb\in\mathcal B$ and a nonzero
scalar $c_b$ such that
$Xb-c_b\widetilde Xb\in\ker X^{\rho_X(b)-1}$,
$\rho_X(\widetilde Xb)=\rho_X(b)-1$, and the map
$b\mapsto\widetilde Xb$ is injective on its domain.
We call the basis \emph{normalized perfect} if $c_b=\rho_X(b)$
for every such $b$.

We use the following form of theta perfectness
\cite[Theorem~7.1]{FeiTheta}. Suppose a seed is adapted to
$X=c x^u\partial_b$, where $b$ is frozen,
$u_b=0$, and $c\ne0$. For the exchange matrix
defining these $g$-vectors, assume that $B_{kb}\ge0$
for every mutable $k$, and that $u_k=0$ whenever
$B_{kb}=0$. Suppose the algebra has a basis of finite theta functions, and $X$
preserves the algebra and is locally nilpotent on it. Then this
basis is perfect for $X$. In the adapted chart a basis element
with $g$-vector $g$ has nilpotence degree $g_b$, and the leading
map sends $g$ to $g+u-e_b$ when $g_b>0$. The basis is normalized
perfect for $c^{-1}X$. The multiplier $x^u$ may contain frozen factors.

\begin{lemma}\label{lem:kr-rank-one-perfectness}
Let $(E,F,H)$ be an $\mathfrak{sl}_2$-triple acting
integrably on a weight module over
$\mathbb C$. An $H$-homogeneous normalized perfect
basis for $F$ is also normalized perfect for $E$.
The leading maps for $E$ and $F$ are partial inverses. For every nonzero vector $v$ of $H$-weight $m$, the lengths
$\varphi=\rho_F(v)$ and $\varepsilon=\rho_E(v)$ satisfy
$\varphi-\varepsilon=m$.
\end{lemma}

\begin{proof}
The assertion about perfect bases is \cite[Lemma~7.4]{FeiTheta}
with the Chevalley generators interchanged. For the string lengths,
decompose the finite-dimensional $\mathfrak{sl}_2$-module generated
by $v$ into simple summands. Let $n$ be the largest highest weight
of a summand on which $v$ has nonzero projection. Then
$\rho_F(v)=(n+m)/2$ and $\rho_E(v)=(n-m)/2$, proving the identity.
\end{proof}

For $F_i=\kappa_i x^{u_i}\partial_b$ in a lowering chart, we
apply the lemma to $\kappa_i^{-1}F_i$ and $\kappa_i E_i$.
Reciprocal rescaling preserves the Chevalley--Serre relations
and the leading maps.

\subsection{Finite-type crystals in every current family}

Let $\Sigma^\circ$ be an origin seed from
Corollary~\ref{cor:kr-origin-cluster}, and use opposite
$g$-vectors. Let $\mathcal B^\circ_{r,s}$ denote
the $g$-vectors of regular theta functions of Cartan degree
$s$. For each finite node $i$, choose a
chart adapted to $F_i$. Let $T_i^\circ$ be the composition of the tropical mutations from
the chosen seed to that chart in the opposite pattern,
and write
$F_i=\kappa_i x^{u_i}\partial_{b(F_i)}$.
Define $v_i=u_i-e_{b(F_i)}$.

\begin{theorem}\label{thm:origin-theta-crystals}
For every current family and node in
Table~\ref{tab:kr-periods}, the algebra $R_r$ has the
regular theta basis of its Schubert Cox mutation class.
This basis is perfect for all finite Chevalley operators
and for the positive affine simple operator whenever it
is nonzero.

For $s\geq0$, its degree-$s$ theta basis defines a finite
crystal of type $\g$, with highest-weight decomposition
\[ \mathcal B^\circ_{r,s}\simeq\coprod_{\lambda\in P_+}\coprod_{j=1}^{[K_{r,s}:V(\lambda)]}B(\lambda). \]
Here $P_+$ is the set of dominant integral weights of
$\g$, and $[K_{r,s}:V(\lambda)]$ is the finite
$\g$-module multiplicity.
For $g\in\mathcal B^\circ_{r,s}$, the string lengths
and lowering map are
\begin{equation}\label{eq:origin-theta-operators} \varphi_i(g)=(T_i^\circ g)_{b(F_i)},\qquad \varepsilon_i(g)=\varphi_i(g)-\wt(g)(h_i),\qquad \widetilde f_i g=(T_i^\circ)^{-1}(T_i^\circ g+v_i).\end{equation}
The last expression applies when $\varphi_i(g)>0$.
The raising map is the inverse translation and applies
when $\varepsilon_i(g)>0$. Otherwise the corresponding
map has value $\mathbf0_{\mathrm{cr}}$.
\end{theorem}

\begin{proof}
For either sign of the word matrix we have a maximal green
sequence and a homogeneous theta basis of $\Cox(Y_r)$
\cite[Lemma~5.1 and Theorem~5.4]{FeiSchubert}. The universal grading
records Cartan degree, finite weight and current degree. Corollary~\ref{cor:kr-origin-currents} identifies
the current operators with the Schubert root operators, so
\cite[Corollary~5.10]{FeiSchubert} gives perfectness, including
for $E_0$ when it acts nontrivially.

The group $G$ acts on $Y_r$ and on its graded Cox ring. Thus
\cite[Proposition~5.12 and Corollary~5.13]{FeiSchubert} identify
the finite crystal in each degree. Rescaling by a weight character
preserves the arrows. Since duality followed by opposition preserves
highest weights, \eqref{eq:opposition-convention} gives the
multiplicities of $K_{r,s}$.
In the $F_i$-chart the ordinary
$b(F_i)$-column is nonpositive. Hence in opposite coordinates the
greatest exponent of $b(F_i)$ is $(T_i^\circ g)_{b(F_i)}$ and the
leading derivative adds $v_i$ in that chart. This gives
\eqref{eq:origin-theta-operators}. Lemma~\ref{lem:kr-rank-one-perfectness}
gives the inverse arrow and its length.
\end{proof}

\paragraph*{Inequalities in the origin seed}
Choose a word of length $d$ beginning with $r$. For each letter $i$
in the word let $a_1<\cdots<a_m$ be its positions. For an opposite $g$-vector
the order along the terminal lift $b_i$ is
\[ \nu_{b_i}(g)=\min_{1\le h\le m}\sum_{\ell=h}^m g_{a_\ell}. \]
To compute the order along $\tau$, visit positions $j=d,d-1,\ldots,2$.
At $j=a_h$ use the list for the letter $i_j$ and mutate at
$a_{m-1},a_{m-2},\ldots,a_{m-h+1}$ in that order, an empty list
for $h=1$. Update the exchange matrix and the opposite $g$-vector
after each mutation. The final $\tau$-coordinate is the required
order. Indeed, only the boundary section for position one survives,
so these are precisely the tests of \cite[Theorem~5.6]{FeiSchubert}.
Nonnegativity of all the orders and $D(g)=s$ in the initial seed
describe $\mathcal B^\circ_{r,s}$. Imposing $\wt(g)=\lambda$ and
$\varepsilon_i(g)=0$ for every finite $i$ counts the copies of
$V(\lambda)$ by \cite[Corollary~6.2]{FeiSchubert}. To count them in
$K_{r,s}[j]$ we impose current degree $-j$ on the dual.
\section{Translated seeds and affine current charts}
\label{sec:translated-structure}

To realize both operators of color $0$ in untwisted type we use
the translated seed of Section~\ref{subsec:translated-seed-recipe}
for $R=R_r$. Recall $M=\langle\theta,\lambda\rangle$,
$\lambda=\omega_r^\vee$ and $L=t_r$. For $a\ne0$ the loop parameter
$u+a$ is invertible modulo $u^M$. We use the adjoint loop group
so that every fundamental coweight is a cocharacter. The simply
connected group acts on the current modules.

For $M=1$ the origin seed suffices. For $M>1$ the degrees in
\eqref{eq:untwisted-origin-degrees} are all positive, so $w$ has
full affine support. We compute the residue of the Poisson pencil
at $D_r$ to obtain the exchange at $\tau$.

\subsection{Source translation and the Poisson pencil}

\begin{lemma}\label{lem:untwisted-framed-borel-cell}
The open Schubert cell is the moduli space of framed
$B_-$-bundles on $\mathbb P^1$ with torus degree
$\lambda$, with the opposition convention fixed above.
Source translation defines a regular additive-group
action $\Psi_a$ on the cell. It commutes with the finite
Cartan torus and preserves the polynomial volume form.
\end{lemma}

\begin{proof}
For a positive finite root $\beta$, set
$m_\beta=\langle\beta,\lambda\rangle$. A transition
function has the form $n_-(u)u^{-\lambda}$.
Changes of unipotent trivialization on the two affine charts,
with value one at infinity, give the quotient
\[ \C[u,u^{-1}]/\bigl(u^{-1}\C[u^{-1}]+u^{m_\beta}\C[u]\bigr) \]
in root direction $-\beta$. Order the roots by height.
Commutators involve only roots of greater height, so successive
elimination gives the unique representative
\[ \left(\prod_{\beta>0}x_{-\beta}\left(\sum_{0\le j<m_\beta}z_{\beta j}u^j\right)\right)u^{-\lambda}. \]
The elimination works over every coefficient algebra. Conjugation
by a representative of $w_0$, followed by pinned opposition
$\varsigma$, takes the representative to $n_+(u)u^\lambda$.
Let $K=G[[u]]$ and take the Iwahori whose value at zero lies in
$B_+$. At $u^\lambda K$ the root group $x_\beta(h(u))$ for
$\beta>0$ lies in the stabilizer precisely when
$u^{m_\beta}$ divides $h(u)$. The Cartan and all negative root
groups of the Iwahori lie in the stabilizer. Thus the ordered root
coordinates of the Iwahori orbit are exactly the coefficients of
$n_+(u)$ in degrees $0,\ldots,m_\beta-1$. This identifies the two
affine cells, including their coordinate maps.

In our affine-root convention $u^\lambda$ represents
$t_{-\lambda}$. For a representative $\dot\pi$ of the length-zero
element, the parahoric for $w=t_{-\lambda}\pi$ is
$K_\pi=\dot\pi^{-1}K\dot\pi$. The equivariant identification
$gK_\pi\mapsto g\dot\pi^{-1}K$ sends the point of $w$ to
$u^\lambda K$ and intertwines the left loop fields. Thus the same
root coordinates apply in every component.

Translation fixes the framed fiber at infinity and therefore
acts regularly on the moduli space, commuting with changes of
Cartan framing. We choose the
parameter so that the source substitution is $u\mapsto u-a$.
Finally, an automorphism of affine space multiplies its
polynomial volume form by a constant. These constants form
a character of the additive group, so they are all one.
\end{proof}

We lift $\Psi_a$ to $R[\tau^{-1}]$ by fixing $\tau$,
and write $J$ for its infinitesimal generator. On the Cox
space this action is rational. Its pole along the Schubert divisor
will determine the new exchange relation.

For an algebra automorphism $\Phi$, the transported tensor $\Phi\Pi$ has
bracket $\{f,g\}_{\Phi\Pi}=\Phi(\{\Phi^{-1}f,\Phi^{-1}g\}_\Pi)$.

Let $\overline\Pi_0$ be the standard trigonometric Poisson
tensor on the projective Schubert variety. We normalize it so
that the finite simple-root summand is
$-E_i\wedge F_i/(2t_i)$. Denote by $\overline\Pi_{\mathrm{rat}}$
the rational loop-group tensor with the corresponding sign.

\begin{proposition}\label{prop:untwisted-poisson-pencil}
On the open cell, we have
\[ \Psi_a\overline\Pi_0=\overline\Pi_0+a\overline\Pi_{\mathrm{rat}},\qquad \Psi_a\overline\Pi_{\mathrm{rat}}=\overline\Pi_{\mathrm{rat}}. \]
Both tensors extend regularly to $Y$. Their canonical
Cox lifts form a regular compatible Poisson pencil $\Pi_a$
on $R$, and $\Pi_a=\Psi_a\Pi_0$ on
$R[\tau^{-1}]$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:untwisted-framed-borel-cell} the cell is open in
the polynomial-loop orbit through $u^\lambda K$.
In the framed-bundle construction of
Proposition~\ref{supp:prop:framed-bundle-pencil}, an affine polynomial
$p$ defines a Poisson tensor that depends linearly on $p$.
The choices $p=1$ and $p=u$ give the rational Grassmannian and
trigonometric flag tensors on the cell. Pullback by source translation
sends $p(u)\partial_u$ to $p(u+a)\partial_u$, which gives both
identities. On a translate of the cell by $g\in G[u]$, the orbit
formula in that proposition adds the action of a polynomial tensor
to the transported bracket. These translates cover the orbit, so both
brackets are regular on it.
Its complement in the spherical Schubert variety $Y$ is a union
of orbits indexed by dominant $\nu<\lambda$ in the same component.
Their codimensions are $\langle2\rho,\lambda-\nu\rangle\ge2$,
since $\lambda-\nu$ is a nonzero sum of simple coroots.
On each affine open of the normal variety $Y$, the bracket of two
regular functions on its intersection with the open orbit therefore
extends uniquely to a regular function. Leibniz and Jacobi extend
by density. This gives regular tensors on all of $Y$.

Every linear combination in the pencil is Poisson on the open cell
by the framed-bundle construction, and hence on $Y$.
Proposition~\ref{prop:canonical-cox-poisson-lift} gives
regular compatible lifts. Source translation preserves the
homogeneous volume form on the Cox localization, because it
fixes $\tau$ and preserves the cell volume form.
Uniqueness of the unimodular lift proves
$\Pi_a=\Psi_a\Pi_0$ there.
\end{proof}

\subsection{Prefix minors on the boundary chart}
We state the boundary calculations here and prove
Lemmas~\ref{lem:boundary-prefix-normalization},
\ref{lem:boundary-reversal-normalization} and~\ref{lem:boundary-commuting-flows}
and Proposition~\ref{prop:boundary-residue-root-action}
in Section~\ref{sec:translation-charts}.

We choose a reduced word $w=s_rv=s_rs_{i_2}\cdots s_{i_d}$
and write $v_k=s_{i_2}\cdots s_{i_k}$, with $v_1=1$.
Let $x_k$ be its minimal Cox prefix variables. Normalize
the first one as $x_1=\eta=F_r\tau$. We write
$U(v)=U_+\cap\dot vU_-\dot v^{-1}$ and
$U^v=U_+\cap\dot vU_+\dot v^{-1}$.

\begin{lemma}\label{lem:boundary-prefix-normalization}
On the chart $\eta\ne0$, set $t=\tau/\eta$.
The quotient by the additive action generated by $F_r$ has coordinates
$\eta^{\pm1}$ and $n_b\in U(v)$. For every $k\ge2$,
\begin{equation}\label{eq:boundary-prefix-normalization} \eta^{-\nu_k}x_k =D_{\Lambda_{i_k},v_k\Lambda_{i_k}}(n_b), \qquad \nu_k=\langle v_k\Lambda_{i_k},\alpha_r^\vee\rangle.\end{equation}
Thus freezing $\eta$, dividing by the indicated powers of $\eta$,
and specializing this coefficient to one gives the reduced-word
seed of $U(v)$.
\end{lemma}

\begin{lemma}\label{lem:boundary-reversal-normalization}
Every CGL mutation sequence for $U(v)$ lifts to a
mutation sequence in the origin Cox seed avoiding $\eta$.
After dividing out the powers of $\eta$, CGL reversal gives,
up to scalars, the pullbacks of the word minors for $U(v^{-1})$
under $\iota_v(n)=\dot v^{-1}n^{\mathsf t}\dot v$, where $\mathsf t$
is the affine Chevalley anti-involution. The exchange matrix is the
negative of the word matrix for the reversed word. The terminal
minors keep their simple-root indices.
\end{lemma}

\subsection{The residue of source translation}

Suppose $M>1$. The shortened word $v=s_rw$ still has full
affine support. Indeed, $w=t_{-\lambda}\pi$ has the inversion
root $-w\alpha_q=\theta+(M-1)\delta_{\rm aff}$. Removing the
initial $s_r$ gives the inversion root
$s_r\theta+(M-1)\delta_{\rm aff}$ of $v$. Since $s_r\theta$ is
positive, this root involves every affine simple root.

Recall that $j_*=\pi^{-1}(r)$. As $\pi$ preserves marks and
the mark at $r$ is $M>1$, we have $j_*\ne0$. The translation
formula also gives
\begin{equation}\label{eq:boundary-residue-root} v^{-1}(\delta_{\mathrm{aff}}-\alpha_r)=\alpha_{j_*}.\end{equation}

\begin{proposition}\label{prop:boundary-residue-root-action}
On $\eta\ne0$, the divisor $\tau=0$ is the product
of the grading torus and the Schubert cell $U(v)$.
The translation field has a decomposition
$J=\cA+t^{-1}\cB$, where $\cA$ and $\cB$ act on
$\C[U(v)][\eta^{\pm1}]$ and annihilate
$t$ and $\eta$. Under the Chevalley transposition $\iota_v$ of
Lemma~\ref{lem:boundary-reversal-normalization}, the residue
derivation $\cB$ is a nonzero
scalar multiple of the positive simple-root operator $E_{j_*}$.
\end{proposition}

The residue comes from the infinitesimal right action of $e_r/u$
on $U(v)$. The Gauss factorization on page~\pageref{proof:boundary-residue}
identifies this action under $\iota_v$ by \eqref{eq:boundary-residue-root}.

\subsection{The translation field in two Gauss charts}

By Proposition~\ref{prop:boundary-residue-root-action}, the residue
$\cB$ is a locally nilpotent root derivation on the chart
$\eta\ne0$.

\begin{lemma}\label{lem:boundary-commuting-flows}
The derivations $\cA$ and $\cB$ commute, and
$\cD=\tau J$ and $\cD^-=[F_r,\cD]$ are commuting
regular locally nilpotent derivations on the Cox ring, of Cartan
degree one. They annihilate $\tau$ and $\eta$.
Under the adjoint action of the finite rank-one subgroup associated
with $r$, they span its natural two-dimensional module.
\end{lemma}

The rank-one invariant
$\Theta_r=\tau\cD^--\eta\cD$ is consequently a regular
locally nilpotent derivation, and
$\cB=-\Theta_r/\eta^2$. This gives a uniform way to
calculate pole orders in every untwisted component.

\begin{proposition}\label{prop:translation-pole-degree}
Let $x\in R\setminus\{0\}$ be homogeneous and satisfy
$F_rx=0$. For every $a\ne0$, the pole order of
$\Psi_a(x)$ along $\tau=0$ is
$\rho_{\Theta_r}(x)$. In particular, for a word beginning with
$r$ and the origin lift $x_k^{(0)}=\tau^{\nu_k(0)}g_k$, we have
\[ \nu_k(a)=\nu_k(0)+\rho_{\Theta_r}\bigl(x_k^{(0)}\bigr). \]
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:boundary-prefix-normalization},
$R[\eta^{-1}]=S[t]$, where
$S=\C[U(v)][\eta^{\pm1}]$ and $F_r=\partial_t$.
Thus $x\in S$. The preceding lemma gives commuting locally
nilpotent derivations $\cA,\cB$ of $S$, with
$J=\cA+t^{-1}\cB$ and $\cB=-\eta^{-2}\Theta_r$.
It follows that
\[ \Psi_a(x)=\exp(a\cA)\left(\sum_{m\ge0}\frac{a^m}{m!}t^{-m}\cB^m x\right). \]
The sum is finite. Its coefficient at the most negative power of
$t$ is nonzero, because $\exp(a\cA)$ is an automorphism of
$S$ and $a\ne0$. Thus its pole order is exactly
$\rho_{\cB}(x)$. Since $\cB\eta=0$, this equals $\rho_{\Theta_r}(x)$.
At the generic point of $\tau=0$, the function $\eta$ is a unit.
Hence $t=\tau/\eta$ and $\tau$ have the same valuation,
which proves the first assertion.
The second follows by applying it to the origin minimal lift,
which is $F_r$-invariant.
\end{proof}
\subsection{The Hamiltonian of the boundary section}\label{sec:cell-hamiltonian}

For each prefix minor $g_k$ set
$\gamma_k=(w_{\le k}-1)\Lambda_{i_k}$, its affine weight on the cell.
In our normalization the standard bracket has
$\{g_k,g_j\}_0=p_{kj}g_kg_j$ with
\[ p_{kj}=-\tfrac12\bigl((w_{\le k}+1)\Lambda_{i_k},\gamma_j\bigr)\quad(k>j),\qquad B^{\rm word}\mathsf P=-\bigl(\diag(1/t_{i_k})\mid0\bigr), \]
where $\mathsf P=(p_{kj})$ and in the compatibility identity we
list the mutable positions first. These are the semiclassical
relations of \cite[(7.7) and Proposition~7.2]{GYIntegral}, with
exchange rows in place of columns and long roots of squared length two.
For a terminal minor $f_i$ and a function $g$ of affine weight
$\gamma$ on the cell this gives
\begin{equation}\label{eq:terminal-hamiltonian}
 \{\log f_i,g\}_0=-\tfrac12\bigl((w+1)\Lambda_i,\gamma\bigr)g.
\end{equation}
Indeed, after the last occurrence of $i$ we have
$w_{\le j}\Lambda_i=w\Lambda_i$. For those $j$ the same formula
follows from skew-symmetry and Weyl invariance of the form.

Let $K$ be the derivation of the dual current grading, so that
a root coordinate of mode $j$ has degree $-j$. Homogeneity of the
framed normalization in $u,a$ gives $[K,J]=-J$. The derivation $J$
commutes with the finite Cartan fields and fixes $\tau$.

\begin{lemma}\label{lem:uniform-translated-nonpoisson}
The canonical Cox pencil $\Pi_a$ satisfies
\begin{equation}\label{eq:uniform-normal-Hamiltonian} \{\tau,-\}_a=\{\tau,-\}_0+\frac{a}{L}\cD, \qquad \cD=\tau J.\end{equation}
If $\langle\theta,\lambda\rangle\ge2$, the divisor
$\tau=0$ is not Poisson for $\Pi_a$ when $a\ne0$.
\end{lemma}

\begin{proof}
For $M=1$ the translation $\Psi_a$ is the identity and $J=0$,
so \eqref{eq:uniform-normal-Hamiltonian} is immediate. Assume $M>1$.
Let $H_{\tau,a}=\tau^{-1}\{\tau,-\}_a$ on $\tau\ne0$.
Since both $w\Lambda_i$ and $\Lambda_i$ have level $k_i$,
\eqref{eq:terminal-hamiltonian} gives rotation coefficient $-k_i$
for the logarithmic Hamiltonian of $f_i$. The remaining part is
a finite Cartan field.
Equation~\eqref{eq:cell-volume} expresses the cell volume form
as the product of the terminal minors times the logarithmic
coordinate volume. The divergence formula
for the canonical lift therefore gives
$H_{\tau,0}|_{\C(Y)}=-\kappa^{-1}\sum_i\{\log f_i,-\}_0$.
Since $\kappa=Lh^\vee$ and $\sum_i k_i=h^\vee$,
the rotation coefficient of $H_{\tau,0}$ is $1/L$.
Thus $H_{\tau,0}$ is $K/L$ plus finite Cartan and grading
fields. The grading field is determined by $H_{\tau,0}\tau=0$.
In particular, $H_{\tau,0}$ is regular on the Cox ring.

By Proposition~\ref{prop:untwisted-poisson-pencil},
$\Pi_a=\Psi_a\Pi_0$. Since $\Psi_a\tau=\tau$, we obtain
$H_{\tau,a}=\Psi_aH_{\tau,0}\Psi_a^{-1}$.
The commutator $[J,H_{\tau,0}]=J/L$ has no further nonzero
commutator with $J$. Consequently
$H_{\tau,a}=H_{\tau,0}+aJ/L$, which proves
\eqref{eq:uniform-normal-Hamiltonian}.

To check nonvanishing, recall that $v=s_rw$ has full support.
Thus $s_{j_*}\le v^{-1}$ in Bruhat order, so the Demazure module
of weight $v^{-1}\Lambda_{j_*}$ contains the weight line
$s_{j_*}\Lambda_{j_*}$. Hence $E_{j_*}$ acts nontrivially on
the terminal $j_*$-minor of $U(v^{-1})$. By
Proposition~\ref{prop:boundary-residue-root-action}, $\cB\ne0$.
In the $\eta$-chart we have $\cD=\eta(t\cA+\cB)$, so
$\cD\bmod\tau=\eta\cB\ne0$.
The first term on the right of
\eqref{eq:uniform-normal-Hamiltonian} is divisible by
$\tau$. The second has nonzero residue when $a\ne0$,
proving that $(\tau)$ is not a Poisson ideal.
\end{proof}

\begin{corollary}\label{cor:terminal-degrees-from-residue}
Suppose $M\ge2$ and $a\ne0$. The minimal lift of the translated
terminal minor of color $i$ has degree $Lk_i$. In terms of the
origin lift $\widetilde b_i$, it is $\Psi_a(\widetilde b_i)$ for
$i\ne j_*$ and $\tau\Psi_a(\widetilde b_i)$ for $i=j_*$.
\end{corollary}

\begin{proof}
Since $v$ has full support, all terminal minors survive the
removal of the first letter. Dividing their origin lifts by powers
of $\eta$ gives the terminal minors of $U(v)$. Chevalley
transposition preserves their indices. On $U(v^{-1})$ the
operator $E_{j_*}$ kills every terminal minor except the one of
color $j_*$. Its string there has length one by the preceding
proof and the fundamental weight pairing. Since $\cB\eta=0$,
we obtain $\rho_{\cB}(\widetilde b_i)=\delta_{i,j_*}$.
For the last occurrence $k$ of $i$, Proposition~\ref{prop:translation-pole-degree}
and \eqref{eq:untwisted-origin-degrees} now give
$\nu_k(a)=\nu_k(0)+\delta_{i,j_*}=Lk_i$.
\end{proof}

\subsection{Recovering an exchange from a divisor}

We now give a criterion for \emph{unfreezing} a coordinate, that
is, making it mutable. When its divisor fails to be Poisson, a
relation among the other coordinates on the divisor will determine
the exchange binomial.

\begin{theorem}\label{thm:poisson-unfreezing}
Let $R$ be a finitely generated normal complex domain with a Poisson bracket,
and let $x_0,x_1,\ldots,x_{N-1}$ be pairwise nonassociated prime
elements which generate its fraction field and form a transcendence
basis. Suppose
\[ \{x_i,x_j\}=p_{ij}x_ix_j,\qquad \mathsf P=(p_{ij})\in\Mat_N(\mathbb Q). \]
Let an algebraic torus act diagonally on these elements and by Poisson
automorphisms on $R$, and let $\mathsf W$ be the matrix of their characters.
Assume that
\[ v\mathsf P=0,\quad v\mathsf W=0\quad\Longrightarrow\quad v=0. \]
Assume also that the prime ideal $(x_0)$ is not a Poisson ideal.
Then there is a primitive vector
$v=(0,v_1,\ldots,v_{N-1})\in\Z^N$, unique up to sign,
and a constant $c\in\C^\times$ such that
\[ x_0'=\frac{\prod_{j>0}x_j^{[v_j]_+}-c\prod_{j>0}x_j^{[-v_j]_+}}{x_0}\in R. \]
The numerator vanishes to order exactly one along $(x_0)$.
Furthermore $v\mathsf W=0$ and $v\mathsf P=-\gamma e_0$ for a nonzero rational number
$\gamma$.

Suppose a compatible extended exchange matrix $B$ has its mutable
indices among $1,\ldots,N-1$, with
$B_i\mathsf P=-\delta_i^{-1}e_i$ and $\delta_i>0$.
Choose the sign of $v$ so that $\gamma>0$. Adjoining $v$ as the
exchange row at $0$ produces a compatible matrix of one greater rank,
with primitive new row and skew-symmetrizable principal part.
After scalar normalization, $x_0'$ is its first exchange variable.
\end{theorem}

\begin{proof}
Let $D=V(x_0)$ and $\mathscr V=R_{(x_0)}$. The $x_j$ for $j>0$
are units in this discrete valuation ring. Write $I$ for the
kernel of the residue map $A=\C[x_1^{\pm1},\ldots,x_{N-1}^{\pm1}]\to\C(D)$.
The derivations $x_j^{-1}\{x_j,-\}$ for $j>0$ preserve $\mathscr V$
and $(x_0)\mathscr V$, since they send $x_0$ to $-p_{0j}x_0$.
Together with the infinitesimal torus action they thus preserve $I$.
Their restrictions to $A$ span the Lie algebra of a diagonal
subtorus by rationality of $\mathsf P$ and integrality of $\mathsf W$.
Hence this subtorus preserves $I$.

The character lattice of the quotient by this diagonal torus consists
of the integer vectors $u\in\Z^{N-1}$ satisfying
$u\mathsf P_{>0,>0}=0$ and $u\mathsf W_{>0}=0$.
For such a vector, $v=(0,u)$ satisfies $v\mathsf P=-\gamma e_0$ and $v\mathsf W=0$.
Our nondegeneracy hypothesis makes the map $u\mapsto\gamma$
injective. Thus the quotient torus has dimension at most one.

If $I=0$, then $\mathscr V$ dominates $A[x_0]_{(x_0)}$.
These discrete valuation rings have the same fraction field,
so they coincide. Log-canonicity would then give
$\{x_0,R\}\subset x_0\mathscr V\cap R=x_0R$, a contradiction.

Thus $I$ defines a nonempty proper invariant subvariety of the torus.
The quotient has dimension one. For a generator $u$ of its character
lattice the subtorus orbits are the fibers of $x^u$. Each is closed
of codimension one, so irreducibility gives $I=(x^u-c)$ for some
$c\in\C^\times$. Clearing denominators gives a binomial $F$
vanishing on $D$, whence $x_0'=F/x_0\in R$.

To compute its order, write $F=F_+-cF_-$ for the two monomials.
Their eigenvalues under $x_0^{-1}\{x_0,-\}$ differ by
$\gamma\ne0$. Hence $\{x_0,F\}/x_0$ has residue
$\gamma F_+\ne0$ along $D$. But this quotient is $\{x_0,x_0'\}$,
which would vanish on $D$ if $x_0$ divided $x_0'$. Thus
$\ord_D F=1$.

For an existing mutable index $i$, skew-symmetry of $\mathsf P$ gives
\[ -\gamma B_{i0}=v\mathsf P B_i^{\mathsf T}=-v(B_i\mathsf P)^{\mathsf T}=\delta_i^{-1}v_i. \]
Thus $\delta_0=\gamma^{-1}$ extends the symmetrizer. The primitive
row $v$ is independent of the old rows since $v\mathsf P$ is supported
at $0$. Full row rank makes the associated map of complex tori
surjective, so rescaling replaces $-c$ by $1$ while preserving the
earlier coefficient ratios.
\end{proof}

\subsection{The translated upper cluster structure}

\begin{theorem}\label{thm:untwisted-translated-cluster}
For every untwisted KR Cartan algebra and every $a\ne0$,
the translated seed $\Sigma_a$ satisfies $R=\Up(\Sigma_a)$.
It has $d-n$ mutable variables and $n+1$
non-inverted frozen variables, represented up to nonzero constants by
the geometric sections
\[ b_i(a)=\tau^{Lk_i}\Psi_a(f_i),\qquad 0\le i\le n. \]
The seed is homogeneous for Cartan degree and finite weight,
the extended exchange matrix has full row rank and primitive rows,
and $\Pi_a$ is compatible with it. The variables $b_i(a)$
are pairwise nonassociated primes of degrees $Lk_i$.

For $M>1$, the seed is obtained by minimally lifting the
translated cell seed and making $\tau$ mutable. For $M=1$,
it is the origin seed, independent of $a$.
\end{theorem}

\begin{proof}
For $M=1$ translation is trivial. The missing letter $j_*$ gives
$b_{j_*}(a)=\tau$ and all other terminal lifts have degree $Lk_i$
by \eqref{eq:untwisted-origin-degrees}. Corollary~\ref{cor:kr-origin-cluster}
gives the seed, and Lemma~\ref{lem:canonical-lift-log-canonical}
with \eqref{eq:cell-volume} gives compatibility.
Assume henceforth that $M>1$.

Translation preserves primality and regularity of first exchanges
on the cell. Each $\nu_j(a)$ in \eqref{eq:translated-seed-lift}
is positive since a nonconstant cell function cannot extend to
the projective variety $Y$. The minimal lifts are distinct primes
coprime to $\tau$ and together with $\tau$ generate $\Frac R$.

Adjoining the homogenizing column preserves rank and the unit
successor entries, hence primitivity. The old exchange quotients
belong to $R[\tau^{-1}]$ and have prime denominators coprime to
$\tau$, so they belong to $R$.
The section $\tau$ trivializes $\OO(D_r)$ over the open cell.
Its $(-\kappa_r)$-th tensor power and the translated volume form
\eqref{eq:cell-volume} differ by a unit there, hence by a constant
since the cell is an affine space. Lemma~\ref{lem:canonical-lift-log-canonical} therefore proves
log-canonicity and compatibility of the homogeneous lift.

We check nondegeneracy in Theorem~\ref{thm:poisson-unfreezing}
first on the standard cell. Let $v$ annihilate both $\mathsf P$
and the finite weights. Compatibility forces the mutable entries
of $v$ to vanish. Write $\ell_i$ for the last occurrence of $i$
and set $\Xi=\sum_i v_{\ell_i}\Lambda_i$.
The finite part of $(w-1)\Xi$ vanishes, so this difference is a
multiple of the null root. By \eqref{eq:terminal-hamiltonian},
$(w+1)\Xi$ is orthogonal to every $\gamma_k$. These weights span
the support lattice. Indeed, at the first occurrence of $i$,
$\gamma_k$ equals $-\alpha_i$ modulo the earlier simple roots.
Since the null root is orthogonal to every simple root, $2\Xi$
is orthogonal to all simple roots of the support. Hence $v=0$.

In the coordinates $\tau,\Psi_a(g_k)$ the Cartan degree first
forces the $\tau$-entry to vanish. The cell calculation then
applies since translation transports the bracket and preserves
finite weights. Passing to homogeneous lifts is a unimodular
monomial change, which preserves nondegeneracy.

By Lemma~\ref{lem:uniform-translated-nonpoisson}, the divisor
$\tau=0$ is not Poisson for $\Pi_a$. Theorem~\ref{thm:poisson-unfreezing} supplies the new primitive
exchange, its regular quotient, and a compatible matrix of
one greater rank. Corollary~\ref{cor:terminal-degrees-from-residue} now gives
$\nu_{\ell_i}(a)=Lk_i$ for every terminal minor. Their degrees
sum to $Lh^\vee$, which is the degree of the
homogeneous volume form on $\Spec R$. Proposition~\ref{prop:volume-criterion} proves the upper cluster equality.

Since the $\gamma_k$ span the affine root lattice, their finite
parts span the finite root lattice. Along with Cartan degree this
gives $n+1$ independent gradings, which span $\ker B$ by full row
rank. For $M=1$ the same argument applies since the simple roots
remaining after deletion of $j_*$ have independent finite parts.
\end{proof}

For $M>1$ the origin seed has $d-n-1$ mutable variables and
one more frozen variable, $\tau$. By \eqref{eq:untwisted-origin-degrees},
$b_i(0)=\tau^{\delta_{i,j_*}}\widetilde b_i$.

\begin{lemma}[Recognizing a common cluster]\label{lem:intrinsic-exchange-row}
Suppose $R$ is the upper cluster algebra of each of two seeds, with
non-inverted frozen variables in both structures. Suppose their
mutation classes contain the same extended cluster up to rescaling,
with the same mutable coordinates. Their exchange rows in this cluster agree
up to signs which are constant on the connected components of the
principal matrix.

In a graded normal domain it suffices to compare homogeneous
clusters on the chart of a common degree-one prime $\tau$.
Suppose both contain $\tau$ with the same mutable or frozen status,
and all other coordinates have order zero along $(\tau)$. If the
coordinates $x/\tau^{\deg x}$ agree up to scalars after matching
mutable and frozen positions, then the two extended clusters agree
up to scalars.
\end{lemma}
\begin{proof}
For the graded assertion, equality on the chart gives
$x=c\tau^{\deg x-\deg y}y$ for matching coordinates.
Taking orders along $(\tau)$ gives $\deg x=\deg y$, hence $x=cy$.

Fix common representatives $x_j$ and a mutable position $k$. Set
$A=\C[x_j^{\pm1}:j\ne k]$, and invert these same coordinates in
$R$ to obtain $R_k$. Write $x_kx_k'=P_k$ in the first structure,
allowing for scalar coefficients in the exchange binomial.
The two neighboring Laurent charts give
\[ A[x_k,P_k/x_k]\ \subseteq\ R_k\ \subseteq\ A[x_k^{\pm1}]\cap A[(P_k/x_k)^{\pm1}]=A[x_k,P_k/x_k]. \]
Indeed, membership in the second Laurent ring requires the coefficient
of $x_k^{-m}$ in the first to be divisible by $P_k^m$ for each $m>0$.
Thus $R_k\simeq A[X,Y]/(XY-P_k)$, with $X$ corresponding to $x_k$.
Reducing modulo $X$ gives $(A/(P_k))[Y]$, so
\begin{equation}\label{eq:exchange-contraction}
 (x_k)R_k\cap A=(P_k).
\end{equation}
The left side depends only on the common coordinates. Hence the two
exchange polynomials differ by a Laurent unit, and their exponent
differences give the same row up to sign. A zero row gives a unit ideal
in both structures.
At a nonzero principal entry, skew-symmetrizability forces the row
signs at the two ends to agree.
\end{proof}

\subsection{Uniform charts for the shifted current operators}
\label{sec:uniform-currents}

Write $h_\theta=\theta^\vee$. For $a\ne0$ the shifted generators on the jet quotient are
\[ E_0(a)=f_\theta\otimes(u+a),\qquad F_0(a)=e_\theta\otimes(u+a)^{-1},\qquad H_0=-h_\theta. \]
Expand the inverse in $\C[u]/(u^M)$ and set $t_0=1$.
For $i>0$ use $E_i(a)=E_i$, $F_i(a)=F_i$. These operators satisfy
the Chevalley relations. The $E_i(a),F_i(a)$ are locally nilpotent
since they preserve finite-dimensional Cartan-degree spaces and
shift finite weight by nonzero roots.

\begin{theorem}\label{thm:untwisted-uniform-currents}
For every untwisted affine type and every $a\ne0$, the
mutation class of $\Sigma_a$ contains an adapted seed for each
$E_i(a)$ and each $F_i(a)$, including the affine generators.
The active frozen variables are $b_i(a)$ for $E_i(a)$ and
$b_{\pi^{-1}(i)}(a)$ for $F_i(a)$.

In each of these charts the operator is a nonzero scalar times
a monomial in the other coordinates multiplied by the derivative
in its active frozen variable. Its mutable exponents are
\begin{equation}\label{eq:shifted-current-exponents} m_k(E_i)=\frac{\delta_k}{t_i}B^{E_i}_{k,b_i}, \qquad m_k(F_i)=-\frac{\delta_k}{t_i}B^{F_i}_{k,b_{\pi^{-1}(i)}}.\end{equation}
When $M>1$, the newly mutable boundary position has
$\delta_\tau=L$. In this case the last mutation in our
construction of the $F_r$-chart exchanges $\tau$ for $\tau'$,
and the coefficient is $\tau'$ or $\eta\tau'$ up to scalar,
where $\eta=F_r\tau$.
\end{theorem}

We prove the theorem in two stages. Propositions~\ref{prop:translated-finite-roots}
and~\ref{prop:affine-lowering-prefix} construct the finite charts and the
chart for $F_0(a)$. We deduce the chart for $E_0(a)$ from reddening
on page~\pageref{proof:affine-raising}. The comparison in
Section~\ref{sec:seed-comparison} uses the spectral current charts
and the root operators on the Schubert cell.

\subsection{The boundary sections and finite root strings}

We first study the component section $c=\tau^Lf_q$, where
$q=\pi^{-1}(0)$.

\begin{lemma}\label{lem:component-section-invariant}
Source translation fixes $c$. If we set $\omega_0=0$,
the translated boundary sections have finite weights
$\wt b_i(a)=\omega_{\pi(i)}-\omega_i$.
Their weights for $H_0=-h_\theta,H_1,\ldots,H_n$
are $\Lambda_{\pi(i)}-\Lambda_i$, interpreted at
level zero.
\end{lemma}

\begin{proof}
Translation fixes $c$ in the evaluation cases. For $M>1$ we have
$q\ne j_*$ and $c=\widetilde b_q$. By
Corollary~\ref{cor:terminal-degrees-from-residue}, $\Psi_a(c)$ lies
in $R_L$ for every $a$. On the localization the orbit is polynomial
in $a$, so interpolation shows that its linear coefficient $Jc$ belongs to $R_L$.

Under the untwisted KR--Demazure identification, $R_L$
is the dual of the Demazure submodule in the level-one module
$V_{\mathrm{aff}}(\Lambda_q)$, with the constant
shift of current degree that gives the cyclic vector degree
zero. Write $p_\xi$ for an extremal coordinate section.
Since $p_{w\Lambda_q}=\tau^L$ and
$f_q=p_{\Lambda_q}/p_{w\Lambda_q}$, after normalization
we have $c=p_{\Lambda_q}$. Thus $c$ is the coordinate
functional on the affine highest-weight line. In the affine derivation
grading, every weight of $V_{\mathrm{aff}}(\Lambda_q)$ has
degree at most that of its highest vector.
Consequently $c$ lies in the lowest dual current
degree of $R_L$. The identity $[K,J]=-J$
would place a nonzero $Jc$ in the next lower degree.
Thus $Jc=0$, and exponentiation proves the first claim.

The finite weight of the cell minor $f_i$ is
$\omega_{\pi(i)}-\omega_i-Lk_i\omega_r$.
Translation commutes with the finite Cartan torus, and
$\tau$ has weight $\omega_r$. Its factor
$\tau^{Lk_i}$ gives the stated weight of $b_i(a)$.
The same formula holds for the missing index in an evaluation
case, where $b_{j_*}(a)=\tau$. Since $\pi$ preserves the comarks,
pairing the finite weight with $-\theta^\vee$ gives
$\delta_{0,\pi(i)}-\delta_{0,i}$. Together with the finite
simple-coroot pairings this gives the asserted affine weight.
\end{proof}

\begin{lemma}\label{lem:finite-boundary-strings}
For each finite node $j$ and each $i\in\widehat I$,
\[ \rho_{E_j}(b_i(a))=\delta_{ij},\qquad \rho_{F_j}(b_i(a))=\delta_{\pi(i),j}. \]
\end{lemma}

\begin{proof}
The origin root strings of Corollary~\ref{cor:kr-origin-currents}
give $\rho_{E_j}(b_i(a))=\delta_{ij}$ in the evaluation cases.
For $M>1$ the same identity follows because $E_j$ fixes $\tau$ and
commutes with source translation. By Lemma~\ref{lem:kr-rank-one-perfectness},
$\rho_{F_j}(b_i(a))$ is the sum of $\delta_{ij}$ and the $H_j$-weight
of $b_i(a)$. Lemma~\ref{lem:component-section-invariant} gives that
weight as $\delta_{\pi(i),j}-\delta_{ij}$, so the lowering length is
$\delta_{\pi(i),j}$.
\end{proof}
\begin{lemma}\label{lem:shifted-current-covariance}
Let $\Pi_a$ be the canonical Cox lift of the translated
trigonometric Poisson structure, and let $\mathsf E$
be the Cartan-degree derivation. For every shifted simple
root operator $D=E_i(a)$ or $F_i(a)$, there is a
grading derivation $A_D$ such that
\[ \cL_D \Pi_a=D\wedge A_D,\qquad [A_D,D]=\begin{cases}-D/t_i,&D=E_i(a),\\ D/t_i,&D=F_i(a). \end{cases} \]
If a frozen section $b$ satisfies $Db\ne0$ and
$D^2b=0$, the Hamiltonian recognition identity has
coefficient $t_i$ for $E_i(a)$ and $-t_i$
for $F_i(a)$.
\end{lemma}

\begin{proof}
We use the projective normalization of Proposition~\ref{prop:untwisted-poisson-pencil}.
Let $\Omega_\g$ be the Casimir tensor for the invariant
form with long roots of squared length two, and set
$t_\alpha=2/(\alpha,\alpha)$ for every finite root $\alpha$. Translating
the standard trigonometric kernel \cite[Corollary~6.6 and~(85)]{AbedinBurban}
to center $-a$ in the positive-Borel chart gives
\[ \mathcal R_a(u,v)=\frac{u+v+2a}{2(u-v)}\Omega_\g +\frac12\sum_{\alpha>0}t_\alpha^{-1} (f_\alpha\otimes e_\alpha-e_\alpha\otimes f_\alpha). \]
Let $V_X$ be the field of left multiplication by $\exp(sX)$ on
the polynomial-loop orbit, with the pinned relabeling of
\eqref{eq:opposition-convention}. The diagram involution preserves
$\mathcal R_a$, and the current field on functions is
$\overline D_X=-V_X$. Differentiating the Poisson action formula of
Section~\ref{supp:app:framed-bundle-pencil}, using
\eqref{supp:eq:cell-coboundary} for $p=u+a$, gives, for $X\in\g[u]$,
\[ \cL_{\overline D_X}\overline\Pi_a =(\overline D\otimes\overline D) [X(u)\otimes1+1\otimes X(v),\mathcal R_a(u,v)] . \]
Indeed, differentiating the group cocycle $C_p$ in
\eqref{supp:eq:cell-coboundary} gives the negative of this commutator.
Passing from $V_X$ to $\overline D_X$ gives the second minus sign.

For $X=e_i,f_i$ the Casimir commutes with the diagonal action.
In the finite skew sum the terms on each root string cancel in
pairs by invariance of the form, except at $\alpha_i$. The
commutator is $h_i\wedge X/(2t_i)$. For the affine node let
$z=u+a$, $w=v+a$ and
\[ A=\tfrac12\Omega_{\h}+ \sum_{\alpha>0}t_\alpha^{-1}e_\alpha\otimes f_\alpha, \qquad \mathcal R_a=\frac{wA+zA^{21}}{z-w}. \]
Write $e=e_\theta$, $f=f_\theta$, $h=h_\theta$.
Highest-root extremality and $t_\theta=1$ give
$[f\otimes1,A^{21}]=f\otimes h/2$ and
$[e\otimes1,A]=-e\otimes h/2$. Flipping the factors gives
the other two identities. Substituting them and using diagonal
invariance of $A+A^{21}=\Omega_\g$ gives
\[
 \begin{aligned}
 [zf\otimes1+1\otimes wf,\mathcal R_a]
     &=\tfrac12(zf\otimes h-h\otimes wf),\\
 [z^{-1}e\otimes1+1\otimes w^{-1}e,\mathcal R_a]
     &=\tfrac12(z^{-1}e\otimes h-h\otimes w^{-1}e).
 \end{aligned}
\]
These are $H_0\wedge X/2$ for $X=zf,z^{-1}e$ and $H_0=-h$.

To apply the second identity to the orbit, take $a\ne0$ and
replace $(u+a)^{-1}$ by its Taylor polynomial through degree
$2M-1$, where $M=\langle\theta,\lambda\rangle$. The ideal
$u^M\g[u]$ lies in the stabilizer at the coweight point and is
invariant under $G[u]$, so it acts trivially throughout the orbit.
The replacement gives the prescribed $M$-jet current. In the
Casimir part of the commutator its error contains the divided
difference $(b(u)-b(v))/(u-v)$ with $b\in u^{2M}\C[[u]]$,
by diagonal invariance. Every term has total degree at least
$2M-1$ and hence belongs to $(u^M,v^M)$. The finite part vanishes
modulo the same ideal. Thus the two currents give
the same projected commutator. For every simple color we obtain
$\cL_{\overline D}\overline\Pi_a
 =\overline D\wedge(-\overline H_i/(2t_i))$ on the orbit and,
by regularity, on $Y$.

The current root fields preserve the homogeneous volume
form, and the Cartan fields do so as their commutators.
Proposition~\ref{prop:canonical-root-covariance} therefore
lifts this identity with an Euler correction. If the volume
degree is $\kappa$, the corrected field is
$A_D=-H_i/(2t_i)-\lambda_D\mathsf E/\kappa$, where
$\lambda_D=-1/t_i$ for a raising operator and
$\lambda_D=1/t_i$ for a lowering operator.
Since $[\mathsf E,D]=0$, its commutator eigenvalue
is unchanged. A grading twist adds to $A_D$ a grading field commuting with
$D$.
Corollary~\ref{cor:graded-covariance} gives the asserted
Hamiltonian coefficient whenever $Db\ne0$ and $D^2b=0$.
\end{proof}
\subsection{The finite root charts}

For the next lemma and its corollary assume $M>1$, so that $\tau$
is mutable. Write $b_*=\widetilde b_{j_*}$ for the origin terminal lift.

\begin{lemma}\label{lem:boundary-chart-completion}
Suppose a sequence of origin mutations avoiding $\eta$
reaches a seed such that every coordinate other than $\tau$
is $F_r$-invariant and, on their fraction field,
$\cB=Q\partial_{b_*}$. Assume that $Q$ is a Laurent
monomial whose only possible negative exponent is at
$\eta$. In the translated cluster structure, perform
the same mutations and then mutate $\tau$.
The resulting seed is adapted to $F_r$, with active
frozen coordinate $b_{j_*}(a)$. Up to nonzero scalar
normalizations, its coefficient is either $\tau'$ or
$\eta\tau'$, where $\tau'$ is the new exchange
variable.
\end{lemma}

We prove this lemma at the end of Section~\ref{sec:translation-charts}
by restricting the exchange relation to the divisor \(\tau=0\).

\begin{corollary}\label{cor:framing-symmetrizer}
The new mutable position $\tau$ has symmetrizer
$\delta_\tau=t_r=L$. In the completed lowering chart,
the coefficient of $F_r$ involves only mutable variables.
\end{corollary}

\begin{proof}
The proof of Proposition~\ref{prop:translated-finite-roots} below
constructs the mutation path in Lemma~\ref{lem:boundary-chart-completion}
on the shortened cell, independently of $\delta_\tau$.
Since $v$ has full support, the first $r$ in $w=s_rv$ is nonterminal.
Thus $\eta$ is mutable in the full seed, as is $\tau'$.
These are the only possible factors of the coefficient.

At $\tau$ the exchange exponent of $b_{j_*}(a)$ is one.
After mutation the corresponding matrix entry still has absolute
value one, and $\tau'$ occurs to exponent one in $F_r b_{j_*}(a)$.
Hamiltonian recognition with coefficient $-t_r$ therefore gives
$\delta_{\tau'}=t_r$ and hence $\delta_\tau=t_r$.
\end{proof}

We can now justify the linear system in
Section~\ref{subsec:translated-seed-recipe}. Start with the primitive
row $(\mathbf u,0)$ constructed from the divisor in
Theorem~\ref{thm:untwisted-translated-cluster}. Homogeneity gives
$\mathbf u\Gamma=0$ and $\mathbf u\nu(a)=0$, so
$X=\prod_k x_k^{u_k}=\prod_k\Psi_a(g_k)^{u_k}$.
By compatibility and Corollary~\ref{cor:framing-symmetrizer},
$\{\log X,\log x_j\}_a=0$ and $\{\log X,\log\tau\}_a=-1/L$.
Transporting the cell bracket therefore gives
\[ (\mathbf u\mathsf P)_j=\{\log X,\log(x_j\tau^{-\nu_j(a)})\}_a=\nu_j(a)/L. \]
Uniqueness follows from the cell nondegeneracy proved in
Theorem~\ref{thm:untwisted-translated-cluster}.
\begin{proposition}\label{prop:translated-finite-roots}
The mutation class of $\Sigma_a$ contains adapted
charts for every finite $E_i,F_i$. When $M>1$,
the chart for $F_r$ is obtained by CGL
reversal on the shortened cell, mutations at the nonterminal
occurrences of $j_*$, and one final mutation at $\tau$.
\end{proposition}

\begin{proof}
If $M=1$, translation is trivial and Corollary~\ref{cor:kr-origin-currents}
gives all the required charts. We therefore assume $M>1$.

Source translation commutes with the positive Borel action
on the framed bundle, since a constant change of framing commutes
with pullback. The Levi generated by the simple roots other than
$r$ centralizes $u^\lambda$ and normalizes the unipotent radical
containing $n_+(u)$. It acts by constant conjugation, which
commutes with the based normalization. These operators fix $\tau$.
We translate their adapted origin charts and take homogeneous
lifts. Homogenizing each exchange gives the same mutation path
without mutating $\tau$. Primality of the reachable variables
ensures minimality of the lifts. All coordinates except the active
frozen one remain invariant. Lemma~\ref{lem:finite-boundary-strings}
and Hamiltonian recognition now give adapted charts for all
$E_i$ and for $F_i$ with $i\ne r$.

For $F_r$, freeze $\eta$ and divide the remaining
coordinates by the powers of $\eta$ prescribed by their Cartan degrees. Lemma~\ref{lem:boundary-prefix-normalization} identifies this seed
with the word seed of $U(v)$, where $v=s_rw$.
By Lemma~\ref{lem:boundary-reversal-normalization}, CGL reversal
gives the word minors of $U(v^{-1})$ with the exchange matrix
negated. The residue derivation there is the positive root operator
at $j_*$. Negating the matrix preserves the exchanges, so the
mutations at the nonterminal occurrences of $j_*$ give an adapted
chart by \cite[Proposition~4.5]{FeiSchubert} upon setting the
boundary sections to one. Lift these mutations
by $\eta$-homogeneity. Lemma~\ref{lem:boundary-chart-completion} supplies the final
mutation at $\tau$ and the asserted $F_r$-chart.
\end{proof}

\subsection{The highest-root current and source translation}

For $0\le j<M$, let $D_j$ be the current derivation
$e_\theta\otimes u^j$. The same notation denotes its
extension to $R[\tau^{-1}]$. Each $D_j$ annihilates $\tau$, by its finite highest-weight
property for $j=0$ and by the current grading for $j>0$.

\begin{lemma}\label{lem:central-current-translation}
On the Schubert cell, and on $R[\tau^{-1}]$, we have
\[ [J,D_0]=0,\qquad [J,D_j]=-(M-j)D_{j-1}\quad(1\le j<M). \]
For $a\ne0$ we have
\begin{equation}\label{eq:all-component-current-translation}
 F_0(a)=(-1)^{M-1}a^{-M}\Psi_aD_{M-1}\Psi_a^{-1}.
\end{equation}
\end{lemma}

\begin{proof}
The highest-root subgroup is central in the positive unipotent
representative. Write $C(u)=\sum_{j=0}^{M-1}x_j u^j$ for its
parameter, so $D_j$ differentiates in the direction $u^j$ up to a
common root-vector scalar. In the opposite-Borel representative,
source substitution is followed by the torus normalization
$(1-a/u)^\lambda$. Hence an increment $h$ of $C$ transforms by
\[ L_a h=\bigl[u^M(u-a)^{-M}h(u-a)\bigr]_{\ge0}, \]
where the brackets take the polynomial part at infinity. By
centrality the gauge corrections from the other roots are
independent of $C$. Conjugation by the pullback $\Psi_a$ therefore
transports a constant derivative by $L_{-a}$. In particular,
\[ L_{-a}(u^j)=\bigl[u^M(u+a)^{j-M}\bigr]_{\ge0} =\sum_{k=0}^j\binom{M-k-1}{j-k}(-a)^{j-k}u^k . \]
The coefficient of $a$ gives the commutators. For $j=M-1$
all binomial coefficients are one, and multiplying by
$(-1)^{M-1}a^{-M}$ gives the expansion of $(u+a)^{-1}$ modulo
$u^M$. Since all the derivations kill $\tau$, the calculation
also holds on the Cox localization.
\end{proof}

\begin{proposition}\label{prop:affine-lowering-prefix}
The initial translated seed is adapted to $F_0(a)$, with
active frozen section $c=b_{\pi^{-1}(0)}(a)$. The derivative $D_{M-1}c$ is
a nonzero scalar multiple of a monomial in $\tau$ and the
preceding prefix $q$-minor, when it exists.
The coefficient $F_0(a)c$ is a monomial in seed variables,
and its factors are mutable when $M>1$.
\end{proposition}

\begin{proof}
Write $w'=ws_q$. Since $q$ is the only right descent
of $w$, every reduced word for $w$ ends in $q$. Its final
inversion root is $\beta=w'\alpha_q=-w\alpha_q
=\theta+(M-1)\delta_{\mathrm{aff}}$. The corresponding root
subgroup is central in the positive-current representative of the
cell, since no positive finite root can be added to $\theta$.
Thus its left and right actions agree. On functions, $D_{M-1}$ is a
nonzero scalar multiple of differentiation along $n\exp(s e_\beta)$.
The scalar depends on the normalization of the root vector and on
our convention for the dual action.

The $q$-string through the highest vector of
$V_{\mathrm{aff}}(\Lambda_q)$ has length one.
Conjugating this string by a representative of $w'$
gives, for suitably normalized extremal vectors,
\[ \exp(s e_\beta)v_{w\Lambda_q}=v_{w\Lambda_q}+\gamma s\,v_{w'\Lambda_q},\qquad e_\beta v_{w'\Lambda_q}=0,\qquad \gamma\ne0. \]
The matrix-coefficient definition of the unipotent minor
therefore gives
$D_{M-1}f_q=\gamma D_{\Lambda_q,w'\Lambda_q}$,
after absorbing the action scalar into $\gamma$.
If $p$ is the preceding occurrence of $q$, all intervening
reflections fix $\Lambda_q$. Hence $w'\Lambda_q=w_{\leq p}\Lambda_q$
and $D_{M-1}f_q=\gamma y_p$ for the prefix minor
$y_p=D_{\Lambda_q,w_{\leq p}\Lambda_q}$. If $q$ occurs only once,
then $w'\Lambda_q=\Lambda_q$ and we take $y_p=1$. Since $c=\tau^Lf_q$ and $D_{M-1}\tau=0$, we have
$D_{M-1}c=\gamma\tau^Ly_p$.

Let $x$ and $x_a$ be the minimal lifts of $y_p$ and
$\Psi_a(y_p)$, of degrees $\nu$ and $\nu(a)$. For $y_p=1$ take
both lifts equal to one. Since $\Psi_ac=c$ by
Lemma~\ref{lem:component-section-invariant},
equation~\eqref{eq:all-component-current-translation} gives
\[ D_{M-1}c=\gamma\tau^{L-\nu}x,\qquad F_0(a)c=(-1)^{M-1}a^{-M}\gamma\tau^{L-\nu(a)}x_a . \]
Both coefficients are regular. The lifts have order zero along
$\tau=0$, so both exponents are nonnegative. A nonconstant
preceding prefix is mutable. The variable $\tau$ is mutable
exactly when $M>1$.

The same root string gives $D_{M-1}^2c=0$. Conjugating by
$\Psi_a$ yields $F_0(a)^2c=0$. Lemma~\ref{lem:shifted-current-covariance}
and the monomial case of Proposition~\ref{prop:hamiltonian-recognition}
now identify the initial translated chart.
\end{proof}

\subsection{Reddening and the affine raising chart}

\begin{theorem}\label{thm:translated-reddening}
For every finite simple Lie algebra, every fundamental node, and
every $a\ne0$, the mutable part of $\Sigma_a$ admits a reddening sequence.
\end{theorem}

We prove this theorem on page~\pageref{proof:all-node-reddening}.
For $M>1$, Theorem~\ref{supp:thm:next-common-spectral-seed}
reduces the problem to the spectral seed. At evaluation nodes the
translated seed is already a Schubert word seed.

We use the following form of \cite[Lemma~1.5]{FeiTheta} here
and in Part~\ref{part:charts}. Recall that reddening is mutation
invariant. To start after mutation at \(k\), prepend \(k,k\) to
the sequence and rotate its first letter \cite[Theorem~2.2.4]{COrbBHIT}.

\begin{lemma}\label{lem:opposite-sign}
If the skew-symmetrizable principal matrix of a seed admits a
reddening sequence, then so does its negative. Moreover, if a
frozen column \(w\) has one sign, we can mutate the seed and
relabel the mutable positions so that the column becomes \(-w\).
\end{lemma}
\begin{proof}
A reddening sequence ends at a negative permutation matrix
\(-P\) of principal coefficients, where \(P\) commutes with the
symmetrizer \cite[Lemmas~2.1.1 and~2.2.1]{COrbBHIT}. Reversing
the sequence and relabeling gives a reddening sequence for the
opposite matrix. Since negation commutes with mutation, we may
therefore assume \(w\ge0\).

Adjoin principal coefficients \(C=I\), with \(c\)-vectors as rows.
After each mutation the frozen column is \(Cw\). By sign coherence
\cite[Corollary~5.5]{GHKK}, the \(c\)-vector \(C_k\) at the
next mutation satisfies
\([{\pm C_k w}]_+=[{\pm C_k}]_+w\), so the two mutation rules
agree. After relabeling, \(C=-I\) and the column is \(-w\).
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:untwisted-uniform-currents}]
\phantomsection\label{proof:affine-raising}
It remains to construct the chart for $E_0(a)$. Write
$q=\pi^{-1}(0)$. The $F_0(a)$-chart gives
$\rho_{F_0(a)}(b_0)=\delta_{q,0}$. Lemma~\ref{lem:component-section-invariant}
gives $\mathrm{wt}(b_0)(H_0)=\delta_{q,0}-1$. Their difference
is $\rho_{E_0(a)}(b_0)=1$ by Lemma~\ref{lem:kr-rank-one-perfectness}.
The active variable in the $F_{\pi(0)}$-chart is $b_0$, and its column
is nonpositive.
Theorem~\ref{thm:translated-reddening} and
Lemma~\ref{lem:opposite-sign} give a chart in which this column
is nonnegative. Since $t_0=1$,
Lemma~\ref{lem:shifted-current-covariance} supplies
\eqref{eq:hamiltonian-recognition} with $\eta_D=1$ for $D=E_0(a)$.
Proposition~\ref{prop:hamiltonian-recognition} now gives the adapted
chart and its mutable exponents.
\end{proof}

\subsection{The shifted affine action}

Fix an untwisted translated seed $\Sigma_a$ with $a\ne0$.
Theorems~\ref{thm:untwisted-translated-cluster}
and~\ref{thm:translated-reddening} give full rank and reddening,
so Proposition~\ref{prop:kr-theta-polytope} supplies the regular
theta basis. We normalize the frozen variables $b_i$ so that both
terms of each exchange binomial have coefficient one, using
Theorem~\ref{thm:poisson-unfreezing} when $\tau$ becomes mutable.
The geometric section $b_i(a)$ spans the same line and has the same current string
lengths. We use opposite $g$-vectors and write
$\mathscr C_r$, $\mathscr P_r$, and
$\mathcal B_{r,s}=s\mathscr P_r\cap\Z^V$
for the corresponding cone, degree-one polytope, and
degree-$s$ $g$-vectors. Set $\mathcal B_{r,0}=\{0\}$.

For $M=1$ the origin inequalities apply. For $M>1$ the suffix
sums still compute the order at each $b_i$ with $i>0$.
Indeed, for the occurrences $a_1<\cdots<a_m$ of $i$, the raising
chart of Proposition~\ref{prop:translated-finite-roots} uses the
mutations $a_1,\ldots,a_{m-1}$ without mutating $\tau$. Adjoining
the new row leaves the path on the $i$-positions unchanged. At each
mutation only the next position on the remaining path is adjacent
to the one being mutated. Thus the successive coordinates satisfy
\[ u_1=g_{a_1},\qquad u_{\ell+1}=g_{a_{\ell+1}}+\min(0,u_\ell). \]
The final $b_i$-column is nonnegative even in the $\tau$-row by
\eqref{eq:shifted-current-exponents}. Thus $u_m$, the least suffix
sum, is the least exponent of $b_i$. For the remaining order,
transport the opposite $g$-vector to the $E_0(a)$-chart constructed
above and take its $b_0$-coordinate. Nonnegativity of these $n+1$
orders cuts out $\mathscr C_r$ by \cite[Lemma~1.1 and Proposition~5.3]{FeiSchubert}.

For each $i\in\widehat I$, choose the chart for
$F_i$ in Theorem~\ref{thm:untwisted-uniform-currents}.
Write $j_i=\pi^{-1}(i)$, and let $T_i$ be
tropical mutation to that chart in the opposite pattern.
Write its adapted expression as
$F_i=c_i x^{u_i}\partial_{b_{j_i}}$, and set
$v_i=u_i-e_{b_{j_i}}$.
We regard $\wt(g)$ as a level-zero classical affine weight by
setting $\wt_0(g)=-\wt(g)(h_\theta)$ and
$\wt_i(g)=\wt(g)(h_i)$ for finite $i$.

We call an affine crystal \emph{regular} if its restriction
to every finite-type set of colors is a disjoint union of
finite-dimensional highest-weight crystals.

\begin{theorem}\label{thm:translated-theta-crystals}
For every untwisted type, finite node $r$, and $a\ne0$,
the regular theta basis of $R_r=\Up(\Sigma_a)$ is perfect for all shifted
affine Chevalley generators $E_i(a),F_i(a)$.
For every $s\geq0$, the set $\mathcal B_{r,s}$
is a finite regular affine crystal with the character
of $(R_r)_s$. Its string functions are
\[ \varphi_i(g)=(T_i g)_{b_{j_i}},\qquad \varepsilon_i(g)=\varphi_i(g)-\wt_i(g). \]
Its operators are
\begin{equation}\label{eq:translated-theta-operators} \widetilde f_i g=T_i^{-1}(T_i g+v_i)\quad(\varphi_i(g)>0),\qquad \widetilde e_i g=T_i^{-1}(T_i g-v_i)\quad(\varepsilon_i(g)>0).\end{equation}
Otherwise they have value $\mathbf0_{\mathrm{cr}}$.
These formulas are independent of the chosen adapted charts.
Every finite-type restriction has the character of the corresponding
restriction of $(R_r)_s$. In particular its $\g$-character is that of $K_{r,s}$
under the opposition convention \eqref{eq:opposition-convention}.
\end{theorem}

\begin{proof}
Proposition~\ref{prop:kr-theta-polytope} gives a single homogeneous
theta basis for all the adapted charts. For each $F_i$, the column
sign and the support of its multiplier meet the hypotheses of theta
perfectness in the opposite pattern. The leading map adds $v_i$ in
that chart. Lemma~\ref{lem:kr-rank-one-perfectness} identifies its
partial inverse with the leading map of $E_i$ and gives
$\varepsilon_i=\varphi_i-\wt_i$. Transporting the two maps to the
reference chart gives \eqref{eq:translated-theta-operators}.
Perfectness makes the leading basis vector unique, so the arrows
are independent of the adapted chart.

For any finite-type set of colors $J$, the Chevalley operators
preserve $(R_r)_s$ and its theta basis is perfect for each color
in $J$. Perfect-basis comparison \cite[Main Theorem~5.55]{BK}
identifies the restricted crystal with the union of the crystals
of the simple Levi summands. This proves regularity and the
character formula, using \eqref{eq:opposition-convention} for
the finite colors.
\end{proof}

\begin{corollary}\label{cor:kr-theta-joint-kernels}
For either theta basis of Theorems~\ref{thm:origin-theta-crystals}
and~\ref{thm:translated-theta-crystals}, choose current operators
$X_1,\ldots,X_m$ for which the basis is perfect. Let $\mathcal B_s$
index its degree-$s$ part. For nonnegative integers $n_1,\ldots,n_m$,
\[ (R_r)_s\cap\bigcap_{j=1}^m\ker X_j^{n_j+1}=\bigoplus_{\substack{g\in\mathcal B_s\\ \rho_{X_j}(\vartheta_g)\leq n_j\ (1\leq j\leq m)}}\C\vartheta_g. \]
\end{corollary}

\begin{proof}
At any fixed nilpotence degree the maximal derivative takes
distinct basis vectors to nonzero multiples of distinct basis
vectors. Hence terms of maximal degree cannot cancel.
Each kernel is therefore spanned by the indicated basis vectors,
and their intersection has the asserted basis.
\end{proof}

\subsection{The transposed lattice and its boundary steps}

For the families of Section~\ref{subsec:transposed-seed-recipe}
we work in the ambient crystal of Theorem~\ref{thm:translated-theta-crystals}.
A boundary derivation $c_i x^{u_i}\partial_b$ gives the step
$v_i=u_i-e_b$. We use ordinary $g$-vectors for raising at $b=b_i$
and opposite ones for lowering at $b=b_{\pi^{-1}(i)}$.
Both variables have scale $t_i$ because a length-zero diagram
automorphism preserves root lengths.

\begin{proposition}\label{prop:transposed-seed-structure}
The transposed exchange rows are integral and have full row rank.
The skew form $\Lambda^\vee=S^{\mathsf T}\Lambda S$ is integral
and compatible. If the $k$th diagonal entry of the ambient
compatibility matrix is $d_k$, the transposed entry is $d_k\delta_k^2$.
The transposed pattern admits a reddening sequence. For each frozen
variable we can reach a seed in which its column is nonnegative
and one in which it is nonpositive. We call these seeds
\emph{optimizing} for the respective signs.
Diagonal scaling intertwines tropical mutation in both $g$-vector
conventions and identifies the regular lattice points as follows.
\[ S(\mathscr C_r^\vee\cap\Z^V)=\mathscr C_r\cap S\Z^V, \qquad S\mathcal B^\vee_{r,s}=\mathcal B_{r,t_rs}\cap S\Z^V. \]
In the corresponding charts $v_i^\vee=t_i S^{-1}v_i$ is an
integral shift. The boundary maps of
Section~\ref{subsec:transposed-seed-recipe} preserve regularity and width.
With $S\mathbf0_{\rm cr}=\mathbf0_{\rm cr}$, they satisfy
\[
 \begin{aligned}
 S\widetilde e_i^\vee g&=\widetilde e_i^{\,t_i}(Sg),
 &\qquad \varepsilon_i(Sg)&=t_i\varepsilon_i^\vee(g),\\
 S\widetilde f_i^\vee g&=\widetilde f_i^{\,t_i}(Sg),
 &\qquad \varphi_i(Sg)&=t_i\varphi_i^\vee(g).
 \end{aligned}
\]
\end{proposition}

\begin{proof}
Let $B_U$ be the mutable rows and $S_U$ the mutable part of the
diagonal matrix $S$. The identity $B_U^\vee=S_U B_U S^{-1}$ persists
under mutation over $\mathbb Q$. In each product through the mutated
position its two scale factors cancel, and positive scaling commutes
with taking positive parts. The transposed principal matrix is integral
because it is the negative transpose of the ambient principal matrix.
To check the frozen column at $b_i$, start in its ambient raising
chart. There $\delta_k B_{k b_i}/t_i=m_k(E_i)\in\Z$ by
\eqref{eq:shifted-current-exponents}. The reverse mutation sequence
uses only this column and the integral principal matrix. Thus all
frozen columns are integral in the initial seed and remain so under
mutation.

Diagonal scaling preserves rank, and compatibility follows from
$-B_U^\vee\Lambda^\vee=S_U(-B_U\Lambda)S$. For a mutable
index $k$, the $k$th diagonal entry is therefore
$d_k\delta_k^2$, where $d_k=m/\delta_k$ for the chosen form.
For principal coefficients, give each extra frozen coordinate the
scale of its mutable copy. Conjugation then fixes the initial
coefficient matrix $I$ and preserves entry signs along every
mutation sequence. Hence the ambient reddening sequence of
Theorem~\ref{thm:translated-reddening} also reddens the transposed
matrix. The raising and lowering charts of
Theorem~\ref{thm:untwisted-uniform-currents} provide the two signs
for each frozen column.

Tropical mutation commutes with $S$ in either convention, since
$\delta_v B^\vee_{kv}=\delta_k B_{kv}$ and
$[\delta_k g_k]_+=\delta_k[g_k]_+$. To compare the two conventions
for the same theta function, recall that its opposite $g$-vector in a
seed $t$ is its \emph{codegree}, the pointed exponent for $-B_t$.
Choose corresponding predecessors $p=t[-1]$ in the two patterns,
using the same reddening sequence and relabeling as above. In $p$
the mutable degrees of the variables of $t$ are the negative
standard vectors up to permutation. Let $\psi$ send $e_v$ to the
degree in $p$ of the $v$th variable of $t$. For a theta function $z$,
$\deg_p z=\psi(\operatorname{codeg}_t z)$
\cite[Lemma~1.2 and Proposition~4.4]{FeiLiu}.
Write $S_t,S_p$ for the diagonal maps in the two seeds.
Tropical equivariance and positive homogeneity give
$S_p\psi^\vee e_v=\delta_v\psi e_v$ for each $v$.
Hence $S_p\psi^\vee=\psi S_t$, so the same scaling relates the
opposite $g$-vectors.

Full row rank, reddening and the optimizing charts characterize
regularity by nonnegative order along all frozen divisors
\cite[Corollary~3.4]{FeiLiu}. In a \emph{source} chart for $b_i$
(its mutable column entries are nonpositive), this order is the
$b_i$-coordinate of the ordinary $g$-vector. In a \emph{sink} chart
(the entries are nonnegative), it is the corresponding coordinate
of the opposite $g$-vector. Both scale by $\delta_{b_i}=t_i$.
Thus a transposed lattice point is regular exactly when its
ambient image is regular. Restricting to $D(Sg)=t_rs$ gives
the second equality and finiteness of the slice.

By \eqref{eq:shifted-current-exponents} the mutable coordinates of
$t_i S^{-1}u_i$ are the absolute values of the ambient column entries.
The paired sections have equal degree since $\pi$ preserves comarks.
By Lemma~\ref{lem:no-frozen-factors} applied to $E_i,F_i$ in either
order, any multiplier involving a frozen variable is proportional
to the paired section, also of scale $t_i$. Hence $t_i S^{-1}v_i$
is integral and has active coordinate $-1$.

For a regular point $g$ of the transposed lattice, theta perfectness
gives the ambient string length $t_i g_b$ at $Sg$ in the adapted
chart. If $g_b>0$, the next $t_i$ steps reach the regular point
$Sg+t_i v_i=S(g+v_i^\vee)$ of the same degree. For $g_b=0$ no
step is possible. Tropical equivariance carries both formulas to
the reference chart. The maps are partial inverses because the
ambient powers are.
\end{proof}

\section{Identification with the quantum KR crystals}\label{sec:theta-simplicity-limit}

For $A_n^{(1)}$ with $n\ge2$, the rectangular finite character
determines the regular affine crystal \cite[Theorem~2.5 and Lemma~2.6]{ST}.
In untwisted type we deduce connectedness from the classical
socle and prove quantum irreducibility. The top two weights on
the $r$-string determine the Drinfeld polynomial up to loop rotation.
In twisted type we transfer simplicity by Proposition~\ref{prop:transposed-seed-structure}
or, for $A_{2n}^{(2)}$, use the multiplicity-free restriction of
Section~\ref{subsec:even-folding-recipe}.

\subsection{Simplicity of the translated crystals}\label{sec:translated-simplicity}

Let $W_0$ be the finite Weyl group and $Q_+=\sum_{i=1}^n\Z_{\ge0}\alpha_i$.
A finite regular crystal of level zero is \emph{simple} if its weights
lie in the convex hull of a single orbit $W_0\lambda$, each weight
in this orbit has multiplicity one, and every extremal element has
weight in the orbit \cite[Definition~1.7]{AK}.

\phantomsection\label{obs:jet-socle}
Every nonzero loop submodule of $(R_r)_s$ contains the line of
weight $s\omega_r$. Indeed, the positive currents raise the bounded
grading of $K_{r,s}$ and the constant currents preserve it. Thus
the positive currents generate a nilpotent ideal in the image of
the enveloping algebra. Every simple quotient factors through the
coinvariants, which are $V(s\omega_r)$ by the highest-weight relations
and the evaluation quotient. Dualizing with the opposition convention
\eqref{eq:opposition-convention} gives a simple socle of highest
weight $s\omega_r$. Every nonzero submodule contains it, and
$t=a+u$ with $a\ne0$ maps the loop algebra onto the finite jet
algebra.

We use the Tits representatives
$\dot s_i=\exp(E_i)\exp(-F_i)\exp(E_i)$. A weight vector is
\emph{extremal in the $i$-string} if it is killed by $E_i$ for
nonnegative $h_i$-weight and by $F_i$ for nonpositive $h_i$-weight.

\begin{lemma}\label{lem:theta-simple-socle}
Let $V$ be a finite-dimensional untwisted loop-algebra module of
level zero with weights in $\lambda_0-Q_+$ for a dominant weight
$\lambda_0$. Suppose the weight space $V_{\lambda_0}$ is a line
contained in every nonzero submodule.
\begin{enumerate}
\item If a nonzero weight vector and all its Tits translates are
extremal in every simple affine string, its weight lies in
$W_0\lambda_0$.
\item If $V$ has a weight basis perfect for every affine Chevalley
generator and the associated crystal is regular, this crystal is simple.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first assertion, choose a Tits translate $v$ of dominant
finite weight $\lambda$. For each finite positive root $\alpha$ and
$m\in\Z$, write $\alpha+m\delta_{\rm aff}=w\alpha_i$ with $w$
in the affine Weyl group. Its coroot pairs nonnegatively with
$\lambda$ since the level is zero. Thus $E_i$ kills the inverse
Tits translate of $v$, and $(e_\alpha\otimes t^m)v=0$.
The loop triangular decomposition now bounds the weights of the
cyclic submodule by $\lambda-Q_+$, since all Cartan modes have
finite weight zero. This submodule contains $V_{\lambda_0}$.
Thus $\lambda_0\le\lambda\le\lambda_0$.

For the second assertion, suppose $b$ is the highest element of an $i$-string of
length $m$, and let $v_b$ be its basis vector.
Perfectness identifies $F_i^mv_b$, up to a nonzero scalar,
with the basis vector at the bottom of the string. The lower terms
have shorter strings and vanish after the remaining applications of
$F_i$. Since $E_iv_b=0$, $\dot s_i$ sends $v_b$ to a
nonzero multiple of this same vector. At the bottom of a string we
interchange $E_i$ and $F_i$. An extremal element lies at one end
of each simple string through every Weyl translate. The Tits
representatives therefore lift the Weyl action on its orbit up to
scalars.

By the first assertion the weight of each extremal element belongs
to $W_0\lambda_0$.
Finite Weyl invariance gives multiplicity one on this orbit and
places all weights in its convex hull by the highest-weight bound.
This proves simplicity.
\end{proof}

\begin{proposition}\label{thm:theta-kr-simple}
For every untwisted type and finite node $r$, the crystal $\mathcal B_{r,s}$
is simple for every $s>0$. Every finite tensor product of
such crystals within one affine type is connected. The same assertions hold for their duals.
\end{proposition}

\begin{proof}
All weights of $(R_r)_s$ lie in $s\omega_r-Q_+$ and the top
weight has multiplicity one. The socle argument above shows that
every nonzero loop submodule contains the top line. We can therefore
apply Lemma~\ref{lem:theta-simple-socle}(2) to the perfect basis of
Theorem~\ref{thm:translated-theta-crystals}. Simple crystals are
connected and closed under tensor products
\cite[Lemmas~1.9--1.10]{AK}. Dualization preserves simplicity.
\end{proof}

\subsection{Quantum realization of the translated crystals}
\label{sec:quantum-realization}

Let $v$ be an indeterminate. We work over $\mathbb Q(v)$ or,
when necessary, a finite extension splitting the Drinfeld polynomials.
For crystal lattices we use the local ring $A_\infty$ at $v^{-1}=0$,
or a discrete valuation ring above it in the extension. We denote
its maximal ideal by $\mathfrak m_\infty$.

In untwisted type complete the translated matrix
to a square matrix $B$ as in Section~\ref{subsec:transposed-seed-recipe}.
The new rows are integral. Their entries at mutable positions
are negatives of the frozen column entries of $B^\vee$, integral
by Proposition~\ref{prop:transposed-seed-structure} in nonsimply
laced types and by skew-symmetry in $A,D,E$. Entries between frozen
vertices are initially zero.

Write $x^{m_i}$ and $M_j^\star$ for the canonical boundary monomials
at a sink $b_i$ and a source $b_j$, respectively. Their exponents
are the absolute values of the corresponding frozen rows on the
mutable positions in the respective charts. The two vertices form
an \emph{exact boundary pair} if in the sink chart the full
$g$-vector of $M_j^\star$ is $e_{b_i}+e_{b_j}-m_i$
\cite[(6.3)]{FeiTheta}.

\begin{proposition}\label{lem:affine-frozen-multiplier}
For a translated seed in untwisted type, let $j=\pi^{-1}(i)$.
Except at the end nodes of type $A$, the current multipliers are
the canonical mutable monomials up to scalar. The sink at $b_i$
and the source at $b_j$ then form an exact pair with commutator
grading $H_i$, and the boundary Cartan matrix is the affine
Cartan matrix.

For type $A_n^{(1)}$ set $N=n+1$ and write $I=\Z/N\Z$, with $0$ the affine node.
Then $\pi(i)=i+r$. For $r=1,N-1$ the seed consists of the $N$
frozen variables $b_i$ of width one. Up to reciprocal scalars the
currents are
\[ E_i=b_{i-r}\partial_{b_i},\qquad F_i=b_i\partial_{b_{i-r}}. \]
No seed with $N$ polynomial boundary vertices, a nonnegative
integral width grading and a single regular point of width zero
realizes these crystals in all widths by exact boundary pairs
whose raising shifts preserve width.
\end{proposition}

\begin{proof}
Since $\pi$ preserves comarks, $b_i$ and $b_j$ have the same
degree. Lemma~\ref{lem:component-section-invariant} gives their
weights. Outside type $A$, Lemma~\ref{lem:no-frozen-factors}
excludes frozen factors in both charts.

In type $A_{N-1}$ each $b_i$ has width one. Its weight
$\omega_{\pi(i)}-\omega_i$, with $\omega_0=0$, is congruent to
$\omega_r$ modulo the root lattice, so $\pi(i)=i+r$.
By the first assertion of Lemma~\ref{lem:no-frozen-factors},
applied also to the opposite triple, a frozen factor in either
multiplier would force
\[ \alpha_i=2\Lambda_i-\Lambda_{i+r}-\Lambda_{i-r} \pmod{\Z\delta_{\rm aff}}. \]
Comparison on the simple coroots gives $r\equiv\pm1\pmod N$.
The two neighbors are counted with multiplicity for $N=2$.

Suppose first that we are outside these two end nodes.
With the frozen exponents zero, \eqref{eq:shifted-current-exponents}
gives the exponents of the canonical boundary monomial, using the right
symmetrizer proportional to $\delta_v^{-1}$, with
$\delta_{b_j}=t_j$.

Let $R_i$ and $R_j^\star$ be the canonical sink and source
derivations in the normalized coordinates of the translated seed.
We have $E_i=\lambda_iR_i$ and $F_i=\mu_iR_j^\star$ for nonzero
scalars. Since $E_i,F_i,H_i$ form a Chevalley triple,
\cite[Theorem~6.5]{FeiTheta} gives exactness and $\lambda_i\mu_i=1$.
Thus $[R_i,R_j^\star]=H_i$. By \cite[Theorem~6.8]{FeiTheta} the
$(i,k)$ entry of the boundary Cartan matrix is the weight of $R_k$
under this commutator, namely $\alpha_k(H_i)$.

At either end, $K_{r,s}$ is the $s$th symmetric power of the vector
representation or its dual \cite[(2.10) and Proposition~2.8]{NaoiFusion}.
Thus there are $\binom{S+N}{N}$ regular points of width at most $S$.
In any seed as in the statement let $m$
be the total number of vertices. Every chart variable has positive
width, and we write $d$ for the largest of these widths. Distinct
nonnegative monomials in this chart give distinct regular points, so
\[ \binom{\lfloor S/d\rfloor+m}{m}\le \binom{S+N}{N}. \]
Growth in $S$ gives $m\le N$. The prescribed boundary exhausts the
chart, and the $N$ points of width one force every variable to have
width one. A canonical sink multiplier could then only be $1$,
so the raising shift would lower width by one. This proves the
obstruction. The same count shows that the translated seed is
polynomial.

The current $E_i$ takes the line of $b_i$ to that of $b_{i-r}$,
since their weights differ by $\alpha_i$ and $H_i b_i=-b_i$.
The current $F_i$ reverses the move. The commutator on $b_i$
makes the coefficients reciprocal. The edges joining $i$ to $i-r$
for the finite colors form a path on the $N$ variables. Rescaling
successively along this path makes every finite coefficient one.
A loop rotation then makes the coefficient at color zero one as well.
\end{proof}

One lowering step of color $r$ in the transposed crystal takes
$t_r$ steps in the ambient crystal. We therefore compute the
multiplicities along the entire ambient $r$-string.

\begin{lemma}\label{lem:pure-root-line}
For the untwisted current module $K_{r,m}$, the weight
$m\omega_r-k\alpha_r$ has multiplicity one for $0\leq k\leq m$.
\end{lemma}
\begin{proof}
At the cyclic vector $v_m$, the relation
$(f_r\otimes u)v_m=0$ and the positive Cartan relations imply
$(f_r\otimes u^j)v_m=0$ for every $j>0$, by commuting with
$h_r\otimes u^{j-1}$ for $j>1$. The triangular decomposition
and the linear independence of the finite simple roots imply
that only the modes of $f_r$ can contribute at the indicated
weights. These modes commute. Thus $f_r^k v_m$ spans each space,
and is nonzero by the finite $\mathfrak{sl}_2$-string through $v_m$.
\end{proof}

\begin{lemma}\label{lem:string-recognition}
Let $V$ be a finite-dimensional simple type-one quantum loop module
at generic parameter. Suppose its highest finite weight is
$\lambda=s\omega_r$, $s>0$, and
$\dim V_{\lambda-\alpha_r}=1$. In untwisted type, and in twisted
type with simply laced covering diagram and mutually nonadjacent
vertices in each orbit, $V$ is a KR module of length $s$ up to
rotation of the loop parameter. We use the fixed-point finite
root datum for the twisted statement.
\end{lemma}
\begin{proof}
Index the Drinfeld polynomials by the finite nodes, using one
representative per orbit in twisted type. Their degrees are
the fundamental-weight coordinates of $\lambda$
\cite[Section~12.2]{ChariPressley}, \cite[Theorem~3.1]{CPTwisted}.
Only the polynomial at $r$ is nonconstant, of degree $s$. At a
fixed node of a folding of order $d$ we read this degree in $u^d$.

Restrict to the rank-one quantum loop algebra at $r$ and take the
cyclic submodule generated by the highest $\ell$-weight vector.
The orbit hypothesis gives type $A_1^{(1)}$, with the modified
parameter at a fixed node \cite[Section~5]{CPTwisted}.
The simple quotient generated by the image of this vector has
the same polynomial at $r$. It is a tensor product of evaluation
modules, one for each string in the general-position decomposition
of the polynomial \cite{CPRankOne}. Its first lower weight space
has dimension equal to the number of strings, since we can lower
one tensor factor at a time. Each lowering mode at $r$ changes
the finite weight by $-\alpha_r$. Hence this nonzero space is a
subquotient of $V_{\lambda-\alpha_r}$ and has dimension one.
The polynomial is a single string of length $s$, as required.
\end{proof}

\paragraph*{From exact pairs to the quantum action}
We first describe the construction for translated and transposed seeds
with exact pairs. The exchange matrix has full row rank, with a compatible
integral skew form and a right symmetrizer $\diag(d_j)$ on all
vertices. The mutable pattern admits a reddening sequence. We keep
all frozen variables polynomial, and the exact pairs
$(b_i,b_{\pi^{-1}(i)})$ cover them.

We compare the classical and quantum bases through their tropical
points. For each such point $g$ let $G_g$ be the unique integral
bar-invariant lift of its residue in the common lattice of the
localized quantum upper cluster algebra \cite[Theorem~1.1]{FeiLiu}.
Write $\nu_b$ for the order at a frozen
variable $b$. Since every $b$ admits an optimizing chart,
\cite[Corollary~3.4]{FeiLiu} gives
$\nu_b(G_g)=\nu_b(\vartheta_g)$ for all $g$ and $b$.
The elements $G_g$ with all these orders nonnegative form the
\emph{global cluster basis} of the polynomial quantum upper cluster
algebra over $\Z[v^{\pm1}]$. The indices also agree in the
opposite convention. As in the proof of
Proposition~\ref{prop:transposed-seed-structure}, the pointed
degree in a predecessor seed determines the codegree by the same
map for both bases \cite[Lemma~1.2 and Proposition~4.4]{FeiLiu}.

By \cite[Theorem~9.1]{FeiLiu} the quantum sink and paired source
operators give an integrable action of the derived quantum group
for the boundary Cartan matrix. Write $H_i$ for the grading given
by the classical commutator of the pair. The toral generator at
$i$ acts on weight $\nu$ by $q_i^{\nu(H_i)}$, with
$q_i=v^{d_{b_i}}$, and the divided powers preserve the integral
form. The spanning assertion above is the remaining hypothesis of
\cite[Corollary~9.2]{FeiLiu}. Thus the global cluster basis is the
upper global basis for this integral form, bar involution and
lattice. The residues form an upper crystal basis with the same
arrows as the sink and paired source operators on the theta basis.

In an optimizing chart each quantum operator shifts monomial
exponents by the same vector as its classical derivation
\cite[Proposition~4.2]{FeiLiu}. If a grading is homogeneous for
the exchanges and these shifts have degree zero, the action preserves
each graded summand. The upper global basis and the crystal basis
restrict to each summand as well, since the exponents of a lift
differ by sums of exchange rows.

\begin{theorem}\label{thm:untwisted-quantum}
For every untwisted affine type, finite node $r$ and width $s\ge1$,
$\mathcal B_{r,s}$ is the crystal of a quantum Kirillov--Reshetikhin
module $W^{r,s}(z)$. The degree-$s$ summand of the translated quantum
upper cluster algebra realizes this irreducible module up to loop
rotation. Its global cluster basis is the upper global basis for the
integral form, bar involution and crystal lattice of the seed.
Its residues carry the arrows of $\mathcal B_{r,s}$.
\end{theorem}
\begin{proof}
We first treat the polynomial seeds of
Proposition~\ref{lem:affine-frozen-multiplier}. Write $X^a$ for
a based monomial, $a\in\Z_{\ge0}^I$, and let $e_i$ be the unit vector
at $i$. For $j=i-r$, set $\tau_i=e_j-e_i$. With quantum parameter
$q=v$ and quantum integer $[d]_q=(q^d-q^{-d})/(q-q^{-1})$, define
\[ E_iX^a=[a_i]_qX^{a+\tau_i},\qquad F_iX^a=[a_j]_qX^{a-\tau_i},\qquad K_iX^a=q^{a_j-a_i}X^a, \]
where we omit terms with zero coefficient. We use the normalization
of Proposition~\ref{lem:affine-frozen-multiplier}. For distinct colors
a raise and a lowering commute. If they share a letter, they either
both remove it or both add it. For the same color use
$[a_j]_q[a_i+1]_q-[a_i]_q[a_j+1]_q=[a_j-a_i]_q$.
Disjoint moves commute. For adjacent colors and $N>2$, removing
the common factors from the three terms of the Serre relation
leaves $[d+1]_q-[2]_q[d]_q+[d-1]_q=0$ for consecutive counts.
For $N=2$ the two raising operators are the opposite generators
$E,F$ of one quantum $\mathfrak{sl}_2$. Write
$C=[E,F]=(K-K^{-1})/(q-q^{-1})$. The cubic Serre relation follows from
\[ E^3F-[3]_q E^2FE+[3]_q EFE^2-FE^3=E^2C-(q^2+q^{-2})ECE+CE^2=0, \]
where the last equality uses $KE=q^2EK$. Reversing the moves gives
the relations for the lowering operators. The divided powers
$E_i^{(k)}$ and $F_i^{(k)}$ have coefficients
$\left[\begin{smallmatrix}a_i\\ k\end{smallmatrix}\right]_q$
and $\left[\begin{smallmatrix}a_j\\ k\end{smallmatrix}\right]_q$,
respectively, so they preserve the Laurent form.

On a string of length $l=a_i+a_j$ the monomial at distance $k$
from the top is $F_i^{(k)}$ of the top divided by the quantum
binomial $\left[\begin{smallmatrix}l\\ k\end{smallmatrix}\right]_q
=[l]_q!/([k]_q![l-k]_q!)$.
This is the upper crystal normalization. Hence
$\varepsilon_i(a)=a_i$, $\varphi_i(a)=a_j$, and a raise moves
one unit from $i$ to $j$. These are exactly the translated crystal
arrows. The based monomials form the global cluster basis since
there are no mutations. They are bar invariant. Their spans over $\mathbb Q[v^{\pm1}]$,
$A_\infty$ and $\overline{A_\infty}$ give a balanced triple, so
they form the upper global basis.

For all remaining nodes we apply the exact-pair construction above.
Theorem~\ref{thm:untwisted-translated-cluster} gives full row rank
and the rational form $\mathsf P$. Choose $m$ as in
Section~\ref{subsec:transposed-seed-recipe}. Then $\Lambda=m\mathsf P$
is integral and compatible, with right symmetrizer
$d_j=m/\delta_j$. The integers $d_{b_i}=m/t_i$ are a common
positive integral multiple $c$ of the primitive affine symmetrizers,
so we take $q=v^c$ as quantum group parameter.
Theorem~\ref{thm:translated-reddening} gives reddening.
Proposition~\ref{lem:affine-frozen-multiplier} supplies the exact pairs,
their Cartan matrix, and the shifts of Cartan degree zero.
The crystal arrows are therefore those of
\eqref{eq:translated-theta-operators}.

In either case the central coroot acts at level zero since $H_0=-h_\theta$.
Thus the degree-$s$ summand $V_s$ is a finite-dimensional quantum
loop module. Its crystal lattice $\mathcal L_s$ is the
$A_\infty$-span of the lifts indexed by $\mathcal B_{r,s}$.

We prove irreducibility as in \cite[Proposition~1.11]{AK}.
The argument works over any finite extension of the coefficient
field, with the lattice extended to a valuation ring above $A_\infty$.
Write $\overline{\mathcal L}_s=\mathcal L_s/\mathfrak m_\infty\mathcal L_s$.
Every nonzero weight-graded subspace of $\overline{\mathcal L}_s$
stable under the Kashiwara operators is the whole space. Indeed,
choose a basis term in a nonzero weight vector of the subspace.
By Proposition~\ref{thm:theta-kr-simple} a word in the operators
sends this term to the unique vertex of weight $s\omega_r$.
Every surviving term has the same weight, and the word is
injective on its domain since the arrows are partial inverses.
Only the chosen term survives. From the top vertex we reach every
vertex by connectedness.

For a nonzero submodule $N\subseteq V_s$, the image of
$N\cap\mathcal L_s$ in $\overline{\mathcal L}_s$ is nonzero by
rescaling. It is weight-graded and stable under the upper
Kashiwara operators, since the rank-one string decompositions
restrict to $N$. The image is therefore all of
$\overline{\mathcal L}_s$. Nakayama's lemma gives
$N\cap\mathcal L_s=\mathcal L_s$ and hence $N=V_s$.

The finite character of $V_s$ is that of $K_{r,s}$ by
Theorem~\ref{thm:translated-theta-crystals} and
\eqref{eq:opposition-convention}. The weight
$s\omega_r-\alpha_r$ thus has multiplicity one by
Lemma~\ref{lem:pure-root-line}. Lemma~\ref{lem:string-recognition}
identifies the module with $W^{r,s}(z)$.
\end{proof}

\begin{proposition}\label{prop:kr-lattice-comparison}
Suppose a quantum KR module has a connected crystal basis and
its highest finite weight $\lambda\ne0$ has multiplicity one.
In a fixed crystal convention, normalization on the highest
weight line determines the lattice and the lines spanned by its
residue basis. The same conclusion holds for a crystal pseudobase.
A loop rotation between two spectral representatives with such
bases has valuation zero at the crystal limit.
\end{proposition}
\begin{proof}
Fix the spectral parameter and let $\mathfrak m$ be the maximal ideal
of the local crystal ring. Normalize $L,L'$ to have the same generator
$x$ on the highest weight line, with $L$ the lattice of the connected
basis. By connectedness, words in the Kashiwara operators applied to
$x$ span $L/\mathfrak m L$. They lie in both lattices, so Nakayama's
lemma gives $L\subseteq L'$. The kernel on residues is weight-graded,
stable under the operators and does not contain the class of $x$.
It vanishes by the connectedness argument in the proof of
Theorem~\ref{thm:untwisted-quantum}. Equal ranks give surjectivity on
residues, hence $L=L'$ by Nakayama's lemma. The same words determine
the residue lines in both bases, even for a pseudobase since signs
do not affect the lines.

For the rotation assertion let $\theta$ be the negative finite
part of $\alpha_0$. On classical weights of level zero $s_0$
acts as reflection $s_\theta$ in the hyperplane orthogonal to $\theta$.
Choose $w\in W_0$ with $m=-\langle h_0,w\lambda\rangle>0$.
Such a choice exists since the finite Weyl orbit spans the weight
space and has barycenter zero. Expand the finite factors in
$w^{-1}s_\theta s_0w$ into simple reflections. The corresponding
crystal reflections return the top vertex to itself by uniqueness
of its weight. The sole affine step uses $m$ raisings.

In either direction the corresponding word in Kashiwara
operators acts on the highest line by a unit, since its residue
is nonzero. Rotation multiplies the two scalars by $z^m$ and
$z^{-m}$, respectively, by the rank-one string formulas.
Both rotated words preserve the highest line lattice in $L'$.
Thus both powers have nonnegative valuation and $z$ is a unit.
The rotated operators preserve the same lattice and induce
the same residue lines.

In the types of Lemma~\ref{lem:string-recognition} we can also
compare upper and lower bases. Take the contravariant dual for
the anti-involution interchanging $E_i,F_i$ and fixing
the toral generators. This preserves weights. On a normalized
upper string $w_0,\ldots,w_N$, we have
$E_iw_{j+1}=[j+1]_{q_i}w_j$. Its dual string therefore satisfies
$w_j^*=F_i^{(j)}w_0^*$, the lower normalization. Transposing
the upper shifts thus gives the opposite lower shifts, and the
dual basis has the same oriented crystal graph.
The dual is simple with the same finite character, so
Lemma~\ref{lem:string-recognition} places it in the same KR family.
Finally, inverting the quantum parameter and the toral generators transports a comparison
basis at $q=0$ to $v^{-1}=0$, since the divided powers and their
string coefficients are unchanged. We can now apply the lattice
comparison in the lower convention.
\end{proof}

\subsection{Quantum recognition for the transposed seeds}\label{sec:kr-dual}

Let $A$ be the affine Cartan matrix of the ambient untwisted type.
We use \eqref{eq:transposed-seed-data} and the scales in
Table~\ref{tab:transposed-nodes}.

\begin{theorem}\label{thm:dual-quantum}
For each twisted type in Table~\ref{tab:transposed-nodes}, the
summand of degree $t_rs$ for $D\circ S$ in the transposed quantum
upper cluster algebra is isomorphic, up to loop rotation, to the
irreducible KR module of type $A^{\mathsf T}$ at node $r$ and width
$s\ge1$. Its global cluster basis is the upper global basis
for the integral form, bar involution and crystal lattice of the
transposed seed. The residues carry the crystal $\mathcal B^\vee_{r,s}$
of Proposition~\ref{prop:transposed-seed-structure}.
\end{theorem}

\begin{proof}
We verify the hypotheses of the exact-pair construction in
Section~\ref{sec:quantum-realization}.
Proposition~\ref{prop:transposed-seed-structure} gives full row rank,
an integral compatible form and reddening. Under
$B^\vee=-B^{\mathsf T}$ the pairs of
Proposition~\ref{lem:affine-frozen-multiplier} remain exact and their
Cartan matrix becomes $A^{\mathsf T}$
\cite[Proposition~6.6]{FeiTheta}.
The full right symmetrizer has entries
$d_j^\vee=(m/\delta_j)\delta_j^2=m\delta_j$.
At $b_i$ this gives $m t_i$, so the quantum parameters are
$(v^m)^{t_i}$. Thus the transposed seed has an integrable
quantum action of type $A^{\mathsf T}$, with upper global basis
given by the global cluster basis.

Under $S$ each shift in color $i$ becomes $t_i$ times the ambient
shift by Proposition~\ref{prop:transposed-seed-structure}, hence
has degree zero for $D\circ S$. This grading is homogeneous by
$B_U^\vee S=S_U B_U$, so each width slice is stable. The same
proposition gives the residue arrows and string lengths, hence
$\mathrm{wt}_i^\vee(g)=\mathrm{wt}_i(Sg)/t_i$.
The transposed comarks are the ambient marks $a_i=t_i k_i$.
The central coroot therefore has weight
$\sum_i a_i\mathrm{wt}_i^\vee(g)=\sum_i k_i\mathrm{wt}_i(Sg)=0$.
Define a rational linear isomorphism on finite weight spaces by
$\iota(\omega_i^{\mathrm{tr}})=t_i\omega_i$. We have
$\iota(\mathrm{wt}^\vee(g))=\mathrm{wt}(Sg)$ and
$\iota(\alpha_i^{\mathrm{tr}})=t_i\alpha_i$ by symmetrizability.
Thus $\iota$ intertwines the finite Weyl actions.
Since $\tau$ has degree one, weight $\omega_r$ and scale $t_r$
(Corollary~\ref{cor:framing-symmetrizer} if mutable, and
$\tau=b_{\pi^{-1}(r)}$ otherwise), $se_\tau$ maps to the unique
ambient top vertex $t_rs e_\tau$.

In fact $W=(D\circ S)/t_r$ is integral on the whole lattice.
For a regular point $g$ let $d=D(Sg)$. Assume $d>0$ and choose
a vertex of maximal squared weight norm in
$\mathcal B_{r,d}\cap S\Z^V$. By Proposition~\ref{prop:transposed-seed-structure}
this set is closed under crystal reflections and under raising or
lowering to either end of a string, since the ambient lengths in
color $i$ are multiples of $t_i$. Reflections preserve the norm at
level zero. Hence every Weyl translate of the chosen vertex is an
end of each string, since the squared norm is strictly convex along
a string. The vertex is therefore extremal. Ambient simplicity
brings it by reflections to the unique top $d e_\tau$. Its
$\tau$-coordinate is divisible by $t_r$, as required. This also
holds for $d=0$. The indices of the initial variables form a
lattice basis, so $W$ is integral everywhere.

The residue crystal is regular by integrability on every finite-type
Levi subalgebra. By Proposition~\ref{thm:theta-kr-simple} the ambient
weights lie in the Weyl polytope of $t_rs\omega_r$. Pulling back by
$\iota$ gives the Weyl polytope bound for $s\omega_r^{\mathrm{tr}}$,
with multiplicity one at the top. The string formulas of
Proposition~\ref{prop:transposed-seed-structure} show that $S$
commutes with every crystal reflection, including color $0$,
and preserves the vanishing of each string length. Hence $S$
takes extremal elements to extremal elements. Their weights lie
in the ambient top orbit, so the original weights lie in the
transposed top orbit. This proves simplicity. Connectedness and
the unique top vertex give irreducibility as in
Theorem~\ref{thm:untwisted-quantum}.

The weight $s\omega_r^{\mathrm{tr}}-\alpha_r^{\mathrm{tr}}$
maps to $t_rs\omega_r-t_r\alpha_r$. The latter has multiplicity
one by Lemma~\ref{lem:pure-root-line}. Hence the former has
multiplicity at most one, and the finite $r$-string through the
highest vertex shows that it occurs.
Lemma~\ref{lem:string-recognition} now identifies this module with
a KR module of width $s$ for the transposed type.
Proposition~\ref{prop:kr-lattice-comparison} identifies the residue
lines whenever a comparison crystal basis or pseudobase is given.
\end{proof}

\subsubsection{The finite character}\label{sec:twisted-character}

The finite restriction of $\mathcal B^\vee_{r,s}$ is isomorphic
to the origin crystal $\mathcal B^\circ_{r,s}$. Indeed, by
Theorem~\ref{thm:cartan-degeneration}, $K_{r,s}$ and $\widehat K_s$
have the same character on the fixed-point algebra $\g$.
The covering character of $\widehat K_s$ is that of the covering
quantum KR module \cite[Proposition~2.8]{NaoiFusion}. Its restriction
is the character of the twisted quantum KR module by the folding
formula \cite[Proposition~3.7 and Theorem~8.1]{HernandezTwisted}.
By Theorems~\ref{thm:origin-theta-crystals} and~\ref{thm:dual-quantum}
the two finite crystals therefore have the same multiplicities of
highest-weight components. The character leaves the matching of
repeated copies undetermined.

\subsection{Quantum recognition in even twisted type}\label{sec:even-transfer}

We use the notation of Section~\ref{subsec:even-folding-recipe}.

\begin{theorem}\label{thm:even-quantum}
The component $\mathcal V_{r,s}$ with the operators
\eqref{eq:even-folding} and their partial inverses is the quantum
KR crystal of type $A_{2n}^{(2)}$ at node $r$ and width $s$, in
the fixed-point numbering. There is a unique finite $B_n$-crystal
isomorphism $J:\mathcal T_{r,s}\to\mathcal V_{r,s}|_{B_n}$.
On the origin crystal the affine operators are
\[ \widetilde f_0=J^{-1}(\widetilde f_0^A)^2J,\qquad \widetilde e_0=J^{-1}(\widetilde e_0^A)^2J . \]
\end{theorem}

\begin{proof}
For $n=1$, the map $J$ of Section~\ref{sec:even-rank-one}
identifies the component, after reversing colors, with Kang's
level-$s$ adjoint crystal \cite[Section~2, (2.1)--(2.3)]{KangA2}.
This is $B^{1,s}$ of \cite{KKM} by \cite[Remark~2.6]{HKOTT}.
We now assume $n\ge2$.

By the shape rule in Section~\ref{sec:cartan-degeneration}, the
finite constituents in degree $\rho_r s$ are indexed by the shapes
obtained from the rectangle $(s^r)$ by deleting horizontal dominoes.
Each occurs once. Theorem~\ref{thm:origin-theta-crystals} gives
this same decomposition of $\mathcal T_{r,s}$.

Our numbering is the $A_{2n}^{(2)\dagger}$ convention of
\cite[Section~2.2]{OSSVirtual}, with folding factors $(2,1,\ldots,1)$
in order $0,\ldots,n$. The virtual realization
\cite[Section~2.4, (2.5a)]{OSSVirtual} embeds the twisted crystal
into $C_r\otimes C_{2n-r}$ with maximal vertex $u_r\otimes u_{2n-r}$.
Changing tensor conventions reverses the factors. The combinatorial
$R$-matrix restores their order and preserves the maximal vertex.
By Okado's alignment theorem \cite[Theorem~5.1]{OkadoSimilarity},
in the dagger convention specified after \cite[(2.5a)]{OSSVirtual},
each ambient string length is the corresponding twisted length
times the folding factor. Thus every defined folded step from an
image point stays in the image. Connectedness identifies the image
with $\mathcal V_{r,s}$.

The branching rule for the fixed-point Lie algebra $B_n$ is the barred
character formula of \cite[Theorem~9.2]{HernandezTwisted}. The same
shapes index its summands, each with multiplicity one
\cite[Lemma~4.9(2)]{FOSNonexceptional}, where our color $j$ is
color $n-j$. Match the unique finite highest vertices of each
weight. Raise any origin vertex to its highest vertex, then
apply the virtual lowerings in reverse order from the matched
vertex. Uniqueness of the finite
highest-weight isomorphism makes $J$ independent of this choice.
Conjugating by $J$ gives the affine operators.
\end{proof}

At width one the finite crystal also determines the $0$-arrows
directly. It is the crystal of $\bigwedge^r V$, where $V$ is the
$B_n$ vector representation, including $r=n$ with $\eta_n=2\omega_n$.
The $\epsilon_1$-coordinate $m$ of a weight is $-1,0$, or $1$.
The operator $\widetilde f_0$ adds $2\epsilon_1$, and the $h_0$-weight is $-m$,
so normality pairs the $m=-1$ and $m=1$ slices and leaves $m=0$
isolated in color $0$. For $n\ge2$ each extreme slice is the
irreducible $\bigwedge^{r-1}V'$ for the $B_{n-1}$ vector
representation $V'$ on colors $2,\ldots,n$. Since these colors
commute with $0$, the pairing is their unique crystal isomorphism.
For $n=1$ each extreme slice is a singleton.

At the spin node the highest weight in an odd Cartan degree has
half-integral $\epsilon$-coordinates, whereas the
$B_n$-weights of twisted quantum KR modules have integral
$\epsilon$-coordinates by \cite[Proposition~3.7]{HernandezTwisted}.

\begin{corollary}[Interior lattice points in all affine types]\label{cor:kr-interior}
In the seed of Section~\ref{sec:seed-constructions} let $\mathbf b$
be the sum of the frozen coordinate vectors. Set $s_*=c_r\widehat h^\vee$,
where $c_r=t_r$ in untwisted type and $c_r=1$ in twisted type.
For every integer $s\ge1$,
\[ \operatorname{relint}(s\mathscr P_r)\cap\Z^V =\mathbf b+\bigl((s-s_*)\mathscr P_r\cap\Z^V\bigr), \]
where the right side is empty for $s<s_*$. At width $s_*$ the
unique interior lattice point is $\mathbf b$.
\end{corollary}
\begin{proof}
All three seeds have full row rank and admit reddening sequences
(Proposition~\ref{prop:schubert-cox} and \cite[Lemma~5.1]{FeiSchubert}
at the origin, Theorems~\ref{thm:untwisted-translated-cluster}
and~\ref{thm:translated-reddening} for translation, and
Proposition~\ref{prop:transposed-seed-structure} for transposition).
Use the positive integral grading $D$ at the origin and after
translation, and $D\circ S$ after transposition.
By \cite[Proposition~6.3]{FeiSchubert}, translation by the index
$\mathbf b$ of the frozen product takes the lattice points of the
regular cone bijectively onto its interior lattice points.

We compute the width of $\mathbf b$ in each seed. In untwisted
type it is $t_r\sum_i k_i=t_r\widehat h^\vee$. For a transposed
seed we apply the translation in its own lattice. Since
$S e_{b_i}=t_i e_{b_i}$ and $D(e_{b_i})=t_r k_i$ in the ambient seed,
\[ W(e_{b_i})=\frac{D(S e_{b_i})}{t_r}=t_i k_i=a_i. \]
These are the twisted comarks of Table~\ref{tab:transposed-nodes}.
In $A_{2n}^{(2)}$ the frozen degrees sum to the anticanonical
degree by Proposition~\ref{prop:schubert-cox}. Thus
$D(\mathbf b)=\kappa_r=\rho_r(2n+1)$ by Table~\ref{tab:kr-periods}.
The width is $D/\rho_r$. At the spin node $\rho_r=2$, so adding
$\mathbf b$ preserves the even-degree sublattice.

In all cases $\mathbf b$ has width $s_*$. The point $(s/s_*)\mathbf b$
lies in the cone interior for $s>0$, so taking relative interiors
commutes with slicing at width $s$. The formula and uniqueness now
follow since width is positive away from the origin.
\end{proof}
\section{Minimum level, perfectness, and coherent limits}
\label{sec:theta-levels}

Fix an untwisted type, a finite node $r$ and $a\ne0$. Let $L=t_r$.
For $g\in\mathcal B_{r,s}$ write
\[ \varepsilon(g)=\sum_{i\in\widehat I}\varepsilon_i(g)\Lambda_i,\qquad \varphi(g)=\sum_{i\in\widehat I}\varphi_i(g)\Lambda_i, \]
where $\Lambda_i$ are the fundamental weights in the classical
affine weight lattice $P_{\mathrm{cl}}$ (weights modulo the null root).
We use the same notation for $\vartheta_g$. Its \emph{level} is
$\ell(g)=\langle c_{\mathrm{aff}},\varepsilon(g)\rangle
=\sum_i k_i\varepsilon_i(g)=\sum_i k_i\varphi_i(g)$,
since $c_{\mathrm{aff}}=\sum_i k_i h_i$ and $\wt(g)$ has level zero.
The \emph{minimal elements} are the vertices of least level.

A crystal of a finite-dimensional quantum affine module is
\emph{perfect of level $h$} ($h\in\Z_{>0}$) if its tensor square is
connected, some weight $\lambda$ occurs once with all weights in
$\lambda-Q_+$, its minimum level is $h$,
and $\varepsilon,\varphi$ each map the minimal elements bijectively
onto the dominant classical affine weights of level $h$
\cite[Definition~2.1]{FOSPerfect}.

\subsection{Primitive theta functions}

Let $U$ be the mutable set and identify the frozen set with
$\widehat I$. Write $g^+(x),g^-(x)$ for the ordinary and opposite
indices of a theta function $x$ in a fixed chart. For a frozen
vector $\mathbf q=\sum_j q_j e_{b_j}$ let $(\pi\mathbf q)_i=q_{\pi^{-1}(i)}$.

After we invert the frozen variables, every integral index occurs
and both signs of the exchange matrix give the same theta functions
\cite[\S5.1 and Proposition~5.8]{FeiSchubert}.
The unique regular theta function with $g^-(x)|_U=p$ and order
zero on each frozen divisor is the \emph{primitive regular theta
function} $\chi_p$. By frozen factorization \cite[Proposition~5.1]{FeiTheta},
\[ R_r=\bigoplus_{p\in\Z^U}\C[b_j:j\in\widehat I]\chi_p. \]
Throughout, a frozen monomial has nonnegative exponents. We write
$d(p)=\deg\chi_p$. Since $(R_r)_0=\C$,
we have $d(p)\ge0$, with equality only for $p=0$.

Write $\nu_j(x)$ for the order of $x$ along $b_j=0$. It equals the
least exponent of $b_j$ in every chart \cite[Lemma~1.1]{FeiSchubert}.
The next lemma defines the \emph{complement} of $x$ relative to a
frozen monomial. We compare string weights coordinatewise.

\begin{lemma}\label{lem:theta-complement}
For any $\mathbf q\in\Z_{\ge0}^{\widehat I}$ the rule
\[ g^+(y)=\mathbf q-g^-(x) \]
defines a bijection from the regular theta functions $x$ with
$\varphi(x)\le\pi\mathbf q$ to the regular theta functions $y$
with $\varepsilon(y)\le\mathbf q$. It holds in every chart, and
\[ \nu_j(y)=q_j-\varphi_{\pi(j)}(x),\qquad \varepsilon_j(y)=q_j-\nu_j(x). \]
For each exchange grading the degrees of $x$ and $y$ add to the
degree of $b^{\mathbf q}$. On regular theta functions multiplication
by $b^{\mathbf q}$ adds $\mathbf q$ to $\varepsilon$ and
$\pi\mathbf q$ to $\varphi$.
\end{lemma}

\begin{proof}
Work first with the frozen variables inverted. In the mutation
formula of Section~\ref{sec:theta-crystals}, simultaneous negation of
the matrix and the $g$-vector negates the mutated $g$-vector. Translation by a
frozen vector commutes with mutation. Thus the rule gives a bijection
on the localized theta basis, independent of the chart. Every exchange
grading is linear on both coordinate systems, giving the degree sum.

For a regular theta function $z$ the extreme exponents of $b_j$ in
the two adapted charts are given below. The column signs refer
to the ordinary exchange matrix.
\[
\begin{array}{c c c c}
\toprule
\text{Chart for} & B_{U,b_j} & \text{Least exponent} & \text{Greatest exponent}\\
\midrule
F_{\pi(j)} & \le0 & g^+_{b_j}(z)=\nu_j(z) & g^-_{b_j}(z)=\varphi_{\pi(j)}(z)\\
E_j        & \ge0 & g^-_{b_j}(z)=\nu_j(z) & g^+_{b_j}(z)=\varepsilon_j(z)\\
\bottomrule
\end{array}
\]
Indeed the ordinary expansion has exponents $g^+(z)-\alpha B$,
and the opposite expansion has exponents $g^-(z)+\beta B$,
with $\alpha,\beta\ge0$. Both initial terms occur. Thus the column
sign determines which coordinate is the least exponent, even before
we impose regularity. For regular $z$ the greatest exponent equals the nilpotence degree
of the indicated derivation, since the multiplier of $\partial_{b_j}$
is independent of $b_j$. These are the string lengths of
Theorem~\ref{thm:translated-theta-crystals}.

Now suppose $\varphi(x)\le\pi\mathbf q$. The first chart gives
$\nu_j(y)=q_j-\varphi_{\pi(j)}(x)\ge0$ for every $j$, so $y$ is regular.
The second then gives $\varepsilon_j(y)=q_j-\nu_j(x)\le q_j$.
Conversely, starting with $\varepsilon(y)\le\mathbf q$, the second
chart gives regularity of $x$ and the first gives the bound on
$\varphi(x)$. Multiplication by $b^{\mathbf q}$ adds $\mathbf q$
to both $g$-vectors, giving the stated changes in the string weights.
\end{proof}

For example, at $r=2$ in type $A_3^{(1)}$ we obtain the cluster
algebra of $\operatorname{Gr}(2,4)$ \cite{Scott}. Using
\eqref{eq:opposition-convention}, index the Pl\"ucker coordinates
$\Delta_{ij}$ by the weights of the standard wedges $e_i\wedge e_j$.
With the usual Pl\"ucker normalization we have
$(b_0,b_1,b_2,b_3)=(\Delta_{12},\Delta_{23},\Delta_{34},\Delta_{14})$.
Let $x=\Delta_{13}$ and $y=\Delta_{24}$. In the $x$-chart the exchange
row on the frozen variables is $(-1,1,-1,1)$. Therefore
\[ xy=b_1b_3+b_0b_2,\qquad g^+(y)=e_{b_1}+e_{b_3}-e_x,\qquad g^-(x)=e_x . \]
Here $\pi$ adds two modulo four. For
$\mathbf q=e_{b_1}+e_{b_3}$ we have
$\varphi(x)=\pi\mathbf q$ and $\varepsilon(y)=\mathbf q$.
The complement of $x$ is $y$, even though $y\ne b^{\mathbf q}/x$.

For $x=\chi_p$ take $\mathbf q=\pi^{-1}\varphi(x)$.
The complement $x^\star$ is primitive and $g^+(x^\star)|_U=-p$.
This gives a bijection on primitive theta functions since the
mutable part of the ordinary $g$-vector also determines a unique
primitive theta function. We have
\begin{equation}\label{eq:theta-complement}
 g^-(x)+g^+(x^\star)=\pi^{-1}\varphi(x),\qquad
 \varepsilon(x^\star)=\pi^{-1}\varphi(x),\qquad
 \varphi(x^\star)=\varepsilon(x).
\end{equation}
Indeed $\wt(b^{\mathbf q})=\pi\mathbf q-\mathbf q$ and
$\wt=\varphi-\varepsilon$, so the last equality follows from
the weight sum.

In the notation of \cite[Section~4.2]{FeiTheta}, the mutable
tropical Donaldson--Thomas transformation in $g$-coordinates is
the bijection $\mathsf T_{\mathrm g}$ defined by
$\chi_p^\star=\chi_{\mathsf T_{\mathrm g}(p)}$.
To check the sign, let $\mathsf B$ denote the opposite exchange
matrix and $f_{-p}$ the greatest exponent of the principal
$F$-polynomial of mutable index $p$ for this matrix.
By \cite[Proposition~1.6]{FeiTheta},
$g^+(\chi_p)|_U=p-f_{-p}\mathsf B_{U,U}$. Thus
$\mathsf T_{\mathrm g}^{-1}(p)=-p+f_{-p}\mathsf B_{U,U}$.

\begin{theorem}\label{thm:theta-degree-level}
For every regular theta function $\vartheta_g=b^{\mathbf q}\chi_p$, we have
\begin{equation}\label{eq:theta-degree-level} L\ell(g)=\deg\vartheta_g+d(\mathsf T_{\mathrm g}(p)).\end{equation}
Consequently $L\ell(g)\ge\deg\vartheta_g$, with equality
if and only if $\vartheta_g$ is a frozen monomial.
\end{theorem}

\begin{proof}
For $x=\chi_p$, take Cartan degrees in \eqref{eq:theta-complement}.
Since $\deg b_j=Lk_j$ and $\pi$ preserves comarks, the right side
has degree $L\ell(x)$. By
Lemma~\ref{lem:theta-complement}, multiplication by $b_j$ adds
$Lk_j$ to both sides of \eqref{eq:theta-degree-level}. Finally
$d(\mathsf T_{\mathrm g}(p))$ vanishes exactly at $p=0$ because
$\mathsf T_{\mathrm g}$ is a bijection fixing zero and $\chi_0=1$.
\end{proof}

\subsection{Minimal elements and simultaneous kernels}

\begin{corollary}\label{cor:theta-minima}
For every untwisted type, node $r$, and Cartan degree $s\ge0$,
\[ \min_{g\in\mathcal B_{r,s}}\ell(g)=\lceil s/L\rceil,\qquad L=t_r . \]
The minimal elements are precisely the $b^{\mathbf q}\chi_p$ with
$d(\mathsf T_{\mathrm g}(p))=L\lceil s/L\rceil-s$ and
$L\sum_i k_iq_i=s-d(p)$.
In degree $s=Lh$ these are the frozen monomials with
$\sum_i k_iq_i=h$. On them the coordinates of $\varepsilon$ and
$\varphi$ are $\mathbf q$ and $\pi\mathbf q$, respectively.
Both maps are bijections onto the dominant classical affine
weights of level $h$.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:theta-degree-level} gives the lower bound and
the equality criterion. Lemma~\ref{lem:theta-complement} gives
the string weights of the frozen monomials, in particular $b_0^h$
of degree $Lh$ and level $h$. It remains to find a level-one
vertex in each degree $0<m<L$.

Here $r$ is short. We have $L=2$ except in $G_2$, where $L=3$.
First take $m=1$. We claim that $K_{r,1}$ contains a finite
summand $V(\mu)$ with $\mu=\omega_j$ and $k_j=1$. We may take
$j=r$ except at node $3$ of $F_4$.

In that case let $\lambda=\omega_3$, $\mu=\omega_4$ and $j=4$.
Both $s_2$ and $s_3$ fix $\theta$, and $w=s_3s_2s_3$ satisfies
$w\alpha_4=\alpha_4+2\alpha_3+\alpha_2=\lambda-\theta$.
Since $\mu$ is the highest short root, $\lambda-\theta\in W_0\mu$.
Let $b$ be the extremal vertex of this
weight in $B(\mu)$ and $u_\theta$ the highest vertex of $B(\theta)$.
Since $\lambda$ is dominant,
$\varepsilon_i(b)=[-\langle h_i,\lambda-\theta\rangle]_+
\le\langle h_i,\theta\rangle=\varphi_i(u_\theta)$.
Hence $u_\theta\otimes b$ is highest of weight $\lambda$.
Self-duality of the adjoint representation gives a nonzero
$\g$-map $P:\g\otimes V(\lambda)\to V(\mu)$.
On $V(\lambda)\oplus V(\mu)$ let $x\otimes u$ act by $P(x\otimes-)$
from the first summand to the second and vanish on the second.
Equivariance gives a current action with higher modes zero.
A highest vector of $V(\lambda)$ generates both summands.
It has $h_\theta$-height two, and $\alpha_3(h_\theta)=0$.
Thus the degree-one Cartan and positive-root currents and
$f_3\otimes u$ kill it, since $V(\mu)$ has maximum height one.
The defining relations \eqref{eq:kr-presentation} therefore give
the desired quotient of $K_{3,1}$.

Since $w_0=-1$ for $L>1$, the lowest vertex of $B(\mu)$ has
weight $-\mu$. The minimum $h_\theta$-height in $K_{r,1}$ is
$-k_r\ge-2$ by Weyl symmetry. Thus $-\mu-\theta$, of height
$-3$, is absent. The lowest vertex has $\varepsilon_0=0$ and
$\varepsilon=\Lambda_j$. In $G_2$ this vertex is primitive since
each frozen degree is at least three. Its complement in
\eqref{eq:theta-complement} has degree two and level one.
Multiplication by $b_0^h$ now attains the bound in degree $hL+m$.
In degree $hL$ the bijections follow
since $\pi$ preserves the comarks.
\end{proof}

\begin{corollary}\label{cor:theta-joint-kernels}
Fix $\mathbf q\in\Z_{\ge0}^{\widehat I}$ and let $h=\sum_i k_iq_i$.
The two spaces
\[ (R_r)_s\cap\bigcap_i\ker E_i^{q_i+1},\qquad (R_r)_{Lh-s}\cap\bigcap_i\ker F_i^{(\pi\mathbf q)_i+1} \]
have theta bases in bijection for $0\le s\le Lh$. Their common
dimension counts the integral points $g=g^+(y)$ of
\[ \mathscr C^+\cap(\mathbf q-\mathscr C^-)\cap\{D=s\}, \]
where $y$ ranges over the first basis and $\mathscr C^\pm$ are the
regular cones in the two conventions. For either family of operators,
the joint kernel in $R_r$ vanishes in degrees above $Lh$ and has basis
$\{b^{\mathbf q}\}$ in degree $Lh$.

For $s\ge0$ let $h_s=\lceil s/L\rceil$ and $d_s=Lh_s-s$.
The number of minimal elements of $\mathcal B_{r,s}$ is
\[ [u^{h_s}]\ \frac{\displaystyle\sum_{x\in\mathcal B_{r,d_s}}u^{\ell(x)}} {\displaystyle\prod_{i\in\widehat I}(1-u^{k_i})}. \]
Here $\mathcal B_{r,0}$ consists of the constant function.
\end{corollary}

\begin{proof}
By Corollary~\ref{cor:kr-theta-joint-kernels} the bases satisfy
$\varepsilon(y)\le\mathbf q$ and $\varphi(x)\le\pi\mathbf q$,
respectively. Lemma~\ref{lem:theta-complement} pairs them by
$g^+(y)+g^-(x)=\mathbf q$, giving the two cone conditions.
Their degrees sum to $\deg b^{\mathbf q}=Lh$ and are nonnegative.
The unique complement of $1$ is $b^{\mathbf q}$.

Now let $\mathbf q$ vary with $\sum_i k_iq_i=h_s$.
For $y$ in the first basis, Corollary~\ref{cor:theta-minima} gives
\[ h_s\le\ell(y)=\sum_i k_i\varepsilon_i(y)\le\sum_i k_iq_i=h_s. \]
Positivity of the $k_i$ forces $\varepsilon(y)=\mathbf q$,
so the bases partition the minimal elements. For each complement
$x$ of degree $d_s$, the possible bounds are
$\mathbf q=\pi^{-1}\varphi(x)+\mathbf m$ with $\mathbf m\ge0$ and
$\sum_i k_im_i=h_s-\ell(x)$, since $\pi$ preserves comarks.
Summing the geometric series for the $m_i$ gives the formula.
\end{proof}

Taking $q_i=\max\{m:E_i^mf\ne0\}$ gives
$\deg f\le L\sum_i k_iq_i$ for every nonzero homogeneous $f$,
with equality precisely on scalar multiples of frozen monomials.

At node $1$ of $C_n^{(1)}$ with $n\ge2$, $L=2$ and all comarks are one.
The complementary width is zero for even $s$ and one for odd $s$.
The $2n$ functions $x_i,x_i'$ of width one in Section~\ref{ex:symplectic-seed}
have level one, since only $E_{i-1}$ raises $x_i$ and only $E_i$
raises $x_i'$, each once. Thus Corollary~\ref{cor:theta-joint-kernels} gives
\[ \#\{y\in\mathcal B_{1,s}:\ell(y)=h_s\}=\begin{cases} \binom{h+n}{n} & (s=2h),\\[2pt] 2n\binom{h+n}{n} & (s=2h+1). \end{cases} \]

\paragraph*{A common toric degeneration}
For $E=(E_i(a))_i$ and $F^\pi=(F_{\pi(i)}(a))_i$ we form the joint
Rees algebras in independent variables $\mathbf z=(z_i)_{i\in\widehat I}$,
\[ \mathcal R_X=\bigoplus_{\mathbf q\in\Z_{\ge0}^{\widehat I}} \left(\bigcap_i\ker X_i^{q_i+1}\right)\mathbf z^{\mathbf q}\subset R_r[\mathbf z],\qquad X\in\{E,F^\pi\}. \]
Both are finitely generated normal domains. Keep the natural
bidegree $(s,\mathbf q)$ on $\mathcal R_E$. On $\mathcal R_{F^\pi}$
assign the component of Cartan degree $s$ and Rees exponent $\mathbf q$
the bidegree $(L\sum_i k_iq_i-s,\mathbf q)$. Both algebras then
admit flat graded degenerations to $\C[\mathscr S]$, with
$\deg(g,\mathbf q)=(D(g),\mathbf q)$ and
\[ \mathscr S=\{(g,\mathbf q)\in\Z^V\times\Z_{\ge0}^{\widehat I}:g\in\mathscr C^+,\ \mathbf q-g\in\mathscr C^-\}. \]

Indeed, the translated seed has full row rank, a reddening sequence
and a positive grading. Each current preserves degree and has an
adapted chart (Theorem~\ref{thm:untwisted-uniform-currents}).
We apply \cite[Theorem~6.1]{FeiSchubert} in ordinary coordinates
for raising and opposite coordinates for lowering. The bounds
$\varphi_{\pi(i)}\le q_i$ are equivalent to $\varphi\le\pi\mathbf q$.
Thus Lemma~\ref{lem:theta-complement} gives $\mathscr S$ for raising
and the same description with $\mathscr C^+$ and $\mathscr C^-$
interchanged for lowering. The additive involution
$(g,\mathbf q)\mapsto(\mathbf q-g,\mathbf q)$ identifies the two
semigroups. It respects the stated gradings since
$D(\mathbf q-g)=L\sum_i k_iq_i-D(g)$. For example, the induced
isomorphism of special fibers sends the initial form of $z_i$ on
the raising side to that of $b_i z_i$ on the lowering side.
\subsection{Perfectness in untwisted type}

\begin{theorem}\label{cor:theta-classical-quantum}
For every untwisted type, finite node $r$, and width $s\ge1$,
$\mathcal B_{r,s}$ is perfect if and only if
$t_r$ divides $s$. Its level in that case is $s/t_r$.
\end{theorem}

\begin{proof}
If $L=t_r$ divides $s$, Corollary~\ref{cor:theta-minima} gives the
level and both bijections on minimal elements. The finite
highest-weight bound and Proposition~\ref{thm:theta-kr-simple} give
the weight condition and connected tensor square, while
Theorem~\ref{thm:untwisted-quantum} supplies the quantum module.

Conversely, let $s=hL+m$ with $0<m<L$. It suffices to find two distinct
vertices of level one in $\mathcal B_{r,m}$ with the same
$\varepsilon$. Indeed, multiplication by $b_0^h$ preserves
distinctness by frozen factorization and adds $h\Lambda_0$ to
$\varepsilon$ by the proof of Corollary~\ref{cor:theta-minima}.
Thus $\varepsilon$ fails to be injective at the minimum level $h+1$.

In $B_n$ and $C_n$ we have $m=1$. We prove these cases of
\cite[Theorem~1.2]{FOSPerfect} directly. The minimum $h_\theta$-height
in degree one is $-1$, so $\varepsilon_0$ vanishes at nonpositive
height since $\widetilde e_0$ subtracts $\theta$. In $B_n$ we have
$r=n$. The extremal weights $-\omega_n$ and $\omega_1-\omega_n$
of the spin representation have heights $-1$ and $0$, respectively.
Both vertices have $\varepsilon=\Lambda_n$ by extremality.

In $C_n$ we have $r<n$. Write $\eta_i=\omega_i-\omega_{i-1}$
with $\omega_0=0$. Tensoring the highest vertex of $B(\omega_r)$
with the vertices of weights $-\eta_r$ and $\eta_{r+1}$ in
$B(\omega_1)$ gives highest vertices of weights $\omega_{r-1}$ and $\omega_{r+1}$.
Reversing the factors preserves highest-weight multiplicities. The tensor rule
therefore gives two vertices of $B(\omega_r)$ of weights
$\omega_{r\pm1}-\omega_1$ with $\varepsilon_i\le\delta_{i1}$
for $i>0$. Both heights are nonpositive, so the level bound gives
$\varepsilon=\Lambda_1$ for both.

In $F_4$ and $G_2$ first take $m=1$. Let $\lambda=\omega_r$ and $\mu=\omega_j$
be the highest short root ($j=4$ and $1$, respectively).
The lowest vertex of $B(\mu)$ in the proof of
Corollary~\ref{cor:theta-minima} has weight $-\mu$ and
$\varepsilon=\Lambda_j$. We seek a vertex of weight zero with the same $\varepsilon$.

Let $N\subseteq(R_r)_m$ be the dual of the evaluation quotient if
$\lambda=\mu$, and of the two-summand quotient in that proof otherwise.
As a $\g$-module, $N$ is $V(\mu)$ or $V(\lambda)\oplus V(\mu)$,
respectively. The current $E_0=f_\theta\otimes(u+a)$ preserves $N$.
With $N_\nu$ denoting its weight spaces, consider
\[ H=N_0\cap\ker E_j^2\cap\bigcap_{i>0,\ i\ne j}\ker E_i . \]

We first show that $H\cap V(\mu)\ne0$. Since $\mu$ is the only
dominant finite weight of $h_\theta$-height one, the nonzero weights of $V(\mu)$
are the short roots, each of multiplicity one. By the Weyl dimension
formula the zero-weight multiplicities are $26-24=2$ and $7-6=1$,
respectively. On the zero-weight space $E_j^2$ and all $E_i$ for
long simple roots vanish. The remaining condition in $F_4$ is
$E_3v=0$, of codimension at most one.

If $\lambda\ne\mu$, we also have $H\cap V(\lambda)\ne0$.
Let $v_+,v_-$ be highest and lowest vectors in $V(\mu)$.
The tensor $v_+\otimes v_-$ has weight zero and satisfies the
kernel conditions defining $H$ since $v_-$ has weight $-\omega_j$.
It generates the tensor square. Indeed, lowering gives
$V(\mu)\otimes v_-$, and from $V(\mu)\otimes z$ we obtain
$V(\mu)\otimes E_i z$ by subtracting the action on the first factor.
Here $\lambda\ne\mu$ occurs only at node $3$ of $F_4$.
The highest vector $v_+\otimes F_jv_+-F_jv_+\otimes v_+$
has weight $2\mu-\alpha_j=\omega_3$. Hence a nonzero $\g$-map
$V(\mu)^{\otimes2}\to V(\lambda)\subset N$ exists. It sends the cyclic
tensor to a nonzero vector in $H$.

Finally, $E_0H\subseteq N_{-\theta}$, which is zero if $\lambda=\mu$.
For $\lambda\ne\mu$ the map $F_j:E_0H\to N_{-\theta-\alpha_j}$ is injective.
Indeed, for finite $i\ne j$ we have $F_iH=0$ by rank-one theory
since $E_iH=0$ and $H$ has weight zero. Thus $F_iE_0H=0$ by
$[F_i,E_0]=0$. A nonzero vector in the kernel would be a finite
lowest vector of weight $-\theta$, whereas the only lowest weights
of $N$ are $-\lambda$ and $-\mu$. Since $w\theta=\theta$ and
$\lambda-\theta=w\alpha_j$ in the proof of
Corollary~\ref{cor:theta-minima}, we have $\theta+\alpha_j=w^{-1}\lambda$.
Thus $N_{-\theta-\alpha_j}$ is an extremal line in $V(\lambda)$.
Its height $-2$ excludes $V(\mu)$.

In both cases $\dim E_0H<\dim H$. Expand a nonzero vector of
$H\cap\ker E_0$ in the theta basis of the full space $(R_r)_m$.
By weight homogeneity and Corollary~\ref{cor:kr-theta-joint-kernels},
every term has weight zero and $\varepsilon\le\Lambda_j$
coordinatewise. The level bound forces equality.

For $G_2$ in width two, take the complements of the zero-weight
vertex just found and the highest vertex of weight $\omega_1$
in width one. Both original vertices are primitive and have
$\varphi=\Lambda_1$. For the first this follows from weight zero.
For the second, $\varphi_0=0$ by the height bound and the finite
strings give the assertion.
Thus \eqref{eq:theta-complement} gives distinct vertices of degree
two with $\varepsilon=\Lambda_1$, since $\pi$ is trivial in $G_2$.
\end{proof}

\subsection{A limit on the degree-zero lattice}

By Corollary~\ref{cor:theta-minima} the minimal vertices at width
$L\ell$ are the frozen exponent vectors of Cartan degree $L\ell$.
Subtracting one of them takes the whole crystal into
\[ \mathcal B_{r,\infty}=\ker(D:\mathsf M\to\Z),\qquad \mathsf M=\Z^V, \]
where $\mathsf M$ is the full lattice of opposite $g$-vectors and
$D$ is Cartan degree. On this lattice use the level-zero weight map
$\wt:\mathsf M\to P_{\mathrm{cl}}$, tropical chart changes $T_i$,
indices $j_i=\pi^{-1}(i)$ and shifts $v_i$ of
Theorem~\ref{thm:translated-theta-crystals}. We omit the string-length
restrictions in \eqref{eq:translated-theta-operators}, defining the
following maps on $\mathsf M$ and restricting them to $\ker D$ for
the limit crystal.
\[ \widetilde f_i^{\infty}(g)=T_i^{-1}(T_i(g)+v_i),\qquad \widetilde e_i^{\infty}(g)=T_i^{-1}(T_i(g)-v_i). \]
The string functions on $\mathsf M$ may take negative values.
\[ \varphi_i^{\infty}(g)=(T_i(g))_{b_{j_i}},\qquad \varepsilon_i^{\infty}(g)=\varphi_i^{\infty}(g)-\langle h_i,\wt(g)\rangle. \]

Extend frozen vectors by zero on $U$ and set
$\Lambda(\mathbf q)=\sum_i q_i\Lambda_i$.
Write $T_\lambda=\{t_\lambda\}$ for the one-element crystal of
weight $\lambda$ with both string functions $-\infty$.

\begin{proposition}\label{prop:theta-common-limit}
The formulas define an abstract crystal on $\mathcal B_{r,\infty}$ independently of chart choices.
For $\mathbf q\in\mathbb Z_{\ge0}^{\widehat I}$ with
$\sum_i k_iq_i=\ell>0$, the map
\begin{equation}\label{eq:theta-limit-embedding} T_{\Lambda(\mathbf q)}\otimes\mathcal B_{r,L\ell} \otimes T_{-\Lambda(\pi\mathbf q)} \longrightarrow\mathcal B_{r,\infty},\qquad t_{\Lambda(\mathbf q)}\otimes g\otimes t_{-\Lambda(\pi\mathbf q)} \longmapsto g-\mathbf q\end{equation}
is a crystal embedding sending $b^{\mathbf q}$ to the lattice origin.
The images of these embeddings cover $\mathcal B_{r,\infty}$,
the limit of the coherent family $\{\mathcal B_{r,L\ell}\}_{\ell\ge1}$.
\end{proposition}

\begin{proof}
Since $v_i$ has degree zero, weight $-\alpha_i$, and active
coordinate $-1$, the two operators are inverse bijections of
$\ker D$ with the required weight and string changes.
At zero both string functions and the weight vanish.

Tropical mutation commutes with every frozen translation.
For an integral frozen vector $\mathbf q$ we have
$\wt(\mathbf q)=\Lambda(\pi\mathbf q)-\Lambda(\mathbf q)$, so
\[ \varepsilon_i^{\infty}(g+\mathbf q)=\varepsilon_i^{\infty}(g)+q_i,\qquad \varphi_i^{\infty}(g+\mathbf q)=\varphi_i^{\infty}(g)+q_{\pi^{-1}(i)}. \]
To compare two lowering charts at $g\in\ker D$, take $q_j=N$
at every frozen index. For $N$ sufficiently large,
$\vartheta_{g+\mathbf q}=b^{\mathbf q}\vartheta_g$ is regular
because the order along each frozen divisor increases by $N$.
The active coordinate in both charts has also increased by $N$,
so both give the $i$-string length and lowering arrow at
$g+\mathbf q$ by Theorem~\ref{thm:translated-theta-crystals}.
Subtracting $\mathbf q$ gives the same arrow and the same
$\varphi_i^\infty$ at $g$. The raising arrows agree by inversion.

For $g\in\mathcal B_{r,L\ell}$ the difference $g-\mathbf q$
has degree zero and weight $\wt(g)-\wt(\mathbf q)$.
The two outer factors in \eqref{eq:theta-limit-embedding} subtract
$q_i$ from $\varepsilon_i(g)$ and $q_{\pi^{-1}(i)}$ from
$\varphi_i(g)$, exactly as above. Frozen translation commutes
with each arrow defined on the finite crystal, so we have a crystal
embedding \cite[Definition~3.2]{KKHead}. It sends $b^{\mathbf q}$
to zero and need not be strict, since arrows can leave its image.

Every $g\in\ker D$ is the image of the regular translate above.
Together with perfectness (Theorem~\ref{cor:theta-classical-quantum})
this proves coherence \cite[Definition~5.2]{KKHead}.
\end{proof}

\subsection{Minimal elements and the limit for transposed seeds}

\begin{corollary}\label{cor:dual-perfect-limit}
In the four transposed families the crystals
$\{\mathcal B^\vee_{r,s}\}_{s\ge1}$ at each node form a coherent
family of perfect crystals of level $s$ at width $s$. Write
$a_i=t_i k_i$ for the transposed comarks. For $g\in\mathcal B^\vee_{r,s}$
factor the ambient theta function of opposite index $Sg$ as
$b^{\mathbf m}\chi_p$. Then
\[ \ell^\vee(g)=s+\frac{d(\mathsf T_{\mathrm g}(p))}{t_r}. \]
Equivalently, if $x$ is the primitive factor in the transposed
seed, then $\ell^\vee(g)=s+W(x^\star)$ for $W=(D\circ S)/t_r$.
The minimum $s$ occurs precisely on the frozen monomials
$(b^\vee)^{\mathbf q}$ with $\sum_i a_iq_i=s$. Their string weights are $\mathbf q$ and
$\pi\mathbf q$ for $\varepsilon$ and $\varphi$, respectively.
The limit is $\ker(D\circ S)$.
\end{corollary}

\begin{proof}
The length equalities of Proposition~\ref{prop:transposed-seed-structure} give
\[ \ell^\vee(g)=\sum_i a_i\varepsilon_i^\vee(g) =\sum_i k_i\varepsilon_i(Sg)=\ell(Sg). \]
Since $D(Sg)=t_rs$, Theorem~\ref{thm:theta-degree-level} gives
the first formula. In the transposed seed, $W(b_i^\vee)=a_i$.
The optimizing charts and string formulas of
Proposition~\ref{prop:transposed-seed-structure} give
Lemma~\ref{lem:theta-complement} in this seed as well. Taking
widths in \eqref{eq:theta-complement} and restoring the frozen
factor gives the second formula. Positivity of $W$ on nonconstant
theta functions gives the equality criterion. The string weights
of the frozen monomials give both bijections as in
Corollary~\ref{cor:theta-minima}. Theorem~\ref{thm:dual-quantum}
gives quantum realization, simplicity and the unique top vertex.
Simplicity implies connectedness of the tensor square
\cite[Lemmas~1.9--1.10]{AK}.

For the limit we apply the proof of Proposition~\ref{prop:theta-common-limit}
in the transposed seed. The integral shift $t_iS^{-1}v_i$ has width
zero and active coordinate $-1$. Frozen translation by $\mathbf q$
adds $q_i$ to $\varepsilon_i^\vee$ and $q_{\pi^{-1}(i)}$ to
$\varphi_i^\vee$. Adding a sufficiently large constant at all frozen
coordinates makes any point of $\ker W$ regular. This proves chart
independence and shows that the embeddings $g\mapsto g-\mathbf q$
cover $\ker W=\ker(D\circ S)$.
\end{proof}

\subsection{Minimal elements and the folded limit}

In the type-$A$ factor $C_k$ of Section~\ref{subsec:even-folding-recipe},
let $m_k(\mu)$ be the frozen monomial for
$\mu\in\Z_{\ge0}^{\Z/(2n)}$ of sum $s$. Its string weights are
$\mu,\pi_k\mu$, where $\pi_k$ is the rotation for node $k$ and
$\pi_{2n-r}\pi_r=1$ \cite[Section~4.1]{FOSPerfect}.

\begin{proposition}\label{prop:even-perfect-limit}
For every node $r$ and width $s\ge1$, the minimum level of
$\mathcal V_{r,s}$ is $s$ and the crystal is perfect of that level.
For $x\otimes y\in\mathcal V_{r,s}$, write the theta function of
the first factor as $b^{\mathbf m}\chi_p$, and use $d$ and $\mathsf T_{\mathrm g}$
for that type-$A$ seed. The level at this vertex is
\begin{equation}\label{eq:even-vertex-level} \ell(x\otimes y)=s+d(\mathsf T_{\mathrm g}(p)) +\sum_{j\in\Z/(2n)}[\varepsilon_j^A(y)-\varphi_j^A(x)]_+ .\end{equation}
For a dominant string weight $\mathbf q=(q_0,\ldots,q_n)$ of
level $s$, so that $2q_0+2\sum_{0<i<n}q_i+q_n=s$, define
\[ \mu_0=2q_0,\qquad \mu_n=q_n,\qquad \mu_i=\mu_{2n-i}=q_i\quad(0<i<n). \]
The minimal element of $\mathcal V_{r,s}$ with string weight
$\varepsilon=\mathbf q$ is
$m_r(\mu)\otimes m_{2n-r}(\pi_r\mu)$, and its $\varphi$ is also
$\mathbf q$. As $s$ varies, these perfect crystals form a coherent
family. Its limit is the component of $0\otimes0$ under
\eqref{eq:even-folding} in the tensor product of the two type-$A$
limits of Proposition~\ref{prop:theta-common-limit}.
\end{proposition}

\begin{proof}
The level-$s$ perfectness and the bijection on minimal elements
are known in the ordinary numbering
\cite[Theorem~1.2 and Proposition~4.9]{FOSPerfect}.
For $n=1$ they follow directly from Section~\ref{sec:even-rank-one}
and \cite[(2.3)]{KangA2}.
Reversing colors as in \cite[Section~2.2]{OSSVirtual} gives the
comarks used here. By alignment, the twisted level is the sum of
the ambient raising lengths. For $n=1$ this follows directly from
the formula for $J$ in Section~\ref{sec:even-rank-one}. Indeed,
at $(p,q)=J(x^ay^bz^c)$ we have
$\varepsilon_0^A=s-p+[s-p-q]_+=2Y$ and
$\varepsilon_1^A=p+[p+q-s]_+=b$.
Now sum the tensor rule
$\varepsilon_j^A(x\otimes y)=\varepsilon_j^A(x)
+[\varepsilon_j^A(y)-\varphi_j^A(x)]_+$
and apply \eqref{eq:theta-degree-level} to $x$ with $L=1$.
This gives \eqref{eq:even-vertex-level}.

Equality with $s$ holds precisely when $x$ is minimal and
$\varepsilon^A(y)\le\varphi^A(x)$. The coordinate sums are then
at least $s$ on the left and exactly $s$ on the right. Thus $y$
is minimal and $\varepsilon^A(y)=\varphi^A(x)$.
Corollary~\ref{cor:theta-minima} gives the unique ambient minimizer
with $\varepsilon^A=\mu$. It belongs to $\mathcal V_{r,s}$ by the
twisted bijection, and $\varphi^A(y)=\pi_{2n-r}\pi_r\mu=\mu$.

For each such $\mathbf q$ subtract $\mu$ and $\pi_r\mu$ from the
opposite $g$-vectors of the two factors, respectively. By
Proposition~\ref{prop:theta-common-limit} this lowers both $\varphi^A(x)$ and
$\varepsilon^A(y)$ by $\pi_r\mu$, so the tensor rule selects the
same factor at every step of a folded arrow, including ties.
The tensor rule then subtracts $\mu$ from both ambient string
weights of the pair, leaving their difference unchanged.
Dividing by the folding factors gives the string functions of
$T_{\Lambda(\mathbf q)}\otimes\mathcal V_{r,s}
 \otimes T_{-\Lambda(\mathbf q)}$ in the twisted datum.
The map is injective and sends the minimal pair to $0\otimes0$.
By connectedness its image lies in the stated component.

Conversely, expand any finite folded path from $0\otimes0$ into
ambient steps. Take $\mu_j=2N$ at every node, so $s=4nN$ and
$\pi_r\mu=\mu$. For large $N$, adding $\mu$ to both factors
makes every vertex regular and all required string lengths positive
before each step. The tensor rule selects the same factors, so
the translated path starts at the minimal pair and has all its
folded vertices in $\mathcal V_{r,s}$. Subtracting $\mu$ preserves
alignment since $\mu$ is constant on each orbit and $\mu_0$ is even.
Every finite path therefore lies in one image, so the images cover
the component. The crystal axioms and commutation within each
interior orbit follow from the finite crystals. This proves
coherence \cite[Definition~5.2]{KKHead}.
\end{proof}

Kang and Kashiwara's condition \cite[(5.4)]{KKHead} now follows.
At every positive level $\varepsilon\circ\varphi^{-1}$ is induced
by $\Lambda_i\mapsto\Lambda_{\pi^{-1}(i)}$ in the untwisted and
transposed cases (Corollaries~\ref{cor:theta-minima} and~\ref{cor:dual-perfect-limit})
and by the identity in $A_{2n}^{(2)}$ (Proposition~\ref{prop:even-perfect-limit}).

\clearpage
\part{Schubert geometry, spectral seeds, and reddening}\label{part:charts}

\section*{Guide by affine type}\label{guide:types}
For an untwisted node \(r\), let \(M\) be the coefficient of
\(\alpha_r\) in the highest root. Section~\ref{supp:app:framed-bundle-pencil}
computes the Poisson pencil. At evaluation nodes (\(M=1\)), including
every node of finite type \(A_n\), the word seed already admits
reddening (page~\pageref{proof:all-node-reddening}). For \(M>1\)
Section~\ref{sec:translation-charts} computes the boundary residue,
and Theorem~\ref{supp:thm:next-common-spectral-seed} transfers
reddening from the spectral seed.

\emph{Types \(D,E\).} Sections~\ref{supp:app:simply-laced} and~\ref{sec:de-charts}
give the exchanges and current charts. The proof of spectral
reddening begins on page~\pageref{proof:de-spectral-reddening}.
Lemma~\ref{supp:de:lem:relative-word-extension} treats minuscule
chambers. For node \(5\) of \(E_7\) see also
page~\pageref{proof:first-minuscule-chamber}.

\emph{Types $B,C,F_4,G_2$.} Sections~\ref{supp:app:weighted}
and~\ref{sec:weighted-charts} give the exchanges and current charts.
For reddening see Proposition~\ref{supp:prop:ordinary-branch-completion}
for ordinary branches, Theorem~\ref{supp:thm:uniform-double-bond} for a
double bond, Section~\ref{proof:G2-spectral-reddening} for the triple
bond and Lemma~\ref{supp:lem:odd-B-chamber-reddening} for odd $r>1$ in $B_n$.

\emph{Twisted types.} Sections~\ref{subsec:transposed-seed-recipe}
and~\ref{sec:kr-dual} use the ambient types in
Table~\ref{tab:transposed-nodes}. In \(A_{2n}^{(2)}\),
Sections~\ref{sec:normal-model} and~\ref{supp:app:even-demazure}
give the geometry, and Sections~\ref{subsec:even-folding-recipe}
and~\ref{sec:even-transfer} give the folding.

\setcounter{secnumdepth}{4}
\section{Schubert geometry and source translation}\label{sec:schubert-geometry}
We prove the even twisted case of Proposition~\ref{prop:kr-demazure-period},
then compute the Poisson pencil and boundary residue in untwisted type.

\subsection{The Demazure realization in type \texorpdfstring{$A_{2n}^{(2)}$}{A2n(2)}}
\label{supp:app:even-demazure}

In the fixed-point realization with finite part \(B_n\), normalize
\((\epsilon_i,\epsilon_j)=\delta_{ij}\). Since \(\Lambda_0(c_{\mathrm{aff}})=2\),
the first parameter in Fourier and Kus's \(D(1,\lambda)\) corresponds
to level two. Let \(\lambda_r=p_r\omega_r=2(\epsilon_1+\cdots+\epsilon_r)\)
and use the word \(w_{n,r}\) of \eqref{eq:origin-even-word}.

\begin{proposition}\label{supp:prop:even-demazure}
For $1\le r\le n$ and $\ell\in\Z_{\ge0}$, there is an isomorphism
of graded current modules
\begin{equation}\label{supp:eq:even-demazure}
 K_{r,\ell p_r}\simeq
 V_{w_{n,r}}\bigl(\ell(\Lambda_0+r\delta_{\mathrm{aff}})\bigr).
\end{equation}
The expression for $w_{n,r}$ is reduced, has length
$r(2n+1-r)$, and is minimal modulo the stabilizer of
$\Lambda_0$. The isomorphisms preserve cyclic vectors and
their tensor maps.
\end{proposition}

\begin{proof}
On a weight \(\Lambda_0+\sum_i x_i\epsilon_i+q\delta_{\rm aff}\),
\(s_i\) interchanges \(x_i,x_{i+1}\) for \(1\le i<n\), \(s_n\) negates
\(x_n\), and \(s_0\) sends \((x_1,q)\) to \((2-x_1,q+x_1-1)\).
Apply \(w_{n,r}^{-1}\) to \(\Lambda_0-\lambda_r\).
The initial \(r(n-r)\) swaps move its \(r\) entries \(-2\) to the
right. Each descending cycle negates the last \(-2\), moves it to the
first position, and applies \(s_0\), which replaces it by zero and
increases \(q\) by one. The result is \(\Lambda_0+r\delta_{\rm aff}\).
At each step the weight pairs negatively with the corresponding
simple coroot. Thus the word is reduced and minimal in its coset,
with length \(r(n-r)+r(n+1)=r(2n+1-r)\). For arbitrary finite
coordinates the swaps move the first \(r\) entries to the end in
order, and the cycles return them to the front with \(2\) added to
each. Thus on finite coordinates at level two, \(w_{n,r}\) translates
by \(-\lambda_r\), as used in Proposition~\ref{prop:kr-boundary-coroot}.

Consider the Demazure module on the right of
\eqref{supp:eq:even-demazure} for $\ell=1$. Its extremal generator
has affine weight $\Lambda_0-\lambda_r$. Finite antidominance makes the module $\g$-stable.
Together with its affine Borel stability, this gives stability under
$\tc$ \cite[Section~4.1]{FK}. Applying the finite longest element gives
a cyclic vector $v$ of affine weight $\Lambda_0+\lambda_r$.
For a real current root of finite weight $-\beta$ and current
degree $j$, the defining relations give nilpotence exponent
\[ 1+\max\{0,\langle\lambda_r,\beta^\vee\rangle -4j/(\beta,\beta)\} \]
on $v$ \cite[Corollary~4.3.1]{FK}, with
$\beta^\vee=2\beta/(\beta,\beta)$ even for twice a short root.
For $\xi_r$ the difference inside the maximum is $2-4/2=0$ for
$r<n$ and $4-4=0$ for $r=n$. The remaining relations in
\eqref{eq:kr-presentation} follow from the same presentation.
Thus $v_{p_r}\mapsto v$ gives a surjection from $K_{r,p_r}$.

The pairwise orthogonal real roots
\(\gamma_i=\delta_{\rm aff}-2\epsilon_i\), \(1\le i\le r\),
all have coroot pairing \(-1\) with \(\Lambda_0+\lambda_r\).
Reflecting in any one leaves the other pairings unchanged. The root
strings along \(\gamma_r,\ldots,\gamma_1\) therefore give nonzero
extremal vectors of dominant finite weights
\(2(\epsilon_1+\cdots+\epsilon_{r-j})\), \(0\le j\le r\).
Each vector is highest for \(\g\). These weights exhaust the
multiplicity-free list \eqref{eq:normal-weights} for \(m=p_r\),
so the surjection is an isomorphism.
By Section~\ref{sec:normal-model} the Veronese of index $p_r$ is
generated by $K_{r,p_r}^*$. Dualizing multiplication embeds
$K_{r,\ell p_r}$ into $K_{r,p_r}^{\otimes\ell}$ with cyclic vector
$v_{p_r}^{\otimes\ell}$, recovering \cite[\S3.4(ii)]{CM} in these
degrees. The integrable Cartan embedding identifies the Demazure
module with the same cyclic submodule. The identifications preserve
the tensor maps since they agree on cyclic vectors.
\end{proof}

\subsection{The Poisson pencil on framed Borel bundles}
\label{supp:app:framed-bundle-pencil}

Let $G$ be a connected semisimple group with opposite Borel
subgroups $B_\pm$ and common Cartan subalgebra $\h$. Write
$\mathfrak n_\pm$ for the nilpotent radicals of their Lie algebras
and fix a dominant coweight $\lambda$.
In the negative-Borel model of the cell let
$m_\alpha=\langle\alpha,\lambda\rangle$ and
\[ \mathfrak n_\lambda =\bigoplus_{\alpha>0}\bigoplus_{j=0}^{m_\alpha-1} \C f_\alpha u^j, \qquad N_\lambda=\exp(\mathfrak n_\lambda). \]
Here $f_\alpha$ is a nonzero root vector of weight $-\alpha$.
The sum for a root with $m_\alpha=0$ is empty.
Brackets stay in this space because
\(j+k<m_\alpha+m_\beta=m_{\alpha+\beta}\) whenever \(\alpha+\beta\)
is a root, and increasing root height gives nilpotence.
The framed Borel-bundle cell has representatives
$n(u)u^{-\lambda}$, with $n\in N_\lambda$.

\begin{proposition}\label{supp:prop:framed-bundle-pencil}
The rational and trigonometric Poisson tensors on
$N_\lambda$ form a regular compatible pencil. If
$\Psi_a$ is the action on functions induced by source
pullback $u\mapsto u-a$, including the based normalization,
then
\[ \Psi_a\Pi_{\mathrm{tr}} =\Pi_{\mathrm{tr}}+a\Pi_{\mathrm{rat}}, \qquad \Psi_a\Pi_{\mathrm{rat}}=\Pi_{\mathrm{rat}}. \]
More generally, this pencil is natural under affine changes
of the source coordinate fixing infinity.
\end{proposition}

\begin{proof}
We first construct the tensor on transition functions and show
that it descends through changes of trivialization. We then compare
it with the loop-group tensor on the Schubert cell.

Normalize \((e_\alpha,f_\alpha)=t_\alpha=2/(\alpha,\alpha)\).
In the quadratic double \(\mathfrak d=\g\oplus\h\) with form
\((x,y)_\g-(h,k)_\h\) on pairs \((x,h),(y,k)\), the subalgebras
\[ \mathfrak l=\{(x_-+h,h):x_-\in\mathfrak n_-,\ h\in\h\}, \qquad \mathfrak l'=\{(x_++h,-h):x_+\in\mathfrak n_+,\ h\in\h\} \]
are complementary Lagrangians, and \(\mathfrak l\) integrates to \(B_-\).
For dual bases \(a_i\in\mathfrak l\) and \(a^i\in\mathfrak l'\), set
\(r_{\mathfrak d}=\tfrac12\sum_i a_i\wedge a^i\).
The right-trivialized Poisson tensor of the double on \(B_-\) is
\(\rho(b)=\Ad_b^{\otimes2}r_{\mathfrak d}-r_{\mathfrak d}
\in\bigwedge^2\mathfrak l\)
\cite[Sections~1.3B, 1.4B and~2.2]{ChariPressley}.
Torus invariance of \(r_{\mathfrak d}\) gives \(\rho(u^{-\lambda})=0\).

We work on the component of the framed-bundle quotient
\[ B_{-,1}[[u^{-1}]]\backslash B_-((u^{-1}))/B_-[u] \]
represented by $n(u)u^{-\lambda}$, where $n\in N_\lambda$ and
the subscript $1$ denotes loops equal to the identity at infinity.
As in Lemma~\ref{lem:untwisted-framed-borel-cell}, normalization
first removes the torus factors on the two charts, then eliminates
the unwanted root coefficients in order of increasing height.

For $p(u)=cu+d$ consider the right-trivialized skew kernel
\[ K_p(b)=p(u)\rho(b(u))\delta(u,v),\qquad \delta(u,v)=\sum_{k\in\Z}u^kv^{-k-1}. \]
The formal delta satisfies $f(u)\delta=f(v)\delta$ for any
Laurent series at infinity. Thus the cocycle identity for $\rho$
gives $K_p(bh)=K_p(b)+(\Ad_{b(u)}\otimes\Ad_{b(v)})K_p(h)$.
We show that the kernel descends to the quotient.

For left multiplication by a based loop $h$ at infinity, the extra
term is $K_p(h)$. As $\rho(h)$ has strictly negative powers of $u$,
every term of $K_p(h)$ has total degree at most $-1$.
At least one factor is therefore tangent to the left orbit.
For right multiplication by $h\in B_-[u]$, the extra term is
the conjugate of $K_p(h)$ by $b$. Now $\rho(h)$ is polynomial,
so each term has total degree at least $-1$ and at least one
power is nonnegative. After conjugation that factor is tangent
to the right orbit. Both extra terms thus project to zero.
We denote the resulting bivector by $\Pi_p$.

To compute the quotient tensor, let $Q$ denote polynomial part
and let
$P_\lambda:\mathfrak l[u]\to\mathfrak n_\lambda$
be the projection in
\[ \mathfrak l[u]=\mathfrak n_\lambda \oplus\Ad_{u^{-\lambda}}\mathfrak l[u]. \]
We regard $\mathfrak n_\lambda$ as a subspace of the
first summand of $\mathfrak d$. Extend $P_\lambda$
by zero on $\mathfrak l'[u]$. At $b=n(u)u^{-\lambda}$ we identify $T_n N_\lambda$
with $\mathfrak n_\lambda$ by left translation.
The differential of based normalization is
\begin{equation}\label{supp:eq:normalization-differential}
 D_n=P_\lambda\Ad_{n^{-1}}Q.
\end{equation}
Indeed, differentiating \(b=b_\infty n u^{-\lambda}b_0\) at normalized
factors gives
\(\dot b b^{-1}=\xi_\infty+\dot n n^{-1}+\Ad_{n u^{-\lambda}}\xi_0\),
where \(\xi_\infty\in u^{-1}\mathfrak l[[u^{-1}]]\) and
\(\xi_0\in\mathfrak l[u]\). Polynomial part kills \(\xi_\infty\), and
\(P_\lambda\Ad_{n^{-1}}\) kills the last term and returns \(n^{-1}\dot n\).

Only finitely many terms contribute to the projection.
Indeed, $D_n$ kills negative powers and also powers of degree
at least $\max_{\alpha>0}m_\alpha$, since $n^{-1}$ is polynomial.
At any other representative, conjugation by a fixed Laurent loop
at infinity increases exponents by a bounded amount. Thus each
exponent of a contributing pair is bounded below. Their sum is
bounded above by the total degree bound on $K_p$.
At the normalized representative the calculation reduces to a
divided difference. For any polynomial tensor $H(u)$,
\begin{equation}\label{supp:eq:polynomial-delta-projection}
 (Q\otimes Q)\bigl(H(u)\delta(u,v)\bigr)
      =\frac{H(u)-H(v)}{u-v}.
\end{equation}
For $H(u)=u^j H_0$ the surviving terms sum to
$\sum_{k=0}^{j-1}u^{j-1-k}v^k H_0$, with empty sum for $j=0$.

Since $\rho(u^{-\lambda})=0$, multiplicativity gives
$\rho(nu^{-\lambda})=\rho(n)$ in right-trivialized
coordinates. Equations \eqref{supp:eq:normalization-differential}
and \eqref{supp:eq:polynomial-delta-projection} therefore give
\begin{equation}\label{supp:eq:framed-divided-difference}
 \Pi_p(n)
 =(P_\lambda\otimes P_\lambda)
 (\Ad_{n(u)^{-1}}\otimes
  \Ad_{n(v)^{-1}})
 \frac{p(u)\rho(n(u))-p(v)\rho(n(v))}{u-v}.
\end{equation}
This formula is polynomial in the coordinates of $n$, so
$\Pi_p$ is regular on the cell.

Write \(\Omega_{\mathfrak d}\) for the Casimir. In the \(p(u)\) term
of \eqref{supp:eq:framed-divided-difference}, substitute
\(r_{\mathfrak d}=\tfrac12\Omega_{\mathfrak d}-\sum_i a^i\otimes a_i\);
in the \(-p(v)\) term use
\(r_{\mathfrak d}=\sum_i a_i\otimes a^i-\tfrac12\Omega_{\mathfrak d}\).
For example, conjugating the first factor of
\(\Ad_{n(u)}^{\otimes2}(a^i\otimes a_i)\) back by
\(n(u)^{-1}\) leaves \(a^i\), which \(P_\lambda\) kills.
The same argument applies in the second slot of the \(-p(v)\)
term. By Casimir invariance, we may therefore replace the divided
difference in \eqref{supp:eq:framed-divided-difference}, before
conjugation and projection, by
\((p(u)+p(v))\Omega_{\mathfrak d}/(2(u-v))-c r_{\mathfrak d}\).
The auxiliary Cartan summand is fixed by \(n\) and killed by \(P_\lambda\).
With the above normalization the resulting kernel on \(\g\) is
\[ \mathcal R_p(u,v)=\frac{p(u)+p(v)}{2(u-v)}\Omega_{\g} +\frac c2\sum_{\alpha>0}t_\alpha^{-1}e_\alpha\wedge f_\alpha . \]

Here the division by \(u-v\) is understood after conjugation and
projection to negative root spaces in both factors. At \(u=v\)
the Casimir is unchanged by simultaneous conjugation and has zero
projection. Thus the numerator is divisible by \(u-v\) before we
extract the prescribed coefficients.

To compare with the ambient brackets, let $t=u^{-\lambda}$
in the negative-Borel chart and $x_\lambda=tG[u]$ in the
polynomial-loop model of the thin Grassmannian inside
$G((u^{-1}))/G[u]$ \cite[\S\S2B--2C]{w-KWWY}. For a polynomial loop $g$,
write $\Ad_g^{\otimes2}=\Ad_{g(u)}\otimes\Ad_{g(v)}$.
With our sign on the homogeneous space, the right-trivialized
multiplicative tensor on the acting group is
\begin{equation}\label{supp:eq:cell-coboundary}
 C_p(g)=\mathcal R_p-\Ad_g^{\otimes2}\mathcal R_p .
\end{equation}
For \(p=1\), pairing \(u^j\) with \(u^{-1-j}\) at infinity gives the
rational kernel \(\Omega_\g/(u-v)\) of
\cite[\S2C and Proposition~2.13]{w-KWWY}. Our coboundary uses
\(r^R-r^L\). For \(p=u\) we obtain the trigonometric kernel of
\cite[(4.11)]{w-FKR}. The positive and negative modes give the
rational representative
\[ -\frac12\left(\frac{u/v}{1-u/v}-\frac{v/u}{1-v/u}\right)\Omega_\g=\frac{u+v}{2(u-v)}\Omega_\g . \]
The pole cancels in the coboundary. Passing from the negative
to the positive Borel as in Lemma~\ref{lem:untwisted-framed-borel-cell}
reverses the finite skew term, giving
\(-\tfrac12\sum_{\alpha>0}t_\alpha^{-1}e_\alpha\wedge f_\alpha\).
At the standard flag coset the unrotated skew root pairs project to zero,
since each has a positive affine root in the parahoric. Thus left root
fields give this normalization under the equivariant flag identification.

At \(x_\lambda\) the ambient tensor is the projection of
\(\Ad_{t^{-1}}^{\otimes2}\mathcal R_p-\mathcal R_p\).
Torus conjugation multiplies opposite root factors by
\((u/v)^{\pm m_\alpha}\), so the diagonal pole cancels.
The resulting Laurent monomials have total degree \(-1\) for \(p=1\)
and \(0\) for \(p=u\). Each therefore has a nonnegative power in at
least one slot and projects to zero, both modulo \(\g[u]\) and in the
thin model modulo \(\g[[u]]\).

By multiplicativity the orbit map \(g\mapsto gx_\lambda\) now pushes
\eqref{supp:eq:cell-coboundary} to the ambient tensor. Its polynomial
stabilizer has Lie algebra
\(\h[u]\oplus\bigoplus_{\alpha>0}
(e_\alpha\C[u]\oplus f_\alpha u^{m_\alpha}\C[u])\),
so the tangent projection at \(x_\lambda\) is \(P_\lambda\).
In left-trivialized coordinates at \(nx_\lambda\) the pushforward is
\[ (P_\lambda\otimes P_\lambda) \bigl(\Ad_{n^{-1}}^{\otimes2}\mathcal R_p-\mathcal R_p\bigr). \]
Each summand of \(\mathcal R_p\) has a positive-root or Cartan factor.
Only the conjugated term survives projection to negative-root modes
\(f_\alpha u^j\), \(0\le j<m_\alpha\), giving
\eqref{supp:eq:framed-divided-difference}. Hence \(\Pi_1\) and \(\Pi_u\)
are the rational Grassmannian and standard flag tensors on the cell.
In particular, $\Pi_u$ is Poisson.

Let $S$ denote substitution $u\mapsto su+h$ on loops, where
$s\ne0$. It preserves both groups of changes of trivialization.
The identity $\delta(su+h,sv+h)=s^{-1}\delta(u,v)$ follows from homogeneity
and $(\partial_u+\partial_v)\delta=0$, expanding at infinity.
Thus $S$ pushes the kernel for $p$ to that for $p(su+h)/s$.
This identity descends through normalization. The action on
functions is pullback, so for $s=1$ and $h=-a$ the transported
bracket is $\Psi_a\Pi_p=\Pi_{p(u+a)}$.
Taking $p=u$ and $p=1$ gives the two asserted identities.
By linearity, $\Pi_{cu+d}=c\Psi_{d/c}\Pi_u$ when $c\ne0$.
Jacobi is polynomial in $c,d$, so it holds also at $c=0$.
This proves compatibility.
\end{proof}

\subsection{The boundary charts for source translation}\label{sec:translation-charts}
In the notation of the translated seed, \(w=s_rv\) is a reduced
word, \(\tau\) is the Schubert section, and \(\eta=F_r\tau\).
On the chart \(\eta\ne0\) we use \(t=\tau/\eta\) and the coordinates
on \(U(v)\). Write \(J\) for infinitesimal source translation.
We first prove the two assertions about word seeds. From
Proposition~\ref{prop:boundary-residue-root-action} onward we assume
$M>1$.

\begin{proof}[Proof of Lemma~\ref{lem:boundary-prefix-normalization}]
Write the open-cell representative as
$n_w=x_r(z)\dot s_r n\dot s_r^{-1}$, with
$n\in U(v)$. In the rank-one subgroup we choose the
standard representatives, so that
\[ x_r(z)\dot s_r =y_r(z^{-1})h_r(z)x_r(-z^{-1}). \]
Factor $x_r(-z^{-1})n=n^{(z)}q^{(z)}$, with
$n^{(z)}\in U(v)$ and $q^{(z)}\in U^v$, and set
$n_b=h_r(z)n^{(z)}h_r(z)^{-1}$.
The Schubert point consequently has coordinates
$y_r(t)n_b\dot vP$, where $t=z^{-1}$.
The homogeneous coordinate changes from $\tau$ to $\eta=z\tau$.
These are coordinates on the whole open set $\eta\ne0$. Indeed,
$\tau$ is a highest vector of $r$-weight one, so $\dot s_r$ interchanges
$\tau$ and $F_r\tau$ up to scalars. Its translate of the open
Schubert cell is $U_{-\alpha_r}U(v)\dot vP/P$, with the two
factors parametrized by $t$ and $n_b$.
Since $F_rt=1$ and the root subgroup acts on the first factor,
$F_r=\partial_t$ and $\eta,n_b$ are invariant.

Fix $k\ge2$ and write $i=i_k$. Let $\ell_i$ extract the
highest-weight coordinate in the fundamental module of highest
weight $\Lambda_i$. The rank-one identity gives
$\ell_i x_r(z)\dot s_r=z^{\delta_{ir}}\ell_i x_r(-z^{-1})$.
Since the inversion set of $v_k$ lies in that of $v$, every root
of $U^v$ remains positive under $v_k^{-1}$. Thus $q^{(z)}$ fixes
the extremal vector of weight $v_k\Lambda_i$ and
\[ D_{\Lambda_i,s_rv_k\Lambda_i}(n_w) =z^{\delta_{ir}} D_{\Lambda_i,v_k\Lambda_i}(n^{(z)}) =z^{\nu_k}D_{\Lambda_i,v_k\Lambda_i}(n_b). \]
Conjugation by $h_r(z)$ gives the last exponent
$\delta_{ir}-\langle\Lambda_i-v_k\Lambda_i,\alpha_r^\vee\rangle
=\nu_k$. The last minor is nonzero at the generic boundary point
because $n_b$ varies freely in $U(v)$. Thus the prefix function has
exact pole order $\nu_k$ along $\tau=0$. Multiplying by $\tau^{\nu_k}$
gives \eqref{eq:boundary-prefix-normalization}.

Deleting the first position removes only its predecessor entry
from the remaining exchange rows, giving the word matrix for $v$.
Homogeneity fixes the powers of $\eta$, which cancel under
\eqref{eq:boundary-prefix-normalization}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:boundary-reversal-normalization}]
By Corollary~\ref{cor:kr-origin-cluster}, freezing $\eta$ leaves
the $\tau$-column zero. It stays zero under mutation. Homogenizing
the cell exchanges by $\eta$ therefore gives the required mutations
in the Cox seed, with every coordinate except $\tau$ fixed by $F_r$.
Now apply \cite[Lemma~4.9]{FeiSchubert} to $v$. It identifies the
reversed minors under $\iota_v$, preserves the terminal indices and
gives the stated sign of the exchange matrix.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:boundary-residue-root-action}]
\phantomsection\label{proof:boundary-residue}
In the chart of Lemma~\ref{lem:boundary-prefix-normalization} write
\[ g(t,n;u)=x_{-r}(t)n(u)\dot s_r u^\lambda,\qquad n\in U(v). \]
The first positive coordinate on $\tau\ne0$ is $1/t$. Here
$F_r=\partial_t$, and $t=0$ gives the boundary chart with
coordinates $n$ and $\eta^{\pm1}$.

Applying \(s_r\) to the inversion roots of \(w\) other than
\(\alpha_r\) gives those of \(v\). Their finite parts remain positive
and differ from \(\alpha_r\). Thus \(n(u)\) is a polynomial loop in
the unipotent radical of the minimal parabolic for \(r\), which the
finite rank-one subgroup at \(r\) normalizes.

In the positive-Borel chart write $g=n_+(u)u^\lambda$.
Substitution $u\mapsto u-a$ gives the infinitesimal variation
$-\partial_u g$. Its right logarithmic derivative has only one
negative term, $-u^{-1}\Ad_{n_+(0)}\lambda$. Removing this term
by a based change of trivialization gives, modulo the right stabilizer,
\[ Jg=-\partial_u g+u^{-1}\zeta g,\qquad \zeta=\Ad_{n_+(0)}\lambda. \]
Equivalently, on the positive unipotent factor we have
\[ Jn_+=-n_+'+u^{-1}\bigl(\zeta n_+-n_+\lambda\bigr). \]

Set $\lambda'=s_r\lambda=\lambda-\alpha_r^\vee$.
The rank-one Gauss identity gives
\begin{equation}\label{supp:eq:boundary-framing-residue}
 \zeta=\Ad_{x_{-r}(t)n(0)}
          \bigl(\lambda'-t^{-1}e_r\bigr).
\end{equation}
To verify this formula, use the factorization in
Lemma~\ref{lem:boundary-prefix-normalization}, with $z=t^{-1}$.
For a positive finite root $\gamma\ne\alpha_r$,
$\langle\gamma,\lambda'\rangle
=\langle s_r\gamma,\lambda\rangle\ge0$.
Thus the constant complementary factor has the form
$q^{(z)}(0)=x_r(-t)q_0$, where $q_0$ is generated by
roots of $\lambda'$-degree zero. Their groups commute with $x_r$,
since a root $\gamma+\alpha_r$ would have negative $\lambda'$-degree.
Thus $q_0$ centralizes $\lambda'$. The same Gauss factorization gives
\[ \zeta =\Ad_{x_{-r}(t)n(0)h_r(z)x_r(-t)}\lambda' =\Ad_{x_{-r}(t)n(0)}(\lambda'-tz^2e_r), \]
which is \eqref{supp:eq:boundary-framing-residue} because
$tz^2=t^{-1}$.

Substitute \eqref{supp:eq:boundary-framing-residue} into the
formula for $Jg$. In the $n$-coordinate the coefficient of $t^{-1}$
is represented by $-u^{-1}\Ad_{n(0)}e_r\,n$.
We may add $u^{-1}ne_r$, since this is tangent to the
right stabilizer of the partial-flag point. In fact,
\eqref{eq:boundary-residue-root} says that conjugating
$e_r/u$ by $\dot v^{-1}$ gives a nonzero multiple
of the finite root vector $f_{j_*}$. Since $j_*\ne q$,
this vector belongs to the Levi subalgebra of the right parabolic. The resulting polynomial vector field
is
\begin{equation}\label{supp:eq:boundary-dressing-field}
 \cB(n)=\frac{ne_r-\Ad_{n(0)}e_r\,n}{u}.
\end{equation}
The numerator has zero constant term. The regular part of
the calculation is
$-n'+u^{-1}(\Ad_{n(0)}\lambda'\,n-n\lambda')$.
The first coordinate $\eta/\tau$ is the constant
polynomial coordinate for the simple root $\alpha_r$.
Source translation fixes it, and hence fixes both $t$
and $\eta$. This proves the stated decomposition.

Let \(X=e_r/u\). The Gauss factorization for the right action is
\[ n\exp(sX)=b_-(s)n_s,\qquad n_s\in U(v),\quad b_-(s)\in U_-\cap\dot vU_-\dot v^{-1}. \]
Indeed, affine Chevalley transposition reverses loop degree. By
\eqref{eq:boundary-residue-root} it takes the left side to
\(\exp(s'e_{j_*})\iota_v(n)\), where \(s'/s\) is a fixed nonzero
scalar. On the right \(\iota_v(b_-(s))\) lies in the complementary
subgroup \(U_+\cap\dot v^{-1}U_+\dot v\) for \(U(v^{-1})\).
Thus the usual positive simple-root action gives this factorization
on the whole cell.

Since $n(u)$ is polynomial with positive finite roots, the
negative affine part of $\Ad_n X$ is $u^{-1}\Ad_{n(0)}e_r$.
This lies in the required complement. Indeed, before applying the
length-zero factor in $v^{-1}=\pi^{-1}t_\lambda s_r$, a root
$\gamma-\delta_{\rm aff}$ with $\gamma>0$ and $\gamma\ne\alpha_r$
acquires loop degree $-1-\langle\gamma,\lambda'\rangle<0$.
For $\gamma=\alpha_r$ it becomes $-\alpha_r$, and $\pi^{-1}$
preserves the sign in both cases. Thus
$\dot b_-=u^{-1}\Ad_{n(0)}e_r$ at zero, and
\(\dot n=nX-\dot b_-n\) gives exactly \eqref{supp:eq:boundary-dressing-field}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:boundary-commuting-flows}]
Choose a faithful matrix representation and expand
$n(u)=n_0+un_1+\cdots$. Set
\[ H=\Ad_{n_0}\lambda',\qquad X=\Ad_{n_0}e_r, \qquad Q=n_1n_0^{-1}. \]
In the proof of Proposition~\ref{prop:boundary-residue-root-action} we obtained
\[ \cA n=-n'+\frac{Hn-n\lambda'}u, \qquad \cB n=\frac{ne_r-Xn}u. \]
Taking their constant coefficients gives
\[ (\cA n_0)n_0^{-1}=-Q+[H,Q], \qquad (\cB n_0)n_0^{-1}=[Q,X]. \]
Since $[\lambda',e_r]=-e_r$, we have $[H,X]=-X$, and
the Jacobi identity yields
\[ \cA X+\cB H =[-Q+[H,Q],X]+[[Q,X],H]=0. \]
Substituting these identities in the commutator gives
\[ [\cA,\cB]n =-\frac{(\cA X+\cB H)n}{u} +\frac{([H,X]+X)n+n([e_r,\lambda']-e_r)}{u^2}=0. \]

On $R[(\tau\eta)^{-1}]$, the derivations $J$ and
$t^{-1}\cB$ are commuting locally nilpotent derivations.
Their difference $\cA$ is therefore locally nilpotent.
Since $\cA$ preserves
$\C[U(v)][\eta^{\pm1}]$, its restriction is locally nilpotent
as well.

The expression on the $\eta$-chart shows that $J$ has
at most a simple pole along $\tau=0$, and it is regular
on $\tau\ne0$. The distinct primes $\tau,\eta$ have no
common prime divisor, so these charts meet every prime divisor.
Normality gives $\cD=\tau J\in\Der(R)$. It is locally
nilpotent because $J\tau=0$ and $J$ is locally nilpotent
on $R[\tau^{-1}]$.

Here $F_r=\partial_t$, so
$\cD=\eta(t\cA+\cB)$ and $\cD^-=\eta\cA$.
These fields commute and annihilate $\tau,\eta$.
The commutator definition makes $\cD^-$ regular on $R$,
and its expression $\eta\cA$ makes it locally nilpotent.

Since the positive Borel acts by constant changes of framing,
$[E_r,J]=[H_r,J]=0$. Hence $[E_r,\cD]=0$ and $[H_r,\cD]=\cD$.
The field $\cD$ is nonzero. Indeed, on $n_+(u)=x_\theta(z u^{M-1})$
the formula for $J$ changes the coefficient of $u^{M-2}$ at rate
$z$. Derivations of degree one form a finite-dimensional rational module, as they
are determined by their values on finitely many homogeneous
generators. The highest weight-one vector $\cD$ therefore spans,
with $\cD^-=[F_r,\cD]$, a copy of the natural module.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:boundary-chart-completion}]
After inverting \(\tau\) and dividing out the Cartan degrees, both
paths give the cell exchanges transported by \(\Psi_a\). The
corresponding variables thus agree up to a power of \(\tau\), fixed
by their valuation zero since they are primes distinct from \(\tau\).
For \(y\ne b_*,\tau\) in the final origin seed, \(\cB y=0\), so
\(y_a=\Psi_a(y)=\exp(a\cA)y\) is regular by
Proposition~\ref{prop:translation-pole-degree}. It is \(F_r\)-invariant
and \(\ker F_r\) is factorially closed. Since \(F_r\tau=\eta\ne0\),
\(\tau\nmid y_a\), identifying \(y_a\) with the translated variable.
Since $\cB$ is locally nilpotent and fixes the variables other than
$b_*$, its monomial coefficient $Q$ is independent of $b_*$. Indeed,
a positive power of $b_*$ in $Q$ would make every iterate on $b_*$
nonzero. Thus $\cB^2 b_*=0$, and the active coordinate is
\begin{equation}\label{supp:eq:completed-boundary-section}
 b_{j_*}(a)=\tau\exp(a\cA)b_*+a\eta\exp(a\cA)Q.
\end{equation}

Write $Q=\eta^mQ_0$, with $Q_0$ a monomial
in the other coordinates of that seed, excluding
$b_*,\tau,\eta$. The derivation
$\Theta_r=-\eta^2\cB$ is regular. Therefore
$\eta^{m+2}Q_0=-\Theta_r b_*$ belongs to the Cox ring.
These coordinates are nonassociated primes, so
$m\ge-2$. Thus $p=\max(0,-m-1)$ is either zero or one.

Multiply \eqref{supp:eq:completed-boundary-section} by $\eta^p$
and restrict to $\tau=0$. This gives
\[ \eta^p b_{j_*}(a)-a\eta^{p+1}\exp(a\cA)Q=0. \]
The terms are monomials in the translated coordinates other than
$\tau$, up to scalars. Indeed, the second term is
$a\eta^{p+1+m}\exp(a\cA)Q_0$, with $p+1+m\ge0$, and contains
no $b_{j_*}(a)$. If $p=1$ then $m=-2$ and it contains no $\eta$
either. Thus the terms are coprime.

Let $A$ be the Laurent ring in these coordinates and
$S=\C[U(v)][\eta^{\pm1}]$. The binomial generates the kernel
of restriction $A\to\Frac S$ at $\tau=0$. In fact it solves for
$b_{j_*}(a)$, and the other coordinates have algebraically
independent restrictions because $\exp(a\cA)$ is an automorphism
of $S$. By \eqref{eq:exchange-contraction}, applied at $\tau$,
the same kernel is generated by the exchange polynomial.
The two binomials agree up to a Laurent unit. Since each has
coprime terms, this unit is a scalar.

After scalar normalization the new variable is $\tau'=\eta^p\exp(a\cA)b_*$,
whose factors are $F_r$-invariant. Applying
$F_r$ to \eqref{supp:eq:completed-boundary-section} gives
\[ F_r b_{j_*}(a)=\eta\exp(a\cA)b_* =\eta^{1-p}\tau'. \]
All other coordinates are fixed. Since $p\in\{0,1\}$,
this is a monomial and proves the assertion.
\end{proof}

\section{Spectral coordinates and first exchanges}\label{sec:spectral-exchanges}
To prove Theorem~\ref{thm:spectral-upper} we compute the boundary
strings and verify the hypotheses of Proposition~\ref{prop:volume-criterion}
for each spectral seed.

\subsection{The component chart and the boundary sections}\label{supp:de:sec:geometry}
\label{supp:de:subsec:geometric-pinning}
We use the spectral indexing of Section~\ref{sec:spectral-data}.
Recall that \(L=t_r\) and that the \(k_i\) are the comarks.
Write \(\lambda=\omega_r^\vee\) and take \(q=0\) when \(\mu=0\).
On \(Y_r=\overline{\deSeedGr}^{\lambda}\) the KR current \(x\otimes u^m\)
acts by \(\varsigma(x)\otimes u^m\) on points and contragrediently
on sections. By Proposition~\ref{prop:kr-demazure-period}, the section
ring of the basic line bundle \(\mathcal L\) is the Veronese algebra
\(S=R_r^{(L)}\). We measure degrees in \(R_r\), so the component
section \(c\) has degree \(L\).

\begin{proposition}\label{supp:de:prop:component-chart}
For \(\deSeedSl_r=\overline{\mathcal W}^{\lambda}_{\mu}\), there is
an isomorphism
\begin{equation}\label{supp:de:eq:component-chart}
 S[c^{-1}]=\C[c^{\pm1}]\otimes\C[U_\mu^-]\otimes\C[\deSeedSl_r].
\end{equation}
The last two factors have degree zero, with
\(\dim U_\mu^-=\langle2\rho,\mu\rangle\) and
\(\dim\deSeedSl_r=2\sum_i d_i\). If \(L=1\), the slice ring is factorial.
\end{proposition}
\begin{proof}
On the negative-loop stratum of type \(\eta\), the least energy is
\((\|\eta\|^2-\|\mu\|^2)/2\). The section \(c\), of KR weight
\(-\omega_q\) with \(\omega_0=0\), therefore selects the opposite
big cell at \(z^{w_0\mu}\) in the \(\mu\)-stratum.
The product chart of \cite[equations~(2.2), (3.1)]{de-KP} identifies
\(Y_r\setminus V(c)\) with \(U_\mu^-\times\deSeedSl_r\).
Indeed, \(U_\beta\) fixes \(z^\nu\) for
\(\langle\beta,\nu\rangle\le0\). The complementary radical is
trivial when \(\mu=0\) and abelian otherwise, since the radical
roots have coefficient one at \(q\) up to sign.
In the pinning of \eqref{de:eq:ward-matrices} the product map is
\((n,\xi)\mapsto\varsigma(n)v\xi\), where \(v=\dot w_0\) if
\(\mu\ne0\) and \(v=1\) otherwise. In type \(B\) with \(r\) odd,
\(w_0=-1\) transports the slice at \(z^{-\mu}\) to the one at \(z^\mu\).
Trivializing \(\mathcal L\) by \(c\) gives
\eqref{supp:de:eq:component-chart}. The slice dimension is
\(\langle2\rho,\lambda-\mu\rangle\). When \(L=1\), \(S=R_r\)
is factorial by Theorem~\ref{thm:kr-primitive-cox}, and factoriality
descends through polynomial and Laurent extensions.
\end{proof}

\paragraph*{The intertwining operators}
Write \(V_{\rm aff}(\Lambda)\) for the integrable highest-weight
module of affine weight \(\Lambda\). The simple current
\(J_k=V_{\rm aff}(k\Lambda_q)\) is the vacuum module if \(q=0\).
Fusion with \(J_{k_i}\) takes the module of highest weight
\(\Lambda_{\pi(i)}\) to that of highest weight \(\Lambda_i\).
Thus for each \(i\) the space of intertwining operators of type
\begin{equation}\label{supp:de:eq:boundary-intertwiner}
 \binom{V_{\rm aff}(\Lambda_i)}
       {J_{k_i}\quad V_{\rm aff}(\Lambda_{\pi(i)})}
\end{equation}
is one-dimensional \cite{de-DLM,de-CS,de-FF}. In odd type \(B\)
the twist sends the first Euclidean coordinate \(a\) to
\(k_i-a\) \cite[Corollary~2.9 and Propositions~2.12 and~5.1]{de-DLM}.
The Demazure embedding identifies \(K_{r,Lk_i}\) with a submodule
for the current algebra in \(J_{k_i}\) \cite[Theorem~4]{FL}.

Choose a nonzero intertwining operator \(\mathcal I_i\) of type
\eqref{supp:de:eq:boundary-intertwiner}. Let \(v_j\) be the highest
vector of \(V_{\rm aff}(\Lambda_j)\) and \(\ell_j\) its normalized
highest-coordinate functional. Define
\begin{equation}\label{supp:de:eq:boundary-definition}
 b_i(m)=\ell_i\bigl(\mathcal I_i(m,1)v_{\pi(i)}\bigr),
 \qquad m\in K_{r,Lk_i}.
\end{equation}
For homogeneous \(m\), only one mode can contribute to the
lowest-energy space of \(V_{\rm aff}(\Lambda_i)\), so evaluation at
one is algebraic.

\begin{proposition}\label{supp:de:prop:boundary-strings}\label{supp:w:prop:boundary}
The sections \(b_i\in(R_r)_{Lk_i}\) are algebraically independent
and pairwise nonassociated primes. We can normalize \(b_q=c\).
For the currents of \eqref{eq:spectral-currents} we have
\[ \rho_{E_j}(b_i)=\delta_{ji},\qquad \rho_{F_j}(b_i)=\delta_{j,\pi(i)},\qquad \wt(b_i)=\omega_{\pi(i)}-\omega_i . \]
\end{proposition}
\begin{proof}
The three lowest-energy spaces in
\eqref{supp:de:eq:boundary-intertwiner} are
\(U=V(k_i\omega_q)\), \(V=V(\omega_{\pi(i)})\) and
\(W=V(\omega_i)\), with \(U\subset K_{r,Lk_i}\).
Write \(x(n)=x\otimes u^n\). The Ward identity is
\[ [x(n),\mathcal I_i(m,z)]=\sum_{j\ge0}\binom nj z^{n-j}\mathcal I_i(x(j)m,z). \]
For \(m\in U\) only \(j=0\) contributes. If
\(\mathcal I_i(U,z)V=0\), commuting negative modes past
\(\mathcal I_i(U,z)\) gives vanishing on the whole second module.
The iterate identity then gives vanishing on the first module
as well, a contradiction. In the restriction to \(U\otimes V\),
positive modes kill the coefficient of least energy by the same
commutator formula. The zero modes make its image a finite
\(\g\)-submodule, so each highest vector in that image is affine
highest. Irreducibility of \(V_{\rm aff}(\Lambda_i)\) places the
image in degree zero and gives a surjection \(T:U\otimes V\to W\).

For each finite simple lowering generator \(f\), equivariance gives
\(\ell_i T(u,fw)=-\ell_i T(fu,w)\). If \(\ell_iT(U,v_{\pi(i)})\)
vanished, moving all lowerings to the first factor would give
\(\ell_iT(U,V)=0\), contradicting surjectivity. Thus \(b_i\ne0\).
For \(i=q\) the second module is the vacuum, so the creation
identity gives \(b_q=c\) after rescaling.

At \(z=1\) the zero modes give the finite weight and the bounds
\(\rho_{E_j}(b_i)\le\delta_{ji}\) for \(j>0\). Indeed \(e_j\)
kills \(v_{\pi(i)}\), and the \(j\)-string through \(v_i\) has
length \(\delta_{ji}\). Taking \(n=1\), \(x=f_\theta\) inserts
\(f_\theta(0)+f_\theta(1)\) in the first argument. This gives the
same bound at \(j=0\), since \(f_\theta(1)v_{\pi(i)}=0\) and
\(k_i-\langle\omega_i,\theta^\vee\rangle=\delta_{i0}\).

An element of \(R_r\) killed by all \(E_j\) is constant.
Indeed, each weight component is dominant of level zero, so all its
simple coroot pairings vanish. Lemma~\ref{lem:kr-rank-one-perfectness}
then gives invariance under every \(F_j\) as well. The resulting loop
invariance is current invariance by Lemma~\ref{lem:uniform-jet},
since \(t=1+u\) generates the jet algebra. By
Proposition~\ref{prop:primitive-cartan-invariants} the corresponding
function on the jet group is left invariant and hence constant.

Since \(b_i\) has positive degree, \(\rho_{E_i}(b_i)=1\).
In any factorization of \(b_i\), additivity of the nilpotence degrees
forces one factor to be killed by all \(E_j\). Thus \(b_i\) is prime
by factoriality. The raising lengths distinguish the sections.
Since \(\pi\) preserves comarks, the weight at every \(H_j=[E_j,F_j]\), including
\(H_0=-\theta^\vee\), is \(\delta_{j,\pi(i)}-\delta_{ji}\).
Lemma~\ref{lem:kr-rank-one-perfectness} gives the lowering orders.
Finally, if there were a nonzero polynomial relation \(P(b)=0\),
choose one of least total degree and take \(i\) with
\(\partial_iP\ne0\). Applying \(E_i\) gives
\((\partial_iP)(b)E_ib_i=0\), contradicting minimality.
\end{proof}

\paragraph*{The extremal matrix coefficient}
Keep \(U,V,W,T\) from the proof and choose a highest vector
\(a\in U\). The image \(T(a,V)\) is
nonzero by equivariance and generation of \(U\) from \(a\).
It is stable under the positive Borel, so it contains \(v_i\).
Consequently \(\ell_iT(a,-)\) selects the weight
\(\omega_i-k_i\omega_q\) in \(V\).

To compute \eqref{supp:de:eq:boundary-definition} on a cone point
\(c\,n\,g(z)e^\mu\), write \(\mathcal I_i^0(m)\) for
\(\mathcal I_i(m,1)\) restricted to \(V\) and projected to \(W\).
Here \(e^\mu\) spans the least-energy highest line, \(g(\infty)=1\)
and \(n\in U_\mu^-\). Write \(\varrho_V\) for the action on \(V\).
For \(m\ge1\) the iterate identity gives
\[ \mathcal I_i^0(x(-m)v)=(-1)^{m-1}\mathcal I_i^0(v)\varrho_V(x). \]
Indeed, the negative modes on the left disappear under projection
to \(W\), and only the zero mode acts on the right. The sign comes
from the \((m-1)\)st divided derivative of \(z^{-1}\) at one.
Iteration reverses the order of the factors, and
\((-1)^{m-1}=-(-1)^{-m}\) gives \(g(-1)^{-1}\) acting on \(V\).
The zero-mode rule contributes \(n^{-1}\) on the right, since
\(\ell_i\) is fixed by \(n\). Thus, up to scalar,
\begin{equation}\label{supp:de:eq:inverse-Ward}
 b_i/c^{k_i}=\ell_i T(a,K(1)v_{\pi(i)}),\qquad K(1)=g(-1)^{-1}n^{-1}.
\end{equation}
For \(\mu=0\), \(T\) is a scalar multiple of the identity on
\(V=W\) after identifying \(U\) with \(\C\). We obtain the principal
minors of \(g(-1)^{-1}\) for \(i>0\).

\subsection{The upper cluster algebra in types D and E}\label{supp:app:simply-laced}
Here \(L=1\), \(S=R_r\) and \(k_i=a_i\). By
\eqref{supp:de:eq:component-chart}, \(X_r=\Spec R_r\) has dimension
\(1+\langle2\rho,\lambda\rangle\). Write \(\deSeedUinv\) for the
upper cluster algebra with frozen variables inverted.

\subsubsection{Pole bounds and the final chambers}\label{supp:de:subsec:ward-loop}
The KR color \(i\) has geometric color \(\varsigma(i)\), with
\(\varsigma(0)=0\). We read coweight powers on a finite cover of
the loop parameter when a fundamental representation requires it.
The based loops lift uniquely with value one at infinity.
For \(\mu\ne0\), \(\bar g(z)z^{-\mu}\) is
bounded by \(\varsigma\lambda\) since opposition sends \(w_0\mu\)
to \(-\mu\) and \(W\) fixes \(\mu\). The least allowed exponent
in \(V(\omega_i)\) is
\(\langle w_0\omega_i,\varsigma\lambda\rangle=-\langle\omega_i,\lambda\rangle\).
Removing \(z^{-\mu}\) gives pole bounds \(d_i\) and
\(d_i+\langle\mu,\alpha_i\rangle\) on the columns of \(v_i\) and
\(f_iv_i\), respectively. In the neutral case \(\varsigma\lambda=\lambda\),
so inversion gives the same bounds.

In a nonneutral component the weight selected in
\eqref{supp:de:eq:inverse-Ward} is
\(\omega_i-a_i\mu=w_Lw_0\omega_{\pi(i)}\). For \(i\ne q\),
passing from \(K(1)\) to its inverse replaces \(V(\omega_{\pi(i)})\)
by its dual \(V(\omega_{\varsigma\pi(i)})\). Conjugating by \(W\)
gives \(\Ad(W)K(1)^{-1}=H\), so the coefficient is the last
chamber of color \(j=\varsigma\pi(i)\) in \eqref{de:eq:color-map}.
As \(\pi\) and \(\varsigma\) preserve the marks, the lift has degree
\(a_{\chi(j)}=a_j\). It has order zero at \(c\) by
Proposition~\ref{supp:de:prop:boundary-strings}.

\subsubsection{Frozen divisors and homogeneous lifts}\label{supp:de:sec:recognition}
The form \(\eta_\Sigma=\bigwedge_j\deSeeddlog x_j\wedge\bigwedge_i\deSeeddd b_i\)
of Proposition~\ref{prop:volume-criterion} changes sign under mutation.

\begin{lemma}\label{supp:de:lem:valuation-residue}
Let the frozen coordinates \(b_i\) be pairwise nonassociated
primes of a normal affine domain \(R\), and the mutable coordinates
units at each \((b_i)\). There \(\eta_\Sigma\) generates the
canonical module precisely when the other coordinates have
algebraically independent residues. If this holds at all \((b_i)\)
in one seed, it holds in every seed, and the order of any nonzero
Laurent polynomial at \((b_i)\) is its least \(b_i\)-exponent.
\end{lemma}
\begin{proof}
At \((b_i)\) the residue of \(\eta_\Sigma/b_i\) is a unit times
the wedge of the complementary differentials. In characteristic
zero this wedge detects algebraic independence. The valuation
is then the monomial valuation of the initial chart, and
\cite[Lemma~1.1 and its proof]{FeiSchubert} gives both assertions
under mutation.
\end{proof}

\begin{corollary}\label{supp:de:prop:polynomial-extension}
Under the hypotheses of Lemma~\ref{supp:de:lem:valuation-residue},
suppose \(\eta_\Sigma\) generates the canonical module at each
\((b_i)\). If \(R[(\prod_i b_i)^{-1}]=\deSeedUinv(\Sigma)\),
then \(R=\Up(\Sigma)\).
\end{corollary}
\begin{proof}
Normality recovers \(R\) by imposing nonnegative orders at the
omitted primes. These are exactly the inequalities defining the
polynomial upper algebra by \cite[Lemma~1.1]{FeiSchubert}.
\end{proof}

Call a function \emph{primitive at \(c\)} if its order at \((c)\) is zero.

\begin{lemma}\label{supp:de:lem:primitive-extension}
Let \(R\) be a normal affine domain and \(c\) a prime element. For
\(0\ne h\in R[c^{-1}]\), the lift \(h^\sharp=c^{-\ord_{(c)}h}h\)
belongs to \(R\) and is primitive at \(c\). If \(h\) is prime in
\(R[c^{-1}]\), then \(h^\sharp\) is prime in \(R\). For \(x\in R\)
with \(c\nmid x\), we have \((x)R[c^{-1}]\cap R=(x)\).
\end{lemma}
\begin{proof}
Normality gives \(h^\sharp\in R\) since it has no divisorial pole.
If \(c^ky=xz\) and \(c\nmid x\), then \(c^k\mid z\), proving
the contraction formula. For \(x=h^\sharp\) it contracts the prime
ideal generated by \(h\) to \((h^\sharp)\).
\end{proof}

\subsubsection{The residual seed and the integral matrix}\label{supp:de:sec:spectral}
We use the notation of Section~\ref{recipe:de}, writing
\(\deSeedpa(i)\) for the parent of \(i\) and omitting its
contribution at the root.

Choose a based representative locally. By the pole bounds in
Section~\ref{supp:de:subsec:ward-loop} we obtain
\(S_i^{\mathrm{op}},T_i^{\mathrm{op}}\) from the column of \(f_iv_i\)
by clearing the pole of order at most
\(d_i+\langle\mu,\alpha_i\rangle\). The rank-one identity is
\begin{equation}\label{supp:de:eq:shifted-QQ}
 Q_iT_i^{\mathrm{op}}-S_iS_i^{\mathrm{op}}
   =(T-c)^{\delta_{ir}}\prod_{j\sim i}Q_j.
\end{equation}
Indeed \(2d_i+\langle\mu,\alpha_i\rangle-\sum_{j\sim i}d_j=\delta_{ir}\).
For \(\mu\ne0\), write \(G_1[u^{-1}]\) for the loops equal to one
at infinity. The based stabilizer
\(G_1[u^{-1}]\cap u^{-\mu}G[[u]]u^\mu\)
consists of the commuting root groups of mode \(-1\) with
\(\langle\beta,\mu\rangle=1\), since \(\mu\) is minuscule.
It fixes \(v_i\) and can only add a multiple of the first column
to the second, leaving the determinant unchanged.

On the locus of distinct nonzero roots, write \(Q_i(T)=\prod_a(T-w_{i,a})\) and \(D_{i,a}=U_i(w_{i,a})\). Lagrange interpolation in \eqref{de:eq:moments}, followed by Cauchy--Binet, gives

\begin{equation}\label{supp:de:eq:subset-functions}
 \deSeedHH_{i,m}^{(\varepsilon)}
 =\sum_{\substack{J\subseteq\{1,\ldots,d_i\}\\|J|=m}}
 \frac{\prod_{a\in J}D_{i,a}w_{i,a}^{\varepsilon}}
      {\prod_{a\in J,\,b\notin J}(1-w_{i,b}/w_{i,a})}.
\end{equation}

\begin{proposition}\label{supp:de:prop:residual-upper}
\textup{(a)} At \(c=1\) the functions \eqref{de:eq:tree-functions}
and the active \(\varphi_i\), normalized as in
Section~\ref{sec:spectral-normalization}, form a seed
\(\Sigma_{\mathrm{res}}\) on \(\deSeedSl_r\). Its frozen variables
are the \(\varphi_i\), and its matrix is \(B^{\rm tr}\) with the
\(c\)-column deleted. The initial coordinates are pairwise
nonassociated primes and generate the rational function field.
Every first exchange variable is regular.

\textup{(b)} With \(P=\prod_{i\in I_+}\varphi_i\), we have
\[ \C[\deSeedSl_r]=\Up(\Sigma_{\mathrm{res}}),\qquad \C[\deSeedSl_r][P^{-1}]=\deSeedUinv(\Sigma_{\mathrm{res}}). \]
\end{proposition}
We prove \textup{(a)} in Section~\ref{supp:de:app:integral} and use it
to establish Theorem~\ref{thm:spectral-upper} in types \(D,E\).
We then deduce \textup{(b)} at the end of Section~\ref{supp:de:sec:global}.

\begin{lemma}\label{supp:de:lem:tree-lattice}
The matrix \(\mathsf A\) is unimodular. The matrix \(B^{\mathrm{tr}}\) is integral, has full row rank and primitive rows, and its principal part is skew-symmetric. Its right kernel is generated over \(\deSeedQ\) by a vector with \(c\)-entry one and \(|I_+|\) independent vectors whose entries at \(c\) and at all principal coordinates vanish.
\end{lemma}
\begin{proof}
The edge and framing characters give each \(\mathbf T_i\), hence
each \(\mathbf L_i\). Strip differences give \(\mathbf P_{i,m}\),
and subtracting \(\mathbf L_i\) gives \(\mathbf X_{i,m}\).
At \(m=d_i\) use the principal and subtree characters.
Consecutive differences invert \(\mathsf A\) over \(\Z\).
Take the skew form \(\mathsf J\) given by
\(\mathsf J(\mathbf p_{i,a},\mathbf x_{j,b})=\delta_{ij}\delta_{ab}\),
with other basis pairings zero up to skew-symmetry.
The character table gives
\(\mathsf D\mathsf J\mathsf A^{\mathsf T}=(I\mid0)\).
Thus \(B^{\rm tr}\) has an integral right inverse given by the
mutable columns of \(\mathsf A\mathsf J\mathsf A^{\mathsf T}\).
Its \(c\)-row is zero since \(\boldsymbol\zeta\) is in the radical,
so deleting the \(c\)-column of \(B^{\rm tr}\) preserves full rank
and primitivity. Also \(\mathsf D\mathsf J\mathsf D^{\mathsf T}\)
is the transpose of the principal part. The functional taking all
\(\mathbf p,\boldsymbol\zeta\) to one and all \(\mathbf x\) to
zero kills the directions, as does each single-color sum on
\(\mathbf x\). These independent functionals exhaust the kernel by rank.
\end{proof}

\paragraph{Chamber amalgamation}\label{supp:de:subsec:matrix-amalgamation}
For \(\mu\ne0\) each inversion root of \(w_Lw_0\) has coefficient
one at \(q\). A three-term braid would give two such roots and
their sum. Thus the word is \emph{fully commutative}, and commuting
adjacent letters simply interchanges their chamber coordinates.

\begin{proposition}\label{supp:de:prop:matrix-rank}
The resulting mutable rows are integral and primitive, and have full row rank. The number of variables is
\(2\sum_i d_i+b+1=\dim X_r\), of which exactly \(n+1\) are frozen.
\end{proposition}
\begin{proof}
For an initial principal coordinate of color \(i\), let \(Y_i\) be the first chamber of that color, and let \(X_j\) be the latest chamber of color \(j\) before it, or \(p_j\) if none has appeared. The word recurrence gives its row
\[ -[Y_i]+\sum_{j\sim i}[X_j]-\frac12\sum_{j\sim i}[p_j]. \]
Adding \eqref{de:eq:half-tree} contributes
\(\frac12\sum_{j\in\deSeedch(i)}[p_j]-\frac12[p_{\deSeedpa(i)}]\),
so all half-integers cancel. Between successive occurrences of one
color the same telescoping gives integral entries. Primitivity follows
from the horizontal unit entry at every nonfinal chamber, the unit
entry at \(Y_i\) for a shared principal coordinate, and
Lemma~\ref{supp:de:lem:tree-lattice} for the residual matrix.

Restrict a relation among the rows to the residual mutable
columns. By skew-symmetry the residual and principal coefficients,
extended by zero at \(c\), lie in \(\ker B^{\rm tr}\).
Thus the principal coefficients vanish by
Lemma~\ref{supp:de:lem:tree-lattice}. On the chamber columns the
remaining word rows have a triangular minor with unit successor
entries, as in Proposition~\ref{prop:schubert-cox}. The residual rows
are independent even without the \(c\)-column.

The tree contributes \(2\sum_i d_i\) variables including the
principals. The \(b\) chambers and \(c\) give the rest.
For \(\mu\ne0\) each finite color occurs and its last chamber is
frozen. For \(\mu=0\) the \(n\) principals are frozen instead.
\end{proof}

\subsubsection{Spectral coordinates and collisions}\label{supp:de:app:integral}
Work at \(c=1\). The empty tree gives a point. Otherwise write
\(u=T-1\). In the nonneutral case \eqref{de:eq:ward-matrices}
takes the base point to \(u^{-\mu}\) and the bound to
\(\varsigma\lambda\). Clearing the pole of
\(\bar g(u)u^{-\mu}v_i\) gives the Pl\"ucker vector
\(u^{d_i}\bar g(u)v_i\), since
\(\langle\omega_i,\lambda-\mu\rangle=d_i\). In the neutral case
inversion preserves the slice since \(\varsigma\lambda=\lambda\).
Thus \(Q_i,S_i\) are the highest and adjacent coefficients of
the based quasimap of \cite[\S2(ii)]{de-BFN} with highest base flag.

The map to the coefficients of the monic \(Q_i\) is flat
\cite[Lemma~2.7]{de-BFN}.
Over distinct roots away from \(1\), ordering the roots gives a
torus of independent values \(S_i(w_{i,a})\), equivalently \(D_{i,a}\).
The same description applies at a single zero root. Flatness
excludes divisors over subsets of codimension at least two.
It suffices to use the one- and two-root models of
\cite[(2.1), Remark~2.2 and Proposition~2.9]{de-BFN}.
Separating disjoint roots multiplies the adjacent coefficients
by units depending on the roots and leaves the other values free.
\paragraph*{Recovering the spectral coordinates}
We give the inverse for one color, also for use in the weighted
types. Suppress the color index and write \(d=\deg Q\),
\(N=\prod_aD_a,\ q=\prod_aw_a\). For any integer \(k\), use
\(H_m^k\) for \eqref{supp:de:eq:subset-functions} with exponent
\(k\). Signed Hankel condensation gives
\[ H_m^{k+1}H_m^{k-1}=(H_m^k)^2-H_{m-1}^kH_{m+1}^k . \]
Since \(H_0^k=1\) and \(H_d^k=Nq^k\), the two shifts \(k=0,1\)
determine all \(H_1^k=m_{d-1+k}\) rationally, where
\(m_j=\sum_a w_a^jD_a/Q'(w_a)\). The determinants we divide by
are generically nonzero by the subset formula. For
\(Q(T)=T^d+\sum_{b<d}q_bT^b\), the equations
\(\sum_{b<d}q_bm_{a+b}=-m_{a+d}\), \(0\le a<d\), have determinant
\((-1)^{\binom d2}N\). The expansion
\(U/Q=\sum_{j\ge0}m_jT^{-j-1}\) at infinity then recovers \(U\).

For \(D,E\) the subtree coordinates give every
\(N_i=\mathfrak a_i/\mathcal L_i\), and \(q_i=\varphi_i\).
Thus the inverse gives \(Q_i,U_i\) and hence \(S_i\) by reduction
modulo \(Q_i\), also for \(d_i=1\). The \(2\sum_i d_i\) seed coordinates generate the field and are algebraically independent.

\paragraph*{Divisors of the tree coordinates}
For \(0<m<d\) and \(k=0,1\), the polynomial \(H_m^k\) is irreducible
over the ordered-root field. A factorization of this homogeneous
multiaffine polynomial would partition the \(D_a\) between its
factors. Every \(m\)-subset would then meet each part in a fixed
number of elements, which is impossible by a single swap.
No variable divides it. Thus it has one reduced horizontal divisor,
also after descent by root permutations. The supports distinguish
colors and sizes even up to Laurent monomials, since each exponent
ranges from zero to one on its color. The shifts differ by the
nonconstant coefficient ratios \(\prod_{a\in J}w_a\).

We check the vertical divisors. At a double root of \(Q_i\) the
nonzero value of \(S_i\) and its first derivative vary independently.
Division by the outgoing factors preserves this freedom.
For \(k=0,1\) the moments in the determinant are
polynomial in \(Q,U\) by \eqref{de:eq:moments}. Taking \(U=1\)
gives \(H_m^0=1\) and \(H_m^1=e_m(w)\), the elementary symmetric
polynomial, by the Vandermonde determinant. Neither vanishes
generically on the discriminant. Nonadjacent colors factor independently.

At an edge \(i\to j\) write \(w_i,w_j\) for the colliding
roots and \(r_i,r_j\) for their adjacent coefficients. The model
is \(r_ir_j=(w_i-w_j)\eta\), with \(\eta\) invertible.
On the branch \(r_j=0\) the corresponding \(D_i,D_j\) have orders
\(-1,1\). On the other branch both are units. Thus only the subtree
product \(\mathfrak a_j\) vanishes, to order one. The factor
\(\mathcal L_i\) cancels the pole at the parent. In
\eqref{supp:de:eq:subset-functions} the surviving parent subsets
contain the colliding root, and the surviving child subsets omit it.
For each proper size such subsets exist. Removing their common
factor leaves distinct monomials in the unaffected independent
values, with nonzero coefficients. Hence there is no cancellation.
On the other branch \(\eta\) and \(r_j\) give two independent
nonzero values after division.

Over \(w=1\) the rank-one model is \(xy=(w-1)^{\delta_{ir}}\)
with \(x\) the adjacent value up to a unit
\cite[\S2(ix), Proposition~2.9]{de-BFN}. At \(i=r\) only
\(\mathfrak a_r\) vanishes along \(x=0\), to order one, and the
surviving proper subsets omit this root. On \(y=0\) the value
\(x\) remains free.
Finally \(q_i\) has one simple zero divisor, since the fiber over
a generic zero root is a torus. In a proper strip of size \(m\)
each term containing that root has order \(d_i-m+k>0\) for
\(k=0,1\). The other terms survive as at the framing. Factoriality
now gives regularity and pairwise nonassociated prime coordinates.

\paragraph*{Principal residues}
At \((q_i)\) the subtree products still determine all norms.
After dividing out the descendant factors, the surviving terms in
\eqref{supp:de:eq:subset-functions} give exactly the determinants
on the other \(d_i-1\) roots. For \(d_i>1\) the two shifts at size
\(d_i-1\) give their norm and, by division, their product of roots.
The Hankel inverse recovers these roots and values up to permutation.
The full norm recovers the omitted value, even for \(d_i=1\).
Inverting as usual at the other colors proves algebraic independence
of all \(2\sum_jd_j-1\) complementary residues.

\paragraph*{First exchanges}
Write \(R_{i,m}=H_{i,m}^1/H_{i,m}^0\), with \(R_{i,0}=1\)
and \(R_{i,d_i}=q_i\). The character table gives the two strip
ratios, in the order \(s,t\), suppressing \(i\),
\[ \frac{H_{m-1}^0H_{m+1}^0}{(H_m^0)^2},\qquad \frac{(H_m^1)^2}{H_{m-1}^1H_{m+1}^1}. \]
Each has residue one on its own divisor by condensation, since
\(H_m^{-1},H_m^2\) are regular at the generic horizontal point.
On the selected edge branch with common root \(w\), the surviving
subsets give \(R_{i,1}=w\) and \(R_{j,d_j-1}=q_j/w\) in the residue
field. Hence \(q_j/(R_{j,d_j-1}R_{i,1})\) has residue one, as does
\(q_r/R_{r,d_r-1}\) at the framing \(w=1\). These formulas include
\(d_i=1\) or \(d_j=1\). Reversing a row takes the reciprocal.
The normalization of Section~\ref{sec:spectral-normalization}
therefore makes each exchange numerator divisible by its prime
denominator. This proves Proposition~\ref{supp:de:prop:residual-upper}\textup{(a)}.

\paragraph*{Signs for the edge reversals}
To use the edge reversals of \cite[\S5.3]{SS} in
Section~\ref{sec:de-charts}, we convert the signed generators
\(Y_\lambda\) of \cite[(3.1)]{SS} to based monomials.
Here \(q\) denotes the quantum parameter of \cite{SS}. Write \(p_{i,a}(\lambda)\)
and \(x_{i,a}(\lambda)\) for the coefficients of a lattice vector
in the basis of Section~\ref{recipe:de}. Let \(e_k\) denote the mutable directions
and \(\operatorname{col}\) the bipartite coloring by \(0,1\) with \(\operatorname{col}(r)=1\).
Define
\begin{equation}\label{supp:de:eq:quadratic-refinement}
 \mathfrak q(\lambda)=\sum_{i,a}
 \bigl(p_{i,a}(\lambda)x_{i,a}(\lambda)
       +\operatorname{col}(i) p_{i,a}(\lambda)+(a-1)x_{i,a}(\lambda)\bigr)
       \pmod2.
\end{equation}

\begin{lemma}\label{supp:de:lem:ordinary-tori}
With \(v=q^{-1}\), the change
\(Z_\lambda=(-1)^{\mathfrak q(\lambda)}Y_\lambda\) identifies the
signed mutations of \cite[\S3]{SS} with ordinary based quantum
torus mutations for the character basis \(\mathsf A\).
\end{lemma}
\begin{proof}
The polarization of \eqref{supp:de:eq:quadratic-refinement}
is \(\mathsf J\bmod2\), so the product in \cite[(3.1)]{SS} becomes
\(Z_\lambda Z_\nu=v^{\mathsf J(\lambda,\nu)}Z_{\lambda+\nu}\).
Each mutable direction has value one under \(\mathfrak q\), by
consecutiveness on strips, opposite colors on edges and the choice
at \(r\). This persists under mutation since adding \(m e_k\)
to \(e_i\) changes the value by \(m(1+\mathsf J(e_i,e_k))\),
which is even when \(m=[\pm\mathsf J(e_i,e_k)]_+\).
Thus \(Y_{-e_k}=-Z_{-e_k}\). Since
\(\mathsf J(e_k,\mathsf A_j)=\delta_{kj}\) by
Lemma~\ref{supp:de:lem:tree-lattice}, conjugation and lattice
mutation give the ordinary two-term exchange and fix the other
characters \cite[Lemmas~3.12--3.13 and Proposition~3.14]{de-Liu}.
\end{proof}

We use \(q=1\) with this sign correction. The Whittaker formulas
\cite[(4.2)--(4.3), (4.19)--(4.25) and Proposition~4.6]{SS}
then send the signed
characters of \(\mathbf X_{i,m}\) and
\(\mathbf X_{i,m}+\mathbf P_{i,m}\) to \(H_{i,m}^0\) and
\((-1)^mH_{i,m}^1\), respectively, and that of \(\mathbf P_{i,d_i}\)
to \(q_i\). Hence the signs on \(t(i,m)\), \(s(i,m)/t(i,m)\),
\(\mathfrak a_i\) and \(\varphi_i\) are respectively
\[ (-1)^{\binom m2+\mathfrak q(\mathbf L_i)},\qquad
   (-1)^{m\operatorname{col}(i)},\qquad
   (-1)^{\mathfrak q(\mathbf T_i)},\qquad
   (-1)^{d_i\operatorname{col}(i)}. \]
They multiply each exchange ratio above by \(-1\).
Any other simultaneous normalization differs by scalars that
multiply the two monomials equally, so the change propagates
through mutations. The Hankel inverse makes this comparison
birational.
\subsubsection{The global realization}\label{supp:de:sec:global}

\paragraph*{Chamber coordinates over a residual base}
Fix the residual loop and write \(L=\bar g(-1)\). We first recover the unipotent factor of \(H=NL\) from its chamber minors.

\begin{lemma}\label{supp:de:lem:relative-chambers}
Let \(w=s_{i_1}\cdots s_{i_b}\) be a reduced word, and let
\(\beta_k=w_{k-1}\alpha_{i_k}\). For a commutative \(\C\)-algebra \(A\) and \(L\in G(A)\), define
\[ N(\mathbf y)=x_{-\beta_b}(y_b)\cdots x_{-\beta_1}(y_1),\qquad C_k=\Delta_{w_k\omega_{i_k},\omega_{i_k}}(N(\mathbf y)L). \]
Let \(p(k)\) be the previous occurrence of color \(i_k\), with \(C_{p(k)}=\varphi_{i_k}=\Delta_{\omega_{i_k},\omega_{i_k}}(L)\) at its first occurrence. There are nonzero constants \(\epsilon_k\) and polynomials \(B_k\) such that
\begin{equation}\label{supp:de:eq:triangular-chambers}
 C_k=\epsilon_k C_{p(k)}y_k+B_k(y_1,\ldots,y_{k-1};L).
\end{equation}
Consequently, after the preceding minors are inverted, these equations give a rational inverse for every \(y_k\). Their Jacobian is
\[ \det\left(\frac{\partial C_k}{\partial y_l}\right) =\left(\prod_k\epsilon_k\right) \prod_{i\in\operatorname{supp}(w)}\varphi_i \prod_{k\text{ nonfinal in its color}}C_k. \]
\end{lemma}
\begin{proof}
For \(l>k\), the root \(w_k^{-1}\beta_l\) is positive, so \(x_{-\beta_l}\) fixes the extremal covector. The \(\beta_k\)-string has length one, giving the affine-linear dependence on \(y_k\). The intervening reflections after \(p(k)\) fix \(\omega_{i_k}\), so the linear coefficient is \(\epsilon_k C_{p(k)}\), with the stated first-occurrence convention. Triangularity gives the inverse and the determinant.
\end{proof}

The next argument also applies to the word of Section~\ref{wmain:chamber}
in type \(B\). To cover both cases, set
\(P_i=\prod_{j\ne i}\varphi_j^{-A_{ji}}\).

\begin{lemma}\label{supp:de:lem:chamber-nonvanishing}
Let \(U=U_\mu^-\), \(w=w_Lw_0\) and \(L\in G(A)\) for a domain \(A\)
over \(\C\). Suppose the constant principal minors are nonzero and
the nonconstant ones are pairwise nonassociated primes in \(A\).
Then every chamber function \(C_k\) in \eqref{de:eq:chamber-functions}
is nonzero modulo each active \(\varphi_j\) in \(A[U]\).
\end{lemma}
\begin{proof}
Let \(i=i_k\) and \(\nu=w_k\omega_i\). As \(w_k\) is a minimal
left \(W_L\)-representative, the covector selecting the \(\nu\)-line
is fixed by the negative Levi unipotent. The reduced word ending
in \(i\) lowers \(v_i\) through \(f_iv_i\) to the extremal vector.
Thus both \(\Delta_{\nu,\omega_i}\) and
\(\Delta_{\nu,s_i\omega_i}\) are nonzero on \(U\), since the Levi
factor drops out by invariance. In \(C_k(N,L)\) the weight components
of \(Lv_i\) have distinct weights under torus conjugation on \(U\).
For \(i\ne j\) the coefficient \(\varphi_i\) of \(v_i\) survives
modulo \(\varphi_j\), proving the claim.

For \(i=j\), write
\[ u_i=(f_iv_i,Lv_i),\qquad v_i^{\mathrm{ad}}=(v_i,Lf_iv_i), \qquad q_i^{\mathrm{ad}}=(f_iv_i,Lf_iv_i). \]
The generalized-minor identity \cite[Theorem~1.17]{de-FZminors} gives
\begin{equation}\label{supp:de:eq:principal-Jacobi}
 \varphi_i q_i^{\mathrm{ad}}-u_i v_i^{\mathrm{ad}}=P_i.
\end{equation}
Since \(P_i\ne0\bmod\varphi_i\), the coefficient \(u_i\) of
\(f_iv_i\) survives. Its weight space is one-dimensional, which
proves the remaining case.
\end{proof}

\begin{proposition}\label{supp:de:prop:chamber-primes-field}
Every chamber function is prime in
\(\C[\deSeedSl_r][U_\mu^-]\). Its primitive homogeneous lift is prime in \(R_r\). The residual functions, the chamber functions, and \(c\) generate \(\Frac R_r\).
\end{proposition}
\begin{proof}
Invert the active \(\varphi_i\). The matrix \(L\) has a Gauss decomposition \(L=l_-tl_+\). Factor \(l_-=l_-^L n_0\), with \(l_-^L\) in the negative Levi unipotent subgroup and \(n_0\in U_\mu^-\). The covector defining each chamber is fixed by \(l_-^L\), whereas \(l_+\) fixes \(v_{i_k}\). Therefore
\begin{equation}\label{supp:de:eq:Gauss-chamber-translation}
 C_k(N,L)=\varphi_{i_k}\,
    \Delta_{w_k\omega_{i_k},\omega_{i_k}}
       \bigl((l_-^L)^{-1}Nl_-^L n_0\bigr).
\end{equation}
The change of \(N\) in \eqref{supp:de:eq:Gauss-chamber-translation}
is an automorphism over the localized base. Chevalley transposition
identifies the minors on \(U_\mu^-\) with the prefix minors on
\(U(w_Lw_0)\) up to scalars. Thus all of them, including the terminal
ones, are prime by \cite[Lemma~3.1 and \S3.2]{FeiSchubert}.
Their hypersurfaces are geometrically integral over \(\C\), so
they remain integral over the localized base.
Lemma~\ref{supp:de:lem:chamber-nonvanishing} excludes all inverted
primes from \(C_k\). Factoriality gives primality before localization
and Lemma~\ref{supp:de:lem:primitive-extension} gives it for the lift.

The Hankel inverse in Section~\ref{supp:de:app:integral} recovers
the slice point and hence the columns \(Lv_i\), which are independent
of the based representative. These columns suffice to recover \(N\)
successively from \eqref{supp:de:eq:triangular-chambers}. Together
with \(c\) the coordinates thus generate the field of
\eqref{supp:de:eq:component-chart}. The dimension count gives
algebraic independence and hence nonassociation.
\end{proof}

\paragraph*{The common exchange identity}
Let \(v\) be the prefix before the first occurrence of color \(i\).
As in Lemma~\ref{supp:de:lem:chamber-nonvanishing}, we include the
Cartan exponents to allow for type \(B\). Write
\[ C_i^{\mathrm{first}}=(\dot v\dot s_i v_i,Hv_i),\qquad D_i^{\mathrm{first}}=(\dot v\dot s_i v_i,Hf_iv_i),\qquad M_i=\prod_{j\ne i}(\dot v v_j,Hv_j)^{-A_{ji}}. \]
For each neighbor \(j\) the factor in \(M_i\) is the last chamber
of color \(j\) before the first \(i\), or \(\varphi_j\) if \(j\)
has not occurred. We use the sign \(\epsilon_i\) of
\eqref{de:eq:shared-sign-equations}.

\begin{lemma}\label{supp:de:lem:shared-Jacobi}
With the notation of \eqref{supp:de:eq:principal-Jacobi},
\begin{align}
 \varphi_iD_i^{\mathrm{first}}-v_i^{\mathrm{ad}}C_i^{\mathrm{first}}
       &=\epsilon_iM_i,\label{supp:de:eq:first-Jacobi}\\
 \epsilon_i u_i M_i-P_iC_i^{\mathrm{first}}
       &=\varphi_i\bigl(u_iD_i^{\mathrm{first}}-q_i^{\mathrm{ad}}C_i^{\mathrm{first}}\bigr).
       \label{supp:de:eq:shared-Jacobi}
\end{align}
\end{lemma}
\begin{proof}
Apply the generalized Jacobi identity \cite[Theorem~1.17]{de-FZminors} to \(H=NL\), using \(\dot v v_i=v_i\) and invariance of the highest covector under \(N\). The vector \(v_i\wedge f_iv_i\) has highest weight
\(2\omega_i-\alpha_i=\sum_{j\ne i}(-A_{ji})\omega_j\), and
\(\dot s_i v_i=\epsilon_i f_iv_i\) gives the scalar in \eqref{supp:de:eq:first-Jacobi}. Eliminating \(v_i^{\mathrm{ad}}\) with \eqref{supp:de:eq:principal-Jacobi} yields \eqref{supp:de:eq:shared-Jacobi}.
\end{proof}

Return to types \(D,E\). At \(c=1\) the generic point of the
integral divisor \(Q_i(0)=0\) has a single zero root, with all
roots distinct and away from the framing point, by the flatness
and torus-fiber calculation above. Equation~\eqref{de:eq:spectral-Q}
rescales this open set by \(c\). Write
\(\mathfrak t_i=\mathcal L_i\deSeedHH_{i,d_i-1}^{(0)}\), with
\(\deSeedHH_{i,0}^{(0)}=1\). At size \(d_i-1\) only the subset
omitting the zero root contributes, giving
\begin{equation}\label{supp:de:eq:zero-root-value}
 \left.\frac{\mathfrak a_i}{\mathfrak t_i}\right|_{\varphi_i=0}
   =U_i(0)
   =(-c)^{\nu_i}\frac{u_i}{\prod_{j\in\deSeedch(i)}\varphi_j},
 \qquad \nu_i=d_i-\sum_{j\in\deSeedch(i)}d_j.
\end{equation}
The tree-lattice inverse and the telescoping word recurrence with \eqref{de:eq:half-tree} give the ratio of the exchange monomials
\[ \frac{\mathfrak a_i M_i}{\mathfrak t_i\varphi_{\deSeedpa(i)}C_i^{\mathrm{first}}},\qquad \varphi_{\deSeedpa(r)}=1 . \]
Its degree before lifting is \(\nu_i\), since each \(D_{i,a}\) scales by \(c^{\nu_i}\) at fixed loop. Completing the degree column multiplies the raw quotient by \(c^{-\nu_i}\). Equations~\eqref{supp:de:eq:zero-root-value} and~\eqref{supp:de:eq:shared-Jacobi} now give its residue
\begin{equation}\label{supp:de:eq:shared-ratio}
 \epsilon_i^{-1}(-1)^{\nu_i}.
\end{equation}

The required rescaling is the negative reciprocal of this residue,
as in \eqref{de:eq:shared-sign-equations}. The calculations in
Section~\ref{supp:de:app:integral} and the pinned word exchanges
give the other constant residues. We apply the normalization of
Section~\ref{sec:spectral-normalization} with \(s_c=1\) and rescale
\eqref{supp:de:eq:boundary-intertwiner} accordingly.

\begin{proposition}\label{supp:de:prop:first-exchanges}
Every first exchange quotient of the homogeneous seed is a regular function on \(X_r\).
\end{proposition}
\begin{proof}
On \(D(c)\) the residual exchanges are regular by the divisibility
in Section~\ref{supp:de:app:integral} and homogeneity.
For an interior chamber,
\eqref{supp:de:eq:Gauss-chamber-translation} reduces the exchange
to the finite word exchange, since the two monomials have the same
right weight. Divisibility descends from the localization because the
chamber denominator is coprime to the inverted principal minors.
For a shared principal coordinate, \eqref{supp:de:eq:shared-ratio}
and \eqref{de:eq:shared-sign-equations} give cancellation along a
dense open subset of its prime divisor. In every case the numerator
is polynomial in the primitive coordinates and \(c\), and the prime
denominator is coprime to \(c\). Lemma~\ref{supp:de:lem:primitive-extension}
therefore gives divisibility in \(R_r\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:spectral-upper} in types \(D,E\)]
On the chart \eqref{supp:de:eq:component-chart},
Propositions~\ref{supp:de:prop:residual-upper}\textup{(a)}
and~\ref{supp:de:prop:chamber-primes-field} give a transcendence basis
of prime elements after primitive lifting.
Proposition~\ref{supp:de:prop:matrix-rank} gives full row rank and
primitive rows, and Proposition~\ref{supp:de:prop:first-exchanges}
gives regular first exchanges. The frozen sections are \(c=b_q\)
and the other Ward coefficients, of total degree
\(\sum_i a_i=h^\vee\). Proposition~\ref{prop:volume-criterion}
gives \eqref{eq:spectral-upper}, and \cite[Lemma~1.1]{FeiSchubert}
gives the localization.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{supp:de:prop:residual-upper}\textup{(b)}]
Write \(A=\C[\deSeedSl_r]\), \(K=\Frac A\), and
\(h=c\prod_{i\in I_+}p_i\). Since the primitive lift \(p_i\) differs
from \(\varphi_i\) by a scalar and a power of \(c\),
\eqref{supp:de:eq:component-chart} gives
\[ R_r[h^{-1}]=A[P^{-1}][c^{\pm1}][U_\mu^-],\qquad K\cap R_r[h^{-1}]=A[P^{-1}]. \]

Apply the same sequence of residual mutations to the residual
and full seeds, obtaining \(t\) and \(\widetilde t\), respectively.
Write \(\mathcal L^{\mathrm{inv}}(t)\) for the Laurent ring in all
coordinates of \(t\). We claim that
\[ K\cap\Lp(\widetilde t)[h^{-1}]=\mathcal L^{\mathrm{inv}}(t). \]
Indeed, the chamber entries in the residual rows remain zero.
With the scalar normalization induced by the full seed,
homogeneity gives the coordinates of \(t\) as \(c^{-\deg x}x\)
for the corresponding \(x\) in \(\widetilde t\). Reversing all rows
does not change the exchanges. Thus \(\Lp(\widetilde t)[h^{-1}]\)
is obtained from \(\mathcal L^{\mathrm{inv}}(t)\) by adjoining
\(c^{\pm1}\) and the chamber coordinates, with the mutable
chambers inverted. By \eqref{supp:de:eq:component-chart} and
\eqref{supp:de:eq:triangular-chambers} the chambers and \(c\)
are algebraically independent over \(K\), proving the claim.

Theorem~\ref{thm:spectral-upper} now gives
\(A[P^{-1}]\subseteq\deSeedUinv(\Sigma_{\mathrm{res}})\).
Conversely, let \(f\in\deSeedUinv(\Sigma_{\mathrm{res}})\).
After inverting \(h\), the claim places \(f\) in the initial
full Laurent ring and in each adjacent ring obtained by a residual
mutation. A chamber or shared principal mutation leaves the residual
mutable variables unchanged. If it replaces \(p_i\), the exchange
relation recovers \(p_i\), and \(p_i^{-1}=c\prod_{j\ne i}p_j/h\).
Thus the initial residual expansion works in these rings as well.
Localizing the finite intersection in \eqref{eq:spectral-upper}
gives \(f\in K\cap R_r[h^{-1}]=A[P^{-1}]\).

At each \((\varphi_i)\) the other residual coordinates have
algebraically independent residues by Section~\ref{supp:de:app:integral}.
Lemma~\ref{supp:de:lem:valuation-residue} and
Corollary~\ref{supp:de:prop:polynomial-extension} therefore give
the equality with polynomial frozen coefficients.
\end{proof}
\subsection{Weighted spectral seeds}\label{supp:app:weighted}
For \(B_n,C_n,F_4,G_2\) with \(M>1\) we lift the spectral
coordinates from \eqref{supp:de:eq:component-chart} to the primitive cone.

\subsubsection{The primitive cover}\label{supp:w:sec:weighted-input}\label{supp:w:sec:KR}
\label{supp:w:sec:geometry}
Let \(H\) stabilize \(u^{-\lambda}\) in \(G_M=G(\C[u]/u^M)\).
Evaluation at zero maps \(H\) to \(P_r\), giving the character
\(\chi\) of weight \(\omega_r\). By Lemma~\ref{lem:uniform-jet}
and Theorem~\ref{thm:kr-primitive-cox}, \(R_r=\C[G_M]^{\ker\chi}\)
is factorial with constant units, \(\mathcal L=\OO_{Y_r}(LD_r)\)
and the volume form \(\Omega\) has degree \(Lh^\vee\) and divisor zero.

The quotient \(\Spec R_r\to\Spec S\) is unramified in codimension
one. Over \(G_M/H\) it is the fiberwise \(L\)-th power on the
punctured line bundle of \(-D_r\), hence \'etale. The orbit dimension
formula gives codimension at least two for the complement, also
after finite pullback.

\subsubsection{The residual field and its prime divisors}\label{supp:w:sec:residual}
In odd type \(B\) we first identify the slice with the neutral
slice for the derived Levi \(G'\) on colors \(2,\ldots,n\), of
coweight \(\lambda'=\lambda-\mu\). Send a based Levi loop \(g'\) to \(g'u^{-\mu}\).
Since \(\mu\) centralizes \(G'\), the open Levi orbit maps into
the orbit of \(u^{-\lambda}\), hence its closure into \(Y_r\).
This is a closed embedding. Indeed, in the based orbit at \(u^{-\mu}\)
we choose the unique representative whose coefficient of \(u^{-1}\)
has zero projection onto the positive radical, by the stabilizer
description following \eqref{supp:de:eq:shifted-QQ}. In these
coordinates the Levi condition and its Schubert bound are closed.
Both slices have dimension \(2\sum d_i\), so the embedding is onto.

Write \(U_i=S_i\prod_{i\to j}Q_j^{-a_{ij}}\bmod Q_i\) with
\(\deg U_i<d_i\). Then \(U_i(w_{ia})=D_{ia}\), with sign chosen
so that \(E_iQ_i=S_i\). The same quasimap description as in
Section~\ref{supp:de:app:integral} applies to the neutral slice
\cite[\S2.2]{w-BDF}, \cite[\S4]{w-NW}. The adjacent values at
distinct roots away from the framing are independent units.

\paragraph*{The primitive norm}
Let \(F=\prod_iN_i^{t_i}\). On the framing model \(xy=w-1\)
let \(E\) denote the branch \(x=0\) where the adjacent value vanishes.
It contributes order \(t_r=L\) to \(F\), its companion order zero.

At an edge number the colors so \(t_2=mt_1\). Up to units the local model is
\[ w_1-w_2=xy,\qquad S_2(w_2)=x,\qquad S_1(w_1)=\eta y^m,\qquad \eta\ne0,\quad m=1,2,3 \]
by \cite[Remark~2.2]{de-BFN} and
\cite[\S3(i), Lemma~3.2 and Remarks~A.2--A.3]{w-NW}.
For \(1\to2\) the two \(D\)-values in color order are
\((\eta x^{-m},x)\) up to units, and for \(2\to1\) they are
\((\eta y^m,-y^{-1})\). Select \(x=0\) in the first case and
\(y=0\) in the second. In parent--child order \(i\to j\) the orders
are \((-a_{ij},a_{ji})\), so the weighted sum vanishes. Both
values are units on the other branch. The same-color and zero-root
calculations of Section~\ref{supp:de:app:integral} are unchanged.
By flatness \cite[Lemma~2.7 and Proposition~2.9]{de-BFN},
\cite[\S4, before Theorem~4.1]{w-NW}, this exhausts the possible
divisors. Thus \(\divisor(F)=LE\).

A homogeneous prime divisor on the basic cone pulls back to a
single reduced Weil divisor. Indeed the connected grading torus
fixes each component, whereas its subgroup \(\mu_L\) permutes them
transitively. Reducedness follows from \'etaleness in codimension one.

In the neutral component let \(v_r^\pm\) be highest and lowest
vectors and let \(\ell_r^-\) extract the \(v_r^-\)-coefficient.
The function \(\phi(k)=\ell_r^-(k(0)^{-1}v_r^+)\) has right
character \(\chi\) since \(H\) evaluates into \(P_r\), and is
nonzero at \(\dot w_0\). It is prime by degree one and factoriality.
Its weight distinguishes it from the invariant \(c\).

Write \(u=z-1\) and \(g(u)=k(u)u^{-\lambda}h(u)\) on the open orbit.
Then \(u^{d_r}g(u)^{-1}v_r^+\) at zero is
\(h(0)^{-1}v_r^-\phi(k)\), since the lowest \(\lambda\)-eigenspace
in \(V(\omega_r)\) is the lowest line. Thus \(\phi=0\) forces
\(Q_r(1)=S_r(1)=0\). By flatness the generic point lies on the
branch \(E\). Hence \(F/\phi^L\) is a unit in \(R_r[c^{-1}]\),
a scalar times \(c^{-1}\) by degree.

In odd type \(B\) let \(\sigma\) negate the first Euclidean coordinate.
The degree-one section
\(\psi(k)=\ell_r^-(k(0)^{-1}v_{\sigma\omega_r})\)
is prime by the same character calculation and factoriality.
Writing \(g'=k'u^{-\lambda'}h'\) in the Levi gives
\(n(v)g'u^{-\mu}=n(v)k'u^{-\lambda}h'\).
The vector \(v_{\sigma\omega_r}\) has minimal first coordinate,
so \(n(v)\) fixes it. It is a Levi highest vector with lowest line
\(\C v_r^-\), also for spin. Thus the vanishing of \(\psi\) is
exactly the Levi condition just proved. The same degree argument
gives \(cF=C\psi^L\) for a nonzero scalar \(C\).

Rescaling gives \(p^L=cF\) as in Section~\ref{wmain:tree}.
The degree-one element \(p=\mathcal T_r\) generates \(\Frac R_r\)
over \(\Frac S\), since dividing a homogeneous element by the
corresponding power of \(p\) gives a degree-zero fraction.
For \(L>1\) a spectral value at a long vertex has exponent one
in \(cF\). Its valuation gives the Eisenstein criterion for
\(X^L-cF\), even over the ordered-root field.

\paragraph*{Recovering the residual coordinates}
We use the one-color Hankel inverse of
Section~\ref{supp:de:app:integral}.
Each norm is the Laurent monomial
\(N_i=\mathcal T_i/\prod_{i\to j}e_{ij}^{\,\gamma_{ij}/t_i}\).
At the root, \(\mathcal T_r\) is a coordinate. Elsewhere the incoming
edge gives \(\mathcal T_i\) directly or, at the first long vertex
below a short-to-long edge, as \(\Theta^L/c\). The Hankel inverse
then recovers \(Q_i,U_i\), and hence \(S_i\) by the defining
congruence for \(U_i\).

\paragraph{The exchange matrix}\label{supp:w:subsec:exchange-model}
Write \(T_i=[\mathcal T_i]\) in the character and direction matrices
of Section~\ref{wmain:matrix}. We check integrality, rank, and primitivity.

The inverse characters are \(P_{im}=[s_{i,m}]-[z_{i,m}]\), \(X_{im}=[z_{i,m}]-\rho_i\), \(X_{i,d_i}=T_i-\rho_i\), with \(\rho_i=\sum_{i\to j}(\gamma_{ij}/t_i)[e_{ij}]\). At the first long vertex below a short-to-long edge use \(T_i=L[e_{\operatorname{pa}(i),i}]-[c]\). Thus \(\mathsf V\mathsf C^{-1}\) is integral. The strip directions span the independent consecutive \(p\)- and \(x\)-differences. Modulo these, the tree directions identify all remaining \(p\)'s and the root direction removes their common value, proving full row rank. The alternating pairing \(\langle p_{ia},x_{jb}\rangle=\delta_{ij}\delta_{ab}/t_i\) gives the prescribed symmetrizer.

Each strip row has a unit entry at a neighboring strip position
unless \(d_i=2\). In that case the row at \(z_{i,1}\) uses \(q_i\)
once and the row at \(s_{i,1}\) uses \(\mathcal T_i\) once, giving
a unit entry at \(c\) if \(\mathcal T_i=\Theta^L/c\).
The edge and framing directions have a unit entry at a principal coordinate.

\paragraph{Primality and first exchanges}\label{supp:w:sec:primes}
At the selected branch of \(i\to j\) the orders inside any subtree
containing both vertices cancel. The incoming edge \(e_{ij}\)
has order one. Indeed it is \(\mathcal T_j\) when \(a_{ji}=1\),
and otherwise \(\mathcal T_j=\Theta^L/c\) has order \(L\) and
\(e_{ij}=\Theta\). Only the root coordinate vanishes at \(E\),
to order one. These assertions concern the tree products on \(D(c)\).

At the selected collision \(\mathcal L_i=\mathcal T_i/N_i\)
has order \(a_{ij}\), canceling the entire parent pole, and
\(\mathcal L_j\) is a unit. The surviving subsets again contain
the parent root and omit the child root. Their distinct monomials
in the free values preclude cancellation. On the other branch
the two values are independent units by the model with parameter
\(\eta\). The remaining vertical checks and the strip, edge and
framing ratios are those of Section~\ref{supp:de:app:integral},
with \(z\) in place of \(t\). In particular the limits
\(R_{i,1}=w\), \(R_{j,d_j-1}=q_j/w\) depend only on which
subsets survive. Over the generic root configuration the factors
\(\mathcal L_i\) are units. The horizontal strip divisors on the
basic cone are prime by the multiaffine argument and homogeneous
since the \(H_{i,m}^k\) have degree zero. Their pullbacks are
therefore reduced and irreducible by the grading argument. Thus the strips, edges, root and principals are pairwise
nonassociated primes in \(R_r[c^{-1}]\).
Here the character calculation uses \(\mathcal T_j=\Theta^L/c\)
at a short-to-long edge, including its \(c\)-power before lifting.

\subsubsection{Odd orthogonal chamber coordinates}\label{supp:w:sec:chambers}
For odd \(r>1\) in type \(B_n\), the radical is abelian of
dimension \(2n-1\). Since \(p^L=cF\) is independent of the
radical coordinates and normalization commutes with adjoining
polynomial variables, they remain free on the primitive cover.
In the word of Section~\ref{wmain:chamber}
denote the ascending and descending chambers by \(C_i,D_i\),
respectively. The initial principal minor
\(\varphi_i=\Delta_{v_i,v_i}(L_0)\) equals \(q_i\) at each active
vertex since \(Q_i(0)=(-1)^{d_i}\varphi_i\).
Write \(w=L_0v\), so \(H=n(-w)L_0\). After inverting the
principal minors, the Gauss factorization \(L_0=l_-h l_+\) gives
\(H=l_-n(-z)h l_+\) with \(z=l_-^{-1}w\).
The element \(l_+\) fixes \(v_i\), and \(l_-\) fixes the chamber covector. Thus \(C_i=\varphi_i C_i^{\rm ord},\ D_i=\varphi_i D_i^{\rm ord}\). In these common Gauss coordinates
\[ C_i^{\rm ord}=-z_{i+1}\ (i<n),\quad C_n^{\rm ord}=-z_0/2,\quad D_i^{\rm ord}=\tfrac12(-1)^{n+i}\mathcal Q_i,\quad \mathcal Q_i=\sum_{j>i}z_jz_{-j}+z_0^2/2 . \]
The spin highest vector fixes the half factor. Successive differences of \(\mathcal Q_i\), with \(\mathcal Q_n=z_0^2/2\), recover the remaining \(z_{-j}\).

For \(i<n\), the terms \(z_{i+1}z_{-(i+1)}+z_0^2/2\) already give
\(\mathcal Q_i\) rank at least three. Hence these quadrics are
geometrically irreducible. The other ordinary chambers are linear. Since \(w=L_0v\) is an invertible change of radical coordinates
even at a principal divisor, Lemma~\ref{supp:de:lem:chamber-nonvanishing}
applies to \(H=n(-w)L_0\). No inverted principal minor divides a
chamber function. Factoriality therefore gives primality before
localization.

With the chosen representatives in the normalizer, the first
exchanges at ascending chambers are
\[ C_iC_i'=\varphi_{i+1}D_i+\varphi_iD_{i+1}\quad(i<n-1),\qquad C_{n-1}C_{n-1}'=\varphi_n^2D_{n-1}+\varphi_{n-1}C_n^2. \]
In Gauss coordinates the numerators are unit multiples of
\(\mathcal Q_i-\mathcal Q_{i+1}=z_{i+1}z_{-(i+1)}\), hence
divisible by \(C_i\). Coprimality with the principal minors
gives divisibility before localization.
For a shared principal \(\varphi_i\) use
Lemma~\ref{supp:de:lem:shared-Jacobi} for the matrix \(L_0\), with
\(C_i^{\mathrm{first}}=C_i\) and \(\epsilon_i=-1\).
It gives \(u_iM_i\equiv-P_iC_i\pmod{\varphi_i}\).
The matrix rule of Section~\ref{wmain:chamber} gives the ratio
\[ \mathscr R_i= \frac{\mathcal T_iM_i} {(\mathcal L_iH_{i,d_i-1}^{0}) \varphi_{\operatorname{pa}(i)}^{-A_{\operatorname{pa}(i),i}}C_i}, \]
with the parent factor omitted at the root. When \(d_i=1\), the
factor \(H_{i,0}^0\) is one.
On the generic divisor \(\varphi_i=0\), the Hankel subset formula gives
\(\mathcal T_i/(\mathcal L_iH_{i,d_i-1}^0)
=N_i/H_{i,d_i-1}^0=U_i(0)\).
Our signed adjacent convention gives
\(S_i(0)=(-1)^{d_i+1}u_i\), while
\(Q_j(0)=(-1)^{d_j}\varphi_j\). Thus, with
\(\sigma_i=1+d_i+\sum_{i\to j}A_{ji}d_j\) understood modulo two,
\[ U_i(0)=(-1)^{\sigma_i} \frac{u_i}{\prod_{i\to j}\varphi_j^{-A_{ji}}}, \qquad \left.\mathscr R_i\right|_{\varphi_i=0}=(-1)^{\sigma_i+1}. \]
The parent factor supplies the remaining factor of \(P_i\), and the
determinant identity supplies \(u_iM_i/(P_iC_i)=-1\).
The tree expressions include the power of \(c\) at a short-to-long
entrance. Hence this is the ratio for the full exchange matrix.
The simultaneous scalar normalization in Section~\ref{supp:w:sec:normalization}
makes every shared first quotient regular.
\paragraph{The exchange matrix and boundary minors}\label{supp:w:subsec:chamber-matrix}
In the skew array of Section~\ref{wmain:chamber}, summing between
successive occurrences of a color gives the Cartan interval rule of
Goodearl and Yakimov \cite[Proposition~7.2]{GYIntegral}, transposed
to our convention. This gives integral entries and unit horizontal
coefficients.

The exchange at the shared principal of color
\(2\le i\le n\) restricts to \([C_{i-1}]-[C_i]\) on the chamber
columns. The ascending chambers give \(-[D_i]+[D_{i+1}]\) for
\(i<n-1\) and \(-[D_{n-1}]+2[C_n]\) at \(n-1\).
Deleting the \(C_n\)-column leaves a triangular minor of order
\(2(n-1)\) with diagonal entries \(\pm1\). The residual rows
vanish on these columns, so full rank follows from the residual
calculation without using the \(c\)-column.

In \eqref{supp:de:eq:inverse-Ward} the weight
\(\omega_i-k_i\omega_q\) is \(w\omega_{\pi(i)}\), where \(w\)
negates the first Euclidean coordinate. Thus the functional selects
the final chamber of color \(\pi(i)\). Here \(K(1)=L_0n(-v)\), so
\(b_i=c^{k_i}C_{\mathrm{last},\pi(i)}\) for \(i\ne q\) up to scalar.
The distinct primes of Proposition~\ref{supp:w:prop:boundary}
give primitive lifts of total degree \(L\sum_i k_i=Lh^\vee\).

\subsubsection{Homogeneous lifts and normalization}\label{supp:w:sec:normalization}
Write \(a(f)=-\ord_c(f)\), \(a_c=0\).
Lemma~\ref{supp:de:lem:primitive-extension} takes each prime obtained
on \(c\ne0\) to a prime \(\widetilde f=c^{a(f)}f\) coprime to \(c\).

\begin{lemma}\label{supp:w:lem:valuation}
The transverse-current formula in Section~\ref{wmain:lift}
computes the order of each nonzero \(f\in\Frac R_r\) at \((c)\).
\end{lemma}
\begin{proof}
By Proposition~\ref{supp:w:prop:boundary}, \(m=Dc\ne0\),
\(Dm=0\), and \(c\nmid m\) by their equal degrees and distinct
weights. In the neutral case \(f_\theta\otimes1\) fixes \(c\).
After inverting \(m\), the element \(c/m\) is a slice for \(D\).
By the slice theorem \cite[Corollary~1.26]{w-Freudenburg},
\(R_r[m^{-1}]=(\ker D)[m^{-1}][c]\), hence
\(R_{r,(c)}=K[c]_{(c)}\) for \(K=\Frac(\ker D)\).
The flow fixes \(K\) and takes \(c\) to \(c+\tau m\). The substitution
of Section~\ref{wmain:lift} sends this last expression to \(\epsilon\),
so its \(\epsilon\)-order computes the \(c\)-valuation.
\end{proof}

Replacing \(f_j\) by \(c^{a_j}f_j\) adds
\(-\sum_{j\ne c}B_{ij}a_j\) to the \(c\)-entry of residual row
\(i\) and preserves the exchange ratio. Homogeneity determines the
other \(c\)-entries and expresses this column in terms of the others.
The rescaling of Section~\ref{wmain:lift} makes each exchange
numerator vanish on the corresponding mutable divisor, so
Lemma~\ref{supp:de:lem:primitive-extension} gives divisibility in \(R_r\).

For example, in type \(C_n\) with \(r=2<n\), write
\(Z=H_1^0,\ S=H_1^1,\ U=H_1^{-1}\) at the long vertex.
Then \(Z^2-N=SU\) and \(\Theta^2=cN\). Hence
\((\Theta/Z)^2=c\) on a dense open subset of \(S=0\).
Specializing to \(c=1\) splits this locus into two branches.
Taking \(e=\mathrm i\Theta\) gives \(e^2+cZ^2=cSU\).

\paragraph{Residual dimension vectors}\label{supp:w:subsec:dimensions}
Substitution of the classical formulas and the six exceptional vectors
in Section~\ref{wmain:tree} into \(A^{\mathsf T}\mathbf d=\lambda-\mu\)
gives the strip sizes. There are \(n+1\) frozen coordinates,
so \(\dim R_r-(n+1)=\langle2\rho,\lambda\rangle-n\) coordinates
are mutable.

\begin{proof}[Proof of Theorem~\ref{thm:spectral-upper} in the weighted types]
The inverse maps for the slice and the radical give
\(2\sum_i d_i+\langle2\rho,\mu\rangle+1=\dim R_r\) generators of
the function field. Their prime divisors are distinct. The rows are
primitive and independent, and the first exchange quotients are
regular by the preceding calculations. Since the frozen degrees sum
to \(\deg\Omega=Lh^\vee\), Proposition~\ref{prop:volume-criterion}
gives \eqref{eq:spectral-upper}. Apply \cite[Lemma~1.1]{FeiSchubert}
to invert the frozen sections.
\end{proof}

\section{Current charts in types D and E}\label{sec:de-charts}
In Sections~\ref{sec:de-charts}--\ref{sec:weighted-charts} we prove
Theorem~\ref{thm:spectral-currents} for the contragredient action at
parameter one. Write $H_i=[E_i,F_i]$. In minuscule components a
derivation of Cartan degree zero and finite weight \(\theta\)
is determined by its value on \(c\) (Corollary~\ref{cor:component-detection}).
We use this criterion for the affine lowering operator.

\subsection{Boundary derivations and the current algebra}\label{supp:de:sec:boundaries}

A reachable chart is \emph{positively optimized} at a frozen variable
\(b\) if its column is nonnegative and \emph{dually optimized} if it is
nonpositive. For a column \(\pm\mathbf a\), with \(\mathbf a\ge0\),
let \(M=\prod_{p\ {\rm mutable}}x_p^{a_p}\).
The corresponding \emph{boundary derivation} \(D_b=M\partial_b\)
fixes the other coordinates. We will identify the current acting on
\(b\) with a nonzero scalar multiple of \(D_b\).

\begin{lemma}\label{supp:de:lem:boundary-regular}
Every boundary derivation associated with a nonnegative or nonpositive
frozen column in a reachable simply laced spectral seed preserves
\(R_r\) and is locally nilpotent.
\end{lemma}
\begin{proof}
We may take the column nonnegative. Write the exchange at \(p\)
as \(x_px'_p=b^{a_p}U+V\), with \(U,V\) independent of \(b,x_p\).
Then \(D_bx'_p=0\) if \(a_p=0\) and
\(D_bx'_p=a_pb^{a_p-1}UM/x_p\) otherwise. In the second case
\(x_p\mid M\). After substitution for \(x_p\), both \(D_bx'_p\)
and \(D_bb\) belong to the adjacent mixed Laurent ring.

The adjacent chart contains the generic point of \((x_p)\).
Indeed, its other mutable coordinates are nonassociated primes
(page~\pageref{obs:coordinate-primes}), and \(x_p\nmid x'_p\).
For the latter assertion, in the adjacent Laurent ring
\(x'_p\) is a unit while \(x_p\) is an exchange binomial times
a unit. Thus \(D_b\) is regular in codimension one. Normality
gives \(D_bR_r\subseteq R_r\), and polynomiality in \(b\) gives
local nilpotence.
\end{proof}

\begin{lemma}[A frozen constant term]\label{supp:de:lem:frozen-constant}
Suppose the initial \(b\)-column is \(\mathbf a\ge0\). Write
\(\mathbf x\) for the mutable coordinates and \(\mathbf z\) for all
initial coordinates. Use \(\widehat y_i=\mathbf z^{B_{i,*}}\), so that
exponents are \(g+\mathbf nB\), as for \(-B\) in Section~\ref{sec:theta-crystals}.
Let \(Y\) be a reachable cluster monomial with pointed exponent
\(g(Y)=-\mathbf a+K\), where \(K\) is supported on the original
frozen variables and \(K_b=0\). Then
\[ [b^0]Y=\mathbf x^{-\mathbf a}\prod_j b_j^{K_j}. \]
\end{lemma}
\begin{proof}
Let \(J=\operatorname{supp}(\mathbf a)\). We use the broken-line expansion
of \(Y\) with principal coefficients \cite[Definitions~3.1 and~3.3,
Theorem~4.9]{GHKK}. After specialization, a term of coefficient degree
\(\mathbf n\) has \(b\)-exponent \(\mathbf n\cdot\mathbf a\), since
\(g(Y)_b=0\). Thus a term contributing to \([b^0]Y\) has \(n_j=0\)
for every \(j\in J\). Each bend adds a positive multiple of its positive
wall normal to the coefficient degree, so every bend of such a broken
line must have normal supported outside \(J\). At the first bend the
incoming exponent is still \(-\mathbf a+K\), which pairs to zero with
every such normal. The wall therefore fixes the incoming monomial, and
no first bend is possible. The straight broken line contributes
\(\mathbf x^{-\mathbf a}\prod_j b_j^{K_j}\) with coefficient one.
\end{proof}

\begin{lemma}[Opposite coefficients in degree one]\label{supp:de:lem:degree-one-opposite-coefficient}
Let \(R=\Up(\Sigma)\) be connected and positively graded, with
skew-symmetric principal part and exchange matrix of full row rank.
Assume the seed coordinates are homogeneous for the grading and
the finite Cartan action, with algebraically independent complementary
residues at each frozen prime as in Lemma~\ref{supp:de:lem:valuation-residue}.
Suppose a reachable seed contains a degree-one frozen variable \(b\)
with column \(\pm\mathbf e_p\), where \(\deg x_p=1\). Let \(m\) be
a nonzero scalar multiple of \(x_p\) and \(n\in R_1\) a finite weight
vector whose weight differs from that of \(b\). Suppose
\begin{equation}\label{supp:de:eq:degree-one-opposite-residue}
 mn\equiv\kappa\prod_jb_j^{k_j}\pmod{b},
 \qquad \kappa\ne0,\qquad k_j\geq0,\quad k_b=0.
\end{equation}
If the mutable quiver admits a reddening sequence, some reachable
chart with the opposite column sign has boundary coefficient
proportional to \(n\).
\end{lemma}
\begin{proof}
Choose the sign of the matrix so that the column is \(\mathbf e_p\).
Apply Lemma~\ref{lem:opposite-sign}. After relabeling the terminal
\(b\)-column is \(-\mathbf e_p\), and both the principal coefficient
matrix and the mutable \(g\)-matrix are \(-I\)
\cite[Proposition~2.4 and Theorem~4.7]{de-KellerMGS},
\cite[Theorem~1.2]{NZTropical}.

By the separation formula \cite[Theorem~3.7]{FZIV}, the terminal
variable \(Y\) at \(p\) has pointed exponent \(-\mathbf e_p+K\)
with \(K\) frozen. The \(F\)-polynomial has constant term one.
Since the \emph{initial} \(b\)-column is nonnegative, the tropical
denominator has \(b\)-exponent zero. Thus \(K_b=0\), and
Lemma~\ref{supp:de:lem:frozen-constant} gives the residue
\(x_p^{-1}\prod_j b_j^{K_j}\) of \(Y\). By
\eqref{supp:de:eq:degree-one-opposite-residue} that of \(n\) is
proportional to the residue of \(Y\prod_j b_j^{k_j-K_j}\).
In the initial chart the residue of \(Y\) is polynomial in the other
frozen variables, so \(K\ge0\). In the terminal chart the residue of
\(n\) is polynomial in them, so \(k-K\ge0\). Both comparisons use the
independence of the complementary residues. Thus
\[ 0<\deg Y=-1+\sum_jK_j\deg b_j\le-1+\sum_jk_j\deg b_j=1. \]
Integrality and positivity of the degrees force \(K=k\).
After rescaling, \(Y-n\in bR\) has degree one, so it is a scalar
multiple of \(b\). The common nonzero residue gives \(Y\)
the weight of \(n\), different from that of
\(b\), so \(Y=n\).
\end{proof}

\begin{corollary}\label{supp:de:lem:maximal-cluster-derivative}
Let \(D=M\partial_b\) be a boundary derivation. Let \(Z\) be a cluster
monomial with frozen variables inverted, polynomial in \(b\) in the
chart of \(D\). If \(d=\max\{j:D^j Z\ne0\}\) and \(D^dZ/d!\in R_r\),
then \(D^dZ/d!\) is a cluster monomial up to scalar.
\end{corollary}
\begin{proof}
By Lemma~\ref{supp:de:lem:valuation-residue}, polynomiality in \(b\)
means that \(Z\) has nonnegative order at \(b\). All other coordinates
in its own chart have order zero there, so after cancellation its
denominator involves only frozen variables distinct from \(b\).
Since the mutable factors of \(M\) are neighbors of \(b\),
Lemma~\ref{lem:adapted-maximal-derivative} applies.
\end{proof}

\paragraph*{The boundary determinant}
Define
\[ m_i=E_i b_i,\qquad n_i=F_{\pi(i)}b_i,\qquad \xi_i=E_iF_{\pi(i)}b_i. \]

\begin{proposition}\label{supp:de:prop:fusion-determinant}
For every affine color there is a nonzero constant \(\kappa_i\) such that
\[ m_i n_i-b_i \xi_i+\delta_{i,\pi(i)}b_i^2 =\kappa_i\prod_{j\sim i}b_j. \]
Adjacency is in the affine Dynkin diagram. Rescaling \(b_j\) by
\(s_j\) multiplies \(\kappa_i\) by \(s_i^2/\prod_{j\sim i}s_j\).
\end{proposition}
\begin{proof}
The simple-root Ward identities for \eqref{supp:de:eq:boundary-intertwiner} give the coefficient matrix
\[ \begin{pmatrix} b_i&n_i\\-m_i&\delta_{i,\pi(i)}b_i-\xi_i \end{pmatrix}. \]
Antisymmetrizing the two copies of
\(V_{\rm aff}(\Lambda_{\pi(i)})\) selects highest weight
\(2\Lambda_{\pi(i)}-\alpha_{\pi(i)}\). For \(V_{\rm aff}(\Lambda_i)\)
it selects \(2\Lambda_i-\alpha_i\), including the null-root shift
at zero. The finite and central parts are the sums of the neighboring
fundamental weights. Thus the product of the neighboring boundary
intertwiners has the same type after restricting to the Cartan
summands.

For the translation axiom on the simple-current summand, the identity
\(2(\rho,\omega_q)=h^\vee\|\omega_q\|^2\) gives conformal weight
\(s\|\omega_q\|^2/2\) at level \(s\). Its additivity makes the coset
conformal weight zero. By unitarity the coset translation kills
the highest vector, since its squared norm is twice this weight.
It commutes with the diagonal currents. Restriction and projection
therefore preserve the translation axiom as well as the Ward identities.

Fusion multiplicity one \cite{de-DLM,de-CS} gives proportionality,
including the vacuum case. Neither \(m_i\) nor \(n_i\) is divisible by
\(b_i\), since each is nonzero of the same degree as \(b_i\) and
of different weight. As \(b_i\) is prime, the determinant reduces
modulo \(b_i\) to the nonzero product \(m_i n_i\). Thus \(\kappa_i\ne0\).
The rescaling formula follows by homogeneity.
\end{proof}

\subsubsection{Poisson brackets and opposite root operators}\label{supp:de:subsec:finite-bracket}
We give the normalization for all the spectral seeds of
Section~\ref{sec:spectral-data}, including the weighted cases
needed in Section~\ref{sec:seed-comparison}. Write
\(\mathfrak t=\mathfrak h\oplus\mathbb C\mathsf E\) for the space
of finite Cartan and Euler fields. On the component chart the
finite torus acts by conjugation on the loop and radical factors
in the corresponding pinnings. Hence the spectral and chamber
coordinates are weight vectors. This also holds for \(p\) in the
weighted types since \(p^L=cF\). Each exchange ratio has weight
zero, as its residue on the invariant prime divisor is a nonzero
constant. Thus the eigenvalue columns of \(\mathfrak t\) lie in
\(\ker B\), of dimension \(n+1\) by Theorem~\ref{thm:spectral-upper}.
They span it. Indeed, if a Cartan field cancels a multiple of the
Euler field, it acts by a scalar on \((R_r)_1\). It therefore
commutes with every root operator there. Since this nontrivial
representation of the simple Lie algebra is faithful, both fields
vanish.

Choose a skew matrix \(\Lambda\) with
\(B\Lambda=-(\operatorname{diag}(\delta_j^{-1})\mid0)\).
Such a matrix exists since the rows of \(B\) are independent and
the prescribed pairing on their span is skew by symmetrizability.
The bracket \(P\) given by \(\{z_j,z_k\}=\Lambda_{jk}z_jz_k\)
is log-canonical in every seed by \cite[Theorem~1.4]{w-GSVPoisson}.
It preserves each mixed Laurent ring and hence their intersection
\(R_r\) by \eqref{eq:spectral-upper}.

Write \(e_b\) for the unit row at a frozen variable \(b\).
Suppose a current has the form \(D=\kappa z^v\partial_b\) in a seed,
where \(v_b=0\) and \(v_j=\gamma\delta_jB_{jb}\) at mutable positions.
In this seed use \(\Lambda\) for the matrix of the same bracket.
Differentiation gives
\begin{equation}\label{eq:chart-covariance}
 \mathcal L_D P=D\wedge A_D,\qquad
 A_D(z_j)=a_jz_j,\qquad a=(e_b-v)\Lambda+\gamma e_b .
\end{equation}
The last term does not affect the wedge. It makes
\(Ba^{\mathsf T}=0\), so \(A_D\in\mathfrak t\).
Skewness gives \([A_D,D]=-\gamma D\).

\begin{proposition}\label{supp:w:prop:boundary-reflection}
Let \((E,F,H)\) be a degree-zero \(\mathfrak{sl}_2\)-triple on \(R_r\)
with \(H\) a Cartan field and \(E,F\) of opposite nonzero finite
weights. Allow either sign in the compatibility relation
\(B\Lambda=\varepsilon(\operatorname{diag}(\delta_j^{-1})\mid0)\),
where \(\varepsilon=\pm1\). Suppose that in some seed
\[ E=\kappa z^v\partial_a,\qquad v_a=0,\qquad v_j=-\frac{\varepsilon\delta_j}{t}B_{ja}\quad(j\ {\rm mutable}), \]
with \(a\) frozen, \(\kappa\ne0\) and \(t>0\). Let \(b\) be frozen and suppose
either \(a=b\) and \(Hb=0\), or \(a\ne b\), \(Eb=0\) and \(Hb=b\).
Then \(Fb\ne0\) and, for a grading derivation \(G^-\),
\begin{equation}\label{supp:w:eq:boundary-opposite-identity}
 bF=-t\{Fb,-\}+(Fb)G^- .
\end{equation}
\end{proposition}
\begin{proof}
Apply \eqref{eq:chart-covariance} with exchange matrix
\(-\varepsilon B\) and \(\gamma=1/t\). Then
\(\mathcal L_EP=E\wedge A_E\) and \(K=A_E+H/(2t)\)
commutes with the triple, since \(E,F\) have opposite weights.
Consequently
\[ Q=P+\frac1{2t}E\wedge F+\frac12H\wedge K \]
is killed by \(E\) and has weight zero for \(H\).
Degree-zero biderivations form a finite-dimensional module.
Indeed, their values on pairs of homogeneous generators determine
them and each graded piece is finite dimensional. Thus \(Q\)
belongs to the trivial summands, so \(\mathcal L_FQ=0\).
Expanding gives
\(\mathcal L_FP=F\wedge A_F\), with \(A_F=-H/t-A_E\) and
\([A_F,F]=F/t\).

If \(a=b\), then \(E^2b=0\) and \(Eb\ne0\). Otherwise \(b\)
is highest of weight one. In either case the string lengths in
Lemma~\ref{lem:kr-rank-one-perfectness} give \(Fb\ne0\) and
\(F^2b=0\). Corollary~\ref{cor:graded-covariance} yields
\eqref{supp:w:eq:boundary-opposite-identity} with
\(G^-=t(T-A_F)\), where \(T=\{\log b,-\}\).
\end{proof}

Returning to \(\varepsilon=-1\), we normalize the bracket
simultaneously for all finite simple roots.

\begin{proposition}\label{supp:de:prop:finite-Poisson}
For each finite \(i\) choose \(X_i\in\{E_i,F_i\}\).
Suppose that each \(X_i\) has a chart as above, with \(\gamma=\epsilon_i/t_i\), where
\(\epsilon_i=1\) for \(E_i\) and \(-1\) for \(F_i\).
After adding a grading bivector to \(P\) we have
\begin{equation}\label{supp:de:eq:finite-cocycles}
 \mathcal L_D P=D\wedge\bigl(-H_i/(2t_i)\bigr)
 \qquad(D=E_i,F_i)
\end{equation}
in every finite color.
\end{proposition}
\begin{proof}
We normalize the bracket by averaging an auxiliary bivector over
the finite Weyl group. Set
\[ Z=P+\tfrac12\sum_{\alpha>0}t_\alpha^{-1}E_\alpha\wedge F_\alpha,\qquad K_i=A_{X_i}+H_i/(2t_i). \]
Here \(E_\alpha,F_\alpha\) are the opposite finite root fields with
bracket \(H_\alpha\). The finite root-string calculation in the proof of
Lemma~\ref{lem:shifted-current-covariance} and
\eqref{eq:chart-covariance} give
\(\mathcal L_{X_i}Z=X_i\wedge K_i\) and \([K_i,X_i]=0\).
Thus \(Z+\epsilon_i H_i\wedge K_i/2\) has weight zero and is killed
by \(X_i\). It is invariant under the corresponding rank-one group
by the argument in Proposition~\ref{supp:w:prop:boundary-reflection}.

The finite Weyl group acts on weight-zero tensors. Since \(s_i\)
fixes \(K_i\) and negates \(H_i\), we have
\(s_iZ-Z=\epsilon_i H_i\wedge K_i\). Thus the Weyl average \(Z_*\)
differs from \(Z\) by a bivector in \(\bigwedge^2\mathfrak t\).
Adding this difference to \(P\) preserves the Poisson identity and
compatibility by Lemma~\ref{lem:grading-twist}.

For each \(i\), the tensor \(Z+s_iZ\) is invariant under the
rank-one group by the first paragraph. So is
\(2Z_*-(Z+s_iZ)\). Indeed, it is an \(s_i\)-fixed grading bivector,
and \(\mathfrak t=\ker\alpha_i\oplus\mathbb C H_i\).
Averaging its expression over \(1,s_i\) leaves only wedges of
fields in \(\ker\alpha_i\), which commute with both root fields.
Thus \(Z_*\) is invariant under every simple root group, which gives
\eqref{supp:de:eq:finite-cocycles} for the adjusted bracket.
\end{proof}

\subsubsection{Derivations of highest-root weight}
We will recover \(F_0\) from its action on a single section.
First we describe the possible derivations on the open Schubert
cell, where the highest-root currents act by translations.

\begin{proposition}\label{prop:highest-root-modes}
In every untwisted type, let \(M=\langle\theta,\omega_r^\vee\rangle\).
The derivations of \(R_r\) of Cartan degree zero and finite weight
\(\theta\) have basis
\[ T_j=\partial_{e_\theta\otimes u^j},\qquad 0\le j<M. \]
\end{proposition}
\begin{proof}
For this proof we use the weights in
\eqref{eq:opposition-convention}. This does not change the weight
\(\theta\), since \(\varsigma\theta=\theta\).
The Schubert section \(\tau\) has weight \(\omega_r\).
All weights of \(K_{r,1}\) lie in \(\omega_r-Q_+\) by
\eqref{eq:kr-presentation}. The same holds for its dual in this
convention, by Weyl symmetry and \(\varsigma=-w_0\).
Thus every derivation \(D\) as in the statement kills \(\tau\).

The degree-zero part of \(R_r[\tau^{-1}]\) is the coordinate ring
of the open cell. In the representative \(n_+(u)u^\lambda\) of
Lemma~\ref{lem:untwisted-framed-borel-cell}, write \(z_{\beta j}\)
for the coordinate of the positive root \(\beta\) in mode
\(0\le j<\langle\beta,\lambda\rangle\), where
\(\lambda=\omega_r^\vee\). These are polynomial coordinates of
weights \(-\beta\), by torus conjugation on points.
Thus \(Dz_{\beta j}\) is a polynomial of weight
\(\theta-\beta\in Q_+\), while every nonconstant monomial has
weight in \(-Q_+\setminus\{0\}\). Consequently \(D\) kills all
coordinates with \(\beta\ne\theta\) and takes constant values on
the \(z_{\theta j}\).

The highest-root subgroup commutes with the positive unipotent
group. Left multiplication by \(x_\theta(tu^j)\) therefore adds
\(t\) to \(z_{\theta j}\) and fixes the other coordinates.
Thus the \(T_j\) restrict, up to nonzero scalars, to the
corresponding partial derivatives. Since \(\tau\) has degree one,
the degree-zero part together with \(\tau^{\pm1}\) generates the
localization. This proves both spanning and independence.
\end{proof}

\begin{corollary}\label{cor:component-detection}
In a minuscule component of type \(D\) or \(E\), two derivations
of Cartan degree zero and finite weight \(\theta\) that agree on
\(c=b_q\) agree on \(R_r\).
\end{corollary}
\begin{proof}
We return to the spectral indexing. We claim that \(c\) generates
\((R_r)_1=K_{r,1}^*\) under \(\g[u]\). Indeed,
\(K_{r,1}\subset V_{\rm aff}(\Lambda_q)\) by the Demazure
realization \cite[Theorem~4]{FL}, and \(c\) is nonzero on the
affine highest line. Every nonzero current submodule of \(K_{r,1}\)
meets this line. Indeed, apply a longest nonzero product of
positive modes to the submodule. Such a product exists, possibly
empty, since these modes raise a bounded grading. Their common
kernel in the submodule is therefore nonzero and is stable
under \(\g\). A finite highest vector in the kernel is killed
also by \(f_\theta\otimes u\), hence by all affine simple raising
operators. Irreducibility of \(V_{\rm aff}(\Lambda_q)\) places
it on the highest line. The annihilator in \(K_{r,1}\) of
\(U(\g[u])c\) must therefore be zero.

The vectors \(T_jc\) have distinct current degrees whenever they
are nonzero, since \(c\) is homogeneous for loop rotation.
We have \(T_0c\ne0\) because \(c\) is a finite lowest vector of
weight \(-\omega_q\) and \(\langle\omega_q,\theta^\vee\rangle=1\).

Suppose \(T_jc=0\) for some \(0<j<M\). All finite lowering
operators kill \(c\), and their adjoint actions generate \(\g\)
from \(e_\theta\). Taking successive commutators therefore gives
\((\g\otimes u^j)c=0\).
In minuscule components \(M\le3\), with equality only at node
\(5\) of \(E_7\). If \(j<M-1\), then \(M=3\), \(j=1\), and taking
brackets gives \((\g\otimes u^2)c=0\) as well. Thus in every
case the ideal \(\g\otimes u^{M-1}\) in the jet algebra of
Lemma~\ref{lem:uniform-jet} kills \(c\), hence kills the cyclic
module \((R_r)_1\). Since \((R_r)_1\) generates \(R_r\), this would
give \(T_{M-1}=0\), contrary to Proposition~\ref{prop:highest-root-modes}.
Thus the \(T_jc\)
are linearly independent.
\end{proof}

\subsection{Adapted charts and Poisson identities}\label{supp:de:app:adapted}

\subsubsection{The two simple-root actions on a strip}
Temporarily let \(Q\) be monic of degree \(d\), with roots
\(w_1,\ldots,w_d\), and let \(\deg R<d\). On the open set of
distinct nonzero roots define
\[ \mu_a=\sum_{j=1}^d\frac{R(w_j)w_j^a}{Q'(w_j)},\qquad \Delta_m^a=\det(\mu_{a+r+s})_{0\leq r,s<m}. \]
We take \(\Delta_0^a=1\). By interpolation,
\(\mu_a=[T^{d-1}](T^aR\bmod Q)\). Thus the moments are regular
even at repeated roots, after inverting \(Q(0)\) for negative \(a\).

\begin{lemma}\label{supp:de:lem:Bezout-strip}
Let \(q_0=Q(0)\), and let \(\mathcal B\) be the coefficient matrix of \(\frac{Q(X)R(Y)-Q(Y)R(X)}{X-Y}\). For \(1\leq m\leq d\), with row and column indices starting at zero,
\begin{align*}
 q_0^m\Delta_m^{-m}
   &=(-1)^m\det\mathcal B_{\{0,\ldots,m-1\},\{d-m,\ldots,d-1\}},\\
 q_0^{m-1}\Delta_m^{1-m}
   &=\det\mathcal B_{\{0,\ldots,m-2,d-1\},\{d-m,\ldots,d-1\}}.
\end{align*}
These two functions and \(q_0^{m+1}\Delta_m^{-m-1}\) for \(m<d\)
are invariant under \(Q\mapsto Q+tR\). We also have
\begin{equation}\label{supp:de:eq:Hankel-DJ}
 \Delta_m^a\Delta_m^{a+2}
   =(\Delta_m^{a+1})^2+\Delta_{m-1}^{a+2}\Delta_{m+1}^a.
\end{equation}
\end{lemma}
\begin{proof}
Let \(L_j(T)=Q(T)/(T-w_j)\). The Bezout polynomial is
\[ \sum_j\frac{R(w_j)}{Q'(w_j)}L_j(X)L_j(Y). \]
The highest coefficients of the \(L_j\) form a reversed
Vandermonde matrix. Their lowest coefficients are obtained by a
unitriangular change from \(-q_0w_j^{-a-1}\), starting at \(a=0\).
Cauchy--Binet gives the two minors, and the Bezout polynomial is
unchanged by \(Q\mapsto Q+tR\). Desnanot--Jacobi condensation of
the consecutive Hankel matrix gives \eqref{supp:de:eq:Hankel-DJ}.
Take \(a=-m-1\) and multiply by \(q_0^{2m}\). The right side
involves only the first minors of sizes \(m,m-1,m+1\), while the
left side is the third function times the second. The second minor
is generically nonzero, so the third function is invariant as well.
\end{proof}

We work at \(c=1\). Consider conjugation of \(\bar g\) by \(G\)
if \(\mu=0\), and by the derived Levi if \(\mu\ne0\).
In the latter case \(i\ne q\) and we use the simple roots after
conjugation by \(W\) in \eqref{de:eq:ward-matrices}.
The columns of \(v_j\) and \(f_iv_i\) are independent of the
based representative. Indeed the stabilizer described after
\eqref{supp:de:eq:shifted-QQ} is normalized by \(W\).
Its roots \(\beta\) kill \(f_iv_i\) as well as all highest
vectors since \(i\ne q\) and \(\beta-\alpha_i\), if a root,
is still positive.

Write \(E_i,F_i\) for the two infinitesimal actions on this slice.
Normalize \(E_iQ_i=S_i\). For a neighbor \(j\) we have
\begin{equation}\label{supp:de:eq:adjacent-root-identity}
 Q_iE_iS_j-S_iS_j=-Q_jT_{ij}.
\end{equation}
Here \(S_i=E_iQ_i\), and \(T_{ij}\) is the coefficient obtained by applying the two adjacent root operators to the fundamental covector. To verify the identity, let \(v_i^\vee\) denote the highest covector dual to \(v_i\), and apply
\[ v_i^\vee\otimes v_j^\vee e_je_i -v_i^\vee e_i\otimes v_j^\vee e_j +v_i^\vee e_ie_j\otimes v_j^\vee \]
to the Cartan component of \(V(\omega_i)\otimes V(\omega_j)\). At the only relevant weight, the spanning vectors are obtained by \(f_if_j\) and \(f_jf_i\). The three evaluations are respectively \((1,-1,0)\) and \((0,-1,1)\). This proves \eqref{supp:de:eq:adjacent-root-identity}. Nonadjacent colors commute.

Thus \(E_i\) fixes \(S_j(w_{j,b})/Q_i(w_{j,b})\) whenever
\(j\) is adjacent to \(i\). Indeed \(E_iQ_j=0\), so we may evaluate
\eqref{supp:de:eq:adjacent-root-identity} at a root \(w_{j,b}\)
of \(Q_j\). On its own color the action is \(Q_i\mapsto Q_i+tS_i\)
with \(S_i\) fixed.

For lowering, \(R=F_iQ_i\) is a nonzero scalar multiple of
\(S_i^{\mathrm{op}}\). Indeed, the highest covector kills \(f_i\)
on the left, and \(f_i^2v_i=0\) on the right. Thus \(F_i\) fixes
\(R\) and acts by \(Q_i\mapsto Q_i+tR\). It fixes \(Q_j,S_j\)
for \(j\ne i\), since \(f_iv_j=0\) and \([e_j,f_i]=0\).

\paragraph*{Reversal of an edge}
Write \(P_i=\prod_a w_{i,a}\). For \(i\to j\) the rectangular
sequence of \cite[Section~5.3]{SS} consists of
\((2d_i-1)(2d_j-1)\) mutations. In the classical field it gives
\begin{equation}\label{supp:de:eq:edge-reversal}
 \widehat D_{i,a}=(-1)^{d_j}P_j^{-1}Q_j(w_{i,a})D_{i,a},\qquad
 \widehat D_{j,b}=w_{j,b}^{d_i}D_{j,b}/Q_i(w_{j,b}).
\end{equation}
We pull the reversed seed characters back to the original chart.
They are universally Laurent by \cite[(3.8)--(3.10) and the ensuing discussion]{SS}
and Lemma~\ref{supp:de:lem:ordinary-tori}. By
\cite[Corollary~5.9 and Proposition~5.11]{SS} we conjugate their
difference operators term by term, replacing each shift \(D\)
by \(F^{-1}DF\), where
\(F=\prod_{a,b}\Psi(w_{i,a}/w_{j,b})\) by \cite[(2.23)]{SS}
with arrow character one. Here \(\Psi\) denotes the quantum
dilogarithm of \cite[(2.11)]{SS}. Write
\(z=w_{i,a}/w_{j,b}\). The shifts \(D_{i,a},D_{j,b}\) replace
\(z\) by \(q^2z,q^{-2}z\), respectively. The identity
\(\Psi(q^2z)=(1-qz)\Psi(z)\) gives factors
\(1-qz\) and \((1-q^{-1}z)^{-1}\). Only these rational factors
and finitely many seed mutations need to be evaluated at \(q=1\).
The latter have generically nonzero denominators by birationality.
Multiplying over the other color gives \eqref{supp:de:eq:edge-reversal}.
For the framing arrow into \(r\) take \(d_i=1\), \(w_{i,1}=1\)
and use the second formula \cite[(5.3)--(5.4)]{SS}.

For an incoming edge \(j\to i\) we can instead read the sequence
for \(i\to j\) backwards, including its relabeling. The roots are
unchanged, so inverting \eqref{supp:de:eq:edge-reversal} gives
\[ \check D_{i,a}=(-1)^{d_j}P_jD_{i,a}/Q_j(w_{i,a}),\qquad \check D_{j,b}=w_{j,b}^{-d_i}Q_i(w_{j,b})D_{j,b}. \]
At the framing take \(Q_j(T)=T-1,\ P_j=1\) and omit the second
shift. This choice of reversal introduces no power of \(w_{i,a}\)
in the first shift.

\paragraph*{The exchange matrix under reversal}
With principal coefficients \([B\mid C]\), write \(C_v\) for the
\(c\)-vector at vertex \(v\), the \(v\)th row of \(C\).
A vertex is \emph{green} if \(C_v\ge0\), and \emph{red} if \(C_v\le0\).
A reddening sequence is \emph{maximal green} if every mutation is at
a green vertex. The empty sequence suffices in rank zero
\cite[Definition~1.0.4]{COrbBHIT}.

Locally number the colors \(0,1\) and let \(e\) be the vertex
for the arrow \(0\to1\), with dimensions \(a,b\).
Use the sign \(-B^{\rm tr}\) of Section~\ref{recipe:de}. Its mutable
entries are the pairings of the directions in
Lemma~\ref{supp:de:lem:tree-lattice}, with
\(\langle\mathbf p_{i,h},\mathbf x_{j,k}\rangle=\delta_{ij}\delta_{hk}\).
Set \(X=2a-2,\ Y=2b-2\). In the Baxter order of
\cite[Section~5.3]{SS}, we visit the cells
\(0\le x\le X,\ 0\le y\le Y\) by increasing \(d=x-y\).
On each diagonal we take even \(x\) in increasing order, then odd
\(x\) in decreasing order. Cell \((x,y)\) mutates vertex \(1+x+y\)
in the order
\[ (s_1,t_1,\ldots,s_{b-1},t_{b-1},e,T_1,S_1,\ldots,T_{a-1},S_{a-1}), \]
where \(S_h,T_h\) denote the strip positions of color \(0\)
and \(s_h,t_h\) those of color \(1\). We call this the
\emph{Baxter sequence} for \(e\).

\begin{lemma}\label{lem:rectangle-action}
Every mutation in the Baxter sequence is green. After relabeling, it
restores the two strips, reverses \(e\) and fixes every other
mutable direction. The only \(c\)-vector that changes is
\(C_e=-\mathbf e_e-U_0-U_1\), where \(\mathbf e_v\) is the initial
unit vector at \(v\) and \(U_i\) is their sum on strip \(i\).
\end{lemma}
\begin{proof}
Identify unit vectors with the initial directions. Under mutation
the pairings of the current \(c\)-vectors give the current exchange
entries. We claim that at cell \((x,y)\) the vector to be mutated is
\begin{equation}\label{supp:eq:rectangle-c-root}
 c_{xy}=\sum_{j=y+1}^{Y+x+1}\mathbf e_j.
\end{equation}
Indeed, the initial vectors are consecutive differences in the list
\(L_0,\ldots,L_Y,A_0,\ldots,A_X\), where
\[
\begin{aligned}
 A_{2r}&=\mathbf p_{0,r+1},&
 A_{2r+1}&=\mathbf p_{0,r+2}+\mathbf x_{0,r+2}-\mathbf x_{0,r+1},\\
 L_{2s}&=\mathbf p_{1,s+1},&
 L_{2s+1}&=\mathbf p_{1,s+1}+\mathbf x_{1,s+1}-\mathbf x_{1,s+2}.
\end{aligned}
\]
Thus \(c_{xy}=L_y-A_x\). The lists are orthogonal, with
\(\langle A_u,A_x\rangle=\Omega(u,x)\) and
\(\langle L_v,L_y\rangle=-\Omega(v,y)\), where
\(\Omega(i,j)=\operatorname{sgn}(i-j)\) for consecutive indices
or odd indices at distance two, and is zero otherwise. Hence
\begin{equation}\label{supp:eq:rectangle-root-pairing}
 \langle c_{uv},c_{xy}\rangle=\Omega(u,x)-\Omega(v,y).
\end{equation}

We show that each mutation interchanges the adjacent letters
\(L_y,A_x\). At the start of diagonal \(d\), the lists are merged
in order of the keys \(v\) for \(L_v\) and \(u-d\) for \(A_u\),
with \(L\) before \(A\) at ties. Thus \(L_y,A_x\) have \(x+y\)
predecessors. Pair each letter with \(c_{xy}\). The values are
\(1,-1\) at keys \(y-1,y+1\), respectively, and zero at \(y\)
or beyond distance two. At keys \(y-2,y+2\), only odd indices
give nonzero values, respectively \(1,-1\). These values are
nondecreasing within each key. Indeed, \(A_{x-2}\) precedes
\(L_{y-2}\) exactly for even \(x\), and \(A_{x+2}\) precedes
\(L_{y+2}\) exactly for odd \(x\), whenever both letters exist.
Thus the only drops are by one at the gaps immediately before
and after the pair, when present. Green mutation adds \(c_{xy}\)
at precisely those gaps and negates it at the pair. This proves
the interchange and \eqref{supp:eq:rectangle-c-root} by induction.

The final order \(A_0,\ldots,A_X,L_0,\ldots,L_Y\) restores both
strips. Its middle difference is \(A_X-L_0\), the direction of
the reversed edge and the negative sum of all initial differences.
An outside edge at color \(h\) contributes either
\(-\mathbf p_{h,1}\) or \(\mathbf p_{h,d_h}\) there. Its pairing
with \(L_y-A_x\) is, respectively, \(-\delta_{x,1}\) or
\(-\delta_{x,X-1}\) for \(h=0\), and \(-\delta_{y,1}\) or
\(-\delta_{y,Y-1}\) for \(h=1\). These entries are nonpositive,
so no green mutation changes the outside vector. Disjoint directions
pair to zero. A framing arrow is the case of an extra leaf of
dimension one, since the framing character is central.
\end{proof}

\begin{proposition}\label{supp:de:prop:finite-strip-charts}
In a neutral component each finite simple current has an adapted
chart. For \(E_i\) reverse the outgoing edges by the Baxter sequences,
then perform \(d_i\) rounds of strip mutations. For \(F_i\) reverse
the incoming edge by the inverse sequence. The columns in
\(B^{\rm tr}\) are respectively nonnegative and nonpositive.
The same constructions apply on the residual slice of a minuscule
component at each active Levi color \(i\ne q\).
\end{proposition}
\begin{proof}
At \(c=1\) write \(d=d_i,\ Q=Q_i,\ q_0=Q(0)\), and let
\(R=S_i\) for raising and \(R=F_iQ_i\) for lowering.
Write \(f\doteq g\) if the quotient is a scalar times a Laurent
monomial in the active principal coordinates \(\varphi_j\).

For raising, the reversals make \(i\) a sink. By
\eqref{supp:de:eq:edge-reversal} the shifts \(\widehat D_{i,a}\)
are \(R(w_{i,a})\) times a common factor in the other principal
coordinates, up to scalar. At a former child \(j\), the dependence
on \(S_j,Q_i\) is through the invariant ratio following
\eqref{supp:de:eq:adjacent-root-identity}.
For lowering, the inverse reversal makes \(i\) a source. Now
\(\check D_{i,a}^{-1}\) is \(R(w_{i,a})\) up to a common factor
of the same kind. Indeed, at \(w=w_{i,a}\) the identity
\eqref{supp:de:eq:shifted-QQ} gives
\[ \check D_{i,a}^{-1}=(-1)^{d_j}\frac{Q_j(w)\prod_{k\in\deSeedch(i)}Q_k(w)}{P_j S_i(w)}=\frac{(-1)^{d_j+1}}{P_j}S_i^{\mathrm{op}}(w), \]
where \(j\) is the former parent, possibly the framing vertex.
If \(j\) is a gauge vertex, \(Q_i(w_{j,b})\) cancels the
corresponding factor in the denominator of \(D_{j,b}\).
In either case all shifts at other colors are fixed, and the
product of the shifts at \(i\) is fixed since
\(\operatorname{Res}(Q+tR,R)=\operatorname{Res}(Q,R)\).

We describe the coordinates after reversal. Write \(t_m,s_m\)
for the two strip variables at \(i\). At a sink their characters
are \(\mathbf X_{i,m},\mathbf P_{i,m}+\mathbf X_{i,m}\) modulo
principal characters. At a source subtract \(\mathbf X_{i,d}\)
from both. Indeed, these characters have the prescribed strip
pairings and pair trivially with all edge directions in
Lemma~\ref{lem:rectangle-action}. By the same calculation the
product of the incident edge variables has character
\(\mathbf X_{i,d}\) at a sink and \(-\mathbf X_{i,d}\) at a source.
Every coordinate off the strip pairs trivially with the strip
directions, so its coefficients on the \(\mathbf x_{i,a}\) are
constant in \(a\), as are those on the \(\mathbf p_{i,a}\).
Thus, by the Whittaker formulas in
Section~\ref{supp:de:app:integral}, it involves the shifts at \(i\)
only through their product, up to principal factors.

It suffices to prove invariance up to \(\doteq\) for each mutable
coordinate. Its order at every principal divisor is zero by
Proposition~\ref{supp:de:prop:residual-upper}\textup{(a)}, the residue
calculation in Section~\ref{supp:de:app:integral} and
Lemma~\ref{supp:de:lem:valuation-residue}. A nonzero invariant
rational function also has order zero at \(\varphi_i\). To see
this, write it as \(\varphi_i^k u\) with \(u\) a local unit.
Differentiating and reducing modulo \(\varphi_i\) after division
by \(\varphi_i^{k-1}\) gives \(kuD\varphi_i=0\) there. By
\eqref{supp:de:eq:shifted-QQ}, \(D\varphi_i\) is a unit at the
generic point for either action \(D\). Hence \(k=0\). The other
principal coordinates are fixed. This proves invariance off the
strip, except at \(\varphi_i\).

\emph{Raising.} Set \(A_m(p)=\Delta_m^{d-m-p}\). At the two ends
we have
\[ A_0(p)=1,\qquad A_d(p)=(-1)^{\binom d2}P_i^{-p}\prod_a R(w_{i,a})\doteq\prod_{e\ {\rm incoming}}x_e , \]
where \(x_e\) is the variable of the edge \(e\).
By \eqref{de:eq:moments}, initially \(t_m\doteq A_m(0)\) and
\(s_m\doteq A_m(-1)\). One round mutates all \(s_m\) and
interchanges the labels \(s_m,t_m\). After \(p\) rounds we claim
that \(t_m\doteq A_m(p)\) and \(s_m\doteq A_m(p-1)\).

Indeed, \eqref{supp:de:eq:Hankel-DJ} gives
\[ A_m(p-1)A_m(p+1)=A_m(p)^2+A_{m-1}(p)A_{m+1}(p). \]
The two mutable monomials on the right are precisely those of the
exchange at \(s_m\), by the sink matrix in the proof of
Proposition~\ref{prop:tree-column-signs}. To check their relative
coefficients, invert the principal coordinates. The moment formula
makes \(A_m(p+1)\) regular there, hence Laurent in the seed mutated
at \(s_m\) by Proposition~\ref{supp:de:prop:residual-upper}\textup{(b)}.
Substituting the exchange for \(s_m\) shows that the exchange
binomial divides the right side in the Laurent ring of the other
variables. In both polynomials the least and greatest exponents
of \(t_m\) are zero and two. Each extremum is additive under
multiplication, so the quotient is independent of \(t_m\).
Comparing the square terms gives a principal monomial up to scalar,
proving the induction.
At \(p=d\) the two expressions are equivalent to
\(q_0^m\Delta_m^{-m}\) and \(q_0^{m-1}\Delta_m^{1-m}\), both
invariant by Lemma~\ref{supp:de:lem:Bezout-strip}.

\emph{Lowering.} At the source we can read both invariants directly.
Suppress the color in \eqref{supp:de:eq:subset-functions} and
indicate the shifts in parentheses. For \(K=d-m\), taking
complementary subsets gives
\[ \frac{\deSeedHH_m^{(k)}(\check D)}{\deSeedHH_d^{(0)}(\check D)}=(-1)^{mK}P_i^{K+k}\deSeedHH_K^{(-d-k)}(\check D^{-1})\doteq q_0^{K+k}\Delta_K^{-K-k}. \]
The quotient on the left represents \(t_m\) for \(k=0\) and
\(s_m\) for \(k=1\), up to principal factors. The first and third
invariants of Lemma~\ref{supp:de:lem:Bezout-strip} apply.

For \(d>1\) we obtain \(t_m\doteq q_0\Delta_1^{-1}=-R(0)\)
with \(m=1\) for raising and \(m=d-1\) for lowering. For \(d=1\)
we obtain \(R(0)\) up to principal factors from the incoming
product for raising and the outgoing product for lowering.
In each case \(R(0)\) has order zero also at \(\varphi_j\) for
\(j\ne i\). Indeed, over the generic point of \(Q_j(0)=0\)
interpolation expresses \(R(0)\) as a nonzero linear combination
of the independent values \(S_i(w_{i,a})\) or, by
\eqref{supp:de:eq:shifted-QQ}, of their reciprocals
(Section~\ref{supp:de:app:integral}). Thus \(D\varphi_i\) is the
indicated monomial up to scalar. Its exponent vector is the
\(\varphi_i\)-column for raising and its negative for lowering.
Here we use only the ordinary arrows in \eqref{eq:tree-column}
and the strip recurrence in the proof of
Proposition~\ref{prop:tree-column-signs}, which follow from
Lemma~\ref{lem:rectangle-action} and matrix mutation.

In a neutral component both currents fix \(c\). By homogeneity
the lift can introduce only a power of \(c\) in the coefficient.
Its exponent is nonnegative since the coefficient is regular and
the mutable variables have order zero at \(c\). Both currents move
\(b_i\), so Lemma~\ref{lem:no-frozen-factors} forces the exponent
to vanish.
\end{proof}

\subsubsection{Principal coordinates and reddening}
For a nonempty chamber word we must also follow the entries
between principal coordinates in \eqref{de:eq:half-tree}. Work in
the spectral array before adjoining the word, divided by two, so
that an arrow \(i\to j\) gives \(b_{p_i,p_j}=1/2\).
We show that the Baxter sequence changes this entry to \(-1/2\)
and leaves the other pairs of principal coordinates unchanged.

Use the local notation of Lemma~\ref{lem:rectangle-action}, with
\(i,j\) in place of \(0,1\). On the rectangle the initial
\(p_i\)-column has a single \(+1\) at \(T_{a-1}\), or at \(e\)
if \(a=1\). The \(p_j\)-column has \(-1\) at \(e\) and, if
\(b>1\), \(+1\) at \(t_{b-1}\). These entries follow by taking
the coefficients of \(\mathbf P_{i,a}\) and \(\mathbf P_{j,b}\)
in the directions of Section~\ref{recipe:de}.
The other principal columns vanish on this rectangle.

Adjoin a formal vector for each \(p_h\) and extend
the skew pairing by the corresponding entries of the array.
At a green mutation with vector \(c\), a vector \(v\) away from
the mutated position changes by \([\langle v,c\rangle]_+c\).
Taking pairings gives the usual matrix mutation, also for the
half-integer entries between principal coordinates.

At the mutation \((x,y)\), the entry in the \(p_i\)-column is
\(\mathbf1_{x\ge X-1}\) by \eqref{supp:eq:rectangle-c-root}.
Indeed the initial \(p_i\)-column is nonnegative there, so the
vector at \(p_i\) receives no additions.
For \(p_j\) we compute the opposite entry, from \(p_j\) to the
mutated vertex. Its positive part is one exactly at
\((2r,Y)\), \(0\le r<a\), and zero elsewhere.
Indeed, initially the pairing with \(c_{xy}\) is \(\delta_{y,Y}\).
By green mutation and \eqref{supp:eq:rectangle-root-pairing},
if the assertion holds up to this cell, the current entry is
\[ \delta_{y,Y}+\sum_{(2r,Y)\prec(x,y)}\bigl(\Omega(2r,x)-\Omega(Y,y)\bigr), \]
where \(\prec\) is the order of mutation. For \(y=Y\) an odd
\(x\) loses one from \(x-1\), while an even \(x\) has no correction.
For \(y<Y\) the terms in \(\Omega(2r,x)\) sum to zero. When
\(x\) is odd both neighbors have already occurred, including
\(x+1\) in the tie at \(y=Y-1\). Also \(\Omega(Y,y)\ge0\).
This proves the assertion by induction.

The \(p_i\)-entry can be positive only at \(x=X-1,X\), and
\(X\) is even. Thus the only change to \(b_{p_i,p_j}\) is \(-1\) at
\((X,Y)\). Neither principal column meets the opposite strip
after reversal. For \(p_i\) this follows from the restored strip
vectors. For \(p_j\) the total addition to its direction is
\(\sum_r c_{2r,Y}=a\mathbf p_{j,b}-\mathbf P_{i,a}\),
which pairs to zero with the \(i\)-strip. Thus subsequent
mutations on the chosen strip leave these half-integers unchanged.

For the relative chart needed below we use this forward sequence
also on the incoming edge \(j\to i\). Write \(d=d_i,\ h=d_j\),
with \(h=1\) at the framing. Let \(\epsilon_v\) denote the unit
column at \(v\). For \(d>1\) the new \(p_i\)-column on the mutable
vertices is \(-h\epsilon_{s_{d-1}}+(h+1)\epsilon_{t_{d-1}}\).
Indeed, the addition \(h\mathbf p_{i,d}-\mathbf P_{j,h}\)
computed above pairs only with the last two strip directions,
and the reversed edge has zero entry. At the framing replace
\(\mathbf P_{j,h}\) by \(\boldsymbol\zeta\).
At this source the strip entries are
\(b_{s_m,t_k}=2\delta_{mk}-\mathbf1_{|m-k|=1}\) and
\(b_{e,s_m}=-b_{e,t_m}=\delta_{m1}\) for each outgoing edge \(e\).
Mutating all \(s_m\) and exchanging the strip labels restores
these entries and replaces \(h\) by \(h-1\) in the column.
Indeed, only the diagonal entry \(-2\) contributes to the other
positions before the interchange. After \(h\) rounds the column is
\(\epsilon_{t_{d-1}}\). For \(d=1\) it is already the sum of the
outgoing unit columns. Since every incident arrow now points away
from \(i\), for the finite Cartan matrix \(C\) we obtain
\begin{equation}\label{supp:de:eq:half-Cartan-row}
 b_{p_i,p_j}=-\tfrac12C_{ij}\quad(j\ne i),\qquad b_{p_i,p_i}=0 .
\end{equation}
The \(p_i\)-column is therefore nonnegative on the residual
mutable vertices in the same chart as \eqref{supp:de:eq:half-Cartan-row}.
The calculation uses only the matrix and applies also at \(q\)
when \(q\) is active.

\paragraph*{Adjoining the minuscule word}
\begin{lemma}\label{supp:de:lem:relative-word-extension}
Suppose each active principal color has the relative chart
\eqref{supp:de:eq:half-Cartan-row} and the residual mutable quiver admits a
reddening sequence. After adjoining a positive reduced word by the rule
of Section~\ref{recipe:de}, the mutable quiver still admits a
reddening sequence, and the column of the last coordinate of each
color can be made nonnegative or nonpositive. We omit any constant
principal coordinate.
\end{lemma}
\begin{proof}
Consider a prefix of the word and a color \(i\). Write
\(z_0,\ldots,z_l\) for the coordinates of color \(i\) so far,
starting with the principal coordinate when present. If the list is
empty there is nothing to check. Otherwise apply the relative
residual sequence at \(i\) when \(i\) is active, then mutate
\(z_0,\ldots,z_{l-1}\). We claim that the column of \(z_l\) is
nonnegative on the mutable vertices.

Fix a mutable vertex outside the chain. Write \(\alpha_t\) for
its entry against \(z_t\) before the chain mutations and \(a_t\)
for the entry after the preceding mutations. Since the chain
has consecutive entries \(b_{z_{t-1},z_t}=-1\), mutation gives
\(a_t=\alpha_t+\min(a_{t-1},0)\), with \(a_{-1}=0\).
For a residual vertex only \(\alpha_0\) can be nonzero and it is
nonnegative.

For a neighboring color, follow the interval during which its
chosen coordinate is the latest of that color. The word rule in
Section~\ref{recipe:de} gives \(-1\) at the \(i\)-coordinate
current at the start of this interval and \(+1\) at the one
current at its end. Indeed each end contributes a half, and
each intervening \(i\)-step contributes \(-1/2,+1/2\) at its
old and new positions. At an initial principal coordinate the
first half comes from \eqref{supp:de:eq:half-Cartan-row}.
If the positions agree, the two contributions cancel. When the
initial \(i\)-coordinate is constant we omit its entry. Thus in every
case the recurrence gives \(a_l\ge0\). Nonneighbors contribute
zero, and for \(l>0\) the final chain mutation gives \(+1\)
at \(z_{l-1}\). This proves the claim.

When we append the next letter \(i\), only entries among old frozen
positions and the new position change before unfreezing \(z_l\).
The preceding mutations therefore make every nonzero entry in
the new column at \(z_l\) positive on the older mutable vertices.
This gives a triangular extension by one vertex, or no extension
if the predecessor is constant. Mutation invariance and
\cite[Lemmas~2.2--2.3]{de-BucherMachacek} preserve reddening at each
step. Lemma~\ref{lem:opposite-sign} gives the other sign.
\end{proof}

\paragraph*{Reddening of the spectral seeds}
\phantomsection\label{proof:de-spectral-reddening}
For a nonempty residual tree the direction pairing in the proof of
Lemma~\ref{supp:de:lem:tree-lattice} identifies the principal matrix
with that of the singly framed tree in \cite[Section~6, (6.2)]{SS},
up to simultaneous reversal of the arrows. The Donaldson--Thomas
sequence there gives reddening, and reversal and relabeling handle
the opposite orientation. An empty tree requires no mutations.
This settles the neutral case. In a minuscule component we apply
Lemma~\ref{supp:de:lem:relative-word-extension} to the chamber word
using the relative charts of \eqref{supp:de:eq:half-Cartan-row}.

\subsubsection{Finite lowering charts in minuscule components}
We now follow the actual action on the chamber minors. The color of
the moving minor can change as the word grows.

\begin{proposition}\label{prop:levi-lowering}
In a minuscule component the finite lowering current \(F_i\)
has a chart of the form \eqref{eq:spectral-chart} at
\(b_{\pi^{-1}(i)}\), with nonpositive column in the convention
of \eqref{de:eq:half-tree}.
\end{proposition}
\begin{proof}
By Proposition~\ref{supp:de:prop:boundary-strings}, every finite
\(F_i\) fixes \(c=b_q\). We may therefore work at \(c=1\).
In every seed the other coordinates are algebraically independent
after this specialization. Indeed, dividing each by the corresponding
power of \(c\) gives independent coordinates of degree zero on the
product chart \eqref{supp:de:eq:component-chart}.

\emph{The Levi action.}
Suppose \(i\ne q\) and write \(a=\sigma_L(i)\).
The derived Levi normalizes \(U_\mu^-\) and centralizes \(z^{-\mu}\).
Thus it acts by conjugation on \(n_-\) and on the based loop
\(g\), up to the right ambiguity considered before
\eqref{supp:de:eq:adjacent-root-identity}. That ambiguity fixes
the highest columns also after conjugation by \(W\).

By \eqref{de:eq:ward-matrices}, \(W\) sends \(f_i\) to a multiple
of \(e_a\). The right action of \(e_a\) kills each highest vector
\(v_k\). Consequently \(D=F_i\) acts on both \(\bar g(z)v_k\)
and \(Hv_k\) by left multiplication by \(e_a\), up to the same
nonzero scalar. If \(a\) is active, perform the raising sequence of
Proposition~\ref{supp:de:prop:finite-strip-charts} at \(a\).
Only \(p_a\) moves among the residual coordinates, and its derivative
is a mutable monomial up to scalar. If \(a\) is inactive, the
residual tree is empty. Indeed, a zero entry away from the leaf \(q\)
in \(C\mathbf d=\lambda-\mu\) forces all its neighbors to have
zero entries. The diagram with \(q\) removed is connected.

\emph{Ordering the letters.}
Let \(u\) be the prefix already read and write \(w=w_Lw_0=uv\).
At the end of each step we require \(u^{-1}\alpha_a=\alpha_j\)
for a simple root, initially \(j=a\).
Since \(w^{-1}\alpha_a=\alpha_{\varsigma(i)}\), we have
\(s_jv=vs_{\varsigma(i)}\). A first letter \(h\) of \(v\) cannot
equal \(j\), since \(v^{-1}\alpha_j>0\).
If \(h\) is not adjacent to \(j\), read \(h\) alone.
Otherwise we may read \(h,j\) together. Indeed
\(v^{-1}s_j\alpha_h=s_{\varsigma(i)}v^{-1}\alpha_h<0\), since
\(v^{-1}\alpha_h<0\) and it cannot be \(-\alpha_{\varsigma(i)}\).
Thus \(j\) is a left descent of \(s_hv\).
After the pair, \(s_js_h\alpha_j=\alpha_h\), so \(h\) replaces \(j\).
The word is fully commutative by
Section~\ref{supp:de:subsec:matrix-amalgamation}. This choice changes
the original seed only by relabeling.

\emph{The moving coordinate.}
We may calculate on a prefix of the word. A suffix adds entries only
among the latest coordinates of the prefix and the new positions.
All preceding mutations are at residual mutable positions or at
principal coordinates and chamber minors already superseded in the
prefix. Adding the suffix leaves the row and column of each such
position unchanged. The mutation formula therefore gives the same
exchanges in the full seed.

Write \(z\) for the latest coordinate of color \(j\), taking \(z=1\)
if it is absent. Let \(N_j\) be the set of latest coordinates of
the neighbors of \(j\), omitting constants. We prove by induction
that \(D\) fixes all coordinates of the prefix except possibly \(z\).
When \(z\ne1\), we also prove that \(Dz\) is proportional to a
monomial \(M\) in the other coordinates and that the entries in
the array divided by two satisfy
\[ b_{k,z}=-\deg_{x_k}M+\tfrac12\mathbf1_{\{x_k\in N_j\}} . \]
Here \(\deg_{x_k}M\) is the exponent of \(x_k\).
Initially the mutable entries follow from the strip calculation,
and the remaining entries from the raising case of
\eqref{supp:de:eq:half-Cartan-row}. A single nonadjacent letter
preserves the assertion, since the new minor is fixed by \(D\)
and no entry at \(z\) changes.

For a pair \(h,j\), let \(x\) be the old coordinate of color \(h\),
again taking \(x=1\) if it is absent. Let \(y,Z\) be the new
chamber minors, in that order. The four left extremal weights
for \(z,x,y,Z\) are
\(u\omega_j,u\omega_h,us_h\omega_h,us_hs_j\omega_j\).
The last two have pairings \(1,0\) with \(\alpha_a^\vee\), so
\(D^2y=DZ=0\) by the extremal strings. We also have
\begin{equation}\label{supp:de:eq:word-differential-identity}
 z\,Dy=\lambda y\,Dz+\lambda' xZ,\qquad
 \lambda,\lambda'\in\C^\times .
\end{equation}
Indeed, on \(\dot u^{-1}H\) the action becomes left multiplication
by \(e_j\) up to scalar. With \(\ell_k=v_k^\vee\), the left covectors
for \(z,Dz,x,y,Dy,Z\) are, up to normalization,
\[ \ell_j,\quad\ell_j e_j,\quad\ell_h,\quad\ell_h e_h,\quad \ell_h e_h e_j,\quad\ell_j e_j e_h . \]
The three-covector identity in the proof of
\eqref{supp:de:eq:adjacent-root-identity} gives
\eqref{supp:de:eq:word-differential-identity}.

If \(z=1\), then \(Dy\) is proportional to \(xZ\).
The word rule gives the column of \(y\) directly, with monomial
\(xZ\) and neighbor set \(N_h\). Otherwise let \(G=\gcd(M,xZ)\).
When \(x\ne1\), the first new letter adds the missing half at \(x\).
The two letters together contribute \(+1\) at \(Z\) and \(-1\)
at \(y\) in the column of \(z\). Thus this column is the exponent
vector of \(xZ/(My)\).

Mutate at \(z\), writing \(zz'=A xZ/G+B My/G\) at \(c=1\),
with \(A,B\ne0\). We use the degree argument of
\cite[proof of Proposition~4.2]{FeiSchubert}. The right side has
\(D\)-degree at most one since \(D^2y=0\) and \(D\) fixes
\(x,Z,M,G\). By Theorem~\ref{thm:spectral-upper}, \(z'\) is regular
before specialization and \(D\) fixes \(c\). Thus \(z'\) lies in
the specialized ring on which \(D\) acts locally nilpotently.
Since \(z\) has degree one, additivity forces \(Dz'=0\).
Differentiating gives \((Dz)z'=B(M/G)Dy\), so \(Dy\) is
proportional to \(Gz'\).

For the column at \(y\), the word rule before mutation gives
the half contributions of the latest neighbors of \(h\) minus the
exponents of \(xZ\), away from \(z\). Since \(b_{z,y}=1\),
mutation adds the exponents of \(xZ/G\) at these positions and
gives \(-1\) at \(z'\). This is precisely the asserted formula
with \(Gz'\) in place of \(M\).

At the end \(j=\varsigma(i)\) and \(z=b_{\pi^{-1}(i)}\) up to
normalization by \eqref{de:eq:color-map}. All the half contributions
are now at frozen positions. This gives the asserted mutable
exponents.

\emph{The color \(q\).}
Here \(f_q\) multiplies \(n_-\) on the left and fixes the loop.
It acts on \(H\) on the left through \(f_\theta\), since
\(w_L\alpha_q=\theta\). Write \(j=\varsigma(q)\).
As \(w^{-1}\theta=-\alpha_j\), we may end the word in \(j\),
with last inversion root \(\theta\). For each proper prefix \(u\),
\(u^{-1}\theta\) is positive. Hence all earlier chambers are
fixed. By \eqref{de:eq:color-map} the last chamber is
\(b_{\chi(\varsigma(q))}=b_{\pi^{-1}(q)}\) up to normalization.
Write \(w=u s_j\). Since \(u\alpha_j=\theta\), the length-one
string takes \(w\omega_j\) to \(u\omega_j\). The derivative is
therefore proportional to the previous coordinate of color \(j\),
with the same convention for a missing coordinate. The last letter
gives the negative of its exponent vector on the mutable positions.

Finally, homogeneity restores the powers of \(c\).
In the localized ring the lifts differ from the preceding
expressions by units \(\kappa c^m\), fixed by \(D\). This holds
throughout mutation because the \(c\)-column balances the degrees.
All powers of \(c\) in the resulting derivative are nonnegative
by regularity and Lemma~\ref{supp:de:lem:valuation-residue}.
Since \(\pi\) preserves marks, the two relevant frozen sections
have equal degree. Proposition~\ref{supp:de:prop:boundary-strings}
gives their Cartan weights, so Lemma~\ref{lem:no-frozen-factors}
excludes all frozen factors.
\end{proof}

\paragraph*{The first chamber and the minuscule node}
\phantomsection\label{proof:first-minuscule-chamber}
To construct the raising chart at \(c=b_q\), we first find
\(\partial_{e_\theta}c\) in a cluster. The first letter of
\(w=w_Lw_0\) is \(q\), since \(w^{-1}\alpha_i>0\) for
\(i\ne q\). With \(H=NL\) as in \eqref{de:eq:ward-matrices}, set
\(y=(f_qv_q,Nv_q)\) and \(u_q=(f_qv_q,Lv_q)\).
Only the highest and the \(\omega_q-\alpha_q\) components of
\(Lv_q\) contribute, so \(C_1=\epsilon_q(u_q+\varphi_q y)\).

On the cone chart of \eqref{supp:de:eq:inverse-Ward}, the
projection of \(c\,n_-g(z)e^\mu\) to the least-energy summand
is \(c\,n_-v_q\). Indeed, \(g(\infty)=1\) and every negative
loop mode increases energy. The representative \(W=\dot w_L^{-1}\)
fixes \(v_q\) and takes \(e_\theta\) to a multiple of \(e_q\).
Since \(N=\operatorname{Ad}(W)n_-\), we get
\[ (\partial_{e_\theta}c)(c\,n_-g(z)e^\mu)=-c(v_q,e_\theta n_-v_q)\ \propto\ cy . \]

For \(d_q=0\) the pole bound of
Section~\ref{supp:de:subsec:ward-loop} gives \(Lv_q=v_q\).
Thus \(C_1=\epsilon_q y\). The only other case is \(E_7\) at
\(r=5\), where \(q=7\) and \eqref{de:eq:main-dimension-vector}
gives \(\mathbf d=(2,3,4,6,5,3,1)\). Here we mutate at the
principal coordinate \(p_7\). At \(c=1\) the leaf \(7\) has
\(d_7=1\), so its adjacent polynomial is constant and
\[ \mathfrak a_7=S_7(0)=-u_7,\qquad \mathfrak t_7=1,\qquad M_7=\varphi_6 . \]
In the exchange ratio preceding \eqref{supp:de:eq:shared-ratio},
\(M_7\) cancels the parent factor. Since \(\nu_7=1\), the
normalization \eqref{de:eq:shared-sign-equations} gives
\[ \left.p_7p_7'\right|_{c=1}\ \propto\ C_1+\epsilon_7\mathfrak a_7 =\epsilon_7\varphi_7 y. \]
As \(p_7|_{c=1}\) is proportional to \(\varphi_7\), the new
coordinate restricts to a nonzero multiple of \(y\).

In both cases the resulting cluster variable differs from
\(\partial_{e_\theta}c\) by a scalar and a power of \(c\), by
homogeneity. Both have order zero at \(c\). The cluster variable
is prime and distinct from \(c\), and \(\partial_{e_\theta}c\)
has degree one and weight \(\theta-\omega_q\). Thus they are
proportional.

Choose a saturated chain from \(\alpha_q\) to \(\theta\) in the
positive root poset. We can always add a simple root until we
reach \(\theta\), and the coefficient of \(\alpha_q\) stays one.
Follow the chain backwards, starting at \(\partial_{e_\theta}c\).
For each step \(\beta\mapsto\beta-\alpha_j\) we have \(j\ne q\)
and \(\langle\beta-\omega_q,\alpha_j^\vee\rangle=1\). Thus
\(F_j\) acts by a maximal lowering of length one in the minuscule
summand. By
Proposition~\ref{prop:levi-lowering} and
Corollary~\ref{supp:de:lem:maximal-cluster-derivative} we reach
\(E_qc\) as a degree-one cluster monomial, up to scalar.
It is a single mutable variable. Indeed, its weight
\(-\omega_q+\alpha_q\) has coefficient \(-1\) at the neighbor
of \(q\), of mark two, whereas a degree-one frozen section can
have a negative coefficient only at a node of mark one.

\subsubsection{Finite raising charts in minuscule components}\label{supp:de:subsec:grading-twist}
The lowering charts of Proposition~\ref{prop:levi-lowering} have
nonpositive columns. Hence
Proposition~\ref{supp:de:prop:finite-Poisson} gives a compatible
bracket satisfying \eqref{supp:de:eq:finite-cocycles} for all
\(E_i\). By Proposition~\ref{supp:de:prop:boundary-strings},
\(E_ib_i\ne0\) and \(E_i^2b_i=0\).
Thus Corollary~\ref{cor:graded-covariance} gives
\eqref{eq:hamiltonian-recognition} with \(\eta_{E_i}=1\).
For \(i\ne q\) the section \(b_i\) is a final chamber coordinate.
Lemma~\ref{supp:de:lem:relative-word-extension} gives a chart
with nonnegative \(b_i\)-column. For \(i=q\) we use the chart
containing \(E_qc\) constructed above. The column and monomial
cases of Proposition~\ref{prop:hamiltonian-recognition}, respectively,
identify the raising fields. As for the lowering fields,
Lemma~\ref{lem:no-frozen-factors} excludes frozen factors.

\subsubsection{Affine charts in neutral components}
Let \(\tau_i=a_i-\sum_{j\to i}a_j\), summing over finite colors.
Define the grading \(\mathcal T\) by
\(\mathcal T(D_{i,a})=\tau_iD_{i,a}\), with all spectral roots
and \(c\) fixed. We compute the affine action in the convention of
\eqref{eq:spectral-currents}. The following loop calculation also applies
to the neutral components of Section~\ref{sec:weighted-charts}.
Write \(g(u)=1+g_1u^{-1}+\cdots\), \(X=cg_1\), \(T=c(u+1)\)
and \(G(T)=g(T/c-1)\). Here \(u\) is the loop variable denoted by
\(z\) in \eqref{de:eq:ward-matrices}. The polynomial part of
\(g^{-1}(u+1)f_\theta g\) is \((u+1)f_\theta+[f_\theta,g_1]\).
Removing this factor in the infinitesimal Birkhoff factorization
and taking the contragredient action gives
\[ E_0g=-(u+1)[f_\theta,g]+g[f_\theta,g_1]. \]
The central term is
\[ m=E_0c=c\operatorname{Res}_{u=0}\bigl((u+1)f_\theta,g'g^{-1}\bigr)\,du=-(f_\theta,X). \]
Since \(cE_0(T/c-1)=-(T/c)m\) at fixed \(T\), the chain rule gives
\begin{equation}\label{eq:neutral-loop-action}
 cE_0G=-T[f_\theta,G]+G[f_\theta,X]-TmG'.
\end{equation}

The multiplicative bracket has \(\{D_{i,a},w_{j,b}\}
=\delta_{ij}\delta_{ab}D_{i,a}w_{i,a}\), with \(c\) central and the
other basic pairings zero. In the character basis of
Section~\ref{recipe:de} its matrix is
\(-\mathsf A\mathsf J\mathsf A^{\mathsf T}\), by the Hankel pairing
\cite[Lemma~5.1]{w-GSV} (see also the calculation with root lengths in
Section~\ref{supp:w:subsec:compatible-brackets}).
Thus \(B\Lambda=-(I\mid0)\) by Lemma~\ref{supp:de:lem:tree-lattice}.
Primitive lifts only multiply coordinates by powers of the central \(c\).

\begin{proposition}\label{supp:de:prop:neutral-affine-Hamiltonians}
For the oriented multiplicative spectral bracket,
\begin{equation}\label{supp:de:eq:neutral-affine-Hamiltonians}
 cE_0=\{m,-\}+m(\Eul+\mathcal T).
\end{equation}
\end{proposition}
\begin{proof}
The additive and multiplicative canonical brackets have respectively
\(\{D_{i,a},w_{j,b}\}_{\rm add}=\delta_{ij}\delta_{ab}D_{i,a}\) and
\(\{D_{i,a},w_{j,b}\}=\delta_{ij}\delta_{ab}w_{i,a}D_{i,a}\).
The first current coefficient gives the additive moment map
\cite[Theorem~4.4, Proposition~5.3, and Corollary~5.12]{de-KPW}.
Write \(F_\theta=\partial_{f_\theta\otimes1}\), so
\(F_\theta G=-[f_\theta,G]\). In the equation for \(G^{-1}\)
obtained from \eqref{eq:neutral-loop-action}, the correction
\(-[f_\theta,X]\) lies in the negative Borel and has Cartan part
\(-m\theta^\vee\). Its coefficients on the highest and adjacent
weight lines are \(-a_i m\) and \(-(a_i-\delta_{ih})m\),
where \(\theta=\omega_h\). The remaining term is a multiple of the
principal polynomial and vanishes at a spectral root. Using
\(\delta_{ih}=2a_i-\sum_{j\sim i}a_j\) on the finite diagram gives
\begin{align*}
 cE_0w_{i,a}&=w_{i,a}F_\theta w_{i,a}+mw_{i,a},\\
 cE_0D_{i,a}&=w_{i,a}F_\theta D_{i,a}
       +m\left(d_i-\sum_{i\to j}d_j+\tau_i\right)D_{i,a}.
\end{align*}
Comparison of the two brackets gives \eqref{supp:de:eq:neutral-affine-Hamiltonians}
on the spectral variables. On \(c\) both sides give \(cm\), since
\(\{m,c\}=\mathcal T(c)=0\) and \(\Eul(c)=c\).
\end{proof}

\paragraph*{The first current coefficient at a leaf}
\phantomsection\label{proof:sink-condensation}
Choose a leaf \(s\ne r\) with incoming edge \(p\to s\), and set
\(d=d_s\). We work in \(R_r[c^{-1}]\) and write \(f\sim g\) here
if \(f/g\in\C^\times c^{\mathbb Z}\). We show that the coefficient
of degree \(d-1\) in \(S_s\) is equivalent to a mutable variable or a
power of one. This calculation also applies to the weighted trees
of Section~\ref{wmain:tree}.

At a sink the spectral values are \(S_s(w)\) for \(Q_s(w)=0\).
Let \(h_m^k=\Delta_m^{d-m+k}\) for \((Q_s,S_s)\), so \(h_0^k=1\).
In the weighted notation \(h_m^k=(-1)^{\binom m2}H_{s,m}^k\).
The determinant \(h_d^0\) is, up to sign, the product of the
spectral values. In types \(D,E\) this is the incoming edge
variable up to a unit. In the weighted case the product is
\(N_s\sim e_{ps}^{\gamma_{ps}/t_s}\) by Section~\ref{wmain:tree}.
In particular, \(N_s=e_{ps}^L/c\) when the edge goes from a short
root to a long leaf and the framing root is short. This proves
the claim for \(d=1\).

For \(d>1\) the initial strip variables are equivalent to
\(h_m^1,h_m^0\), \(1\le m<d\). In round \(j=1,\ldots,d-1\),
write \(k=1-j\) and mutate the positions of \(h_m^{k+1}\)
for \(1\le m\le d-j\). We claim that the new variables are
equivalent to \(h_m^{k-1}\). By \eqref{supp:de:eq:Hankel-DJ},
\[ h_m^{k+1}h_m^{k-1}=(h_m^k)^2+h_{m-1}^kh_{m+1}^k . \]
In the first round the row \(\mathbf x_{s,m+1}-\mathbf x_{s,m}\)
gives these monomials, including the edge power at \(m=d-1\).
The mutations commute. On the next shorter range the contributions
between unmutated positions cancel in pairs by symmetry of the
tridiagonal matrix with diagonal \(-2\) and adjacent entries \(1\).
Only the last mutated position meets the upper boundary, and the
two entries along the path from the preceding size to this boundary
have opposite signs. Reversing the entries against the mutated
positions therefore gives the same rows on the shorter range.

It remains to compare coefficients. Since \(d-m+k-1=d-m-j\ge0\),
the moment formula makes \(h_m^{k-1}\) regular on \(c\ne0\).
By Theorem~\ref{thm:spectral-upper} it is Laurent in the adjacent
seed after inverting \(c\). Substituting the exchange relation for
the old variable therefore shows that the exchange binomial divides
the right side in the Laurent ring of the unchanged coordinates.
Both binomials are quadratic in the coordinate equivalent to \(h_m^k\),
with nonzero constant terms. Comparing their leading coefficients
shows that the quotient belongs to \(\C^\times c^{\mathbb Z}\).
The last mutation thus gives a variable equivalent to
\(h_1^{1-d}=\mu_0=[T^{d-1}]S_s\).

\emph{From the leaf to the lowest root.}
For any simple \(\g\), start with a nonzero weight vector in the
adjoint representation and repeatedly apply a maximal nonzero
divided lowering \(F_i^{(a)}\) with \(a>0\) whenever possible.
The height of the weight strictly decreases. The last vector is
killed by all \(F_i\), so it spans the lowest weight line
\(\g_{-\theta}\). This argument also works for a short simple root,
even if a string passes through weight zero.

\phantomsection\label{proof:neutral-affine-pair}
In types \(D,E\), constant conjugation makes
\(\xi(x)=-(x,X)\) equivariant. Since \(\xi(f_\theta)=E_0c\ne0\)
is regular of degree one, its finite translates span an adjoint
submodule of \((R_r)_1\). Expanding \eqref{de:eq:spectral-S}
at infinity gives \([T^{d-1}]S_s=-(f_sv_s,Xv_s)=\xi(e_s)\).
Thus the lifted variable \(y\) is proportional to
\(c^{\deg y-1}\xi(e_s)\). Its degree is positive and its order
at \(c\) is zero by Lemma~\ref{supp:de:lem:valuation-residue}, so
\(\deg y=1\).

By Proposition~\ref{supp:de:prop:finite-strip-charts} and
Corollary~\ref{supp:de:lem:maximal-cluster-derivative}, every
step to the lowest root gives a cluster monomial up to scalar.
In degree one it is a single variable. The last one is mutable,
since \(E_0c\) has nonzero weight and the frozen sections have
weight zero. Now \eqref{supp:de:eq:neutral-affine-Hamiltonians}
and Proposition~\ref{prop:hamiltonian-recognition} identify \(E_0\)
with \(\eta_{E_0}=1\). Proposition~\ref{supp:w:prop:boundary-reflection}
with \(a=b=c\) and \(t=1\) gives \(\eta_{F_0}=-1\).
By spectral reddening and Lemma~\ref{lem:opposite-sign}, we can
make the \(c\)-column nonpositive. Hamiltonian recognition in this
chart gives \(F_0\).

\subsubsection{Affine charts in minuscule components}
The boundary determinant determines the two affine coefficients.
To identify the corresponding operators we use
Corollary~\ref{cor:component-detection} for \(F_0\) and
Proposition~\ref{supp:w:prop:boundary-reflection} for \(E_0\).
\begin{proof}[Proof of Theorem~\ref{thm:spectral-currents} in types \(D,E\)]
In a neutral component Proposition~\ref{supp:de:prop:finite-strip-charts}
gives the finite charts. For the affine pair we use
Propositions~\ref{supp:de:prop:neutral-affine-Hamiltonians}
and~\ref{supp:w:prop:boundary-reflection} as on
page~\pageref{proof:neutral-affine-pair}.

In a minuscule component write \(c=b_q\).
Proposition~\ref{prop:levi-lowering} and
Section~\ref{supp:de:subsec:grading-twist} give the finite charts.
Both \(c\) and \(b_0\) have degree one. Hence the finite
coefficients \(E_qc\) and \(F_{\pi(0)}b_0\) are single mutable
variables up to scalar, and the corresponding frozen columns
are signed unit vectors. Since \(\pi(q)=0\),
Proposition~\ref{supp:de:prop:fusion-determinant} gives
\[
\begin{aligned}
 (E_qc)(F_0c)&\equiv\kappa_q\prod_{j\sim q}b_j\pmod c,\\
 (F_{\pi(0)}b_0)(E_0b_0)&\equiv\kappa_0\prod_{j\sim0}b_j\pmod{b_0}.
\end{aligned}
\]
By spectral reddening (page~\pageref{proof:de-spectral-reddening})
and Lemma~\ref{supp:de:lem:degree-one-opposite-coefficient},
the opposite charts at \(c\) and \(b_0\) have coefficients
proportional to \(F_0c\) and \(E_0b_0\), respectively.

In the first chart let \(\delta\) be the boundary derivation
normalized by \(\delta c=F_0c\). It preserves \(R_r\) by
Lemma~\ref{supp:de:lem:boundary-regular}. As the chart is
homogeneous, \(\delta\) has Cartan degree zero and finite
weight \(\mathrm{wt}(F_0c)-\mathrm{wt}(c)=\theta\).
Corollary~\ref{cor:component-detection} now gives \(\delta=F_0\).
For example, at node \(5\) of \(E_7\) the value on \(c\)
determines all three coefficients in
\(F_0=T_0-T_1+T_2\), since \((1+u)^{-1}=1-u+u^2\) modulo \(u^3\).
Finally apply Proposition~\ref{supp:w:prop:boundary-reflection}
to \((F_0,E_0,-H_0)\) with bracket \(-P\), \(a=c\), \(b=b_0\)
and \(t=1\). Indeed \(F_0b_0=0\) and \(-H_0b_0=b_0\).
Returning to \(P\) gives \(\eta_{E_0}=1\).
Proposition~\ref{prop:hamiltonian-recognition} therefore identifies
\(E_0\) in the chart containing \(E_0b_0\).
\end{proof}

\section{Reddening and column signs for weighted trees}\label{sec:weighted-mutations}
In \(B,C,F_4\) we add one pair of vertices at a time, alternating
between strips at a double bond. In \(G_2\) we reduce the unframed
matrix to a word matrix. The column signs in Section~\ref{sec:tree-signs}
will identify the finite currents.

\subsection{Weighted spectral trees}\label{supp:sec:supp-weighted}

For each active color \(i\) of dimension \(d_i\) and weight \(t_i\),
use the skew pairing
\(\langle p_{i,h},x_{j,k}\rangle=\delta_{ij}\delta_{hk}/t_i\),
with all \(p,p\) and \(x,x\) pairings zero. We denote the directions for the coordinates \(s_{i,h},z_{i,h}\) of
Section~\ref{wmain:matrix} by \(s_{i,h},t_{i,h}\), respectively.
For \(1\le h<d_i\) these are
\[ s_{i,h}=x_{i,h+1}-x_{i,h},\qquad t_{i,h}=p_{i,h}-p_{i,h+1}-s_{i,h}. \]
The edge \(i\to j\) has direction \(p_{j,d_j}-p_{i,1}\), and the framing
has direction \(p_{r,d_r}\). Write \(v_a\) for the direction at
vertex \(a\). Assign weight \(\delta_a=t_i\) on a strip,
\(\delta_a=\operatorname{lcm}(t_i,t_j)\) on an edge and \(\delta_a=t_r\)
at the framing. Then \(B_{ab}=-\delta_b\langle v_a,v_b\rangle\) for mutable \(a,b\).
To see this directly, let \(J\) be the pairing above, with
\(\zeta\) central. The matrices of Section~\ref{wmain:matrix} satisfy
\begin{equation}\label{eq:tree-duality}
 \mathsf VJ\mathsf C^{\mathsf T}
 =(\operatorname{diag}(\delta_a^{-1})\mid0).
\end{equation}
For the strip directions use
\(\langle s_{i,h},P_{im}\rangle
=\langle p_{i,h}-p_{i,h+1},X_{im}\rangle=\delta_{hm}/t_i\).
For \(e:i\to j\), the direction \(v_e\) pairs with the full sums
\(X_{h,d_h}\) by \(\delta_{hj}/t_j-\delta_{hi}/t_i\).
Inverting the tree relations of
Section~\ref{supp:w:subsec:exchange-model} gives
\(\langle v_e,[e']\rangle=\delta_{ee'}/\delta_e\) and
\(\langle v_e,T_r\rangle=0\). Indeed these values give exactly
the preceding differences on \(X_{h,d_h}=T_h-\rho_h\).
On each proper prefix at \(i\), the term \(\rho_i\) cancels the
pairing with \(-p_{i,1}\). The framing direction pairs only with \(T_r\).
This proves \eqref{eq:tree-duality}. Now use
\(B_{\rm res}\mathsf C=\mathsf V\) and skew-symmetry of \(J\).
Homogeneous lifting changes only the \(c\)-column.

\subsection{Extending a strip}\label{supp:sec:uniform-double-bond}

As in Lemma~\ref{lem:rectangle-action}, we reverse the sign of the exchange matrix.
Consider an isolated strip or two strips joined by
an unframed double bond \(0\to1\) with dimensions \(a,b\) and
weights \(1,2\). For the double bond write \(Q(a,b)\) for the
matrix with the original sign and \(A(a,b)=-Q(a,b)\).
On each strip the entries from the \(s\)-layer to the \(t\)-layer
form the Cartan matrix of a path. The pairs next to the edge
vertex \(e\) have indices \(1\) at color \(0\) and \(b-1\)
at color \(1\). We extend a strip at the other end, its
\emph{outer end}. On an isolated strip either end will do.

We identify vertices with their unit rows and extend rows by zero
when adjoining vertices. Let \(i,j\) be the outer \(s,t\) pair of a
strip of weight \(\delta\). If this strip is empty at a double bond, take
\(i=j=(2/\delta)e\). Write \(h[i]\) for the entry of a row \(h\)
at the unique vertex supporting \(i\), so \(h[2e]=h[e]\).
If we enlarge a matrix \(A\) on \(\mathcal I\) by a new \(s,t\)
pair \(u,v\), the resulting matrix \(B\) satisfies
\begin{equation}\label{eq:strip-attachment}
 B_{u,\mathcal I}=-j,\quad B_{v,\mathcal I}=i,\quad B_{uv}=2,\qquad
 hB_{\mathcal I,u}=h[j],\quad hB_{\mathcal I,v}=-h[i].
\end{equation}
For consecutive pairs this follows from the Cartan matrix.
For the first pair on either strip the pairing gives
\(B_{e,u}=1,\ B_{e,v}=-1\). Skew-symmetrizability gives the
factor \(2/\delta\) since \(e\) has weight two.
At color \(1\) we increase the old strip indices by one.

Suppose a word \(R\) on \(A\) takes \(C\) from \(I\) to \(-I\)
without relabeling. Adjoin a vertex \(z\) with integral exchange
row \(f\) on \(\mathcal I\), choosing its weight to be a common
multiple of the old weights. Write \(C_z=z+H(f)\) after \(R\).
This increment depends only on \(A,R,f\). We never
mutate at \(z\), and at mutation \(k\) we add
\([\operatorname{sgn}(C_k)b_{zk}]_+C_k\) to \(C_z\), where
\(b_{zk}\) is the current exchange entry. Thus \(H\) is independent
of the weight at \(z\).

If \(f\le0\), the initial column at \(z\) on \(\mathcal I\)
is nonnegative. It evolves as the principal coefficient matrix on
\(\mathcal I\) times that column, as in Lemma~\ref{lem:opposite-sign}.
Hence \(b_{zk}\) is zero or has sign opposite to \(C_k\), and
\(H(f)=0\). We also use the formula
\(CBD^{-1}C^{\mathsf T}D\) for the current matrix with initial
matrix \(B\) and left symmetrizer \(D=\operatorname{diag}(\delta_a)\)
\cite[(2.9)]{NZTropical}. Thus \(R\) restores \(A\) and takes
\(f\) to \(-f-H(f)A\). This map on integral rows is bijective,
since we can reverse each mutation with the current principal matrix.

\begin{lemma}\label{supp:lem:conditional-strip-extension}
If \(H(i)[j]\le2\), the word
\[ \widehat R=R\,u\,R^{-1}\,v\,R \]
takes the principal coefficients of \(B\) to \(-I\).
We read words from left to right, with \(R^{-1}\) the reverse word.
Let \(\widehat H\) be the function for \(\widehat R\).
For a row \(f+\alpha u+\beta v\), with \(\alpha,\beta\in\mathbb Z\),
set \(p=[\alpha+H(f)[j]]_+\). Let \(g\) be the unique row with
\(g+H(g)A=f+H(f)A-pj\). Write \(K=H(f)-H(g)\) and
\(q=[\beta+2p-K[i]]_+\). Then
\begin{equation}\label{eq:strip-increment}
 \widehat H(f+\alpha u+\beta v)=K+H(g+qi)+pu+qv .
\end{equation}
\end{lemma}

\begin{proof}
After the first \(R\) we have \(C_u=u,\ C_v=v+H(i)\).
The exchange row of \(u\) on the old vertices is now \(j\)
and its entry at \(v\) is \(2-H(i)[j]\ge0\).
Thus mutation at \(u\) leaves the exchange matrix and \(c\)-vectors
on the old vertices and \(v\) unchanged. On this set \(R^{-1}\)
restores the initial data. Mutation at \(v\) now leaves the old
vertices unchanged and negates \(C_v\) and the exchange row \(i\)
of \(v\) on them. The nonnegative column at \(v\) keeps
\(C_v=-v\) throughout the last \(R\), which reddens the old vertices.
Only \(C_u\) has a nonzero \(u\)-coordinate after mutation at \(u\),
so that coordinate stays \(-1\). Sign coherence makes \(u\) red.
Since the final \(C\) is a negative permutation matrix
\cite[Lemmas~2.1.1 and~2.2.1]{COrbBHIT}, it must be \(-I\).

To compute \(\widehat H\), adjoin \(z\) with row \(f+\alpha u+\beta v\).
After \(R\) its entry at \(u\) is \(\alpha+H(f)[j]\)
by \eqref{eq:strip-attachment} and the formula for the current matrix.
Mutation at \(u\) adds \(pu\) to \(C_z\). The exchange row on
the old vertices becomes \(-f-H(f)A+pj=-g-H(g)A\), the row reached
from \(g\) by \(R\).
Reading the same steps backwards restores \(g\) and subtracts
\(H(g)\) from \(C_z\), since the increments are independent of the
initial value of \(C_z\). Now \(C_z=z+K+pu\) and \(C_v=v\), so the
entry at \(v\) is \(\beta+2p-K[i]\). Mutation at \(v\) adds
\(qv\) to \(C_z\) and changes \(g\) to \(g+qi\). The last \(R\)
adds \(H(g+qi)\).
\end{proof}

We will use two consequences of \eqref{eq:strip-increment}.
\begin{align}
 \widehat H(f+nu+(1-n)v)
 &=H(f+(n+1)i-nj)+nu+(n+1)v &&(f\le0,\ n\ge0),\label{eq:strip-shift}\\
 \widehat H(f-cu)&=H(f) &&(c\ge H(f)[j]).\label{eq:strip-fix}
\end{align}
In the first take \(g=f-nj\), so \(K=0,\ p=n,\ q=n+1\).
In the second take \(g=f\), so \(K=p=q=0\).

\subsection{Attaching ordinary branches}

\begin{proposition}\label{supp:prop:ordinary-branch-completion}
For a set \(S\) of colors let \(K\) consist of their strips and
the edges internal to \(S\). Suppose all other edges are
\emph{ordinary}, meaning that their two colors have equal weight.
If the principal submatrix on \(K\) admits a reddening sequence,
then so does the tree, with or without a framing, for either
orientation of each ordinary edge.
\end{proposition}
\begin{proof}
Work with \(-B\), using reversal and relabeling for the opposite
sign as in Lemma~\ref{lem:opposite-sign}. Apply the Baxter sequence
to each edge outside \(K\), including the framing if present.
Lemma~\ref{lem:rectangle-action} applies because at a mutation
of weight \(t\) the entry from an outside direction \(v\) is
\(t\langle v,c_{xy}\rangle\). The factor \(t\) cancels \(1/t\)
at the shared color, whatever the weight of \(v\).

Each reversed edge has coefficient \(-1\) at its own initial
position. The remaining \(c\)-vectors are unit vectors supported
away from these positions. Mutating only the remaining vertices
therefore preserves those negative entries, so sign coherence keeps
the reversed edges red. The remaining matrix is the disjoint union
of \(K\) and the strips at colors outside \(S\).

An empty strip needs no mutations. For a single pair \(i,j\)
the word \(i\,j\) gives \(C=-I\) and \(H(i)=i+2j\).
Lemma~\ref{supp:lem:conditional-strip-extension} now applies
repeatedly, since \eqref{eq:strip-shift} with \(f=0,\ n=1\)
gives \(\widehat H(u)[v]=2\) at each new end.
\end{proof}

\subsection{Reddening at the double bond}

\begin{theorem}\label{supp:thm:uniform-double-bond}
For every pair of positive integers \((a,b)\), the weighted two-strip
matrix \(Q(a,b)\) admits a reddening sequence, in either orientation
of its double bond. Consequently every weighted spectral tree with
one double bond, arbitrary ordinary branches and a single framing
admits a reddening sequence.
\end{theorem}

\begin{proof}
We first reduce to \(A(m,m)\), where \(m=\max(a,b)\).
Its principal submatrix on \(e\), the first \(a-1\) pairs of color
\(0\) and the last \(b-1\) of color \(1\) is \(A(a,b)\).
Reddening passes to principal submatrices \cite[Lemma~4.9]{CaoLiTriangular}.
The symplectic map
\((p_{i,h},x_{i,h})\mapsto-(p_{i,d_i+1-h},x_{i,d_i+1-h})\)
reflects each strip and sends the edge direction to \(p_{0,a}-p_{1,1}\),
giving the opposite orientation. Reversal and relabeling give the other
sign as in Lemma~\ref{lem:opposite-sign}. Proposition~\ref{supp:prop:ordinary-branch-completion}
then attaches the ordinary branches and framing.

We pass from \(A=A(m,m)\) to \(B=A(m+1,m)\) by adding \(U,V\)
at color \(0\), then to \(A'=A(m+1,m+1)\) by adding \(u,v\)
at color \(1\). Each time we use Lemma~\ref{supp:lem:conditional-strip-extension}.
We will show that the entry in the lemma is exactly two at
both steps. To compute it we follow a family of rows at each end,
since \eqref{eq:strip-shift} expresses the value at index \(n\)
in terms of the previous strip at index \(n+1\).

\paragraph*{The induction hypothesis}
Let \(S,T\) and \(s,t\) denote the outer pairs at colors \(0,1\),
respectively, with the convention for empty strips above.
Write \(\mathbf1\) for the row of ones on the current vertex set.
The column sums give \(\mathbf1 A=T-S+t-s\). This holds also
for unequal dimensions with the corresponding outer pairs.
Let \(h_m\) have entry \(2m\) at \(e\) and entry \(2k\) at both
vertices of the \(k\)th pair on either strip, counting from the
outer end starting at one. Then \(h_m A=0\), since the second
differences vanish with boundary values \(0,2m\) and the two
entries of each pair cancel at \(e\).

We construct a word ending at \(C=-I\) on \(A\) for which
\begin{equation}\label{eq:strip-ends}
 H(S)=H(T)=h_m,\qquad H(t)[t]=1,\qquad H(T-2s)[T]\le1 .
\end{equation}
For \(P_n=nX+(1-n)Y\) we use the two choices
\[ (X,Y,i,j,d)=(S,T,s,t,2)\quad\text{or}\quad(s,t,S,T,1). \]
In both cases we require, for all integers \(n\ge0\),
\begin{equation}\label{eq:strip-families}
 H(P_n)[j]=d,\qquad H(P_{n+d})-H(P_n-di)=d\mathbf1 .
\end{equation}
For \(m=1\) the word consists of \(e\) alone. Here \(S=T=2e\),
\(s=t=e\) and \(H(f)=[f[e]]_+e\), proving both formulas.

\paragraph*{How the two families change}
Suppose we extend \(X,Y\) by \(u,v\), and set
\(\widehat P_n=nu+(1-n)v\). By \eqref{eq:strip-shift},
\[ \widehat H(\widehat P_n+f)=H(P_{n+1}+f)+nu+(n+1)v \qquad(f=0,-di). \]
Thus both identities in \eqref{eq:strip-families} at \(n\)
follow from the old ones at \(n+1\). In the difference the two
new entries are both \(d\).

If instead we extend \(i,j\) by \(u,v\),
\eqref{eq:strip-fix} gives \(\widehat H(P_n-du)=H(P_n)\).
In \eqref{eq:strip-increment} take \(f=P_{n+d}\), \(\alpha=\beta=0\)
and \(g=P_n-di\). Indeed \(p=d,\ K=d\mathbf1\), and
\(\mathbf1 A=Y-X+j-i\) gives \(f-dj+KA=g\).
Hence \(q=d\) and
\begin{equation}\label{eq:strip-across}
 \widehat H(P_{n+d})=H(P_n)+d\mathbf1_{\rm new},
\end{equation}
where \(\mathbf1_{\rm new}\) includes the two new positions.
Subtracting \(\widehat H(P_n-du)\) proves the difference identity
for every \(n\). Reading the entry at \(v\) gives the first
identity at all indices at least \(d\).

\paragraph*{The two extensions}
Since \(H(S)[T]=2\), we may add \(U,V\). Write \(H_B\) for
the resulting function. At the other end
\eqref{eq:strip-across} with \(d=1,\ n=0\) gives
\(H_B(s)=H(t)+\mathbf1_B\), so \(H_B(s)[t]=2\).
We may therefore add \(u,v\). Write \(H'\) for the new function.
For color \(1\) the first extension gives \(H_B(P_n)[V]=1\)
for \(n\ge1\), and the second shifts the index by one. For color
\(0\) we obtain \(H'(P_n)[v]=2\) for \(n\ge2\). Thus the only
missing entries in \eqref{eq:strip-families} are \(H'(V)[v]\)
and \(H'(U)[v]\).
By \eqref{eq:strip-shift}, \(H'(v)[v]=1\) and
\(H_B(V)=h_m+V\). Hence \(H_B(V)[t]=2\), and
\eqref{eq:strip-fix} gives \(H'(V-2u)[V]=H_B(V)[V]=1\).

We compute \(H'(U)\) first.
By \eqref{eq:strip-shift}, \eqref{eq:strip-fix} and
\eqref{eq:strip-ends},
\[ H_B(U)=H(2S-T)+U+2V,\qquad H_B(T-U-2s)=H(T-2s). \]
Their difference is \(K=2\mathbf1_B-U\) by \eqref{eq:strip-families}
at \(n=0,\ d=2\). In the second extension take \(f=U\),
\(\alpha=\beta=0\) and \(g=T-U-2s\). We have \(p=H_B(U)[t]=2\)
by the first identity on \(B\). Since \(\mathbf1_B B=V-U+t-s\)
and \(UB=-T+2V\), we get \(U-2t+KB=g\) and \(q=4-K[s]=2\).
Formula~\eqref{eq:strip-increment} gives
\[ H'(U)=2\mathbf1_{A'}-U+H_B(T-U). \]
For \(H_B(T-U)\) use \eqref{eq:strip-increment} in the first
extension with \(f=T,\ \alpha=-1,\ \beta=0\).
We have \(p=1\) and may take \(g=0\) since \(K=h_m,\ h_m A=0\).
Then \(q=0\), giving \(H_B(T-U)=h_m+U\).
Hence \(H'(U)=h_m+2\mathbf1_{A'}=h_{m+1}\).

Finally, let \(\sigma\) swap the vertices of each pair and fix
\(e\). By \eqref{eq:strip-attachment}, \(\sigma\) negates the
exchange matrix. It also reverses the word, by induction from the
one-letter word and the formula for \(\widehat R\).
Since \(h_{m+1}A'=0\), the exchange row \(U\) ends at \(-U\).
Read the mutations backwards after negating both the exchange
matrix and the principal coefficients. Negation commutes with
mutation, so the old vertices start with matrix \(-A'\) and
coefficients \(I\). The exchange row at \(z\) starts at \(U\), while
\(C_z\) goes from \(-z-h_{m+1}\) to \(-z\). Its increment is
independent of its initial value.
Relabeling by \(\sigma\) gives \(H'(V)=\sigma h_{m+1}=h_{m+1}\).
This supplies the two missing entries and completes the induction.
\end{proof}

The word on \(A(m,m)\) has length \(2\cdot9^{m-1}-1\), since each
extension replaces \(\ell\) by \(3\ell+2\).

In type \(F_4\) the double bond joins colors \(2,3\), of weights
\(1,2\). For \(r=1,2,3,4\) the pairs \((d_2,d_3)\) are
\((3,2),(6,4),(8,6),(4,3)\), respectively. The bond points from
\(2\) to \(3\) in the first two cases and from \(3\) to \(2\)
in the last two. Thus the theorem applies at every node.

\subsection{Reddening at the triple bond}\label{proof:G2-spectral-reddening}
For \(G_2\) at \(r=1\) the dimensions are \((2,3)\) and the
weights are \((3,1)\). Omit the framing and order the vertices by
\[ (s_{1,1},t_{1,1},s_{2,1},t_{2,1},s_{2,2},t_{2,2},e), \]
where \(e\) corresponds to \(1\to2\). With the sign \(-B\)
of Lemma~\ref{lem:rectangle-action} the principal matrix is
\[
 U=\begin{pmatrix}
0&2&0&0&0&0&-1\\
-2&0&0&0&0&0&1\\
0&0&0&2&0&-1&0\\
0&0&-2&0&1&0&0\\
0&0&0&-1&0&2&-3\\
0&0&1&0&-2&0&3\\
1&-1&0&0&1&-1&0
\end{pmatrix}.
\]
Mutate \(U\) in the order \((7,5,6,3,7,5,2,1,7,4,3,6)\) from left
to right. Ordering rows and columns by \((7,4,2,3,5,1,6)\) gives the
principal part of \eqref{eq:word-matrix} for the \(G_2^{(1)}\) word
\[ \mathbf i=(1,2,1,2,0,1,2,1,2,0),\qquad (s(1),\ldots,s(7))=(3,4,6,7,10,8,9). \]
Here \(A_{12}=-3\), \(A_{21}=-1\), and node \(0\) is joined only
to \(2\) by a single edge. By \cite[Lemma~5.1]{FeiSchubert},
the word matrix admits a maximal green sequence. Mutation
invariance gives reddening for \(U\).

For \(r=2\) the dimensions are \((1,2)\) and the arrow is \(2\to1\).
Its direction is \(p_{1,1}-p_{2,1}\). In the order
\((s_{2,1},t_{2,1},e)\) the matrix is therefore the principal
submatrix of the original \(U\) on \(5,6,7\).
It admits reddening by \cite[Lemma~4.9]{CaoLiTriangular}.
At both nodes Proposition~\ref{supp:prop:ordinary-branch-completion}
adjoins the framing, which is an ordinary arrow into \(r\).

\subsection{Signs of the principal columns}\label{sec:tree-signs}
We work on the residual tree before adjoining chambers, so the
principal coordinate \(q_i\) is frozen. Ordinary edge reversals
and mutations on a single strip give one sign for its column.
Reddening gives the other.

\begin{proposition}\label{prop:tree-column-signs}
Suppose the residual tree has one framing and at most one double
bond, with all other edges ordinary, or is one of the two trees
of type \(G_2\). For each active color \(i\) there are mutations
making the \(q_i\)-column nonnegative and mutations making it
nonpositive.
\end{proposition}

\begin{proof}
Fix \(i\) and write \(d=d_i\). Count the framing as an ordinary
arrow into the root from an extra vertex of dimension one and the
same weight. Write \(I_i,O_i\) for the incoming and outgoing arrows
at \(i\). Let \(\epsilon_v\) be the unit column at the mutable
position \(v\), and abbreviate the strip positions to \(s_m,t_m\).
In the initial orientation the column is
\begin{equation}\label{eq:tree-column}
 w=B_{*,q_i}=\sum_{e\in I_i}\epsilon_e-
 \begin{cases}
   \epsilon_{t_{d-1}},&d>1,\\
   \sum_{e\in O_i}\epsilon_e,&d=1 .
 \end{cases}
\end{equation}
Indeed, in the inverse characters of
Section~\ref{supp:w:subsec:exchange-model}, only
\(p_{i,d}=P_{i,d}-P_{i,d-1}\) involves \([q_i]\), with coefficient
one, where \(P_{i,0}=0\). We show that \eqref{eq:tree-column}
continues to hold after reversing any ordinary arrow at \(i\).

First let \(e:i\to j\) be ordinary. Apply the Baxter sequence of
Lemma~\ref{lem:rectangle-action} to the matrix with principal part
\(-B\) and column \(-w\).
Negation commutes with mutation. On the rectangle, consisting of
\(e\) and the two strips, \(-w\) is nonnegative. If we start with
principal coefficients \(C=I\), the evolving column is \(C(-w)\).
Indeed, by \eqref{supp:eq:rectangle-c-root} each row of \(C\) at
the instant we mutate it is nonnegative and supported on the
rectangle. Its pairing with \(-w\) is therefore nonnegative,
so the column and the principal coefficients obey the same
linear update.

After relabeling, only the \(c\)-vector at \(e\) changes, to
\(-\mathbf e_e-U_i-U_j\), where \(U_h\) is the sum of the initial unit
vectors on strip \(h\). The entries of \(w\) on the rectangle sum
to \(-1\), so reversing \(e\) gives \(w_e=1\) and leaves all other
entries unchanged. This is \eqref{eq:tree-column} in the new orientation.
For an incoming ordinary arrow, including the framing, undo the
relabeling and read the sequence backwards. We may start each
reversal with fresh principal coefficients at the current seed.

If all arrows into \(i\) are ordinary, reverse them. Now \(w\le0\).
Otherwise the multiple bond points into \(i\), so every outgoing
arrow is ordinary. Reverse these arrows to make \(i\) a sink.
For \(d=1\) we already have \(w\ge0\).

Suppose \(d>1\). At the sink the nonzero entries involving the
strip are determined by skew-symmetrizability and the formulas
\[ B_{s_m,t_k}=-2\delta_{mk}+\mathbf1_{|m-k|=1},\qquad B_{e,s_m}=-B_{e,t_m}=-\delta_{m,d-1}\quad(e\in I_i). \]
Even at a multiple bond the entry \(B_{e,s_{d-1}}\) is \(-1\),
since the column weight \(t_i\) cancels the factor \(1/t_i\)
in the pairing. In each round mutate at all \(s_m\) and interchange
the labels \(s_m,t_m\). The mutations commute. This restores the principal matrix. Indeed,
the contributions between two \(t\)-positions cancel by symmetry,
and each incident arrow has the same sign against the mutated
positions. Its entry at \(t_{d-1}\) changes from \(1\) to \(-1\)
before the interchange, with no change at the other \(t\)-positions.

Write \(\epsilon_{t_d}=\sum_{e\in I_i}\epsilon_e\) and
\(\epsilon_{s_0}=0\). In the first round all mutated entries of
\(w\) vanish, so the interchange gives
\(\epsilon_{t_d}-\epsilon_{s_{d-1}}\). Each subsequent round sends
\[ \epsilon_{t_{m+1}}-\epsilon_{s_m}\ \longmapsto\ \epsilon_{t_m}-\epsilon_{s_{m-1}}\qquad (m=d-1,\ldots,1). \]
In fact the negative entry at \(s_m\) subtracts one at each
neighboring \(t\)-position, canceling the positive entry above it.
At the upper boundary it subtracts one at every incoming arrow.
After \(d\) rounds only \(\epsilon_{t_1}\) remains.

Theorem~\ref{supp:thm:uniform-double-bond} gives reddening for a
tree with a double bond, Proposition~\ref{supp:prop:ordinary-branch-completion}
for an ordinary tree, and Section~\ref{proof:G2-spectral-reddening}
for \(G_2\). By mutation invariance we can start at the seed just
constructed. Lemma~\ref{lem:opposite-sign} gives the
other sign.
\end{proof}

\section{Current charts in types \texorpdfstring{$B$, $C$, $F_4$, and $G_2$}{B, C, F4, and G2}}\label{sec:weighted-charts}
Proposition~\ref{prop:tree-column-signs} gives the signs for finite
currents. For affine currents we use the adjoint representation in
neutral components and chamber coordinates in odd orthogonal components.

\subsection{Poisson brackets and boundary derivations}\label{supp:w:sec:poisson}
\subsubsection{Compatible Poisson brackets}\label{supp:w:subsec:compatible-brackets}
The finite Cartan fields and the Euler field span \(\ker B\)
by Section~\ref{supp:de:subsec:finite-bracket}. We use the convention
\(B\Lambda=\varepsilon(\diag(\delta_v^{-1})\mid0)\)
of Proposition~\ref{supp:w:prop:boundary-reflection}.
In a neutral component we take \(\varepsilon=-1\) and define
the bracket on ordered spectral coordinates by
\begin{equation}\label{supp:w:eq:spectral-pairs}
 \{D_{ia},w_{jb}\}=\delta_{ij}\delta_{ab}D_{ia}w_{ia}/t_i,\qquad
 \{w,w\}=\{D,D\}=\{c,-\}=0 .
\end{equation}
The bracket is invariant under permutations within each color
and extends uniquely to the separable primitive cover.
To compute the Hankel brackets, suppress the color \(i\), write \(d=d_i,\ t=t_i\)
and let \(Z_m=H_m^0,\ S_m=H_m^1\), so \(Z_d=N,\ S_d=Nq\).
We claim that
\[ \{\log H_m^a,\log H_k^b\}=(b-a)\min(m,k)/t\qquad(a,b\in\{0,1\}). \]
For \(d=1\) this is \eqref{supp:w:eq:spectral-pairs}. For \(d>1\) take
\[ r_j=\frac{w_j^{d-1}D_j}{Q'(w_j)},\qquad \mathcal M(\xi)=\sum_j\frac{r_j}{\xi+w_j}. \]
For \(j\ne l\) we have
\(t\{\log r_j,\log r_l\}=-(w_j+w_l)/(w_j-w_l)\).
Partial fractions therefore give \cite[(5.6)]{w-GSV} for the
bracket multiplied by \(-t\). The moments of \(\mathcal M\) in that convention
are \(m_{d-1+j}\). With \(\epsilon=(2,1,\ldots,1,0)\), the shifts
\(\kappa_m\) in \cite[(3.11)]{w-GSV} vanish for \(m<d\).
By \cite[(5.8)--(5.9) and (5.14)]{w-GSV} the seed coordinates
are \(Z_m,S_m\) for \(m<d\) and \(Nq^{d-1},q^{-1}\), up to signs.
Thus \cite[Lemma~5.1]{w-GSV} gives log-canonicity, including for
\(Z_d,S_d\) by a monomial change of the last pair.
To find the constants, compare the coefficient of
\((D_1\cdots D_m)(D_1\cdots D_k)\) in the bracket and the product
using \eqref{supp:de:eq:subset-functions}. Only the two nested
initial subsets contribute. The logarithmic derivatives of the
denominators cancel, and the common indices contribute
\((b-a)/t\) each.
Set
\[ \mathsf x_a=\frac{Z_a}{Z_{a-1}},\qquad \mathsf p_a=\frac{S_a/Z_a}{S_{a-1}/Z_{a-1}}. \]
Taking consecutive differences of the logarithmic pairings gives
\[ \{\mathsf p_a,\mathsf x_b\}=-\delta_{ab}\mathsf p_a\mathsf x_b/t,\qquad \{\mathsf p_a,\mathsf p_b\}=\{\mathsf x_a,\mathsf x_b\}=0. \]
The products \(Z_m=\prod_{a\le m}\mathsf x_a\) and \(S_m=\prod_{a\le m}\mathsf p_a\mathsf x_a\), including \(m=d\), give the character matrix of Section~\ref{supp:w:sec:residual}. With its alternating form \(J\),
\[ \Lambda=-\mathsf C J\mathsf C^{\mathsf T},\qquad B_{\rm res}\Lambda=-\mathsf VJ\mathsf C^{\mathsf T}=-\bigl(\operatorname{diag}(\delta_v^{-1})\mid0\bigr). \]
Here we used \eqref{eq:tree-duality}, including every frozen
character and the relation \(p^L=c\prod_iN_i^{t_i}\) at a short framing. Multiplication by powers of the central \(c\) preserves \(\Lambda\) and changes only the \(c\)-column of \(B\), so compatibility survives primitive lifting.

In an odd orthogonal component we choose \(\varepsilon=1\).
The prescribed pairings on the independent rows of \(B\) extend
to a rational skew form since \(B_{\rm mut}\diag(\delta_v^{-1})\)
is skew-symmetric.
For either sign we apply Proposition~\ref{prop:hamiltonian-recognition}
with \(\mathsf P=-\varepsilon\Lambda\). Thus an identity
\(bD=\sigma\{Db,-\}+(Db)G\) with \(G\) a grading derivation gives
\(\eta_D=-\varepsilon\sigma\) and, in an adapted chart, mutable
exponents \(-\varepsilon\delta_jB_{jb}/\sigma\).

In \(R=R_r\) all seed coordinates are pairwise nonassociated primes
within each seed (page~\pageref{obs:coordinate-primes}).
By Proposition~\ref{prop:volume-criterion}, the form
\(\Omega=(\prod_{f\ {\rm frozen}} x_f)\bigwedge_j d\log x_j\)
generates the canonical sheaf on the smooth locus and changes
sign under mutation. Thus Lemma~\ref{supp:de:lem:valuation-residue}
applies at every frozen prime.

\paragraph*{Degrees along current strings}

\begin{lemma}\label{supp:w:lem:boundary-exact-degrees}
Let \(D\) be a locally nilpotent derivation of \(R\) that fixes
all frozen variables except \(b\), with \(Db\ne0\) and \(D^2b=0\).
In any seed, the nilpotence degrees
\(\rho_j=\rho_D(x_j)\) transform under mutation at \(k\) by
\begin{equation}\label{supp:w:eq:boundary-tropical-degrees}
 \rho_k'=\max\left\{\sum_j[B_{kj}]_+\rho_j,\sum_j[-B_{kj}]_+\rho_j\right\}-\rho_k.
\end{equation}
\end{lemma}
\begin{proof}
The flow preserves \(\Omega\). By normality the ratio of the
pullback to \(\Omega\) is a unit in \(R[s]\), hence independent
of \(s\) and equal to its value \(1\) at \(s=0\).
Set \(t=b/(Db)\) and \(K=\operatorname{Frac}(\ker D)\).
By the slice theorem \(\operatorname{Frac}R=K(t)\) and
\(D=\partial_t\). Invariance gives \(\Omega=dt\wedge\omega\)
for a nonzero form \(\omega\) over \(K\).

Write \(x_j=a_jt^{\rho_j}(1+O(t^{-1}))\) at infinity. Since
\(\sum_{f\ \mathrm{frozen}}\rho_f=1\), comparison of the constant
coefficient of the \(dt\)-term of \(\Omega\) gives, up to sign,
\[ \omega=\Bigl(\prod_{f\ \mathrm{frozen}}a_f\Bigr)\sum_j(-1)^{j-1}\rho_j\bigwedge_{\ell\ne j}d\log a_\ell . \]
The sum is the coefficient of \(d\log T\) in
\(\bigwedge_jd\log(a_jT^{\rho_j})\). Its nonvanishing proves that
the leading monomials are algebraically independent. The two exchange
terms therefore cannot cancel in highest degree, giving
\eqref{supp:w:eq:boundary-tropical-degrees}.
\end{proof}

\subsection{Hamiltonian identities and current transport}\label{supp:w:sec:current-transport}
\subsubsection{Hamiltonian identities in neutral components}\label{supp:w:sec:neutral-hamiltonians}
We first treat the raising currents. Proposition~\ref{supp:w:prop:boundary-reflection}
will then give the lowering currents in the opposite charts.
Write \(\Eul\) for the Euler field. The finite Cartan torus fixes
the spectral roots and \(c\), and \(D_{ia}\) has weight
\(\alpha_i\). We can therefore specify a Cartan field by its
eigenvalues on the spectral values, one per color.
We normalize \(b_0=c\) and \(b_i=c^{k_i}\prod_a w_{ia}\)
for \(i>0\) by \eqref{supp:de:eq:inverse-Ward}.

\begin{proposition}\label{supp:w:prop:hamiltonian-identities}
For each affine color \(i\), write \(m_i=E_ib_i\). On the primitive
fraction field we have
\begin{equation}\label{supp:w:eq:neutral-raising}
 b_iE_i=t_i\{m_i,-\}+m_iG_i .
\end{equation}
For \(i>0\), the Cartan field \(G_i\) has eigenvalue
\(-A_{ij}\mathbf1_{i\to j}\) on \(D_{j\beta}\).
For \(i=0\), \(G_0=\Eul/L+\mathcal T\), where the Cartan field
\(\mathcal T\) has eigenvalue
\(\tau_i=k_i-\sum_{j\to i}a_{ij}k_j\) on \(D_{ia}\), where
the sum runs over the finite arrows into \(i\).
\end{proposition}
\begin{proof}
We use the additive bracket with \(c\) central and
\(\{D_{ia},w_{jb}\}_{\rm add}=\delta_{ij}\delta_{ab}D_{ia}/t_i\),
all other basic pairings being zero.
To identify it with the rational loop bracket, recall that our
sign on \(g\) is \(r^R-r^L\) in \eqref{supp:eq:cell-coboundary}.
Inversion gives the sign of \cite[Proposition~2.13]{w-KWWY}
on \(g^{-1}\). Applying the matrix coefficient formula to the
highest and adjacent covectors \(\ell_i,-\ell_i e_i\) gives
\(\{Q_i(z),Q_j(v)\}_{\rm add}=0\) and
\[ (z-v)\{Q_i(z),S_j(v)\}_{\rm add}=\frac{\delta_{ij}}{t_i}\bigl(Q_i(z)S_i(v)-S_i(z)Q_i(v)\bigr). \]
Hence \(y_{ia}=S_i(w_{ia})\) has the required pairing with the
roots. For two distinct roots the terms involving a principal
polynomial vanish on evaluation. For different colors the Cartan
term is
\(\{\log y_{ia},\log y_{jb}\}_{\rm add}=-(\alpha_i,\alpha_j)/(w_{ia}-w_{jb})\),
and for equal colors the bracket vanishes.
Along \(i\to j\) division by \(Q_j(w_{ia})^{a_{ij}}\) cancels
the mixed term since \((\alpha_i,\alpha_j)=-a_{ij}/t_j\).
This recovers the additive bracket in the \(D,w\) coordinates
\cite[Section~1.1]{w-FKR}. Taking the first Laurent coefficient
on the loop gives
\[ \{-(x,g_1),g\}_{\rm add}=-[x,g]=D_xg. \]

For \(i>0\) suppress \(i\) on the roots. The leading coefficient
of \(S_i\) is \((e_i,g_1)/t_i\). Interpolation gives
\[ R_a=\frac{D_{ia}\prod_{i\to j}Q_j(w_a)^{a_{ij}}}{Q_i'(w_a)},\qquad \mathcal H_i=\sum_a R_a=(e_i,g_1)/t_i . \]
Thus \(E_i=-t_i\{\mathcal H_i,-\}_{\rm add}\),
\(E_iw_a=-R_a\) and \(m_i=-b_i P\), where \(P=\sum_aR_a/w_a\).
This proves \eqref{supp:w:eq:neutral-raising} on the roots.
On \(D_{ib}\) it reduces to
\(\partial_{w_b}\mathcal H_i=P+w_b\partial_{w_b}P\), since
\(\partial_{w_b}R_a=R_a/(w_a-w_b)\) for \(a\ne b\).
On \(D_{j\beta}\) for \(i\to j\), use
\(\partial_{w_{j\beta}}R_a=-a_{ij}R_a/(w_a-w_{j\beta})\).
The difference \(b_iE_i-t_i\{m_i,-\}\) acts there by
multiplication by \(m_i t_i a_{ij}/t_j=-m_i A_{ij}\).
All other colors and \(c\) are fixed.

For the affine color write \(z=u+1\), \(f=f_\theta\) and
\(m=m_0=-c(f,g_1)\). At fixed \(z\) the loop calculation preceding
\eqref{eq:neutral-loop-action} gives
\(E_0g=zD_fg+g[f,g_1]\).
In \(E_0(g^{-1})\) the correction acts on the left by
\(-[f,g_1]\), which lies in the negative Borel with Cartan part
\(-(m/c)\theta^\vee\). The strictly negative part kills the
highest covector and takes the adjacent covector into its span.
As \(\omega_i(\theta^\vee)=k_i\), we get
\[
\begin{aligned}
 cE_0 Q_i(z)&=czD_f Q_i(z)-k_i m Q_i(z),\\
 cE_0 S_i(z)&\equiv czD_f S_i(z)+\bigl(\alpha_i(\theta^\vee)-k_i\bigr)m S_i(z)
                    \pmod {Q_i(z)} .
\end{aligned}
\]
Differentiating \(Q_i(w_{ia})=0\) gives
\(cE_0w_{ia}=cw_{ia}D_f(w_{ia})\). Thus the terms from differentiating
the argument agree on both sides when we evaluate the second
identity at \(w_{ia}\). Dividing by the outgoing principal factors
adds \(\sum_{i\to j}a_{ij}k_j\) to the coefficient of \(m\).
Since \(\alpha_i(\theta^\vee)=2k_i-\sum_{j\sim i}a_{ij}k_j\), we obtain
\[ cE_0D_{ia}=cw_{ia}D_f(D_{ia})+m\tau_iD_{ia}. \]
For \(x=w_{ia},D_{ia}\), the two brackets satisfy
\(\{m,x\}=w_{ia}\{m,x\}_{\rm add}=cw_{ia}D_fx\).
This proves \eqref{supp:w:eq:neutral-raising} on the spectral
coordinates and also on \(c\), since \(G_0c=c\).
The identities descend by permutation invariance and extend
to the primitive field by separability.
\end{proof}

Suppose we have identified \(E_i\) in a chart with nonnegative
\(b_i\)-column and mutable exponents \(\delta_v B_{v,b_i}/t_i\).
Since \(H_i b_i=0\) by Proposition~\ref{supp:w:prop:boundary},
Proposition~\ref{supp:w:prop:boundary-reflection} applies with
\(a=b=b_i\) and \(t=t_i\), also for \(i=0\). For
\(T_i=\{\log b_i,-\}\), equations \eqref{eq:chart-covariance} and
\eqref{supp:w:eq:neutral-raising} give \(A_{E_i}=T_i+G_i/t_i\).
Thus the proof of that proposition gives
\[ b_iF_i=-t_i\{F_ib_i,-\}+(F_ib_i)(G_i+H_i+2t_iT_i). \]
Proposition~\ref{prop:hamiltonian-recognition} now identifies
\(F_i\) in any chart with nonpositive \(b_i\)-column.
Lemma~\ref{lem:no-frozen-factors} excludes frozen factors in
both charts since both currents move \(b_i\).

\subsubsection{The finite charts}\label{supp:w:sec:transport}

\begin{proposition}\label{supp:w:prop:finite-charts}
In a neutral component, each of \(E_i,F_i\) for \(i>0\) has a chart
of the form \eqref{eq:spectral-chart} at \(b_i\). In particular the
nilpotence degrees in that chart form the unit vector at \(b_i\).
\end{proposition}
\begin{proof}
The lift of \(q_i\) is \(b_i\). Lifting changes only the column of
\(c\), and deletion of a frozen column commutes with mutation.
Thus Proposition~\ref{prop:tree-column-signs} gives the two signs of
the \(b_i\)-column in all four types.

By Proposition~\ref{supp:w:prop:boundary}, \(E_i b_i\ne0\).
In the chart with nonnegative column,
\eqref{supp:w:eq:neutral-raising} and
Proposition~\ref{prop:hamiltonian-recognition} give the raising
operator with mutable exponents \(\delta_v B_{v,b_i}/t_i\).
The preceding argument gives the lowering operator in the chart
with nonpositive column and excludes frozen factors.
\end{proof}

\subsection{Affine charts and odd orthogonal components}\label{supp:w:sec:current-charts}

\subsubsection{Neutral affine charts}\label{supp:w:sec:affine}
\paragraph*{A first-mode coefficient at a sink}
Let \(s\) be a leaf with incoming arrow \(p\to s\) and write
\(d=d_s\). In all four types the residue formula
\(D_{x\otimes u}c=-c(x,g_1)\) and interpolation of \(S_s\) give
\[ z_0=D_{e_s\otimes u}c=-t_sc\sum_{a=1}^d\frac{D_{sa}}{Q_s'(w_{sa})}=-t_sc H_{s,1}^{\,1-d}. \]
Indeed \(D_{sa}=S_s(w_{sa})\) at a sink, so the sum is the
coefficient of \(z^{d-1}\) in \(S_s(z)\).

For \(F_4\) take \(s=4\) when \(r=1,2,3\) and \(s=1\) when \(r=4\).
For \(G_2\) take the other node. In order of \(r\), the leaf
dimensions are \((1,2,3,2)\) and \((3,1)\), respectively.
Suppress the leaf index on its strip. The condensation on
page~\pageref{proof:sink-condensation} requires no mutation for
\(d=1\), just \(s_1\) for \(d=2\), and \(s_1,s_2,z_1\) in that
order for \(d=3\).
For \(G_2\) at \(r=1\) the size-three determinant is
\(H_{2,3}^0=N_2=\Theta^3/c\), so the first round uses the cube
of the incoming edge variable.

In all four types condensation gives
\(z_0=\kappa c^a y^b\), where \(y\) is a mutable variable,
\(\kappa\in\C^\times\), \(a\in\mathbb Z\), and \(b>0\).
Since \(z_0\) is regular and \(y\) has order zero at \(c\)
by Lemma~\ref{supp:de:lem:valuation-residue}, \(a\ge0\).
Now \(\deg z_0=\deg c=L\) and \(\deg y>0\) force \(a=0\).

\paragraph*{The two affine charts}
The finite Lie algebra fixes \(c\), so \(x\mapsto D_{x\otimes u}c\)
is equivariant. It sends \(f_\theta\) to \(E_0c\ne0\), hence embeds
the adjoint representation. Successive maximal simple lowerings
take \(z_0\) to a nonzero multiple of \(E_0c\), even for a short
root \(\alpha_s\), by the height argument on
page~\pageref{proof:sink-condensation}.
At each step Proposition~\ref{supp:w:prop:finite-charts} gives the
adapted chart, so Lemma~\ref{lem:adapted-maximal-derivative}
gives a cluster monomial up to scalar. The final
monomial has weight \(-\theta\) and degree \(L\). All frozen
sections have weight zero and degree at least \(L\), so none divides it.

In a seed containing this monomial, the monomial case of
Proposition~\ref{prop:hamiltonian-recognition} applied to
\eqref{supp:w:eq:neutral-raising} identifies \(E_0\) and shows
that the \(c\)-column is nonnegative. By the spectral reddening
argument of Section~\ref{sec:weighted-mutations} and
Lemma~\ref{lem:opposite-sign}, we can negate this column up to
relabeling. The rank-one argument of
Section~\ref{supp:w:sec:neutral-hamiltonians} identifies \(F_0\)
in the resulting chart.

In types \(F_4\) and \(G_2\), each of \(E_0c\) and \(F_0c\) is a
single mutable variable up to scalar. Write \(\theta=\omega_j\),
where \(j=1\) in \(F_4\) and \(j=2\) in \(G_2\).
For \(i>0\), \(F_i(E_0c)=0\) since \([F_i,E_0]=0\) and \(F_ic=0\).
Thus the weight \(-\omega_j\) gives
\(\rho_{E_i}(E_0c)=\delta_{ij}\) by rank-one theory.
This also holds for \(i=0\) since \(E_0^2c=0\) by
Proposition~\ref{supp:w:prop:boundary}. Additivity of nilpotence
degrees forces any factorization of \(E_0c\) into two factors
to have one killed by all \(E_i\), hence constant by the proof
of that proposition. Thus \(E_0c\) is a single variable up to scalar.
By \eqref{eq:spectral-chart} its exponent vector is
\((\delta_v B_{v,c})_v\), so the \(c\)-column is a unit vector at a
vertex of weight one. Lemma~\ref{lem:opposite-sign} preserves
these weights under relabeling, so the negative unit column gives
a single variable for \(F_0c\) as well.

\subsubsection{Odd orthogonal components}\label{supp:w:sec:nontrivial}
Let \(\g=B_n\) with \(r>1\) odd, so \(c=b_1\) and \(\pi=(0\ 1)\).
For \(1\le j<n\) let \(A_j\) be the primitive lift of the ascending
chamber \(C_j\) of color \(j\) in Section~\ref{supp:w:sec:chambers}.
Up to scalars the terminal chamber of color \(j\) lifts to \(b_j\)
for \(j\ge2\) and to \(b_0\) for \(j=1\).

\paragraph*{Nilpotence degrees of the finite currents}
For \(2\le i\le n\) write \(p_i\) for the lift of the principal
minor \(\varphi_i\) of Section~\ref{wmain:chamber}. A finite Levi
element \(h\) acts by
\[ v\longmapsto hv,\qquad L_0\longmapsto hL_0h^{-1},\qquad H=L_0n(-v)\longmapsto hHh^{-1}. \]
For an ascending chamber \(A_j\), \(j<n\), the left extremal weight
in \(\Delta_{w_k\omega_j,\omega_j}(H)\) is
\(w_k\omega_j=\epsilon_2+\cdots+\epsilon_{j+1}\).
Its vector is highest for the Levi on \(2,\ldots,n\), so \(F_i\)
kills the corresponding covector. The right vector \(v_j\) gives
\(\rho_{F_i}(A_j)\le\delta_{ij}\). Since the Levi fixes \(c\), the
lift has weight \(\omega_j-w_k\omega_j=\epsilon_1-\epsilon_{j+1}\)
on the Levi coroots. Lemma~\ref{lem:kr-rank-one-perfectness} gives
\[ \rho_{F_i}(A_j)-\rho_{E_i}(A_j)=-\langle h_i,\epsilon_{j+1}\rangle . \]
For \(i=j\) the right side is one, forcing equality in the bound.
For \(i\ne j\) the bound is zero. This determines both degrees,
including the factor two at \(i=n,\ j=n-1\).
Proposition~\ref{supp:de:prop:boundary-strings} gives the degrees of
\(b_j\). We obtain
\[
\begin{array}{c|cc}
 & A_j\ (j<n)&b_j\ (j\ge2)\\\hline
F_i\ (2\le i\le n)&\mathbf1_{j=i}&\mathbf1_{j=i}\\
E_i\ (2\le i<n)&\mathbf1_{j=i-1}&\mathbf1_{j=i}\\
E_n&2\mathbf1_{j=n-1}&\mathbf1_{j=n}
\end{array}
\]
No residual mutable vertex meets a chamber. Mutations at those
vertices therefore preserve all chamber columns. The residual
matrix is the negative of the neutral matrix, so both give the
same exchange polynomials. The ambient lifts differ from the
residual lifts by scalars and powers of \(c\), fixed by the Levi.
This remains true under mutation because the \(c\)-column balances
the two terms. Thus the sequence of
Proposition~\ref{supp:w:prop:finite-charts} leaves \(p_i\) as the
only residual coordinate of positive nilpotence degree, namely one.
For the remaining mutations we restrict
\eqref{supp:w:eq:boundary-tropical-degrees} to the vertices of
positive nilpotence degree, since the others contribute zero
and remain unmutated.

For \(2\le i<n\), these vertices form the path \((p_i,A_i,b_i)\)
for \(F_i\) and \((p_i,A_{i-1},b_i)\) for \(E_i\).
All three degrees are one and the consecutive matrix entries are
\(-1\) for \(F_i\), \(+1\) for \(E_i\).
Mutating the first two vertices in order leaves degree one only
at \(b_i\). For \(F_n\) the path is \((p_n,b_n)\) and we mutate
\(p_n\). For \(E_n\) the restriction to \((p_n,A_{n-1},b_n)\) is
\[ \begin{pmatrix}0&1&-1\\-2&0&2\end{pmatrix},\qquad (\rho_{E_n}(p_n),\rho_{E_n}(A_{n-1}),\rho_{E_n}(b_n))=(1,2,1). \]
Mutation at \(p_n\) preserves its degree and cancels the entry
between \(A_{n-1}\) and \(b_n\). Mutating \(A_{n-1}\) and then
\(p_n\) reduces both degrees to zero. For \(F_1\), radical translation
\(v\mapsto v+\tau\mathbf v_2\) fixes \(L_0,c\). Only \(A_1,b_0\)
have positive degree, both one, so we mutate \(A_1\).

\paragraph*{The coefficients in the primitive ring}
We work first in \(R_r[c^{-1}]\), whose units have the form
\(\kappa c^m\).

For \(2\le i\le n\) the sign reversal gives \(M_i=F_ip_i\) the mutable
exponents \(\delta_v B_{v,p_i}/t_i\). Since \(\delta_{p_i}=t_i\),
skew-symmetrizability gives
\[ p_ip_i'=U+M_iCV,\qquad C=A_i\ (i<n),\quad C=b_n\ (i=n), \]
where \(U,V\) are invariant monomials up to units. Differentiating
and using \(F_iM_i=F_ip_i'=0\) gives \(p_i'=V(F_iC)\).
The weight of \(F_iC\) is \(-\epsilon_i\) for \(i<n\) and
\(-\alpha_n\) for \(i=n\), so it is a nonunit. Since \(p_i'\)
is prime, \(V\) is a unit.

For \(i<n\) the subsequent exchange at \(A_i\) contains \(p_i'b_i\)
in one term, both factors to exponent one. Every other factor is
invariant. Differentiation and the preceding identity express
\(A_i'\) as \(F_ib_i\) times an invariant monomial and a unit.
Again \(F_ib_i\) has nonzero Levi weight and \(A_i'\) is prime.
Consequently \(F_ib_i=\kappa c^m y\), where \(y=A_i'\) for \(i<n\)
and \(y=p_n'\) for \(i=n\). Since \(\ord_c y=0\), regularity
gives \(m\ge0\). Lemma~\ref{lem:no-frozen-factors}, with the triple
\((F_i,E_i,-H_i)\), gives \(m=0\) because the two currents act
on the same frozen variable.

For \(i\ge2\), \(H_ib_i=0\) and \(E_i^2b_i=F_i^2b_i=0\).
Thus \(b_i\) lies in the sum of rank-one summands of highest weights
zero and two. The Weyl representative takes \(F_ib_i\) to the same
scalar multiple of \(E_ib_i\) on every summand of highest weight two,
so \(E_ib_i\) is also prime. Similarly \(F_1b_0\) is prime since it
is a Weyl translate of \(b_0\), a highest weight vector of weight one.

We can now identify all these coefficients at once. In the chart
just constructed for a current \(D\), only the frozen \(b\) moves.
At any mutable neighbor \(x_k\) its exchange has the form
\(x_kx_k'=b^hU+V\) with \(h>0\) and \(U,V\) invariant. Hence
\(x_k D x_k'=h b^{h-1}U\,Db\). Since \(x_k\) is coprime to \(bU\),
it divides \(Db\). The latter is prime, so there is at most one
such neighbor and its variable is proportional to \(Db\).
The initial column has a unit entry, and mutation preserves the
greatest common divisor of its entries. The paths above therefore
give one entry, \(+1\) for \(F_i\) and \(-1\) for \(E_i\).
Its position is \(A_i\) for \(F_i\) with \(i<n\), \(A_{i-1}\) for
\(E_i\) with \(2\le i<n\), and \(p_n\) for either operator at \(n\).
In each case its symmetrizer is \(t_i\).

\paragraph*{The remaining finite operator}
In the vector summand of \(K_{r,L}^*\) take weight vectors
\(\xi_{\pm j}\) of weights \(\pm\epsilon_j\), normalized so that
\(b_0=\xi_1\) and \(c=\xi_{-1}\). The maximal string
\[ F_1,F_2,\ldots,F_{n-1},F_n^{(2)},F_{n-1},\ldots,F_2 \]
sends \(b_0\) to \(m=E_1c=\xi_{-2}\), up to the pinning scalar.
By Lemma~\ref{lem:adapted-maximal-derivative}, \(m\) is a cluster
monomial. It is a Weyl translate of the prime \(c\), and no frozen
variable has its weight, so it is a single mutable coordinate.
In the \(F_1\)-chart, \(F_1c=0\) and \((-H_1)c=c\).
Proposition~\ref{supp:w:prop:boundary-reflection} applied to
\((F_1,E_1,-H_1)\) with bracket \(-P\) gives the Hamiltonian
identity for \(E_1\). Proposition~\ref{prop:hamiltonian-recognition}
therefore identifies \(E_1\) in the chart containing \(m\).

\paragraph*{The affine operators}
Let \(V=\mathbb C\mathbf v_1\oplus V_0\oplus\mathbb C\mathbf v_{-1}\)
be the vector representation with
\((\mathbf v_i,\mathbf v_{-j})=\delta_{ij}\).
The basic module \(K_{r,L}\) is
\(\bigoplus_{j=0}^{(r-1)/2}\bigwedge^{r-2j}V\), with \(L=2\)
at an odd spin node \cite[Theorem~2.2(i)]{CM}.
For \(w\in\bigwedge^jV\), let
\(\xi_w(\mathbf P)=\langle w,\mathbf P_j\rangle\) denote the
determinant pairing with the degree-\(j\) exterior component.
In particular, \(\xi_{\mathbf v_{\pm j}}=\xi_{\pm j}\).

The tensor embeddings identify the Cartan algebra with the coordinate
ring of the cyclic orbit cone. The ideal \(\g\otimes u^2\C[u]\)
annihilates all degrees, since the additional spin factor at odd
degrees is an evaluation module. Normalizing the equivariant maps
between consecutive summands as negative contractions gives the
action \(T_Xw=X\wedge w\) of \(X\otimes u\) on functions.
Writing \(L_X\) for the finite action, we have
\(E_0=L_{f_\theta}+T_{f_\theta}\), \(F_0=L_{e_\theta}-T_{e_\theta}\)
\cite[Sections~2.5--2.6 and Theorem~2.2(ii)]{CM}.

We identify \(a\wedge b\) with the orthogonal endomorphism
\(x\mapsto(b,x)a-(a,x)b\), and take
\[ e_\theta=\mathbf v_1\wedge\mathbf v_2,\qquad f_\theta=-\mathbf v_{-1}\wedge\mathbf v_{-2}. \]
A general orbit point is obtained from a volume vector on an
isotropic \(r\)-plane by exponentiating contraction with a skew
form of rank \(r-1\). In a Darboux basis with radical vector \(w_1\),
the result is proportional to
\(w_1\wedge\prod_{j=1}^{(r-1)/2}(1+w_{2j}\wedge w_{2j+1})\).
On \(c\ne0\) normalize \(w_1=n(v)\mathbf v_1\).
Subtract multiples of \(w_1\) from the other basis vectors to
remove their \(\mathbf v_1\)-components. After applying \(n(-v)\)
these vectors lie in \(V_0\), since \(n(-v)\) fixes \(\mathbf v_{-1}\)
and the plane is isotropic. Hence
\[ \mathbf P=c\,n(v)\bigl(\mathbf v_1\wedge\exp\Xi\bigr),\qquad \Xi\in\bigwedge^2V_0,\qquad a(x)=-\iota_x\Xi,\qquad a^2=0. \]
The exponential is truncated at exterior degree \(r\). The support
of \(\Xi\) is isotropic. The standard representation has pole order
one, so \(g_{\rm res}(u)=1+g_1/u\). For
\(X\in\mathfrak{so}(V_0)=\bigwedge^2V_0\), the contraction model
gives \(D_{X\otimes u}c/c=\langle X,\Xi\rangle\), while the residue
formula gives \(-(X,g_1)\). Since \((X,a)=-\langle X,\Xi\rangle\),
nondegeneracy on \(\mathfrak{so}(V_0)\) gives \(g_1=a\).
Thus \(L_0=(1-a)^{-1}=1+a\). In particular,
\[ \mathbf P_1=c\bigl(\mathbf v_1+v-\tfrac12(v,v)\mathbf v_{-1}\bigr). \]
Contraction with \(\mathbf v_{-1}\) and projection to \(V_0\) recover \(c\exp\Xi\), fixed by \(E_0\). In the \(V_0\)-part of the vector component the finite action on \(\mathbf P_1\) and the contraction from \(\mathbf P_3\) give
\[ E_0c=E_0a=0,\quad E_0v=-(1-a)\mathbf v_{-2},\quad E_0(-L_0v)=\mathbf v_{-2},\quad E_0H=f_\theta H , \]
using \(a^2=0\).

Among the chamber weights \(w_k\omega_j\), only the last weight
of color one, \(-\epsilon_1\), pairs negatively with
\(\theta^\vee\). All other chamber covectors therefore vanish on the
image of \(f_\theta\). Thus \(E_0\) fixes the residual and lifted
chamber coordinates except \(b_0\). The covector for \(b_0\) goes
to that for \(A_1\) up to scalar, so \(m_0=E_0b_0=\kappa c^m A_1\).
Regularity gives \(m\ge0\). If \(c\mid m_0\), equality of their
degrees \(L\) would force proportionality, contrary to their
weights \(-\epsilon_2,-\epsilon_1\).
The only nonzero entry in the \(b_0\)-column is \(-1\) at \(A_1\).
At the spin node the identity extends uniquely from the even
Veronese subring by separability.

It remains to reach \(F_0c\). Define the Levi-equivariant linear map
\[ \jmath:V_0\longrightarrow R_L,\qquad \jmath(w)=\xi_w-\xi_{\mathbf v_1\wedge\mathbf v_{-1}\wedge w}. \]
The finite and exterior actions give \(E_0b_0=\jmath(\mathbf v_{-2})\), \(F_0c=-\jmath(\mathbf v_2)\). The maximal Levi string
\[ E_2,E_3,\ldots,E_{n-1},E_n^{(2)},E_{n-1},\ldots,E_2 \]
therefore takes \(m_0\) to \(F_0c\) up to scalar.
By Lemma~\ref{lem:adapted-maximal-derivative} each successive
maximal derivative is a cluster monomial. It is a Weyl translate
of the prime \(m_0\), of weight \(\pm\epsilon_j\) for \(j\ge2\),
whereas frozen weights are zero or \(\pm\epsilon_1\).
Hence each is a single mutable coordinate. Since \(E_0c=0\) and
\(H_0c=c\), Propositions~\ref{supp:w:prop:boundary-reflection}
and~\ref{prop:hamiltonian-recognition} identify \(F_0\) in the last chart.

\begin{proof}[Proof of Theorem~\ref{thm:spectral-currents} in the weighted types]
Proposition~\ref{supp:w:prop:finite-charts} gives the finite charts
in neutral components, and Section~\ref{supp:w:sec:affine} gives
the affine charts there. For odd orthogonal components we use
Section~\ref{supp:w:sec:nontrivial}. In every case the coefficient
has the mutable exponents in \eqref{eq:spectral-chart} and no frozen
factor. The resulting field identities restrict to \(R_r\).
\end{proof}

The finite lowering charts also let us extend reddening from the
residual seed to the odd orthogonal component.

\begin{lemma}\label{supp:lem:odd-B-chamber-reddening}
Let \(r>1\) be odd in type \(B_n\). If the neutral seed of type
\(B_{n-1}\) at \(r-1\) admits a reddening sequence, then so does
the spectral seed of type \(B_n\) at \(r\).
\end{lemma}
\begin{proof}
The residual matrix is the negative of the neutral matrix
(Section~\ref{wmain:chamber}), so Lemma~\ref{lem:opposite-sign}
gives reddening. Adjoin \(p_2,\ldots,p_n\), then \(A_{n-1},\ldots,A_1\).
By \cite[Theorem~4.5, Remark~4.6]{CaoLiTriangular}, it suffices to
make the column of each new vertex nonnegative or nonpositive on
the preceding vertices by mutations at those vertices. We may
compute in the full matrix since these mutations commute with
restriction.

For \(2\le i\le n\) let \(B^0\) be the matrix after the residual
part of the lowering sequence for \(F_i\). These mutations leave
the chamber columns unchanged. For \(i<n\) the chamber rule gives
\(B^0_{*,b_i}=e_{A_{i-1}}-e_{A_i}\) and \(B^0_{p_i,A_i}=-1\).
Among the principal minors only \(p_i,p_{i+1}\) meet \(A_i\).
Set \(B^1=\mu_{p_i}B^0\). Since \(B^0_{p_i,b_i}=0\), the \(b_i\)-column
is unchanged. Mutation at \(A_i\) now takes it to \(e_{A_i}\) by
the lowering chart. For \(k\ne A_i,A_{i-1}\) the change in entry
\((k,b_i)\) is therefore \(0=-[-B^1_{k,A_i}]_+\), giving
\(B^1_{k,A_i}\ge0\).

For every \(k\) preceding \(p_i\) we have \(B^0_{k,A_i}=0\), so
\(0\le B^1_{k,A_i}=-[-B^0_{k,p_i}]_+\) gives \(B^0_{k,p_i}\ge0\).
For \(i=n\) the \(b_n\)-column of \(B^0\) is
\(2e_{A_{n-1}}-e_{p_n}\) and becomes \(e_{p_n}\) after mutation at
\(p_n\). Thus \(0=-[-B^0_{k,p_n}]_+\) for every preceding \(k\).

For \(2\le i<n\) the mutations leading to \(B^1\) use only vertices
preceding \(A_i\). Since \(A_{i-1}\) is still absent, the inequality
\(B^1_{k,A_i}\ge0\) applies to all preceding \(k\). Finally, only
\(p_2\) meets \(A_1\) among its predecessors in the initial seed.
\end{proof}

\section{Comparison of spectral and translated seeds}\label{sec:seed-comparison}

We compare the charts of Theorems~\ref{thm:spectral-currents}
and~\ref{thm:untwisted-translated-cluster}. Once we locate the
Schubert section \(\tau\) in the spectral mutation class, Poisson
brackets and finite root operators identify the frozen minors.
We then recover a word cluster from the product of its minors.

Write \(R=R_r\) and return to the indexing of
Section~\ref{subsec:translated-seed-recipe}. In particular,
\(b_i^{\rm sp}\) denotes the spectral section indexed by \(\varsigma(i)\)
in Section~\ref{sec:spectral-data}, at parameter one.
Indeed, \(\partial_{\varsigma(X)}=D_X\) by \eqref{eq:opposition-convention},
and \(\varsigma\) fixes the affine node. Since the finite Weyl group
acts trivially on the coweight lattice modulo the coroot lattice,
opposition acts on the quotient by negation.
It therefore conjugates each length-zero element to its inverse.
Thus \(\varsigma^{-1}\pi_{\rm sp}\varsigma=\pi_{\rm tr}\), which
we again denote by \(\pi\). With this indexing, \(E_i\) and \(F_i\)
act at \(b_i^{\rm sp}\) and \(b_{\pi^{-1}(i)}^{\rm sp}\), respectively.

Let \(R_z=z^K\) denote rotation for the dual current grading.
For \(a\ne0\) define the spectral seed at \(a\) by
\(\Sigma_{\rm sp}(a)=R_{a^{-1}}\Sigma_{\rm sp}(1)\), where
\(\Sigma_{\rm sp}(1)\) is the seed of Section~\ref{sec:spectral-data}.

\begin{theorem}\label{supp:thm:next-common-spectral-seed}
Suppose \(M>1\) and \(a\ne0\). The mutation classes of
\(\Sigma_{\rm sp}(a)\) and \(\Sigma_a\) contain a common extended
cluster up to rescaling, with the same frozen sections.
At this cluster the exchange matrices
agree up to relabeling and a choice of sign for the rows of each
connected component of the principal part. In particular,
either both principal matrices admit reddening sequences or neither
does.
\end{theorem}

\subsection{The Schubert section and its projective bracket}

\begin{lemma}\label{supp:lem:next-spectral-tau}
The Schubert section \(\tau\) and its finite Weyl translates occur,
up to scalar, as spectral cluster variables.
\end{lemma}
\begin{proof}
Starting with \(c=b_{\pi^{-1}(0)}^{\rm sp}\) of degree \(L\), take successive
maximal divided derivatives for the \(E_i,F_i\) at parameter one.
By Theorems~\ref{thm:spectral-upper} and~\ref{thm:spectral-currents}
the spectral charts satisfy the hypotheses of
\cite[Proposition~4.11]{FeiSchubert}. Thus each step gives a
cluster monomial up to scalar.
Since \(R_L\) is finite-dimensional, we can choose such a monomial
\(f\) whose finite weight has maximal norm.
Write \(m=\langle h_i,\mathrm{wt}(f)\rangle\) for any affine
simple coroot, with \(h_0=-h_\theta\).
Let \(\ell\) be the largest highest weight of a rank-one summand on
which \(f\) has nonzero projection. The maximal \(E_i\)- and \(F_i\)-derivatives have
coroot coordinates \(\pm\ell\) and the same perpendicular component
as \(f\). Maximality forces \(\ell=|m|\). Thus each simple
Tits reflection takes \(f\), up to scalar, to one of these
derivatives. The result still has maximal norm. Repeating the
argument shows that every Tits translate of \(f\) is extremal
in every simple string.

Every nonzero loop submodule of \(R_L\) contains the line
\(\mathbb C\tau^L\) of weight \(L\omega_r\) by the argument on
page~\pageref{obs:jet-socle}, with \(t=1+u\).
All weights lie in \(L\omega_r-Q_+\). Lemma~\ref{lem:theta-simple-socle}(1)
therefore places the weight of \(f\) in \(W_0(L\omega_r)\).
Consequently \(\tau^L\) and its finite Weyl translates are cluster
monomials up to scalar. Unique factorization and the primality of
\(\tau\), its translates and the cluster variables give the claim.
\end{proof}

\begin{lemma}\label{supp:lem:next-projective-poisson}
After a possible reversal of the exchange matrix, the spectral
seed at parameter one admits a compatible Poisson bracket whose restriction to \(\mathbb C(\operatorname{Proj}R)\)
is the translated trigonometric bracket.
\end{lemma}
\begin{proof}
We apply Proposition~\ref{supp:de:prop:finite-Poisson}
to normalize the bracket. In neutral components
we use the raising charts with nonnegative columns from
Propositions~\ref{supp:de:prop:finite-strip-charts}
and~\ref{supp:w:prop:finite-charts}. In the remaining components
we use the lowering charts with nonpositive columns. These are the
charts of Proposition~\ref{prop:levi-lowering} in \(D,E\), and those
of Section~\ref{supp:w:sec:nontrivial} after negating the exchange
matrix in odd orthogonal components. Write \(P\) for the resulting
compatible bracket.

By Theorem~\ref{thm:spectral-currents} and
\eqref{eq:chart-covariance}, \(\mathcal L_{E_0}P=E_0\wedge A\)
for some \(A\in\mathfrak t\). To determine its Cartan part, take
\(X=F_i\) for finite \(i\), except that we take \(X=E_i\) when
\(i=\pi(0)\) in the indexing of this section. In this case \(i\)
is a minuscule node of \(D,E\) or node \(1\) of \(B_n\), hence
nonadjacent to \(0\).
In both cases \(X\) commutes with \(E_0\) and the two fields move
distinct frozen sections by Theorem~\ref{thm:spectral-currents}, so \(X\wedge E_0\ne0\).
Writing \(\beta=\wt X\) and using \(\wt E_0=-\theta\), we obtain
\[ 0=[\mathcal L_X,\mathcal L_{E_0}]P=\bigl(\beta(A)+\theta(H_i)/(2t_i)\bigr)X\wedge E_0 . \]
For \(X=E_i\) the second term vanishes. Thus
\(\alpha_i(A)=(\theta,\alpha_i)/2\) for all finite \(i\), so
\(A=-H_0/2\) modulo the Euler field.

Homogeneous localization gives a regular bivector \(\overline P\)
on \(Y=\operatorname{Proj}R\), where the Euler field vanishes.
For the translated bracket \(\overline\Pi_1\) of
Proposition~\ref{prop:untwisted-poisson-pencil}, the proof of
Lemma~\ref{lem:shifted-current-covariance} gives precisely
\eqref{supp:de:eq:finite-cocycles} on \(Y\) and the same formula
at \(E_0\), with \(t_0=1\). Thus \(Q=\overline P-\overline\Pi_1\)
is invariant under \(\mathfrak g\) and
\(E_0=f_\theta\otimes(1+u)\). Subtracting the constant mode gives
invariance under \(f_\theta\otimes u\). Bracketing with
\(\mathfrak g\) gives \(\mathfrak g\otimes u\) by simplicity, and
successive brackets give the entire jet algebra.

At \(u^\lambda G[[u]]\) the tangent space of the open orbit is
\(\bigoplus_{\alpha>0}\bigoplus_{0\le j<\langle\alpha,\lambda\rangle}
\mathfrak g_\alpha u^j\) by the stabilizer calculation in
Lemma~\ref{lem:untwisted-framed-borel-cell}. Its exterior square
has no zero weight. Thus \(Q\) vanishes at this point and, by
invariance under the connected jet group, on the dense orbit.
This proves the equality on \(\mathbb C(Y)\).
\end{proof}

\subsection{The common cluster}

\begin{lemma}\label{supp:lem:next-normal-calibration}
On \(U(w)\) with its standard bracket \(\overline\Pi_0\), every
nonzero Poisson-normal function that is a finite Cartan weight vector
is a monomial in the terminal minors \(f_i=D_{\Lambda_i,w\Lambda_i}\)
up to scalar.
\end{lemma}
\begin{proof}
Let \(p\) be such a function. In the word torus,
\(\{p,x_j\}/x_j=pq_j\) with \(q_j\) Laurent. Log-canonicity gives
\(\operatorname{supp}(pq_j)\subseteq\operatorname{supp}(p)\).
If \(q_j\ne0\), the Newton polytope of the product is the sum of the
two Newton polytopes, so the Newton polytope of \(q_j\) is \(\{0\}\).
Thus \(q_j=c_j\) is constant in every case. Every exponent \(v\) of \(p\)
satisfies \(v\mathsf P=c\) for the log-canonical matrix \(\mathsf P\).
The difference of two exponents therefore annihilates both
\(\mathsf P\) and the finite Cartan weights. The nondegeneracy
calculation for the standard cell in the proof of
Theorem~\ref{thm:untwisted-translated-cluster} shows that this
difference is zero.

Apply the same logarithmic bracket calculation to the adjacent variable
\(x_k'\). Both monomials of \(x_kx_k'\) must have the same eigenvalue
under \(\{\log p,-\}\), so \(Bc^{\mathsf T}=0\). Compatibility gives
\(v_{\rm mut}=0\). The frozen exponents are nonnegative since \(p\)
belongs to the mixed Laurent ring.
\end{proof}

\begin{lemma}\label{supp:lem:next-project-optimization}
If a frozen column can be made nonnegative by mutation, then
its restriction to any set \(I\) of mutable positions can be made
nonnegative by mutations in \(I\). The same holds for nonpositive columns.
\end{lemma}
\begin{proof}
Let \(B,z\) be the initial principal matrix and frozen column,
and let \(t_0\) denote the initial seed. Suppose a mutation
sequence ends at \(t\) with column \(z_t\ge0\). We use the column
convention for \(C,G\)
of \cite{NZTropical}. Transposing the extended matrix turns
\(z\) into the coefficient row \(z^{\mathsf T}\) for \(B^{\mathsf T}\).
Sign coherence makes backward transport linear on the positive cone,
and tropical duality \cite[(1.13)]{NZTropical} gives
\[ z=(C_{t_0}^{B_t^{\mathsf T};t})^{\mathsf T}z_t =G_t^{B;t_0}z_t . \]
Apply the enough \(g\)-pairs theorem with principal coefficients
and initial matrix \(B\). There is a path from \(t_0\) using only
mutations in \(I\) to a seed \(t'\) with
\((G_t)_{I,*}=(G_{t'})_{I,I}Q,\ Q\ge0\)
\cite[Proposition~4.6 and Theorem~4.8]{CaoLiGPairs}.
Extend \(Qz_t\) by zeros outside \(I\) at \(t'\). Its backward
transport restricts to \((G_{t'})_{I,I}Qz_t=z_I\).
Since mutation in \(I\) commutes with restriction to \(I\) and is
involutive, the forward path carries \(z_I\) to \(Qz_t\ge0\).
For the other sign replace \((B,z)\) by \((-B,-z)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{supp:thm:next-common-spectral-seed}]
Take \(a=1\). By Lemma~\ref{supp:lem:next-spectral-tau} some spectral
seed contains \(T\) proportional to \(\tau\). Its weight \(\omega_r\)
excludes every frozen variable \(b_i^{\rm sp}\), whose weight is
\(\omega_{\pi(i)}-\omega_i\) with \(\omega_0=0\)
(Proposition~\ref{supp:de:prop:boundary-strings}). Indeed, equality
requires \(i=0\) and \(\pi(0)=r\), whereas \(\pi\) preserves marks
and \(M>1\). Hence \(T\) is mutable.

\smallskip
\noindent\emph{Identifying the frozen sections.}
In \(S=(R[\tau^{-1}])_0=\mathbb C[U(w)]\) set
\(p_i=\Psi_1^{-1}(b_i^{\rm sp}/\tau^{Lk_i})\).
These are pairwise nonassociated primes, since the distinct prime
divisors of the \(b_i^{\rm sp}\) survive in
\(R[\tau^{-1}]=S[\tau^{\pm1}]\). The logarithmic Hamiltonian of
\(b_i^{\rm sp}\) preserves \(R\) by log-canonicity in every seed
and Theorem~\ref{thm:spectral-upper}. Hence it preserves the localization,
as does the logarithmic Hamiltonian of \(\tau\). Both have degree zero,
so the logarithmic Hamiltonian of the quotient preserves \(S\).
By Lemma~\ref{supp:lem:next-projective-poisson}, undoing \(\Psi_1\)
makes \(p_i\) Poisson-normal on the standard cell. Translation
commutes with the Cartan torus, so \(p_i\) is a weight vector.
Lemma~\ref{supp:lem:next-normal-calibration} and primality now give
\(p_i\) proportional to a single \(f_h\).

For finite \(j\), \(E_j\) fixes \(\tau\) and commutes with \(\Psi_1\).
Thus \(E_jp_i\ne0\) exactly for \(j=i\)
(Proposition~\ref{supp:de:prop:boundary-strings}). The same test
distinguishes the terminal minors by Corollary~\ref{cor:kr-origin-currents}.
Since all letters occur for \(M>1\), this identifies each finite
index and hence also \(0\). Multiplying by \(\tau^{Lk_i}\) recovers
the frozen sections of Theorem~\ref{thm:untwisted-translated-cluster}.

\smallskip
\noindent\emph{Passing to the cell.}
Freeze \(T\) and replace each other coordinate \(x\) by
\(\Psi_1^{-1}(x/T^{\deg x})\). The resulting cell seed \(\Gamma\)
has frozen coordinates proportional to \(f_i\). By homogeneity the
two exchange monomials acquire the same power of \(T\). Thus
dehomogenization commutes with mutation away from \(T\) and both
coefficients remain one.

In Theorem~\ref{thm:spectral-upper}, invert \(T\), take degree zero
and apply \(\Psi_1^{-1}\). We obtain an inclusion of \(S\) in
each mixed Laurent ring of \(\Gamma\).
Each such ring is therefore the localization of \(S\) at the
mutable coordinates of that seed. As above, these coordinates
are pairwise nonassociated primes in \(S\).
Exchange partners cannot be associated, since \(S\) has only scalar
units and the exchange would contradict algebraic independence.
At a height-one point at most one mutable coordinate vanishes,
and then its exchange partner is a unit. The chart and its neighbors
therefore cover in codimension one, so normality gives \(\Up(\Gamma)=S\).

Write \(B,\mathsf P\) for the spectral exchange and log-canonical
matrices at this seed. Delete the row and column of \(T\) from
\(B\) to obtain \(\bar B\). For \(A\) with rows
\(e_x-\deg(x)e_T\), \(x\ne T\), the remaining rows of \(B\) are
\(\bar BA\) by homogeneity. Thus \(\bar B\) has full row rank
and \(A\mathsf P A^{\mathsf T}\) has the same compatibility
constants at the remaining mutable positions.

\smallskip
\noindent\emph{The simple root operators on the cell.}
Theorem~\ref{thm:spectral-currents} gives both signs of every
spectral frozen column. Applying Lemma~\ref{supp:lem:next-project-optimization}
with \(I\) all mutable positions except \(T\), we can make
each \(f_i\)-column nonnegative by mutations of \(\Gamma\).
The finite Cartan fields act diagonally in these coordinates.
So does loop rotation. Indeed, the logarithmic Hamiltonian of
\(f_i\) is diagonal by log-canonicity, and it equals a finite
Cartan field minus \(k_i\) times rotation by the calculation in
Lemma~\ref{lem:uniform-translated-nonpoisson}. The finite Cartan
fields and rotation span \(\ker\bar B\), which has dimension \(n+1\).
To see independence, the finite parts of the inversion roots span
the finite root space by the proof of
Theorem~\ref{thm:untwisted-translated-cluster}, and the inversion
roots \(\theta,\theta+\delta_{\rm aff}\) distinguish loop degree
when \(M>1\).
The inversion-root coordinates generate \(S\), and the coordinate
for \(\beta\) has affine weight \(-\beta\). Giving it degree
\(\operatorname{ht}(\beta)\), the sum of the simple-root coefficients,
therefore defines a positive grading on \(S\). Every seed of
\(\Gamma\) is homogeneous for this grading. Each simple raising
operator \(e_i\) on the cell, including \(e_r\) and \(e_0\), has
weight \(\alpha_i\), hence degree \(-1\), so it is locally nilpotent.

By Corollary~\ref{cor:kr-origin-currents} we have \(e_if_i\ne0\)
and \(e_i^2f_i=0\). The projective calculation in the proof of
Lemma~\ref{lem:shifted-current-covariance} at \(a=0\) gives
\(\mathcal L_{e_i}\overline\Pi_0=e_i\wedge(-H_i/(2t_i))\).
Corollary~\ref{cor:graded-covariance} therefore gives
\(\eta_{e_i}=t_i>0\). Proposition~\ref{prop:hamiltonian-recognition}
identifies each chart with nonnegative \(f_i\)-column as adapted
to \(e_i\).

\smallskip
\noindent\emph{Recovering the word cluster.}
For a reduced word \(w=s_{i_1}\cdots s_{i_d}\), write
\(w_{<t}=s_{i_1}\cdots s_{i_{t-1}}\).
Start with \(1\). At steps \(t=d,\ldots,1\), take the maximal divided
\(e_{i_t}\)-derivative and then multiply by \(f_{i_t}\). Each result
is a cluster monomial up to scalar by
Lemma~\ref{lem:adapted-maximal-derivative}, since \(f_{i_t}\) is frozen.

The resulting monomial is proportional to
\[ \prod_{t=1}^d D_{w_{<t}\Lambda_{i_t},\,w\Lambda_{i_t}} . \]
By \cite[Lemma~4.9]{FeiSchubert} its factors are exactly the
coordinates of the reverse order on \(U(w)\), up to scalars.

To verify the claim, follow the factor inserted at step \(t\).
Its right vector of weight \(w\Lambda_{i_t}\) is fixed by
\(N_+\cap wN_+w^{-1}\), where \(N_+\) is the positive unipotent
group. Since \(w\) is the minimal coset representative, this is
also the stabilizer in \(N_+\) of the corresponding Schubert point
in the partial flag variety. Thus the coefficient descends to the
cell, and the simple root operators there differentiate its left
covector. Before step \(k<t\)
the left weight is \(u\Lambda_{i_t}\) with
\(u=s_{i_{k+1}}\cdots s_{i_{t-1}}\). Since \(u^{-1}\alpha_{i_k}>0\),
the full rank-one string takes this weight to
\(s_{i_k}u\Lambda_{i_t}\). The last derivative in each string
remains nonzero on the cell, since otherwise the final reverse-order
minor would vanish there. By the Leibniz rule, the maximal divided
derivative of a product is the product of the maximal divided
derivatives. This proves the claim.

The same interval mutations with \(\tau\) fixed give the reverse
word in the translated seed. Its \(d=\dim U(w)\) variables other
than \(\tau\) remain pairwise nonassociated primes in \(S\) after
dehomogenization. Each divides the product above, so each is
proportional to a coordinate of the extended cluster of \(\Gamma\)
supporting that product. This accounts for all \(d\) coordinates,
with the terminal minors frozen in both clusters.

Both lifts to \(R\) restore \(\tau\) up to scalar, and every other
coordinate has order zero along \(\tau=0\).
Lemma~\ref{lem:intrinsic-exchange-row} thus identifies the lifts
and recovers the matrices up to the stated signs. Since the components
mutate independently, Lemma~\ref{lem:opposite-sign} gives invariance
of reddening under these sign changes and mutation.

Finally, \([K,J]=-J\) gives
\(R_z\Psi_1R_z^{-1}=\Psi_{z^{-1}}\). Rotation scales \(\tau\)
and each origin word minor, preserving the order of vanishing
along \(\tau=0\). Thus \(R_{a^{-1}}\) carries the translated seed
at one to \(\Sigma_a\) up to rescaling, and carries the spectral
seed to \(\Sigma_{\rm sp}(a)\) by definition.
\end{proof}

\subsection{Reddening of the translated seeds}\label{sec:reddening}
\begin{proof}[Proof of Theorem~\ref{thm:translated-reddening}]
\phantomsection\label{proof:all-node-reddening}
When \(M=1\), translation preserves the Schubert word seed, so
\cite[Lemma~5.1]{FeiSchubert} applies. For \(M>1\),
Theorem~\ref{supp:thm:next-common-spectral-seed} reduces the claim
to reddening of the spectral seed. We proved this for \(D,E\) on
page~\pageref{proof:de-spectral-reddening} and for \(G_2\) in
Section~\ref{proof:G2-spectral-reddening}.

For the neutral components in \(B,C,F_4\) we use
Theorem~\ref{supp:thm:uniform-double-bond} for a double bond and
Proposition~\ref{supp:prop:ordinary-branch-completion} for ordinary
branches. In the odd orthogonal case we first apply these results
at \(r-1\) in \(B_{n-1}\), then use
Lemma~\ref{supp:lem:odd-B-chamber-reddening}.
\end{proof}

This completes the construction of the affine raising chart on
page~\pageref{proof:affine-raising} and the proof of
Theorem~\ref{thm:untwisted-uniform-currents}.

\vspace{.5cm}
\addtocontents{toc}{\protect\addvspace{12pt plus 2pt}}
\bookmarksetup{startatroot}
\section*{Declaration of generative AI and AI-assisted technologies}
The author used \mbox{ChatGPT 6.0} to help develop proofs, including the
uniform reddening argument, to perform and check exact computations,
to write verification programs, and to edit the manuscript.
The author takes responsibility for the paper.

\bibliographystyle{amsplain}

\begin{thebibliography}{HKOTT}
\setlength{\baselineskip}{10.6pt}

\bibitem[AB]{AbedinBurban}
R.~Abedin and I.~Burban,
\emph{Algebraic geometry of Lie bialgebras defined by solutions of the
classical Yang--Baxter equation},
\href{https://doi.org/10.1007/s00220-021-04188-7}{Comm. Math. Phys. \textbf{387} (2021), 1051--1109}.

\bibitem[AK]{AK}
T.~Akasaka and M.~Kashiwara,
\emph{Finite-dimensional representations of quantum affine algebras},
\href{https://doi.org/10.2977/prims/1195145020}{Publ. Res. Inst. Math. Sci. \textbf{33} (1997), no.~5, 839--867}.

\bibitem[BK]{BK}
A.~Berenstein and D.~Kazhdan,
\href{https://arxiv.org/abs/math/0601391}{\emph{Geometric and unipotent crystals II: From unipotent bicrystals
to crystal bases}}, in \emph{Quantum Groups}, Contemp. Math.
\textbf{433}, Amer. Math. Soc., Providence, RI, 2007, 13--88.

\bibitem[BZ]{BZ}
A.~Berenstein and A.~Zelevinsky, \href{https://arxiv.org/abs/math/0404446}{\emph{Quantum cluster algebras}},
Adv. Math. \textbf{195} (2005), 405--455.

\bibitem[BS22]{BS7}
R.~Biswal and T.~Scrimshaw,
\emph{Kirillov--Reshetikhin crystals $B^{7,s}$ for type $E_7^{(1)}$},
\href{https://doi.org/10.1080/00927872.2021.1959923}{Comm. Algebra \textbf{50} (2022), no.~2, 508--523}.

\bibitem[BDF16]{w-BDF}
A.~Braverman, G.~Dobrovolska, and M.~Finkelberg,
  \emph{Gaiotto--Witten superpotential and {Whittaker} {$D$}-modules on
  monopoles}, Adv. Math. \textbf{300} (2016), 451--472,
  \href{https://arxiv.org/abs/1406.6671}{arXiv:1406.6671}.

\bibitem[BFN19]{de-BFN}
A.~Braverman, M.~Finkelberg, and H.~Nakajima,
\href{https://doi.org/10.4310/ATMP.2019.v23.n1.a3}{\emph{Coulomb branches of 3d \(\mathcal N=4\) quiver gauge theories and slices in the affine Grassmannian}},
Adv. Theor. Math. Phys. \textbf{23} (2019), no.~1, 75--166.
\href{https://arxiv.org/abs/1604.03625v5}{arXiv:1604.03625v5}.

\bibitem[BHIT]{COrbBHIT}
T.~Br\"ustle, S.~Hermes, K.~Igusa, and G.~Todorov,
\href{https://arxiv.org/abs/1503.07945}{\emph{Semi-invariant pictures and two conjectures on maximal green
sequences}}, J. Algebra \textbf{473} (2017), 80--109.

\bibitem[BM20]{de-BucherMachacek}
E.~Bucher and J.~Machacek,
\emph{Reddening sequences for Banff quivers and the class \(\mathcal P\)},
SIGMA \textbf{16} (2020), 049, 11~pp.
\href{https://arxiv.org/abs/1807.03359v3}{arXiv:1807.03359v3}.

\bibitem[CL1]{CaoLiTriangular}
P.~Cao and F.~Li, \href{https://doi.org/10.1007/s10801-018-0861-z}{\emph{Uniform column sign-coherence and the existence
of maximal green sequences}}, J. Algebraic Combin. \textbf{50} (2019),
403--417.

\bibitem[CL2]{CaoLiGPairs}
P.~Cao and F.~Li, \href{https://arxiv.org/abs/1803.05281}{\emph{The enough \(g\)-pairs property and denominator
vectors of cluster algebras}}, Math. Ann. \textbf{377} (2020), 1547--1572.

\bibitem[CM]{CM}
V.~Chari and A.~Moura,
\emph{The restricted Kirillov--Reshetikhin modules for the current
and twisted current algebras},
\href{https://doi.org/10.1007/s00220-006-0032-2}{Comm. Math. Phys. \textbf{266} (2006), no.~2, 431--454},
\href{https://arxiv.org/abs/math/0507584v2}{arXiv:math/0507584v2}.

\bibitem[CP91]{CPRankOne}
V.~Chari and A.~Pressley,
\emph{Quantum affine algebras},
\href{https://doi.org/10.1007/BF02102063}{Comm. Math. Phys. \textbf{142} (1991), 261--283}.

\bibitem[CP]{ChariPressley}
V.~Chari and A.~Pressley,
\emph{A Guide to Quantum Groups},
Cambridge University Press, Cambridge, 1994.

\bibitem[CPT]{CPTwisted}
V.~Chari and A.~Pressley,
\emph{Twisted quantum affine algebras},
\href{https://doi.org/10.1007/s002200050431}{Comm. Math. Phys. \textbf{196} (1998), no.~2, 461--476}.

\bibitem[CS09]{de-CS}
W.~J.~Cook and C.~M.~Sadowski,
\href{https://arxiv.org/abs/0901.4791}{\emph{On a symmetry of the category of integrable modules}},
New York J. Math. \textbf{15} (2009), 133--160.

\bibitem[DLM96]{de-DLM}
C.~Dong, H.~Li, and G.~Mason,
\href{https://arxiv.org/abs/q-alg/9504008}{\emph{Simple currents and extensions of vertex operator algebras}},
Comm. Math. Phys. \textbf{180} (1996), 671--707.

\bibitem[FeiC]{FeiCrystal}
J.~Fei,
\emph{Crystal structure of upper cluster algebras},
\href{https://arxiv.org/abs/2309.08326v4}{arXiv:2309.08326}, version~4 (2026).

\bibitem[FeiT]{FeiTheta}
J.~Fei,
\emph{Crystal structures on theta bases},
\href{https://hexagonmath.org/2611.00790v4}{Hexagon 2611.00790v4} (2026).

\bibitem[FeiS]{FeiSchubert}
J.~Fei,
\emph{Schubert Cox rings and root operators},
\href{https://hexagonmath.org/2611.00668v2}{Hexagon 2611.00668v2} (2026).

\bibitem[FLiu]{FeiLiu}
J.~Fei and T.~Liu, \emph{Common crystal lattices and upper global
bases for quantum cluster algebras},
\href{https://arxiv.org/abs/2611.38705v3}{arXiv:2611.38705v3} (2026).

\bibitem[FF08]{de-FF}
A.~J.~Feingold and S.~Fredenhagen,
\emph{A new perspective on the Frenkel--Zhu fusion rule theorem},
J. Algebra \textbf{320} (2008), 2079--2100.
\href{https://arxiv.org/abs/0710.1620v1}{arXiv:0710.1620v1}.

\bibitem[FKR18]{w-FKR}
M.~Finkelberg, A.~Kuznetsov, and L.~Rybnikov, \emph{Towards a
  cluster structure on trigonometric zastava}, Selecta Math. (N.S.) \textbf{24}
  (2018), no.~1, 187--225, with an appendix by G.~Dobrovolska.
  \href{https://arxiv.org/abs/1504.05605}{arXiv:1504.05605}.

\bibitem[FZ99]{de-FZminors}
S.~Fomin and A.~Zelevinsky,
\href{https://arxiv.org/abs/math/9802056}{\emph{Double Bruhat cells and total positivity}},
J. Amer. Math. Soc. \textbf{12} (1999), 335--380.

\bibitem[FZ]{FZIV}
S.~Fomin and A.~Zelevinsky, \href{https://arxiv.org/abs/math/0602259}{\emph{Cluster algebras IV: Coefficients}},
Compos. Math. \textbf{143} (2007), 112--164.

\bibitem[FK]{FK}
G.~Fourier and D.~Kus,
\emph{Demazure modules and Weyl modules: the twisted current case},
\href{https://doi.org/10.1090/S0002-9947-2013-05846-1}{Trans. Amer. Math. Soc. \textbf{365} (2013), no.~11, 6037--6064}.

\bibitem[FL07]{FL}
G.~Fourier and P.~Littelmann, \emph{Weyl modules, Demazure modules,
  KR-modules, crystals, fusion products and limit constructions}, Adv. Math.
  \textbf{211} (2007), no.~2, 566--593,
  \href{https://arxiv.org/abs/math/0509276v4}{arXiv:math/0509276v4}.

\bibitem[FOS09]{FOSNonexceptional}
G.~Fourier, M.~Okado, and A.~Schilling,
\href{https://arxiv.org/abs/0810.5067}{\emph{Kirillov--Reshetikhin crystals for nonexceptional types}},
Adv. Math. \textbf{222} (2009), 1080--1116.

\bibitem[FOS]{FOSPerfect}
G.~Fourier, M.~Okado, and A.~Schilling,
\href{https://arxiv.org/abs/0811.1604}{\emph{Perfectness of Kirillov--Reshetikhin crystals for nonexceptional
types}}, in \emph{Quantum Affine Algebras, Extended Affine Lie Algebras,
and Their Applications}, Contemp. Math. \textbf{506},
Amer. Math. Soc., Providence, RI, 2010, 127--143.

\bibitem[Fra]{Francone}
L.~Francone,
\emph{Cluster structures on Cox rings},
preprint, 2024.
\href{https://arxiv.org/abs/2412.04173}{arXiv:2412.04173}.

\bibitem[FraL]{FranconeLifting}
L.~Francone,
\emph{The minimal monomial lifting of cluster algebras I:
branching problems},
\href{https://doi.org/10.1016/j.aim.2026.111102}{Adv. Math. \textbf{500} (2026), 111102}.

\bibitem[Fre17]{w-Freudenburg}
G.~Freudenburg, \emph{Algebraic theory of locally nilpotent derivations},
  second ed., Encyclopaedia of Mathematical Sciences, vol. 136, Springer,
  Berlin, 2017.

\bibitem[GLS]{GLSFlags}
C.~Gei\ss, B.~Leclerc, and J.~Schr\"oer,
\emph{Partial flag varieties and preprojective algebras},
\href{https://doi.org/10.5802/aif.2371}{Ann. Inst. Fourier (Grenoble) \textbf{58} (2008), no.~3, 825--876}.

\bibitem[GSV03]{w-GSVPoisson}
M.~Gekhtman, M.~Shapiro, and A.~Vainshtein, \emph{Cluster algebras
  and {Poisson} geometry}, Mosc. Math. J. \textbf{3} (2003), no.~3, 899--934,
  \href{https://arxiv.org/abs/math/0208033}{arXiv:math/0208033}.

\bibitem[GSV11]{w-GSV}
M.~Gekhtman, M.~Shapiro, and A.~Vainshtein, \emph{Generalized {B\"acklund--Darboux} transformations for
  {Coxeter--Toda} flows from a cluster algebra perspective}, Acta Math.
  \textbf{206} (2011), no.~2, 245--310,
  \href{https://arxiv.org/abs/0906.1364}{arXiv:0906.1364}.

\bibitem[GY]{GYIntegral}
K.~R.~Goodearl and M.~T.~Yakimov,
\emph{Integral quantum cluster structures},
\href{https://doi.org/10.1215/00127094-2020-0061}{Duke Math. J. \textbf{170} (2021), no.~6, 1137--1200}.

\bibitem[GHKK]{GHKK}
M.~Gross, P.~Hacking, S.~Keel, and M.~Kontsevich,
\emph{Canonical bases for cluster algebras},
\href{https://doi.org/10.1090/jams/890}{J. Amer. Math. Soc. \textbf{31} (2018), no.~2, 497--608},
\href{https://arxiv.org/abs/1411.1394}{arXiv:1411.1394}.

\bibitem[HKOTT]{HKOTT}
G.~Hatayama, A.~Kuniba, M.~Okado, T.~Takagi, and Z.~Tsuboi,
\href{https://arxiv.org/abs/math/0102113}{\emph{Paths, crystals and fermionic formulae}}, in
\emph{MathPhys Odyssey 2001}, Progr. Math. Phys. \textbf{23},
Birkh\"auser, Boston, 2002, 205--272.

\bibitem[HKOTY]{HKOTY}
G.~Hatayama, A.~Kuniba, M.~Okado, T.~Takagi, and Y.~Yamada,
\href{https://arxiv.org/abs/math/9812022}{\emph{Remarks on fermionic formula}}, in
\emph{Recent Developments in Quantum Affine Algebras and Related
Topics}, Contemp. Math. \textbf{248}, Amer. Math. Soc.,
Providence, RI, 1999, 243--291.

\bibitem[Her]{HernandezTwisted}
D.~Hernandez, \href{https://arxiv.org/abs/0704.2838}{\emph{Kirillov--Reshetikhin conjecture: the general case}},
Int. Math. Res. Not. IMRN (2010), no.~1, 149--193.

\bibitem[Hir]{HiroshimaMinuscule}
T.~Hiroshima, \emph{Perfectness of Kirillov--Reshetikhin crystals
$B^{r,s}$ for types $E_6^{(1)}$ and $E_7^{(1)}$ with a minuscule
node $r$}, \href{https://arxiv.org/abs/2107.08614v3}{arXiv:2107.08614v3}
(2021).

\bibitem[Jan]{JangMinuscule}
I.-S.~Jang, \emph{A combinatorial realization of Kirillov--Reshetikhin
crystals for type $E$ arising from translations},
\href{https://doi.org/10.1016/j.jalgebra.2021.11.050}{J. Algebra \textbf{595} (2022), 660--694}.

\bibitem[JS26]{JangScrimshaw}
I.-S.~Jang and T.~Scrimshaw,
\emph{Special Kirillov--Reshetikhin crystals},
\href{https://arxiv.org/abs/2608.27949}{arXiv:2608.27949} (2026).

\bibitem[JS10]{JS}
B.~Jones and A.~Schilling,
\href{https://arxiv.org/abs/0909.2442}{\emph{Affine structures and a tableau model for $E_6$ crystals}},
J. Algebra \textbf{324} (2010), 2512--2542.

\bibitem[Kac]{Kac}
V.~G.~Kac,
\emph{Infinite-Dimensional Lie Algebras}, 3rd ed.,
Cambridge University Press, Cambridge, 1990.

\bibitem[KPW22]{de-KPW}
J.~Kamnitzer, K.~Pham, and A.~Weekes,
\href{https://doi.org/10.1016/j.aim.2022.108281}{\emph{Hamiltonian reduction for affine Grassmannian slices and truncated shifted Yangians}},
Adv. Math. \textbf{399} (2022), 108281.
\href{https://arxiv.org/abs/2009.11791v3}{arXiv:2009.11791v3}.

\bibitem[KWWY14]{w-KWWY}
J.~Kamnitzer, B.~Webster, A.~Weekes, and O.~Yacobi, \emph{Yangians and
  quantizations of slices in the affine {Grassmannian}}, Algebra Number Theory
  \textbf{8} (2014), no.~4, 857--893,
  \href{https://arxiv.org/abs/1209.0349}{arXiv:1209.0349}.

\bibitem[Kang]{KangA2}
S.-J.~Kang, \emph{Young wall model for $A_2^{(2)}$-type adjoint crystals},
\href{https://doi.org/10.1080/00927872.2017.1404088}{Comm. Algebra \textbf{46} (2018), 2862--2889}.

\bibitem[KK]{KKHead}
S.-J.~Kang and M.~Kashiwara,
\emph{Quantized affine algebras and crystals with core},
\href{https://doi.org/10.1007/s002200050410}{Comm. Math. Phys. \textbf{195} (1998), no.~3, 725--740},
\href{https://arxiv.org/abs/q-alg/9710008}{arXiv:q-alg/9710008}.

\bibitem[KKM92]{KKM}
S.-J.~Kang, M.~Kashiwara, K.~C.~Misra, T.~Miwa,
T.~Nakashima, and A.~Nakayashiki,
\emph{Perfect crystals of quantum affine Lie algebras},
Duke Math. J. \textbf{68} (1992), no.~3, 499--607.

\bibitem[KMOY07]{KMOY}
M.~Kashiwara, K.~C.~Misra, M.~Okado, and D.~Yamada,
\href{https://arxiv.org/abs/math/0610873}{\emph{Perfect crystals for $U_q(D_4^{(3)})$}},
J. Algebra \textbf{317} (2007), 392--423.

\bibitem[KNO]{KNO}
M.~Kashiwara, T.~Nakashima, and M.~Okado,
\href{https://arxiv.org/abs/math/0512657}{\emph{Affine geometric crystals and limit of perfect crystals}},
Trans. Amer. Math. Soc. \textbf{360} (2008), 3645--3686.

\bibitem[Kel20]{de-KellerMGS}
B.~Keller, with an appendix by L.~Demonet,
\href{https://doi.org/10.1090/conm/758/15239}{\emph{A survey on maximal green sequences}},
in \emph{Representation Theory and Beyond}, Contemp. Math. \textbf{758},
Amer. Math. Soc., Providence, RI, 2020, 267--286.

\bibitem[KP21]{de-KP}
V.~Krylov and I.~Perunov,
\href{https://doi.org/10.1016/j.aim.2021.108034}{\emph{Almost dominant generalized slices and convolution diagrams over them}},
Adv. Math. \textbf{392} (2021), 108034.
\href{https://arxiv.org/abs/1903.08277v5}{arXiv:1903.08277v5}.

\bibitem[Kum]{Kumar}
S.~Kumar,
\emph{Kac--Moody Groups, Their Flag Varieties and Representation Theory},
\href{https://doi.org/10.1007/978-1-4612-0105-2}{Progr. Math. \textbf{204}, Birkh\"auser, Boston, MA, 2002}.

\bibitem[KV]{KV}
D.~Kus and R.~Venkatesh,
\emph{Twisted Demazure modules, fusion product decomposition and twisted $Q$-systems},
\href{https://doi.org/10.1090/ert/478}{Represent. Theory \textbf{20} (2016), 94--127}.

\bibitem[LNSSS]{LNSSS}
C.~Lenart, S.~Naito, D.~Sagaki, A.~Schilling, and M.~Shimozono,
\emph{A uniform model for Kirillov--Reshetikhin crystals II:
Alcove model, path model, and $P=X$},
\href{https://doi.org/10.1093/imrn/rnw129}{Int. Math. Res. Not. IMRN (2017), no.~14, 4259--4319}.

\bibitem[LS]{LenartScrimshaw}
C.~Lenart and T.~Scrimshaw,
\emph{On higher level Kirillov--Reshetikhin crystals,
Demazure crystals, and related uniform models},
\href{https://doi.org/10.1016/j.jalgebra.2019.07.036}{J. Algebra \textbf{539} (2019), 285--304}.

\bibitem[Lin]{LinTwisted}
M.~S.~Lin, \emph{Twisted fusion products and quantum twisted
$Q$-systems}, \href{https://doi.org/10.3842/SIGMA.2025.041}{SIGMA \textbf{21} (2025), 041}.

\bibitem[Liu26]{de-Liu}
T.~Liu,
\emph{Categorified cluster structures on Coulomb branches of certain star-shaped quivers},
\href{https://arxiv.org/abs/2610.11427v2}{arXiv:2610.11427v2} (2026).

\bibitem[Mil]{Milne}
J.~S.~Milne,
\emph{Algebraic Groups: The Theory of Group Schemes of Finite Type over a Field},
Cambridge Studies in Advanced Mathematics \textbf{170},
Cambridge University Press, Cambridge, 2017.
\href{https://www.jmilne.org/math/Books/iAG2017.pdf}{Author's book text}.

\bibitem[MMO]{MMOG2}
K.~C.~Misra, M.~Mohamad, and M.~Okado,
\href{https://arxiv.org/abs/0911.2579}{\emph{Zero action on perfect crystals for $U_q(G_2^{(1)})$}},
SIGMA \textbf{6} (2010), 022.

\bibitem[NSag]{NaitoSagaki}
S.~Naito and D.~Sagaki, \href{https://arxiv.org/abs/math/0503287}{\emph{Construction of perfect crystals
conjecturally corresponding to Kirillov--Reshetikhin modules over
twisted quantum affine algebras}}, Comm. Math. Phys. \textbf{263}
(2006), 749--787.

\bibitem[NW23]{w-NW}
H.~Nakajima and A.~Weekes, \emph{Coulomb branches of quiver gauge
  theories with symmetrizers}, J. Eur. Math. Soc. (JEMS) \textbf{25} (2023),
  no.~1, 203--230, \href{https://arxiv.org/abs/1907.06552}{arXiv:1907.06552}.

\bibitem[NZ]{NZTropical}
T.~Nakanishi and A.~Zelevinsky, \href{https://arxiv.org/abs/1101.3736}{\emph{On tropical dualities in cluster
algebras}}, Contemp. Math. \textbf{565} (2012), 217--226.

\bibitem[Nao17]{NaoiFusion}
K.~Naoi, \emph{Tensor products of Kirillov--Reshetikhin modules and
fusion products}, \href{https://doi.org/10.1093/imrn/rnw183}{Int. Math. Res. Not. IMRN \textbf{2017} (2017), no.~18, 5667--5709}.

\bibitem[Nao]{NaoiG2}
K.~Naoi,
\emph{Existence of Kirillov--Reshetikhin crystals of type $G_2^{(1)}$
and $D_4^{(3)}$}, \href{https://doi.org/10.1016/j.jalgebra.2018.06.029}{J. Algebra \textbf{512} (2018), 47--65}.

\bibitem[NScr]{NaoiScrimshaw}
K.~Naoi and T.~Scrimshaw, \href{https://arxiv.org/abs/1903.11681}{\emph{Existence of Kirillov--Reshetikhin
crystals for near adjoint nodes in exceptional types}},
J. Pure Appl. Algebra \textbf{225} (2021), 106593.

\bibitem[Oka13]{OkadoSimilarity}
M.~Okado, \href{https://arxiv.org/abs/1212.0353}{\emph{Simplicity and similarity of Kirillov--Reshetikhin crystals}},
in \emph{Recent Developments in Algebraic and Combinatorial Aspects of
Representation Theory}, Contemp. Math. \textbf{602}, Amer. Math. Soc.,
Providence, RI, 2013, 183--194.

\bibitem[OS08]{OSExistence}
M.~Okado and A.~Schilling,
\href{https://arxiv.org/abs/0706.2224}{\emph{Existence of Kirillov--Reshetikhin crystals for nonexceptional types}},
Represent. Theory \textbf{12} (2008), 186--207.
Erratum, ibid., 499--500.

\bibitem[OSS18]{OSSVirtual}
M.~Okado, A.~Schilling, and T.~Scrimshaw,
\emph{Rigged configuration bijection and proof of the $X=M$
conjecture for nonexceptional affine types},
\href{https://doi.org/10.1016/j.jalgebra.2018.08.031}{J. Algebra \textbf{516} (2018), 1--37}.

\bibitem[Pol]{PolishchukPoisson}
A.~Polishchuk, \emph{Algebraic geometry of Poisson brackets},
J. Math. Sci. \textbf{84} (1997), no.~5, 1413--1444.
\href{https://pages.uoregon.edu/apolish/alg-geom-poisson.pdf}{Author's manuscript}.

\bibitem[Pop]{Popov}
V.~L.~Popov,
\emph{Picard groups of homogeneous spaces of linear algebraic groups
and one-dimensional homogeneous vector bundles},
Math. USSR-Izv. \textbf{8} (1974), no.~2,
\href{https://doi.org/10.1070/IM1974v008n02ABEH002107}{301--327}.

\bibitem[ST]{ST}
A.~Schilling and P.~Tingley,
\href{https://arxiv.org/abs/1104.2359}{\emph{Demazure crystals, Kirillov--Reshetikhin crystals, and the energy
function}}, Electron. J. Combin. \textbf{19} (2012), no.~2, Paper~4.

\bibitem[SS]{SS}
G.~Schrader and A.~Shapiro,
\emph{$K$-theoretic Coulomb branches of quiver gauge theories and cluster varieties},
\href{https://arxiv.org/abs/1910.03186v2}{arXiv:1910.03186v2} (2026).

\bibitem[Sco]{Scott}
J.~S.~Scott,
\emph{Grassmannians and cluster algebras},
\href{https://doi.org/10.1112/S0024611505015571}{Proc. London Math. Soc. (3) \textbf{92} (2006), no.~2, 345--380}.

\bibitem[Sta]{Stacks}
The Stacks Project Authors,
\emph{The Stacks Project}.
\href{https://stacks.math.columbia.edu}{stacks.math.columbia.edu}.

\bibitem[Yam]{YamaneG2}
S.~Yamane, \href{https://arxiv.org/abs/q-alg/9712012}{\emph{Perfect crystals of $U_q(G_2^{(1)})$}},
J. Algebra \textbf{210} (1998), 440--486.

\end{thebibliography}
\bookmarksetup{startatroot}

\end{document}